\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{bm}
\usepackage{amsmath,amssymb,mathtools,mathrsfs}
\usepackage{booktabs,array}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage{enumitem,graphicx,longtable,tabularx}
\usepackage[dvipsnames]{xcolor}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,
 bookmarksnumbered=true,pdflang={en},
 pdftitle={Integral linearization of excellent Frobenius and canonical lifts of Laurent pencils},pdfauthor={Santiago Pineda Montoya}]{hyperref}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}
\DeclareMathSizes{8.15}{8.15}{6}{5}
\allowdisplaybreaks[2]
\setlist{topsep=4pt,itemsep=2pt,parsep=1pt,leftmargin=7mm}
\definecolor{mar}{HTML}{125C60}
\definecolor{tinta}{HTML}{132E3C}
\definecolor{ocre}{HTML}{894722}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}

\theoremstyle{plain}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\theoremstyle{plain}
\newtheorem{mainthm}{Theorem}

\title[Excellent Frobenius and canonical lifts]{Integral linearization of excellent Frobenius and canonical lifts of Laurent pencils}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\subjclass[2020]{Primary 14F30, 14G17. Secondary 14D15, 14J32, 11S40}
\keywords{Excellent Frobenius, Cartier operator, canonical lifts, Dwork crystals, Calabi--Yau varieties, algebraic correspondences}
\date{}
\begin{document}
\begin{abstract}
We prove an integral analytic linearization of excellent Frobenius on every nonzero residue disk satisfying the symmetry, prime and two Hasse--Witt conditions of Beukers and Vlasenko. The multiplier is the ratio of the slope-one and unit Cartier eigenvalues. Each iteration gains exactly one digit, and the off-diagonal Cartier coefficient evaluated at equal parameters is an isometric coordinate. We prove Yu Fu's Conjecture 1.7 at every Witt length for smooth proper Calabi--Yau families with Bloch--Kato 2-ordinary special fibre, assuming that the marked disk contains the Brantner--Taelman canonical lift and a generic correspondence over the same parameter acts nontrivially on top forms. The correspondence may have arbitrary degree and ramification and need not specialize at the canonical point. We verify the comparison and disk membership for the Hulek--Verrill quotient, the resolved mirror quartic and a simplicial elliptic pencil. An elliptic construction attains the degree bound for loss of precision and shows why infinitely many fibrewise isogenies alone do not suffice.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

A Frobenius lift selected by Laurent coefficients and a canonical deformation selected by a period map give two ways of singling out a point of a residue disk. Yu Fu asks when they select the same point \cite[\S\S1.3, 2.4, Conjecture 1.7]{Fu}. The first construction belongs to the theory of Dwork crystals of Beukers and Vlasenko \cite[\S7]{BV}. The second uses the deformation group of Brantner and Taelman \cite[Theorem 8.28 and Definition 8.31]{BT}. The difficulty is to relate a calculation of Laurent coefficients on the torus to the period of the whole smooth proper fibre. Even the natural compactification of the Laurent cut can be singular. We first give a metric description of the Laurent construction. We then compare the two distinguished points by transporting one Frobenius class across a correspondence.

\subsection{Two integral coordinates}
Fix an odd prime $p$, put $k=\mathbb F_p$, $W=W(k)=\mathbb Z_p$, $K=W[1/p]$, $W_h=W/p^hW$ for $h\ge1$, and $W_\infty=W$. We normalize $v_p(p)=1$, $v_p(0)=+\infty$. Let $a\in k^\times$ and write
\[
 D_a(R)=\{s\in R:s\bmod p=a\}\qquad(R=W_h,\ 1\le h\le\infty).
\]
Let $d\ge1$. Write $x=(x_1,\ldots,x_{d+1})$, $f_T=1-Tg(x)$ for an integral Laurent polynomial $g$, and $\theta=T\,d/dT$. We use the completely symmetric case of \cite[\S2.2]{Fu}. The convex hull $\Delta$ of the exponents is full dimensional with zero interior and facets at lattice distance one. Its only nonzero lattice points are its vertices. A finite group of lattice symmetries preserving $g$ acts transitively on them. The prime divides none of the group order, the common vertex coefficient $c_g$ and the index of the lattice generated by the support. The two Dwork tests are invertibility of the first Hasse--Witt scalar and of the second Hasse--Witt determinant divided by $p$, with the extraction formula in \eqref{eq:tests}.

Cartier extracts coefficients indexed by $p$ times an exponent and divides their indices by $p$. The level-two quotient is obtained from the completed module of invariant admissible fractions by killing the elements whose successive Cartier images are divisible by $p^{2j}$ at step $j$ for every $j\ge1$. Section~\ref{sec:setup} specifies the numerator and target conventions. Under the two tests the ordered basis of \cite[Corollary~5.9 and (20)]{BV} is
\[
       e_0(T)=1/f_T,\qquad e_1(T)=\theta e_0(T)=Tg/f_T^2 .
\]
For $s,u\in D_a(W)$ use the coefficient lift $T\mapsto us^{-p}T^p$, equal to the identity on $W$. Write $C_{s,u}$ for the specialized Cartier matrix, with images in rows, $C_s=C_{s,s}$ and $\lambda_1(s,u)=(C_{s,u})_{01}$. Thus $\lambda_1(s,u)$ multiplies $e_1(u)$ in the image of $e_0(s)$. The excellent Frobenius lift $\sigma_{\rm exc}$ of \cite[Theorem~7.3, Lemma~7.13 and Definition~7.14]{BV} satisfies $\lambda_1(s,\sigma_{\rm exc}(s))=0$. The entry studied here uses the same input and output parameter. Set
\[
 L_D(s)=\lambda_1(s,s),\qquad h_D=[x^0](1-ag)^{p-1}\in k,
\]
where $[x^0]$ takes the constant Laurent coefficient after reduction.

\begin{mainthm}[Integral linearization and the Cartier coordinate]\label{thm:isometry}
Under the Laurent hypotheses of Section~\ref{sec:setup}, $L_D$ maps $D_a(W)$ isometrically and bijectively onto $pW$. Its zero $\xi$ is the unique fixed point of $\sigma_{\rm exc}$. For $s\ne t$ in this disk,
\begin{equation}\label{eq:isometryintro}
 v_p(L_D(s)-L_D(t))=v_p(s-t),\qquad
 \frac{L_D(s)-L_D(t)}{s-t}\equiv-\frac{h_D}{a}\pmod p .
\end{equation}
Both $x\mapsto L_D(\xi+px)/p$ and its inverse are given by restricted power series over $W$, meaning that their coefficients tend to zero. Reduction gives bijections $D_a(W_h)\simeq pW_h$ at all finite lengths. At each fixed $s$, $u\mapsto\lambda_1(s,u)$ is also an analytic isometric bijection onto $pW$, with unique zero $\sigma_{\rm exc}(s)$.

Let $\alpha,\beta$ be the eigenvalues of $C_\xi$ of valuations zero and one, respectively. Put $\mu_{\rm exc}=\beta/\alpha$. There is an isometry $\tau_{\rm lin}:D_a(W)\xrightarrow{\sim}pW$ with the same restricted-series property such that
\[
 \tau_{\rm lin}(\xi)=0,\qquad \tau_{\rm lin}'(\xi)=1,\qquad
 \tau_{\rm lin}(\sigma_{\rm exc}(s))=\mu_{\rm exc}\tau_{\rm lin}(s).
\]
In particular, for all $j\ge0$,
\[
 v_p(\sigma_{\rm exc}^j(s)-\sigma_{\rm exc}^j(t))=j+v_p(s-t).
\]
\end{mainthm}

Thus a difference of Cartier entries measures the full distance between two parameters, even if neither parameter is fixed. The two coordinates have different purposes. The diagonal evaluation detects the fixed point directly, while $\tau_{\rm lin}$ makes every iterate linear. Beukers and Vlasenko already give a functional equation in the formal coordinate $q(T)$ at $T=0$ defined from the regular and logarithmic solutions $F_0,F_0\log T+G_0$ of their second-order equation by $q(T)=T\exp(G_0/F_0)$. In this normalization $q(\sigma_{\rm exc}(T))=c_g^{p-1}q(T)^p$ \cite[proof of Theorem~7.3]{BV}. Our coordinate is centered at a fixed point on a nonzero residue disk. We require no analytic continuation of $q$ to that disk. Theorems~\ref{thm:analytic-coordinate} and~\ref{thm:linearization} prove Theorem~\ref{thm:isometry} using only the Laurent pencil.

\subsection{The marked question}
Let $S/W$ be a smooth relative curve, $\bar t\in S(k)$, and $T$ an \'etale local coordinate with $T(\bar t)=a$. Let $\mathscr X/S$ be a smooth proper family of geometrically integral Calabi--Yau $d$-folds, $d\ge1$, with marked special fibre $X_0=\mathscr X_{\bar t}$. We use triviality of the canonical bundle and work locally with a relative volume generator $w$. Such a generator is obtained from the direct image of the relative canonical bundle by cohomology and base change, since the dimension of the space of top forms is constantly one. Shrink about $\bar t$ whenever necessary. Fix the polarized or equivariant deformation problem. Its space $\operatorname{Def}(X_0)$ classifies lifts with an identification of the reduction with $X_0$ and the chosen auxiliary structure. Write $\widehat S_{\bar t}$ for the formal completion at $\bar t$. The classifying morphism is
\[
 \iota:\widehat S_{\bar t}\longrightarrow\operatorname{Def}(X_0),
 \qquad t\longmapsto [\mathscr X_t,\ \mathscr X_t\otimes k\simeq X_0].
\]
The marking is the one coming from the family. At infinite length we take the compatible formal object. We identify points of this disk with their $T$-values, writing $s$ for a lift in $W$. The symbol $\sigma_{\rm exc}(t)$ denotes the point whose coordinate is obtained by evaluating the excellent Frobenius at $T(t)$.

Formal \'etaleness identifies the points of the disk over $W_h$ with $D_a(W_h)$. Here is the setting of \cite[\S1.3]{Fu}. The fibre is $1$-ordinary in the sense that absolute Frobenius is bijective on $H^d(X_0,\mathcal O_{X_0})$, the level-two Dwork quotient and excellent Frobenius are defined, and $\iota$ identifies the disk with a one-dimensional polarized or equivariant formal subscheme $\mathcal D_{\bar t}$. The Achinger--Zdanowicz lift \cite[Corollary 4.1.3 in the arXiv version]{AZ}, marked using $X_0^{(p)}\simeq X_0$, is assumed to be in $\mathcal D_{\bar t}(W_2)$. Immediately before Conjecture 1.7 Fu assumes in addition that the Brantner--Taelman deformation group exists and its canonical formal point belongs to $\mathcal D_{\bar t}$. Denote the unit in that group by $e$.

\begin{conjecture}[Fu]\label{conj:fu}
For every $t\in\widehat S_{\bar t}(W(k))$ one has
\[
             \sigma_{\rm exc}(t)=t\quad\Longleftrightarrow\quad\iota(t)=e .
\]
\end{conjecture}

In particular membership of the unit in the given disk is an input to the general question. The assertion about $W_2$ alone would not give this membership. The original quantifier is over $W(k)$. For comparison, \cite[\S2.4]{Fu} also uses the hypotheses of \cite[\S\S1.1--1.2]{Grabowski} on the marked lifts at length two, including freeness and Hodge to de Rham degeneration. Write $\operatorname{gr}^i=\operatorname{Fil}^i/\operatorname{Fil}^{i+1}$ for the graded pieces of the Hodge filtration on de Rham cohomology. Put $f_a=1-ag$ over $k$ and denote the reduction of the level-two quotient at $a$ by $\bar Q$. Let $\bar L$ be generated by $1/f_a$. The prescribed residue comparisons identify $\bar L$ with $\operatorname{gr}^d H^d_{\rm dR}(X_0/k)$ and $\bar Q/\bar L$ with the line $I$ in $\operatorname{gr}^{d-1}$ obtained by Kodaira--Spencer contraction with the volume. A line in $\operatorname{gr}^1$ dual to $I$ is chosen using polarization. These normalizations serve the equality of obstruction \emph{maps} in Conjecture 1.6. We compare marked points. The proof works with a single pairing and leaves the equality of normalized maps in Conjecture 1.6 separate.

\subsection{The meaning of a Laurent model}
In \cite[\S\S1.1, 1.2, 2.4]{Fu} a Laurent model is attached to the family itself. The coordinate $T$ is fixed before the comparison data in \S2.4 are specified. The residue assumptions there identify two reduced lines. They do not define what presentations of the generic family are admitted. There is no general definition there in terms of cycles, or assertion that the two residual lines construct such a cycle. Moreover the example in \cite[\S\S1.2, 6.1]{Fu} involves a quotient. Requiring that the proper family itself contain the torus cut as an open would unnecessarily restrict this example. The mirror quartic of \cite[\S8.1]{Fu} has an open given by the cut itself. We isolate the common geometric feature of these two constructions.

Take the component of $S_K$ through the disk and put $F=K(S_K)$ on this component. Let $\widetilde Z/F$ be a smooth projective resolution of the toric closure of $1-Tg=0$, with residue form
\[
 \eta=\operatorname{Res}_{f_T=0}\frac{\Omega}{f_T},\qquad
 \Omega=\bigwedge_{i=1}^{d+1}d\log x_i .
\]
Write $\mathrm{CH}^d$ for codimension-$d$ cycles modulo rational equivalence. A subscript $\mathbb Q$ denotes rational coefficients. For a component with projections $u$ to the proper family and $v$ to the resolution, its action on top forms is $v_*u^*$ on a resolution of the component, using the trace on differentials. We use the following condition.
\begin{equation}\tag{G}\label{eq:G}
\begin{gathered}
 \text{For some finite }F'/F\text{ there is }\Gamma\in
 {\rm CH}^d(\mathscr X_{F'}\times_{F'}\widetilde Z_{F'})_{\mathbb Q}
 \text{ with}\\
                  \Gamma_*w=r\eta,\qquad r\in (F')^\times .
\end{gathered}
\end{equation}
Both factors are pulled back along the very same $T$. We extend the action linearly. One may equivalently ask for a cycle representative with nonzero trace. Indeed the trace formula agrees with the cohomological action on top forms, as checked by integration in Lemma~\ref{lem:constant}. This action factors through rational equivalence by the cycle class map. All our constructions can be made with representatives. The form $\eta$ spans the space of top forms by Lemma~\ref{lem:residue}. A field extension allows a choice of component or branch. Replacing $T$ on just one side by a coordinate that agrees with it after reduction is a different operation.

For $j\ge1$ let $B^j$ be the image of the differential in degree $j$ in the de Rham complex pushed forward by relative Frobenius $X_0\to X_0^{(p)}$. Bloch--Kato $q$-ordinarity means that $H^i(X_0^{(p)},B^j)=0$ for all $i$ and $1\le j\le q$. The torsion condition on constant \'etale coefficients in \cite[Theorem~8.28]{BT} follows here from Lemma~\ref{lem:unit-constants}. We use a marked unit in the chosen problem, with equality tested on marked lifts.

\begin{mainthm}[The canonical parameter]\label{thm:main}
Assume the Laurent hypotheses of Section~\ref{sec:setup}, the smooth proper marked setting above with $\iota$ identifying the disk with its image, and \eqref{eq:G}. Suppose $X_0$ is Bloch--Kato $2$-ordinary and $e$ belongs to the disk. Write $s_*$ for its unique parameter. Then $\xi=s_*$ and for every $s\equiv a\bmod p$ in $W$,
\[
       v_p(\lambda_1(s,s))=v_p(\sigma_{\rm exc}(s)-s)=v_p(s-s_*).
\]
For every $1\le h\le\infty$ and every $t\in\widehat S_{\bar t}(W_h)$,
\[
 \sigma_{\rm exc}(t)=t\quad\Longleftrightarrow\quad
 T(t)=s_*\ \text{in } W_h\quad\Longleftrightarrow\quad
 \iota(t)=e|_{W_h}.
\]
At infinite length this is Conjecture~\ref{conj:fu} in the stated geometric setting.
\end{mainthm}

The correspondence can be absent at $s_*$. Its action near $s_*$ is enough. Theorem~\ref{thm:near} uses nearby cycles with controlled loss, while Propositions~\ref{prop:quotient} and~\ref{prop:bounded} use rational Frobenius maps at a single point in opposite directions. Corollary~\ref{cor:weakperiod} isolates a one-way result even in the absence of a deformation-group equivalence. These alternatives separate the comparison of points from any assertion that all cohomological maps arise from cycles.

\begin{corollary}\label{cor:maps}
Condition \eqref{eq:G} holds for a birational Laurent presentation and for a dominant generically finite rational map in either direction after a finite extension of $F$. This includes a smooth proper model of a generically finite quotient of the pencil with a volume generator. There is no restriction on the degree $m$ or on ramification. On good nearby fibres the graph costs at most $v_p(m)$ digits of precision in the pairing estimate.
\end{corollary}

This includes maps with $p\mid m$. The distinction between a bounded loss and a loss proportional to the precision is essential when one passes to the limit. Theorem~\ref{thm:models} gives intrinsic tests for \eqref{eq:G}, including a criterion on an uncountable set of fibres which requires no uniform degree bound.

\begin{corollary}\label{cor:hvintro}
For the Hulek--Verrill quotient of \cite[\S6.1]{Fu} let $p>5$ and $a\in\mathbb F_p^\times$ with
$(1-a)(1-9a)(1-25a)\ne0$. If both Dwork tests are units at $a$, all conclusions of Theorem~\ref{thm:main} hold. In this statement the marked disk contains the canonical lift without an extra membership assumption.
\end{corollary}

\begin{corollary}\label{cor:k3intro}
Consider the resolved mirror quartic of \cite[\S8.1]{Fu} with Laurent polynomial $x_1+x_2+x_3+(x_1x_2x_3)^{-1}$. For $p>3$, $a\in k^\times$, $(4a)^4\ne1$ and both Dwork tests invertible, the marked disk contains the canonical lift and all conclusions of Theorem~\ref{thm:main} hold.
\end{corollary}

The two corollaries settle the geometric comparison for the two applications of \cite[\S\S6, 8]{Fu} on the stated loci. The first uses a quotient of degree ten. The second uses nineteen divisor classes on a K3 surface. In both cases we prove that the marked parameter varies in the required direction. Theorem~\ref{thm:elliptic} gives an application in dimension one. Proposition~\ref{prop:translate} shows that even agreement of the geometric data to any prescribed finite precision cannot replace a relation at the same parameter. This tests a weakening of the model hypothesis. It does not refute Fu's conjecture for geometric models. Thus under the birational or covering meanings of model the needed implication is proved. A broader usage would require a theorem deriving one of the sufficient comparisons from the extra structure meant by the word model. Theorem~\ref{thm:countable} shows exactly how a sequence of fibrewise isogenies can fail to provide the necessary precision, while Corollary~\ref{cor:presentations} gives a positive result for maps in a single family of finite type. We make no necessity claim for algebraic correspondences.

\subsection{Relation to previous comparison results}
Fu's fixedness criterion \cite[Theorem 1.1 and Lemma 3.1]{Fu} and his comparison at length two in the attractor example concern complementary aspects of the problem. Our method pairs a single slope-one class with the volume on the proper family. It accommodates a singular cut, a correspondence missing at the desired parameter and a Frobenius comparison valid only for an iterate. The argument for the threefold uses no conjectural modular decomposition. Determining whether the particular rational number $-1/7$ is the canonical coordinate is a separate application in Corollary~\ref{cor:attractor}.

\section{Proof strategy and dependencies}\label{sec:strategy}

The two main assertions have different inputs. Theorem~\ref{thm:isometry} is a statement about fractions. Its proof runs from Section~\ref{sec:setup} directly to the transport lemma in Section~\ref{sec:cartier}. The comparison of Theorem~\ref{thm:main} also requires a geometric realization of the matrix and the vanishing of a period.

\subsection{Changing the Cartier frame}
For $s=\xi+px$ and $u=\xi+py$, write $A(x)$ for the matrix expressing the two basis elements at $s$ in the fixed quotient at $\xi$ by expansion in powers of $s-\xi$. The key identity is
\[
 C_{s,u}=A(x)C_\xi A(y)^{-1},\qquad
 A(x)\equiv I_2\bmod p,\qquad A_{01}(x)\equiv px/\xi\bmod p^2 .
\]
Here $I_2$ is the identity matrix. The letters $x,y$ in this formula are scalar disk coordinates. The torus variables do not occur in the matrix. The first row of $C_\xi$ ends in zero. The two diagonal entries of $C_\xi$ have distinct valuations. Conjugation therefore controls the diagonal evaluation $s\mapsto\lambda_1(s,s)$, while the action on the ratio of the entries in the transported first row gives the linearizing coordinate. In the geometric construction a second matrix arises from pullback on cohomology. Theorem~\ref{thm:cartier} identifies the two matrices exactly by a pairing at all pole orders.

\subsection{A single pairing}
The slope of an eigenvalue of crystalline Frobenius is its $p$-adic valuation, and slope spaces include the generalized eigenspaces. Let $\langle\, ,\,\rangle$ denote cup product followed by the top trace. On a nearby fibre where the cut and cycle have good characteristic-zero presentations we construct an integral class $v_s$ in the slope-one space of the proper fibre, possibly zero. For a scalar $c_s$ of valuation $v_p(L_D(s))$ and a multiplier $r_s$ on the volume line, the central identity is
\[
 -c_sr_s=\langle w_s,v_s\rangle
        =\langle w_s-w_{s_*},v_s\rangle .
\]
The first equality uses the trace calculation. For the second we use only the implication from the unit period to annihilation of slope one. Agreement of the parameters modulo $p^N$ puts the right hand side in $p^N$ times the ring of integers of the comparison field. One needs $N-v_p(r_s)$ to tend to infinity.

The order on the base curve suffices for that limit. A separate argument with divisors above $p$ gives a uniform bound. This distinction lets one read the proof of Theorem~\ref{thm:main} without Section~\ref{sec:vertical}. Conversely, a map on the canonical fibre as in Proposition~\ref{prop:quotient} or~\ref{prop:bounded} avoids both order estimates.

\subsection{Reading the three diagrams}
Read each numbered band by rows. Within a row the arrows record inputs, a deduction and its use. Downward arrows carry results into a later row. Repeated references connect bands and pages. Ochre outlines and dashed arrows identify alternative hypotheses, refinements or applications. The last diagram separates the two arithmetic identifications of individual parameters from the arguments on entire disks. The accompanying table lists dependencies by source label, including those suppressed in the drawings for clarity. Figures~\ref{fig:flow1}, \ref{fig:flow2} and~\ref{fig:flow3} use the conventions below.

\newpage
\subsection{Notation and hypotheses for the comparison}
We keep the parameter of the base separate from its image in a deformation space. At finite length $\xi$ or $s_*$ in a coordinate equation denotes its reduction. An equality involving $e$ is an equality of marked deformations.

\begin{center}
\small
\renewcommand{\arraystretch}{1.14}
\begin{tabularx}{.98\textwidth}{@{}lX@{}}
\toprule
Notation & Meaning in the comparison\\ \midrule
$a,\ s,\ u$ & Residue, lifted source, lifted target.\\
$\xi,\ s_*$ & Fixed parameter of the pencil and parameter of the marked unit.\\
$e,\ e_0,e_1$ & Deformation unit and the two basis elements of the quotient.\\
$C_{s,u},\ C_s$ & Cartier matrices in row convention, with $C_s=C_{s,s}$.\\
$L_D,\ \tau_{\rm lin}$ & Diagonal evaluation and normalized linearizing coordinate.\\
$w,\ \eta$ & Proper volume and the residue on the Laurent cut.\\
$r,\ b$ & Multipliers on these lines for a cycle and its transpose in Section~\ref{sec:horizontal}.\\
$e_y,\ e_L$ & Order of the base parameter on a branch and absolute ramification of a coefficient field, respectively.\\
$H_X,\Phi_X$ & Rational middle crystalline cohomology of $X_0$ and its Frobenius pullback, identified with rigid cohomology in Section~\ref{sec:trace}.\\
$\Psi$ & Adjoint $p^d\Phi_X^{-1}$, used in the two tests at the canonical parameter.\\
$\Lambda_X$ & Integral crystalline cohomology in degree $d$ modulo torsion.\\
$\zeta_0,\zeta_1$ & Two Laurent cohomology classes whose pairings with the pole basis give the identity matrix.\\
$J$ & Map from the cohomology of the cut to that of the proper fibre obtained by transport along a cycle.\\
$M$ & Matrix of Frobenius on the two classes modulo ambient Chern terms. The equality $M=C_s$ is proved in Section~\ref{sec:cartier}.\\
\bottomrule
\end{tabularx}
\end{center}

Three distinctions affect the statements. First, the matrix $C_s$ is calculated with a lift fixing $s$. The vanishing defining excellence is a statement about $C_{s,\sigma_{\rm exc}(s)}$. The entry with equal parameters measures the displacement only after the change of target has been justified.

Second, the two Dwork conditions refer to a Laurent polynomial. The Bloch--Kato conditions refer to exact forms on a proper variety. The comparison theorem uses both sets of conditions. In the threefold application we first find the two smallest Newton slopes using a fibre away from $\xi$. This establishes the required ordinarity before any use of the canonical period. For the quartic and the cubic the first scalar has a direct interpretation on the structure sheaf.

Third, the vanishing supplied by the canonical period is used on the whole slope-one space. A correspondence may act only after a finite extension, and transporting a class can require a power of Frobenius. If that power is $j$, a vector of slope one belongs to the slope-$j$ space for the power. We never need to distinguish two eigenvalues of the same valuation after powering. This is why the period input still applies.

The next three figures separate the construction of these inputs, the comparison itself and the refinements used in applications. The first row in each band names the objects or external results entering that part of the proof.

\clearpage
\begin{figure}[p]
\centering
\begin{tikzpicture}[x=1mm,y=1mm,>=Stealth,
 head/.style={font=\sffamily\bfseries\fontsize{9.4}{11}\selectfont,text=tinta,anchor=west,inner sep=0pt},
 box/.style={draw=mar,line width=.5pt,rounded corners=1.1mm,text=tinta,fill=mar!3,align=center,font=\sffamily\fontsize{8.15}{9.45}\selectfont,text width=43.6mm,minimum height=12.3mm,inner sep=.85mm},
 test/.style={box,draw=ocre,fill=ocre!5},
 result/.style={box,fill=mar!12},
 edge/.style={-{Stealth[length=1.5mm,width=1.2mm]},line width=.55pt,draw=mar},
 alt/.style={edge,draw=ocre,dash pattern=on 1pt off .75pt}]
\begin{scope}[shift={(0,0)}]
\node[head] at (-74,0) {\textcolor{mar}{01}\hspace{3mm}The Laurent disk};
\draw[mar!45,line width=.35pt] (-74,-3.3)--(74,-3.3);
\node[box] (a) at (-51,-13) {Completely symmetric $g$\\Two tests \eqref{eq:tests}};
\node[box] (b) at (0,-13) {Split specialization\\Lemma \ref{lem:specialized-coordinate}};
\node[result] (c) at (51,-13) {Transport both rows\\Lemma \ref{lem:cartiertransport}};
\node[box] (d) at (-51,-31) {Coefficient lift\\Beukers--Vlasenko};
\node[box] (e) at (0,-31) {Unique fixed point $\xi$\\Lemma \ref{lem:contraction}};
\node[box] (f) at (51,-31) {$A(x)C_\xi=C_{s,u}A(y)$\\Identity \eqref{eq:changingframe}};
\node[box] (g) at (-51,-49) {Distance \ref{cor:distance}\\Diagonal isometry \ref{thm:analytic-coordinate}};
\node[box] (h) at (0,-49) {Linearization \ref{thm:linearization}\\Factorization \eqref{eq:bivariate}};
\node[result] (i) at (51,-49) {Theorem \ref{thm:isometry}\\Exact gain per iterate};
\draw[edge] (a) -- (b);
\draw[edge] (b) -- (c);
\draw[edge] (d) -- (e);
\draw[edge] (e) -- (f);
\draw[edge] (c) -- (f);
\draw[edge] (f.south) -- ++(0,-2.85) -| (g.north);
\draw[edge] (g) -- (h);
\draw[edge] (h) -- (i);
\end{scope}
\begin{scope}[shift={(0,-69)}]
\node[head] at (-74,0) {\textcolor{mar}{02}\hspace{3mm}The two pole classes};
\draw[mar!45,line width=.35pt] (-74,-3.3)--(74,-3.3);
\node[box] (a) at (-51,-13) {Toric compactification\\Orientation character};
\node[box] (b) at (0,-13) {First thickening\\Lemma \ref{lem:dual-low}};
\node[result] (c) at (51,-13) {Extraction modulo $p^2$\\Lemma \ref{lem:dual-mod}};
\node[box] (d) at (-51,-31) {Integral pole pairing\\Lemma \ref{lem:cartierbound}};
\node[box] (e) at (0,-31) {Adjunction at every order\\Lemma \ref{lem:cartieradjunction}};
\node[box] (f) at (51,-31) {Integral cocycles\\Theorem \ref{thm:dual}};
\node[box] (g) at (-51,-49) {Pair with $e_0,e_1$\\Use \ref{lem:specialized-coordinate}};
\node[result] (h) at (0,-49) {Matrix equals $C_s$\\Theorem \ref{thm:cartier}};
\node[result] (i) at (51,-49) {Rigid classes modulo\\ambient terms \ref{cor:dual-rigid}};
\draw[edge] (a) -- (b);
\draw[edge] (b) -- (c);
\draw[edge] (c) -- (f);
\draw[edge] (a) -- (d);
\draw[edge] (d) -- (e);
\draw[edge] (e) -- (h);
\draw[edge] (f) -- (i);
\draw[edge] (f) -- (h);
\draw[edge] (d) -- (g);
\draw[edge] (g) -- (h);
\end{scope}
\begin{scope}[shift={(0,-138)}]
\node[head] at (-74,0) {\textcolor{mar}{03}\hspace{3mm}The period of the marked lift};
\draw[mar!45,line width=.35pt] (-74,-3.3)--(74,-3.3);
\node[box] (a) at (-51,-13) {Bloch--Kato ordinarity\\Volume on the lift};
\node[box] (b) at (0,-13) {Constants and torsion\\Lemma \ref{lem:unit-constants}};
\node[result] (c) at (51,-13) {Deformation group\\Brantner--Taelman};
\node[test] (d) at (-51,-31) {Bounded annihilation\\Alternative \eqref{eq:period-bound}};
\node[box] (e) at (0,-31) {Specialization of units\\Lemma \ref{lem:unit-specialization}};
\node[box] (f) at (51,-31) {Marked unit on disk\\Zero period \eqref{eq:period-zero}};
\node[box] (g) at (-51,-49) {Weight-one comparison\\Moore, Bhatt--Lurie};
\node[box] (h) at (0,-49) {Slope one in Hodge step 1\\Lemma \ref{lem:unit-hodge}};
\node[result] (i) at (51,-49) {Canonical volume\\annihilates slope one};
\draw[edge] (a) -- (b);
\draw[edge] (b) -- (c);
\draw[edge] (c) -- (f);
\draw[edge] (f) -- (e);
\draw[alt] (d) -- (e);
\draw[edge] (b) -- (e);
\draw[edge] (e) -- (h);
\draw[edge] (g) -- (h);
\draw[edge] (h) -- (i);
\end{scope}
\end{tikzpicture}
\caption{The Laurent calculation and the two geometric inputs.}\label{fig:flow1}
\end{figure}
\clearpage
\begin{figure}[p]
\centering
\begin{tikzpicture}[x=1mm,y=1mm,>=Stealth,
 head/.style={font=\sffamily\bfseries\fontsize{9.4}{11}\selectfont,text=tinta,anchor=west,inner sep=0pt},
 box/.style={draw=mar,line width=.5pt,rounded corners=1.1mm,text=tinta,fill=mar!3,align=center,font=\sffamily\fontsize{8.15}{9.45}\selectfont,text width=43.6mm,minimum height=12.3mm,inner sep=.85mm},
 test/.style={box,draw=ocre,fill=ocre!5},
 result/.style={box,fill=mar!12},
 edge/.style={-{Stealth[length=1.5mm,width=1.2mm]},line width=.55pt,draw=mar},
 alt/.style={edge,draw=ocre,dash pattern=on 1pt off .75pt}]
\begin{scope}[shift={(0,0)}]
\node[head] at (-74,0) {\textcolor{mar}{04}\hspace{3mm}Integral transport and precision};
\draw[mar!45,line width=.35pt] (-74,-3.3)--(74,-3.3);
\node[box] (a) at (-51,-13) {Closure of the cycle\\Resolution on generic fibre};
\node[box] (b) at (0,-13) {Top trace on the closure\\Lemma \ref{lem:top-trace}};
\node[result] (c) at (51,-13) {Integral transport\\Proposition \ref{prop:transport}};
\node[box] (d) at (-51,-31) {Matrix \ref{thm:cartier} and volume \ref{lem:residue}\\Pairings \eqref{eq:twopairs}};
\node[box] (e) at (0,-31) {Two eigenvectors\\Lemma \ref{lem:slopes}};
\node[box] (f) at (51,-31) {Common iterate\\Remark \ref{rem:iterate-slopes}};
\node[box] (g) at (-51,-49) {Canonical pairing\\Lemma \ref{lem:unit-hodge}};
\node[box] (h) at (0,-49) {Compare integral lifts\\Theorem \ref{thm:near}};
\node[result] (i) at (51,-49) {Nearby criterion \eqref{eq:loss}\\Gain $N-v_p(r_s)$};
\draw[edge] (a) -- (b);
\draw[edge] (b) -- (c);
\draw[edge] (c) -- (f);
\draw[edge] (f) -- (e);
\draw[edge] (d) -- (e);
\draw[edge] (e) -- (h);
\draw[edge] (g) -- (h);
\draw[edge] (h) -- (i);
\end{scope}
\begin{scope}[shift={(0,-69)}]
\node[head] at (-74,0) {\textcolor{mar}{05}\hspace{3mm}The same parameter and the limit};
\draw[mar!45,line width=.35pt] (-74,-3.3)--(74,-3.3);
\node[test] (a) at (-51,-13) {Field and fibre tests\\Theorem \ref{thm:models}};
\node[test] (b) at (0,-13) {Covers and jets\\Corollary \ref{cor:presentations}};
\node[result] (c) at (51,-13) {Generic comparison \eqref{eq:G}\\Spread on a curve};
\node[box] (d) at (-51,-31) {Graphs in either direction\\Corollary \ref{cor:maps}};
\node[box] (e) at (0,-31) {Transpose and positivity\\Lemma \ref{lem:constant}};
\node[box] (f) at (51,-31) {Order at a branch\\Proposition \ref{prop:order}};
\node[test] (g) at (-51,-49) {Weaker period test\\Corollary \ref{cor:weakperiod}};
\node[box] (h) at (0,-49) {Nearby limit \ref{thm:near}\\Gain \eqref{eq:horizprecision}};
\node[result] (i) at (51,-49) {Theorem \ref{thm:main}\\All marked Witt lengths};
\draw[alt] (a) -- (b);
\draw[alt] (b) -- (c);
\draw[edge] (c) -- (e);
\draw[edge] (d) -- (e);
\draw[edge] (e) -- (f);
\draw[edge] (f) -- (h);
\draw[alt] (h) -- (g);
\draw[edge] (h) -- (i);
\end{scope}
\begin{scope}[shift={(0,-138)}]
\node[head] at (-74,0) {\textcolor{mar}{06}\hspace{3mm}Alternatives on the canonical fibre};
\draw[mar!45,line width=.35pt] (-74,-3.3)--(74,-3.3);
\node[box] (a) at (-51,-13) {Adjoint of Frobenius\\Cup product};
\node[box] (b) at (0,-13) {Dual slope-one projection\\Use \ref{lem:unit-hodge}};
\node[result] (c) at (51,-13) {Volume projects to zero\\Also for an iterate};
\node[test] (d) at (-51,-31) {Map to the quotient\\Volume maps to $K^\times e_0$};
\node[test] (e) at (0,-31) {Frobenius quotient\\Proposition \ref{prop:quotient}};
\node[box] (f) at (51,-31) {Zero entry of a power\\Interpolate at $\alpha,\beta$};
\node[test] (g) at (-51,-49) {Bounded map from fractions\\Slope-one image nonzero};
\node[test] (h) at (0,-49) {Kill the filtered kernel\\Proposition \ref{prop:bounded}};
\node[result] (i) at (51,-49) {$\lambda_1(s_*,s_*)=0$\\Marked conclusion of \ref{thm:main}};
\draw[edge] (a) -- (b);
\draw[edge] (b) -- (c);
\draw[edge] (c) -- (f);
\draw[alt] (d) -- (e);
\draw[alt] (e) -- (f);
\draw[alt] (g) -- (h);
\draw[alt] (h) -- (f);
\draw[edge] (f) -- (i);
\end{scope}
\end{tikzpicture}
\caption{From cycles to the canonical parameter.}\label{fig:flow2}
\end{figure}
\clearpage
\begin{figure}[p]
\centering
\begin{tikzpicture}[x=1mm,y=1mm,>=Stealth,
 head/.style={font=\sffamily\bfseries\fontsize{9.4}{11}\selectfont,text=tinta,anchor=west,inner sep=0pt},
 box/.style={draw=mar,line width=.5pt,rounded corners=1.1mm,text=tinta,fill=mar!3,align=center,font=\sffamily\fontsize{8.15}{9.45}\selectfont,text width=43.6mm,minimum height=12.3mm,inner sep=.85mm},
 test/.style={box,draw=ocre,fill=ocre!5},
 result/.style={box,fill=mar!12},
 edge/.style={-{Stealth[length=1.5mm,width=1.2mm]},line width=.55pt,draw=mar},
 alt/.style={edge,draw=ocre,dash pattern=on 1pt off .75pt}]
\begin{scope}[shift={(0,0)}]
\node[head] at (-74,0) {\textcolor{mar}{07}\hspace{3mm}The loss at vertical divisors};
\draw[mar!45,line width=.35pt] (-74,-3.3)--(74,-3.3);
\node[box] (a) at (-51,-13) {Differents and base change\\Lemma \ref{vert:rules}};
\node[box] (b) at (0,-13) {Adjunction and purity\\Proposition \ref{vert:lc}};
\node[result] (c) at (51,-13) {Laurent chart\\Lemma \ref{vert:chart}};
\node[box] (d) at (-51,-31) {Trace in both directions\\Test at multiplicity one};
\node[box] (e) at (0,-31) {Vertical order of $\eta$\\Theorem \ref{vert:order}};
\node[box] (f) at (51,-31) {Pullback of the residue\\Bound \eqref{vert:val}};
\node[box] (g) at (-51,-49) {Integral multipliers\\Corollary \ref{cor:degree}};
\node[test] (h) at (0,-49) {Fixed cycle \ref{vert:branch}\\Use $rb$ from \ref{lem:constant}};
\node[test] (i) at (51,-49) {Varying cycles \ref{vert:varying}\\Use nearby bound \ref{thm:near}};
\draw[edge] (a) -- (b);
\draw[edge] (b) -- (c);
\draw[edge] (c) -- (f);
\draw[edge] (f) -- (e);
\draw[edge] (e) -- (d);
\draw[edge] (d) -- (g);
\draw[alt] (g) -- (h);
\draw[edge] (g.south) -- ++(0,-2.6) -| (i.south);
\end{scope}
\begin{scope}[shift={(0,-69)}]
\node[head] at (-74,0) {\textcolor{mar}{08}\hspace{3mm}Two applications of Theorem \ref{thm:main}};
\draw[mar!45,line width=.35pt] (-74,-3.3)--(74,-3.3);
\node[box] (a) at (-51,-13) {Degree ten and volume\\Lemma \ref{lem:hv-cover}};
\node[box] (b) at (0,-13) {Hodge and tangent spaces\\Lemma \ref{lem:hv-hodge}};
\node[result] (c) at (51,-13) {Ordinarity \ref{prop:hv-ordinary}\\Threefold disk \ref{cor:hvintro}};
\node[box] (d) at (-51,-31) {Quotient quartic\\Resolution \ref{lem:kres}};
\node[box] (e) at (0,-31) {K3 ordinarity \ref{lem:kordinary}\\Nineteen classes \ref{lem:kmarked}};
\node[box] (f) at (51,-31) {Marked quartic disk\\Corollary \ref{cor:k3intro}};
\node[test] (g) at (-51,-49) {Xiao--Wu and Fu\\Threefold at $-1/7$ \ref{cor:attractor}};
\node[test] (h) at (0,-49) {Fu at $p=37$\\Root in $15+37W$ \ref{cor:k37}};
\node[test] (i) at (51,-49) {Exact digit checks\\Section \ref{sec:code}};
\draw[edge] (a) -- (b);
\draw[edge] (b) -- (c);
\draw[edge] (d) -- (e);
\draw[edge] (e) -- (f);
\draw[alt] (c.east) -- ++(2,0) |- (-75.7,-4.95) |- (g.west);
\draw[alt] (f.south) -- ++(0,-2.1) -| (h.north);
\draw[alt] (h) -- (i);
\end{scope}
\begin{scope}[shift={(0,-138)}]
\node[head] at (-74,0) {\textcolor{mar}{09}\hspace{3mm}Limits of weaker comparisons};
\draw[mar!45,line width=.35pt] (-74,-3.3)--(74,-3.3);
\node[box] (a) at (-51,-13) {Simplicial cubic\\Ordinary smooth locus};
\node[box] (b) at (0,-13) {Marked elliptic disk\\Theorem \ref{thm:elliptic}};
\node[result] (c) at (51,-13) {Excellent fixed point\\Canonical parameter};
\node[box] (d) at (-51,-31) {Change the parameter\\on one side only};
\node[box] (e) at (0,-31) {No generic isogeny\\Proposition \ref{prop:translate}};
\node[box] (f) at (51,-31) {Finite jets can agree\\Corollary \ref{cor:finitejets}};
\node[box] (g) at (-51,-49) {Canonical subgroup\\Degree $p^n$ quotients};
\node[box] (h) at (0,-49) {Countably many maps\\Theorem \ref{thm:countable}};
\node[result] (i) at (51,-49) {Sharp loss of $n$ digits\\Formula \eqref{eq:sharpcountable}};
\draw[edge] (a) -- (b);
\draw[edge] (b) -- (c);
\draw[edge] (b) -- (e);
\draw[edge] (d) -- (e);
\draw[edge] (e) -- (f);
\draw[edge] (e) -- (h);
\draw[edge] (g) -- (h);
\draw[edge] (h) -- (i);
\end{scope}
\end{tikzpicture}
\caption{Uniform bounds, geometric applications and sharpness.}\label{fig:flow3}
\end{figure}
\clearpage

\section{The Laurent disk and its two coordinates}\label{sec:setup}

We specify the integral module on which Cartier acts. It is important to distinguish its level-two quotient from a two-dimensional subspace of the cohomology of a smooth proper variety. No such subspace is part of the Laurent hypotheses.

\subsection{The symmetry and the two tests}
Set $n=d+1$ and $M_\Delta=\mathbb Z^n$. For $u\in M_\Delta$ use
$x^u=\prod_{j=1}^n x_j^{u_j}$. The support of a Laurent polynomial is
the set of exponents with nonzero coefficient and its Newton polytope
is their convex hull. Let $g\in\mathbb Z[x_1^{\pm1},\ldots,x_n^{\pm1}]$ have full-dimensional reflexive Newton polytope $\Delta$ in $M_\Delta$. Thus zero is interior and the facets are at lattice distance one. The only nonzero lattice points of $\Delta$ are its vertices, and a finite group $\mathcal G$ of integral invertible linear substitutions on exponents preserving $g$ acts transitively on them. With $c_g$ the common vertex coefficient and $\Gamma_g$ the lattice generated by the support, assume
\[
                  p\nmid |\mathcal G|c_g[M_\Delta:\Gamma_g].
\]
These are the symmetry and prime conventions of \cite[\S2.2]{Fu}. We reserve \eqref{eq:G} for the relation between the two geometric families. The group $\mathcal G$ is part of the Laurent data alone.

At $s\in D_a(W)$ write $f=f_s$. For any series with defined coefficients let
$\mathscr C(\sum_m b_m x^m)=\sum_m b_{pm}x^m$. At a vertex $\nu$ of $\Delta$
the coefficient $-s c_g$ is invertible. A vertex expansion amounts to
factoring that monomial out of $f$ and expanding the remaining inverse
as a geometric series. An integral linear functional uniquely minimized
at $\nu$ is positive on all nonconstant exponents after this factorization.
Consequently each coefficient is a finite sum. For a Laurent polynomial
$B$ and a series $D$ the extraction rule gives
\[
       \mathscr C\big(B(x^p)D(x)\big)=B(x)\mathscr C(D(x)),
       \qquad x^p=(x_1^p,\ldots,x_n^p),
\]
since the coefficient at $x^{pu}$ before extraction is
$\sum_w [x^w]B\,[x^{p(u-w)}]D$. With $N_0=f$, $N_1=sg$, put
\[
 D_f=2f(x^p)f^{p-2}-f^{2p-2},\qquad
 \mathscr C(N_iD_f)=\sum_{j=0}^1 H_{ij}(s)N_j .
\]
The support on the left lies in $\Delta$ because $(2p-1)\Delta/p$ has integral points only in $\Delta$. Indeed each primitive facet inequality has integral left side strictly less than two. Invariance leaves the constant and the vertex sum, and $(N_0,N_1)$ is an integral basis because $s c_g$ is a unit and $N_0+N_1=1$. This is the second Hasse--Witt extraction in the basis of the introduction at equal source and target \cite[Definition~5.1 and Lemma~7.2]{BV}. The hypotheses are
\begin{equation}\label{eq:tests}
 h_D=[x^0] f_a^{p-1}\ne0,\qquad
 h_{D,2}=\left(\det H(s)/p\right)\bmod p\ne0.
\end{equation}
Reduction is after division. At a fixed integral value, modulo $p$ the multiplier $D_f$ is $f(x^p)f^{p-2}$. Extraction of $N_i f^{p-2}$ gives only a constant by the same facet calculation. Hence the second column is divisible by $p$. For independence of the lift write $f_U(x^p)$ for the factor with target variable $U$ in the first term of $D_f$. Modulo $p$, extraction on $N_iD_f$ over $k[T,U]$ gives
\[
  [x^0](N_i f_T^{p-2})(2f_U-f_{T^p}) .
\]
Indeed $f_T^p=f_{T^p}(x^p)$ over this ring. Both rows are multiples of a common vector, so the determinant in the target basis is divisible by $p$ already over $W[T,U,U^{-1}]$. After division its reduction depends only on $(a,a)$. This permits either $U=s$ or the target of any coefficient lift at $s$. Lemma~\ref{lem:dual-mod} will explain the appearance of precisely this polynomial in cohomology.

\subsection{Completion, filtration and the target of Cartier}
Let $P_{\rm HW}\in W[T]$ lift the product of the two reduced Hasse--Witt
polynomials computed at target $T^p$. These reductions are polynomials
with nonzero constant terms by \cite[\S7, Lemma~7.2]{BV}. Use
\[
 R=\varprojlim_b W_b[T,1/P_{\rm HW}(T)].
\]
Evaluation at $s\in D_a(W)$ is defined at each length by
\eqref{eq:tests}. Expansion at zero embeds $R$ in $W[[T]]$, since
the denominator is invertible in $W_b[[T]]$ at each length. These
are two distinct uses of the coefficient ring. Evaluation on the
disk does not require convergence of an arbitrary Taylor series
at a unit. For $m\in M_\Delta$ let $\deg_\Delta(m)$ be the least integer $j\ge0$ with $m\in j\Delta$. Write $CY(g)$ for the completed $R$-module generated by
\[
 (\ell-1)!\,A/f_T^\ell,\quad \ell\ge1,\qquad
 A=\sum_{m\in\Gamma_g\cap(\ell\Delta)^\circ}a_m(T)x^m,\]
\[
 \operatorname{ord}_T a_m\ge\deg_\Delta(m),\quad A^{\tau}=A\ \ (\tau\in\mathcal G).
\]
Here $(\ell\Delta)^\circ$ is the Euclidean interior, the span is
taken in rational fractions before completion, and $A^\tau$ substitutes the transformed monomials. The order is measured in $W[[T]]$. This is the admissibility convention of \cite[Definitions~2.5 and 7.1]{BV}. The order condition is equivalent to $a_m(T)\in T^{\deg_\Delta(m)}R$.
Indeed modulo $T^j$ the localization at $P_{\rm HW}$ has the same
quotient as $W[T]$, also after reduction modulo each power of $p$.
The quotients by $T^j$ commute with this inverse limit because the
first $j$ Taylor coefficients can be lifted compatibly and
multiplication by $T^j$ is injective at every length.

A coefficient Frobenius $\sigma$ fixes $W$ and takes $T$ to $T^p v$
with $v\in1+pR$. It extends to $R$ since the substituted denominator
reduces to $P_{\rm HW}(T)^p$ modulo $p$. Write $CY(g)^{\sigma^j}$ for the
successive coefficient twists, using the $R$-span of the twisted
numerators. For a primitive facet description $\Delta=\{u:\ell_i(u)\le1\}$
we have $\deg_\Delta(u)=\max_i\ell_i(u)$ and
$\deg_\Delta(pu)=p\deg_\Delta(u)$. Also $pu\in\Gamma_g$ implies
$u\in\Gamma_g$ by the index hypothesis. Thus extraction of a monomial
$T^{\deg_\Delta(pu)}x^{pu}$ lands in the twisted span since
\[
 T^{p\deg_\Delta(u)}x^u
 =v^{-\deg_\Delta(u)}\sigma(T)^{\deg_\Delta(u)}x^u.
\]
The same argument works for orbit sums, since extraction commutes
with the group. The twisted spans are $p$-saturated by the description
with powers of $T$, and multiplication by the corresponding denominator
preserves the numerator conditions by subadditivity of degree. These
are the compatibility conditions of \cite[Definition~2.1, Lemma~2.4
and Proposition~2.7]{BV}. With $\mathscr C^j$ denoting the corresponding successive extractions, put
\[
 \mathscr F_2=\{q\in CY(g):\mathscr C^j q\in p^{2j}CY(g)^{\sigma^j}
                  \text{ for every }j\ge1\},\qquad
 Q^{(2)}=CY(g)/\mathscr F_2 .
\]
The elements at level one have constant numerator. At level two the
integral points of $(2\Delta)^\circ$ are those of $\Delta$, by the
primitive facet inequalities. The invariant admissible numerators
are generated freely by $1$ and $T\sum_{\nu}x^\nu$ with $\nu$ ranging
over the vertices. They therefore have basis $f_T,Tg$, since the
change of basis has determinant $c_g\in W^\times$. At denominator
$f_T^2$ this gives $e_0,e_1$, an extended basis in the sense of
\cite[Definition~5.4]{BV} since its first element already spans level
one. The first two Hasse--Witt determinants are units of $R$ by the
choice of $P_{\rm HW}$. As $p>2$, the splitting of
\cite[Definition~3.1, Theorem~4.2, Corollary~5.9 and (20)]{BV} identifies
$Q^{(2)}$ with the free module on $e_0,e_1$. For $s,u\in D_a(W)$ one can use $\sigma(T)=us^{-p}T^p$. Here $us^{-p}\equiv1\bmod p$ since $a^p=a$. At $s$ the target is
$u$ and for $u=s$ all iterates fix $s$. For any such choice let
$C_{s,u}$ be the matrix in the specialized source and target bases
on the two quotients, with images written in rows. Thus its first
row is $(\lambda_0(s,u),\lambda_1(s,u))$ in the notation of
\cite[(5)]{Fu}. The specialized module $Q^{(2)}_s$ is obtained by
applying $T\mapsto s$ to the coefficients of the free quotient.
Write $C_s=C_{s,s}$, so that
\[
 \mathscr C_{s,s}e_i(s)=\sum_{j=0}^1(C_s)_{ij}e_j(s)
 \quad\text{in }Q^{(2)}_s,\qquad (C_s)_{01}=L_D(s).
\]
In fact $C_s\equiv H(s)\pmod{p^2}$. By \cite[(10), Definition~5.1
and (13)]{BV}, reducing the first Cartier step modulo $p^2$ in
the target quotient gives precisely the extraction matrix in the
twisted basis. Evaluating the target at $s$ gives the formula above.
For $N_0=f$ the common constant in the rank-one calculation modulo
$p$ is $[x^0]f^{p-1}$. In particular, in agreement with
\cite[Lemma~2.1 and (5)]{Fu} and \cite[Proposition~7.7]{BV},
\[
 (C_s)_{00}\equiv h_D\bmod p,\qquad
 (C_s)_{i1}\in pW,\qquad v_p(\det C_s)=1 .
\]
We shall use this fixed target for the slope calculation and the excellent target for the zero of the coordinate. Section~\ref{sec:cartier} will compare them integrally.

\subsection{The fixed point before the comparison}
The existence of a fixed point is already a consequence of the form of a Frobenius lift. We include the distance calculation because it controls all finite lengths.

\begin{lemma}\label{lem:contraction}
There is exactly one excellent fixed point $\xi$ on $D_a(W)$. For every $s$ in that disk,
$v_p(\sigma_{\rm exc}(s)-s)=v_p(s-\xi)$.
\end{lemma}
\begin{proof}
Write $\sigma_{\rm exc}(T)=T^p+pH_{\rm exc}(T)$ with $H_{\rm exc}\in R$. For $s,t$ in the disk any $A\in R$ satisfies $A(s)-A(t)\in(s-t)W$. This follows for polynomials by division, for inverses of units by subtraction of fractions, and for limits because the ideal is closed. For distinct $s,t$ we have
\[
 \frac{s^p-t^p}{s-t}=\sum_{i=0}^{p-1}s^it^{p-1-i}\equiv p a^{p-1}=0\bmod p.
\]
Thus the self-map of the disk raises the valuation of every difference by at least one. Starting with $s_0$ and iterating, $s_{j+1}-s_j\in p^{j+1}W$. Completeness and continuity give a fixed point, and two distinct fixed points would contradict the strict increase. For $s\ne\xi$ the two terms of $(\sigma_{\rm exc}(s)-\xi)-(s-\xi)$ have different valuations. The second has the smaller valuation, giving the formula. At $\xi$ both sides are infinite.
\end{proof}

\subsection{The quotient on a fixed disk fibre}
To compare varying targets it is useful to construct the two
coordinate functionals at a fixed parameter over $W$. There are two
possible procedures, namely specializing the split quotient and
forming a quotient of specialized fractions. We verify their
compatibility without assuming exactness of completed tensor products.

Let $\mathcal M_{f_s}$ be the $p$-adic completion of the $W$-span of
$(m-1)!\,h/f_s^m$ with $m\ge1$ and $h\in W[M_\Delta]$ supported in
$(m\Delta)^\circ$. Write $\mathcal I_s$ for the analogous completion
with $\mathcal G$-invariant numerators supported in $\Gamma_g$.
Thus $W[M_\Delta]$ denotes the Laurent polynomial ring of the character
lattice. Put
\[
 \mathscr F_{2,s}=\{z\in\mathcal I_s:
    \mathscr C_{s,s}^jz\in p^{2j}\mathcal I_s
    \text{ for all }j\ge1\}.
\]
Here $\mathscr C_{s,s}$ acts on the actual fractions by the integral
Cartier expansion of \cite[(3) and Proposition~2.7]{BV}. We use
the same symbol for the induced operator on the quotient.

\begin{lemma}\label{lem:specialized-coordinate}
The natural map from $\mathcal I_s$ to $\mathcal M_{f_s}$ is a split
injection. There is a decomposition and associated coordinate row
\[
 \mathcal I_s=W e_0(s)\oplus W e_1(s)\oplus\mathscr F_{2,s},
 \qquad \pi_s:\mathcal I_s\longrightarrow W^2 .
\]
Projection $\pi_s$ agrees on evaluated fractions with specializing
the universal quotient and satisfies
\[
                \pi_s(\mathscr C_{s,s}z)=\pi_s(z)C_s .
\]
\end{lemma}

\begin{proof}
On rational generators project the numerator to its monomials in
$\Gamma_g$ and average over $\mathcal G$. This integral operator
commutes with multiplication by $f_s$, since the monomials of $f_s$
all belong to $\Gamma_g$ and $f_s$ is invariant. It therefore respects
relations, as one sees by passing to a common denominator. It fixes the
restricted span, hence still splits the inclusion after completion.

Over $W$ the coefficient Frobenius is the identity. For
$W[\Gamma_g]^{\mathcal G}$ the three conditions of
\cite[Definition~2.1]{BV} hold directly. The module is $p$-saturated,
multiplication by $f_s$ preserves it, and extraction preserves it
by the index and symmetry argument above. The levels one and two
have the same extended basis as before, now using the unit $s$
in place of $T$. The Hasse--Witt tests over this ring are exactly
\eqref{eq:tests}. Hence \cite[Corollary~5.9]{BV} applied over $W$
gives the claimed decomposition. Its projection is $W$-linear and
thus continuous.

Use $\sigma(T)=s^{1-p}T^p$ and evaluate the universal crystal and
each successive twist at $s$. Every evaluated generator is in
$\mathcal I_s$, and evaluation preserves relations by clearing a common
denominator and extends continuously since it preserves divisibility
by every power of $p$. It commutes with each Cartier step. In the
expansion \cite[(3)]{BV} the error polynomial
$(f_T^\sigma(x^p)-f_T(x)^p)/p$ specializes to
$(f_s(x^p)-f_s(x)^p)/p$, and the coefficient multiplying the
$j$th integral generator at input pole order $m$ is
\[
 \frac{p^j(m-1)!}{j!(\lceil m/p\rceil-1)!}\in p^{j-v_p(j!)}W .
\]
These coefficients tend to zero, so the equality on each term can
be summed before or after evaluation. For all $z\in\mathscr F_2$
one therefore has
\[
  \mathscr C_{s,s}^j\,\operatorname{ev}_s(z)
     =\operatorname{ev}_s(\mathscr C^jz)\in p^{2j}\mathcal I_s
                \qquad(j\ge1),
\]
where $\operatorname{ev}_s$ means evaluation in the appropriate
twist. Thus the universal projection followed by evaluation gives
$\pi_s$ on the evaluated elements, since both send the two generators
to the two coordinate rows. The same holds starting at the first
twist. Applying this to the images of $e_0,e_1$ gives the matrix
$C_s$. Finally $\mathscr F_{2,s}$ is Cartier-stable by its defining
divisibilities, so the matrix identity holds on all of $\mathcal I_s$.
\end{proof}

This projection suffices for the metric and dynamical statements
in Section~\ref{sec:cartier}. For the canonical comparison we need
the same two coordinates as geometric functionals acting on a
larger module. We first isolate the Hodge condition on the proper
family and then construct the integral classes that will test it.

\section{The unit period and slope one}\label{sec:unit-hodge}

Over $K=\mathbb Q_p$ the Frobenius of a rational crystalline
cohomology group is linear. Its Newton slope-$\nu$ subspace is
the sum of the generalized eigenspaces with eigenvalue valuation
$\nu$, descended from a splitting field. Descent is possible since
the valuation is Galois invariant.

The proper family enters the comparison through one vanishing.
At the canonical parameter $s_*$, the trace pairing of the volume class
$w_{s_*}$ with every crystalline class of Newton slope one is zero.
There are two meanings of unit here. The distinguished point belongs
to a formal group of periods. Its image is computed by a boundary
map for the sheaves of invertible functions. We describe this map
before using the comparison with syntomic cohomology. The direction
we need makes sense even when the period map is not known to
classify deformations.

\subsection{Ordinarity, torsion and the choice of period}

Fix an algebraic closure $\bar k$ of $k$. Write $Y=X_0$, $Y'=Y_{\bar k}$
and $F_{Y/k}\colon Y\to Y^{(p)}$ for relative Frobenius to the
Frobenius twist.
For $j\geq 1$ write
\[
 B^j=\operatorname{im}\bigl(
 F_{Y/k,*}\Omega^{j-1}_{Y/k}\xrightarrow{\,d\,}
 F_{Y/k,*}\Omega^j_{Y/k}\bigr).
\]
Bloch--Kato $q$-ordinarity means
$H^i(Y^{(p)},B^j)=0$ for all $i$ and $1\leq j\leq q$
\cite[Definition~8.8]{BT}. These are conditions on the proper fibre.
The two Dwork tests concern the Laurent pencil.

In our situation $Y$ is smooth, proper and geometrically irreducible
of dimension $d$ with $\omega_{Y/k}\simeq\mathcal O_Y$.
The additional hypotheses of \cite[Theorem~8.28]{BT} are
\begin{equation}\label{eq:unit-assumptions}
 Y\text{ is Bloch--Kato }2\text{-ordinary},\qquad
 H^d_{\mathrm{\acute et}}(Y',\mathbb Z_p)\text{ is torsion-free}.
\end{equation}
Here the \'etale cohomology uses the constant coefficient system
$(\mathbb Z/p^b)_{b\ge1}$ on the geometric special fibre. In the
presence of our smooth proper family the torsion condition will
follow already from $1$-ordinarity and the existence of a lift with
a volume generator (Lemma~\ref{lem:unit-constants}). We distinguish
this verification from the hypotheses as stated in the cited theorem.

Write $\operatorname{ST}_Y$ for the Serre--Tate period domain and
$\operatorname{st}_Y$ for the morphism to it from the formal moduli
problem of deformations, both as in \cite[Definition~8.27]{BT}.
The construction there assumes only $1$-ordinarity in addition to
smoothness and properness over a perfect field. Under
\eqref{eq:unit-assumptions}, $\operatorname{st}_Y$ is an equivalence.
Here $\pi_0$ denotes connected components.
The unit in $\pi_0\operatorname{ST}_Y(W_h)$ is the zero class under
addition of morphisms. By \cite[Definition~8.31]{BT} the canonical
lift corresponds to this class at each length. In the polarized setting the diagram in
\cite[Definition~8.27]{BT} carries the polarized unit to the unit
after forgetting the line bundle. In the equivariant setting we use
the given membership of the underlying marked unit in the image of
the disk. Neither the existence of the period map nor its invertibility
alone puts the unit on an arbitrary subdisk.

For length two, Moore \cite[Proposition~4.2(1)]{Moore} identifies
the reduction of this canonical lift with the lift obtained from the
Achinger--Zdanowicz Frobenius splitting. Part~(1) applies under
\eqref{eq:unit-assumptions}. In particular, formal membership gives
the required length-two membership. This identifies a marked point
without comparing normalizations of obstruction maps.

We use the syntomic argument of Moore \cite[proof of Theorem~A]{Moore}
in one direction. For a complex $E$ define its derived reduction
and completion by
\[
 E/p^b=\operatorname{cofib}(p^b\colon E\to E),
 \qquad E^\wedge_p=R\!\varprojlim_b E/p^b .
\]
For a scheme or a bounded $p$-adic formal scheme $V$ put
$\mathbf U(V)=R\Gamma_{\mathrm{\acute et}}(V,\mathbb G_m)^\wedge_p$.
We use cohomological degrees, derived tensor products of complexes
and derived inverse limits. Moore's characterization of quasicanonical
lifts assumes in addition that $H^d(\mathbf U(Y'))$ is torsion-free
and that the lifting field has absolute ramification index less than
$p$ \cite[Theorem~A and Situation~2.4]{Moore}. A quasicanonical
lift is a lift whose period is torsion. In that setting
\cite[Proposition~2.6(1), (3)]{Moore} gives a description of the
whole group of periods and a surjectivity criterion under the
additional hypothesis in \cite[Situation~2.4]{Moore}. We return
to the defining extension and prove directly the implication
from a zero period to surjectivity. The comparison with syntomic
cohomology takes place over a Witt ring, before any ramified
extensions used for the geometric correspondence.

\subsection{The constants inside the cohomology of a lift}

Let $\mathfrak X$ be the completion of a smooth proper lift of $Y$ over
$W$ with a relative volume generator and geometrically connected fibres.
At $s_*$ we take the member of the given family. Set
\[
 W'=W(\bar k),\qquad W'_h=W'/p^hW',\qquad K'=W'[1/p],
 \qquad \mathfrak X'=\mathfrak X\widehat{\times}_W W'.
\]
Write $X'_h$ for its reduction over $W'_h$, so $X'_1=Y'$.
Use the common small \'etale site of the reductions over $W'_h$,
identified by invariance under nilpotent thickening
\cite[Theorem~59.45.2]{Stacks}. The constant complex and its
top group are
\[
 P_Y=R\!\varprojlim_b R\Gamma_{\mathrm{\acute et}}
             (Y',\mathbb Z/p^b),\qquad A_Y=H^d(P_Y).
\]
The following calculation controls the coefficients in the period
map, including their integral structure.

\begin{lemma}\label{lem:unit-constants}
If $Y$ is Bloch--Kato $1$-ordinary, $P_Y$ is perfect over
$\mathbb Z_p$ with cohomology in $[0,d]$, and $A_Y$ is free of rank
one. For every $h\geq1$ the constants induce compatible equivalences
\begin{equation}\label{eq:unit-constants}
 c_h\colon P_Y\otimes_{\mathbb Z_p}W'_h
       \xrightarrow{\ \sim\ }R\Gamma(X'_h,\mathcal O_{X'_h}).
\end{equation}
\end{lemma}

\begin{proof}
\emph{Reduction of the coefficient tower.}
Let $b\ge1$. On the constant sheaf $\mathbb Z/p^j$ for $j\ge b$,
the two-term complex of multiplication by $p^b$, in degrees $-1,0$,
has kernel and cokernel
\[
  p^{j-b}\mathbb Z/p^j\simeq\mathbb Z/p^b,\qquad
  (\mathbb Z/p^j)/p^b\simeq\mathbb Z/p^b.
\]
Under these identifications the transitions from $j+1$ to $j$
are multiplication by $p$ on the kernel and the identity on the
cokernel. Every composition of $b$ transitions on the kernels is
zero. The truncation triangle separating these two groups thus
gives, after derived sections and inverse limit,
\[
     P_Y/p^b\simeq R\Gamma_{\mathrm{\acute et}}(Y',\mathbb Z/p^b).
\]
Indeed the system on kernels has contractible derived limit
(the shift on the product of the tower is nilpotent), and taking
a cone commutes with both operations. Consequently $c_h$ is the
composite
\[
\begin{aligned}
 P_Y\otimes_{\mathbb Z_p}W'_h
   &\simeq R\Gamma_{\mathrm{\acute et}}(Y',\mathbb Z/p^h)
                              \otimes_{\mathbb Z/p^h}W'_h\\
   &\longrightarrow R\Gamma_{\mathrm{\acute et}}(X'_h,\mathcal O_{X'_h})
      \simeq R\Gamma(X'_h,\mathcal O_{X'_h}).
\end{aligned}
\]
The arrow uses constants and scalar multiplication. The last
equivalence is the comparison for quasi-coherent sheaves
\cite[Theorem~59.22.4]{Stacks}.

\emph{Perfectness.}

At $h=1$, \eqref{eq:unit-constants} is
\cite[Proposition~8.11]{BT} evaluated over $\bar k$. Faithful
flatness over $\mathbb F_p$ and properness show that $P_Y/p$ has
finite cohomology concentrated in $[0,d]$. The triangles
\[
 P_Y/p\ \xrightarrow{\ p^b\ }\ P_Y/p^{b+1}
       \longrightarrow P_Y/p^b\longrightarrow(P_Y/p)[1]
\]
give the same assertions at every length. In each degree the inverse
system of finite groups satisfies the Mittag--Leffler condition.
The first derived limit therefore vanishes, and the cohomology
sequence for a derived inverse limit \cite[Lemmas~15.88.1
and 15.88.10]{Stacks} gives
$H^i(P_Y)=\varprojlim_b H^i(P_Y/p^b)$ is compact and vanishes outside
$[0,d]$. The exact sequences
\begin{equation}\label{eq:unit-coefficient}
 0\longrightarrow H^i(P_Y)/p^b
 \longrightarrow H^i(P_Y/p^b)
 \longrightarrow H^{i+1}(P_Y)[p^b]\longrightarrow0
\end{equation}
give finite generation by compact Nakayama. In fact, let $N$ be the
span of lifts of a basis modulo $p$ in $H^i(P_Y)$. This is a continuous
image of a finite product of $\mathbb Z_p$ and hence closed. The quotient
by $N$ is a profinite abelian pro-$p$ group on which $p$ is surjective.
All its finite $p$-group quotients must therefore be zero. This proves
$N=H^i(P_Y)$. Perfectness
follows since finitely generated modules over $\mathbb Z_p$ have free
resolutions of length at most one.

\emph{The comparison at all lengths.}
For the induction on $h$ compare the sequences
\[
\begin{array}{ccccccccc}
 0&\to&\bar k&\xrightarrow{\ p^h\ }&W'_{h+1}
     &\to&W'_h&\to&0\\
 0&\to&\mathcal O_{Y'}&\xrightarrow{\ p^h\ }&
      \mathcal O_{X'_{h+1}}&\to&\mathcal O_{X'_h}&\to&0 .
\end{array}
\]
The injections multiply any lift by $p^h$ and are injective by
flatness. Tensor the first row with $P_Y$ and take sections of the
second in the derived category. The comparison on the three terms
is $(c_1,c_{h+1},c_h)$. Indeed the constants for a section in
the left column map to $p^h$ times any of their lifts in the middle
column, and reduction commutes with constants. The two outside maps
are equivalences by the initial case and the induction hypothesis,
so the map in the middle is an equivalence as well. We may compute
the left inverse limit using a bounded finite free representative
of $P_Y$ and the surjections $W'_{h+1}\to W'_h$. On the right take
a finite affine cover of the proper algebraic model over $W'$.
Intersections are affine by separatedness, and sections of the
structure sheaf on each intersection reduce surjectively along
the tower. Thus the limiting \v Cech complex computes formal
cohomology. The result is
\[
 P_Y\otimes_{\mathbb Z_p}W'\simeq
 R\Gamma(\mathfrak X',\mathcal O_{\mathfrak X'}).
\]
\emph{Rank and torsion.}
By \eqref{eq:unit-coefficient} in degree $d$, the vanishing of
$H^{d+1}(P_Y)$ and Serre duality \cite[Lemmas~48.27.4--5]{Stacks},
\[
 \dim_{\mathbb F_p} A_Y/p
   =\dim_{\bar k}H^d(Y',\mathcal O_{Y'})
   =\dim_{\bar k}H^0(Y',\omega_{Y'/\bar k})=1 .
\]
Let $X'_{K'}$ denote the generic fibre of the algebraic model over
$W'$. Since $W'$ is a complete discrete valuation ring, formal
functions for the proper model and flat base change
\cite[Theorem~30.20.5 and Lemma~30.5.2]{Stacks} give
\[
 A_Y\otimes_{\mathbb Z_p} K'
 \simeq H^d(X'_{K'},\mathcal O_{X'_{K'}})
 \simeq H^0(X'_{K'},\omega_{X'_{K'}/K'})^\vee\simeq K'.
\]
The last step uses geometric connectedness, smoothness, properness
and the chosen trivialization. The finitely generated module $A_Y$
therefore has rank one and one generator modulo $p$. A nonzero
finite torsion summand would contribute another generator modulo $p$.
This proves the asserted freeness.
\end{proof}

For the application to the family, choose \emph{any} section with
$T$-value in $D_a(W)$. Such a section exists by formal \'etaleness
and completeness. Its pullback is a smooth proper algebraic lift
with the required relative volume form. This verifies the torsion
hypothesis in \eqref{eq:unit-assumptions} as soon as $Y$ is
$1$-ordinary, before the canonical parameter is known.

The first ordinarity condition on the proper side has a useful
top-degree test. In fact assume Frobenius
is nonzero on $H^d(Y,\mathcal O_Y)$. For $0\ne x\in H^i(Y,\mathcal O_Y)$,
Serre duality and a volume generator give $z\in H^{d-i}(Y,\mathcal O_Y)$
with $x\cup z\ne0$. Writing $F^*$ for absolute Frobenius, we have
\[
 F^*x\cup F^*z=F^*(x\cup z)\ne0 .
\]
Thus $F^*$ is injective and hence bijective in each degree. Since
$k=\mathbb F_p$, the exact sequence
\[
 0\longrightarrow\mathcal O_{Y^{(p)}}\xrightarrow{F_{Y/k}^{\#}}
 F_{Y/k,*}\mathcal O_Y\longrightarrow B^1\longrightarrow0
\]
gives $H^i(Y^{(p)},B^1)=0$ for all $i$. The vanishing for $B^2$
in \eqref{eq:unit-assumptions} remains a separate check.

\subsection{From the unit period to specialization of units}

The Serre--Tate period records a projection of an extension.
For the degree we need, that projection induces an isomorphism on
the target of the connecting homomorphism. Write $X_h$ for the
reduction of $\mathfrak X$ over $W_h$, with its given marking,
and put
\[
  \wp_h(\mathfrak X)=[\operatorname{st}_Y(X_h)]
               \in\pi_0\operatorname{ST}_Y(W_h).
\]
If a polarization or a group action is present we first forget it.
The condition used for a lift with unit period is
\begin{equation}\label{eq:period-zero}
            \wp_h(\mathfrak X)=0\quad\text{for every }h\ge1 .
\end{equation}
This hypothesis concerns a specified lift. It does not assert
that the period map is an equivalence. In fact a weaker condition
also suffices. On some unbounded sequence of lengths suppose there
are integers $0\le r_h<h$ such that
\begin{equation}\label{eq:period-bound}
     p^{r_h}\wp_h(\mathfrak X)=0,\qquad h-r_h\longrightarrow\infty .
\end{equation}
The multiplication here is taken in the additive group of
morphisms defining the period domain. Condition \eqref{eq:period-zero}
gives $r_h=0$, and any fixed power of $p$ killing the periods gives
\eqref{eq:period-bound} after omitting finitely many lengths.

\begin{lemma}\label{lem:unit-specialization}
Let $\mathfrak X$ be as in Lemma~\ref{lem:unit-constants}. Suppose
$p>2$, $Y$ is Bloch--Kato $1$-ordinary and
\eqref{eq:period-bound} holds. Then specialization induces a surjection
\[
 H^{d-1}(\mathbf U(\mathfrak X'))\longrightarrow
 H^{d-1}(\mathbf U(Y')).
\]
\end{lemma}

\begin{proof}
\emph{The integral extension.}
Put $D_h=pW'/p^hW'$, so $D_1=0$. On the common \'etale site the
sequence of sheaves
\[
 1\longrightarrow 1+p\mathcal O_{X'_h}\longrightarrow
 \mathcal O_{X'_h}^{\times}\longrightarrow
 \mathcal O_{Y'}^{\times}\longrightarrow 1
\]
is exact, since units lift across a nilpotent ideal. On a flat
$p$-adically complete chart with ring $B$, the two series
\[
 \log(1+x)=\sum_{j\ge1}(-1)^{j+1}x^j/j,\qquad
 \exp(x)=\sum_{j\ge0}x^j/j!
\]
are inverse on $1+pB$ and $pB$, respectively. Indeed for $x\in p^bB$,
$b\ge1$, the nonconstant terms lie in $p^{bj-v_p(j)}B$ and
$p^{bj-v_p(j!)}B$. Both exponents are at least $b$ and tend to
infinity since $v_p(j!)\le(j-1)/(p-1)$ and $p>2$. The formal identities
over $B[1/p]$ therefore identify $1+p^bB$ with $p^bB$ for each $b$.
Thus $\log$ induces a functorial isomorphism
\[
 (1+pB)/(1+p^hB)\xrightarrow{\ \sim\ }pB/p^hB .
\]
One may compute this on the common \'etale site. Indeed every affine
\'etale chart at length one lifts uniquely up to unique isomorphism
through the successive nilpotent thickenings and remains affine.
The resulting compatible rings have flat reductions over each
$W'_h$. Their limit is $p$-torsion-free, since the kernel of $p$
at level $h+1$ maps to zero at level $h$. For a fixed $b$ and $j\ge b$, if $B_j$ denotes the ring of the
chart at level $j$, flatness identifies the kernel of $B_j\to B_b$
with $p^b B_j\simeq B_{j-b}$, taking $B_0=0$. The transitions on
these kernels are surjective. Their inverse limit is the image of
$p^b$ on the limiting ring, so reduction of the latter gives $B_b$.
This proves the asserted logarithmic identification of sheaves. For $h>1$, multiplication by $p$ identifies
$\mathcal O_{X'_{h-1}}$ with $p\mathcal O_{X'_h}$ and $W'_{h-1}$ with
$D_h$. Lemma~\ref{lem:unit-constants} thus identifies the complex of
principal units with $P_Y\otimes_{\mathbb Z_p}D_h$. This complex is
already derived $p$-complete. Exactness of derived completion gives
the compatible triangles
\begin{equation}\label{eq:unit-triangle}
 P_Y\otimes D_h\longrightarrow \mathbf U(X'_h)
 \longrightarrow \mathbf U(Y')
 \xrightarrow{\ \delta_h\ }(P_Y\otimes D_h)[1].
\end{equation}

\emph{The period morphism.}
The horizontal fibre sequence of
\cite[Proposition~8.20, Construction~8.21 and Remark~8.22]{BT}
uses the map from the completed units of the base to those of the
lift. Concretely the square is formed by reducing both the
constant Witt algebra and the algebra of the lift from $W_h$
to $k$. Its Cartesian property after applying the derived direct
image of completed units identifies the two horizontal fibres.
Over $\bar k$ the group $\bar k^\times$ is uniquely
$p$-divisible, so the completed units of $W'_h$ are its principal
units. By \cite[Proposition~8.6 and Lemma~8.18]{BT} the extension is a map
to the shift of the constant complex tensored with these units.
For $h>1$ the identification of this tensor product with the
fibre in \eqref{eq:unit-triangle} is given by
\[
 P_Y\otimes D_h \xleftarrow[\sim]{\ 1\otimes p\ } P_Y\otimes W'_{h-1}
 \xrightarrow[\sim]{\ c_{h-1}\ } R\Gamma(X'_{h-1},\mathcal O)
 \xrightarrow[\sim]{\ \exp(p\,\cdot)\ } R\Gamma(X'_h,1+p\mathcal O).
\]
Indeed the map from the constant principal units to those on the
lift sends $\exp(pz)$ to $\exp(p\,c_{h-1}(z))$ on local sections,
where $c_{h-1}$ here denotes the underlying map of constants.
This formula commutes with restriction, hence induces the indicated
morphism of complexes. This identifies the left
term of the Brantner--Taelman triangle with the specific term in
\eqref{eq:unit-triangle}, including its scalar normalization.
In cohomological indexing the truncation in
\cite[\S8.5, before Definition~8.27]{BT} becomes
$\pi_Y\colon P_Y\to A_Y[-d]$. Pushing the extension out along
this truncation gives the morphism
\begin{equation}\label{eq:unit-projection}
 \mathbf U(Y')\xrightarrow{\ \delta_h\ }(P_Y\otimes D_h)[1]
  \xrightarrow{\ (\pi_Y\otimes1)[1]\ } (A_Y\otimes D_h)[1-d].
\end{equation}
The unit is represented by the zero morphism in this mapping
group. The calculation describes the boundary in
\cite[proof of Proposition~2.6(1), equation~(1)]{Moore}. It does
not use the assertion that a single cohomology group determines
the homotopy class of that morphism.

\emph{Evaluating at a geometric point.}
The period is a morphism of $p$-adic sheaves over $\operatorname{Spec} k$.
We justify the calculation \eqref{eq:unit-projection} on complexes
over $\bar k$. The two indices are different. We fix a length $h>1$
of the lift. The coefficient reductions modulo $p^b$ in
\cite[Remark~8.4 and Definition~8.5]{BT} are taken independently
of $h$. Let $L_h=\mathbb Z/p^{h-1}$ and set
$J_h=(A_Y\otimes D_h)[1-d]$. Since $J_h$ is a complex of
$L_h$-modules, extension of scalars in the derived categories gives
\[
 \operatorname{Hom}_{D(\mathbb Z_p)}(E,J_h)
   =\operatorname{Hom}_{D(L_h)}(E\otimes_{\mathbb Z_p}L_h,J_h).
\]
The same adjunction holds for the sheaves defining the period on
the small \'etale site of $\operatorname{Spec}k$. The target is
defined over $L_h$ because $D_h$ is killed by $p^{h-1}$ and the
tensor product is taken with this module. Thus we may evaluate the
source after reducing modulo $p^{h-1}$. More generally, reduction
modulo $p^b$ for any $b$ is unchanged by derived completion. This
follows from the calculation on the coefficient tower in the proof
of Lemma~\ref{lem:unit-constants}, tensored with the complex in
question. In that calculation the kernel subsystem has zero
composite over $b$ steps even after tensoring. Formation of the
cone of $p^b$ commutes with derived pushforward, an exact functor
between stable categories. For $V$ one of the finite thickenings
or the special fibre over $k$, let $V_l$ denote its base change to the
finite extension $l/k$ using Witt vectors for a thickening. Then
\[
 \varinjlim_{l\subset\bar k}
 \bigl(R\Gamma_{\mathrm{\acute et}}(V_l,\mathbb G_m)/p^{h-1}\bigr)
 \simeq R\Gamma_{\mathrm{\acute et}}(V_{\bar k},\mathbb G_m)/p^{h-1}.
\]
Indeed, the transition morphisms are affine, the schemes are
quasi-compact and quasi-separated, and units on affine charts commute
with filtered colimits. Apply \cite[Tag~09YQ]{Stacks} to both terms
of the cone, or use \cite[Remark~7.2.4]{BL}. The same continuity
applies to finite constant coefficients, and
$W_h(\bar k)=\varinjlim_{l\subset\bar k}W_h(l)$ because a Witt vector
of length $h$ has only $h$ coordinates. The geometric value of the
truncated constant object in \cite[\S8.5]{BT} is $A_Y[-d]$.
One can also see the truncation on every coefficient reduction.
In the triangle
\[
  \tau_{\le d-1}P_Y \longrightarrow P_Y
               \xrightarrow{\pi_Y}A_Y[-d]\longrightarrow
                   (\tau_{\le d-1}P_Y)[1]
\]
the first term remains concentrated in degrees $\le d-1$ after
derived reduction, and $A_Y$ is free. Thus the map on the $b$th
reduction is the projection onto $(A_Y/p^b)[-d]$. The logarithms
and all maps of constants commute with the finite base changes. This proves the claimed description at the geometric
point without commuting an unrestricted stalk with a $p$-adic
inverse limit.

\emph{The degree detected by the projection.}
At each length in \eqref{eq:period-bound}, multiplication by $p^{r_h}$
kills the morphism \eqref{eq:unit-projection} since passage to the
geometric point is additive. The last arrow of that composite
induces the isomorphism
\[
 H^{d-1}((P_Y\otimes D_h)[1])=H^d(P_Y\otimes D_h)
   \xrightarrow{\ \sim\ } A_Y\otimes D_h .
\]
Indeed $\tau_{\le d-1}P_Y\otimes D_h$ has no cohomology in degrees
$\ge d$. Hence
\[
   p^{r_h}H^{d-1}(\delta_h)=0
      \quad\text{at each length in \eqref{eq:period-bound}}.
\]
In particular $H^{d-1}(\delta_h)=0$ at every length under
\eqref{eq:period-zero}. This argument
uses only the projected boundary and makes no splitting assertion
about \eqref{eq:unit-triangle}.

\emph{The limit of the connecting homomorphisms.}
Perfectness of $P_Y$ and the surjections $D_{h+1}\to D_h$
give $R\!\varprojlim_h(P_Y\otimes D_h)=P_Y\otimes pW'$.
By \cite[Remark~7.2.3]{BL},
$R\!\varprojlim_h\mathbf U(X'_h)\simeq\mathbf U(\mathfrak X')$,
since taking cones of multiplication by $p^b$ commutes with limits
and the two derived limits commute. More explicitly, if
$E_h=R\Gamma_{\mathrm{\acute et}}(X'_h,\mathbb G_m)$, then
\[
 R\!\varprojlim_h R\!\varprojlim_b(E_h/p^b)
   \simeq R\!\varprojlim_b\bigl((R\!\varprojlim_h E_h)/p^b\bigr).
\]
In the term involving $P_Y$, the module $pW'$ is flat over
$\mathbb Z_p$, so $H^d(P_Y\otimes pW')=A_Y\otimes pW'$.
The long exact sequence for
the limit of \eqref{eq:unit-triangle} contains
\[
 H^{d-1}(\mathbf U(\mathfrak X'))\longrightarrow
 H^{d-1}(\mathbf U(Y'))\xrightarrow{\ \partial\ }A_Y\otimes pW'.
\]
For $z\in H^{d-1}(\mathbf U(Y'))$, functoriality of the boundary
gives $(1\otimes\operatorname{red}_h)\partial z=H^{d-1}(\delta_h)z$
where $\operatorname{red}_h:pW'\to D_h$ is reduction. In the
free $W'$-module $A_Y\otimes W'$ we obtain
\[
 p^{r_h}\partial z\in p^h(A_Y\otimes W')
 \quad\Longrightarrow\quad
 \partial z\in p^{h-r_h}(A_Y\otimes W').
\]
The exponents on the right tend to infinity on the specified
sequence and the module is separated. Hence $\partial z=0$.
Exactness proves surjectivity without requiring a compatible choice
of preimages at the finite levels.
\end{proof}

\subsection{Passage to the Hodge filtration}

A shift by one in the weight-one syntomic comparison turns the
preceding surjection into a statement in degree $d$. We use the
Hodge filtration in the image convention, so $\operatorname{Fil}^i$
is the image on cohomology of the subcomplex of de Rham forms in
degrees at least $i$. No integral degeneration assertion is needed.

\begin{lemma}\label{lem:unit-hodge}
Suppose $p>2$, $Y$ is Bloch--Kato $1$-ordinary and $\mathfrak X$
is the completion of a smooth proper lift with geometrically connected
fibres and a relative volume generator. Assume \eqref{eq:period-zero},
or more generally \eqref{eq:period-bound}. Then under crystalline
comparison for the lift one has
\[
 H^d_{\mathrm{cris}}(Y/W)[1/p]_{\mathrm{slope}\,1}
 \ \subseteq\ \operatorname{Fil}^1 H^d_{\mathrm{dR}}(\mathfrak X/W)[1/p].
\]
In particular the volume of this lift pairs trivially with every
slope-one vector under cup product followed by the top de Rham
trace. For the marked Brantner--Taelman point $s_*$ this says
$\langle w_{s_*},v\rangle=0$ for every such $v$.
\end{lemma}

\begin{proof}
\emph{Weight one.}
Write $R\Gamma_{\mathrm{syn}}(-,\mathbb Z_p(1))$ for the
weight-one syntomic complex of Bhatt and Lurie and use
$\mathbb Q_p(1)$ for its rationalization after $p$-completion.
On an affine
formal chart $\operatorname{Spf} B$ the ring $B$ is $p$-complete
with bounded $p$-power torsion, both for the lift and for the
special fibre. By \cite[Corollary~7.2.14 and Theorem~7.5.6]{BL}
the maps
\[
 \mathbf U(\operatorname{Spf} B)[-1]\ \xleftarrow{\ \sim\ }\
 \mathbf U(\operatorname{Spec} B)[-1]\ \xrightarrow{\ \sim\ }\
 R\Gamma_{\mathrm{syn}}(\operatorname{Spf} B,\mathbb Z_p(1))
\]
are functorial equivalences. Take a finite affine cover of
$\mathfrak X'$ and its restriction to $Y'$. Their intersections
are affine. Zariski descent on each side and compatibility with
reduction give the same identification for the specialization map.
In our convention $H^d(E[-1])=H^{d-1}(E)$, so
Lemma~\ref{lem:unit-specialization} and flatness of $\mathbb Q_p$
over $\mathbb Z_p$ give a surjection
\begin{equation}\label{eq:unit-syn}
 H^d_{\mathrm{syn}}(\mathfrak X',\mathbb Q_p(1))
       \longrightarrow H^d_{\mathrm{syn}}(Y',\mathbb Q_p(1)).
\end{equation}

\emph{The formal smoothness hypotheses.}
Put
\[
 C_{\ge i}=R\Gamma(\mathfrak X',\Omega^{\ge i}_{\mathfrak X'/W'})[1/p],
 \qquad C_{\mathrm{cris}}=R\Gamma_{\mathrm{cris}}(Y'/W')[1/p] .
\]
Formal differentials here are continuous. To apply Moore's comparison,
consider a lift chart with ring $B$ over $W'$. It is $p$-complete
and $p$-torsion-free. In this case quasisyntomicity requires the
cotangent complex $L_{B/\mathbb Z_p}$ modulo $p$ to have Tor
amplitude in $[-1,0]$ \cite[Definition~4.10]{BMS19}. Flatness
gives Tor-independent base change. With $B_1=B/pB$ this yields
\[
 L_{B/\mathbb Z_p}\otimes_B^{\mathbf L}B_1
   \simeq L_{B_1/\mathbb F_p}
   \simeq L_{B_1/\bar k}
   \simeq \Omega^1_{B_1/\bar k}[0] .
\]
For the middle equivalence use transitivity and
$L_{\bar k/\mathbb F_p}=0$. Indeed $\bar k$ is a filtered union
of finite \'etale extensions of $\mathbb F_p$. The last equivalence
uses smoothness \cite[Lemma~92.9.1]{Stacks}. The resulting module is
locally free, as required.

To identify the lower row in the comparison square, set
$B_b=B/p^bB$. A polynomial resolution over $W'$ reduces to a
resolution of $B_b$ over $W'_b$ because $B$ is flat over $W'$.
Formation of the derived de Rham complex and its augmentation
commutes with this derived base change, as is seen on the polynomial
terms. By Bhatt \cite[Corollary~3.10]{BhattDR}, smoothness of
$B_b/W'_b$ gives
\[
 \operatorname{dR}_{B_b/W'_b}\simeq\Omega^\bullet_{B_b/W'_b},
 \qquad
 \operatorname{Fil}^1\operatorname{dR}_{B_b/W'_b}
              \simeq\Omega^{\ge1}_{B_b/W'_b}.
\]
For the second identity take the fibre of the augmentation to $B_b$
on both sides. In particular no passage from an unfiltered comparison
to an arbitrary filtration step is needed. Taking derived inverse
limits, applying descent and inverting $p$ identifies the arrow in
the lower row with $C_{\ge1}\to C_{\ge0}$.

\emph{The comparison square.}
We may now apply \cite[Proposition~3.2]{Moore} with coefficient
field $K'$ and weight one to obtain
\begin{equation}\label{eq:unit-square}
 \begin{array}{ccc}
 R\Gamma_{\mathrm{syn}}(\mathfrak X',\mathbb Q_p(1))
   &\longrightarrow&R\Gamma_{\mathrm{syn}}(Y',\mathbb Q_p(1))\\[2pt]
 \downarrow&&\downarrow\scriptstyle\psi\\[2pt]
 C_{\ge1}&\longrightarrow&C_{\ge0}.
 \end{array}
\end{equation}
As $W'$ has absolute ramification index $1<p$, the same proposition
identifies the right vertical map under $C_{\ge0}\simeq C_{\mathrm{cris}}$
with
\[
 \operatorname{fib}(\Phi'-p\colon C_{\mathrm{cris}}\to C_{\mathrm{cris}})
       \longrightarrow C_{\mathrm{cris}},
\]
where $\Phi'$ is crystalline Frobenius, viewed as a $\mathbb Q_p$-linear
operator because it is semilinear over $K'$. The long exact sequence
gives
\[
\begin{aligned}
 0\longrightarrow&\
  \operatorname{coker}(\Phi'-p\mid H^{d-1}(C_{\mathrm{cris}}))
   \longrightarrow H^d_{\mathrm{syn}}(Y',\mathbb Q_p(1))\\
 \xrightarrow{\ H^d(\psi)\ }&\
  \ker(\Phi'-p\mid H^d(C_{\mathrm{cris}}))\longrightarrow0 .
\end{aligned}
\]
Only the image matters. Every class on the upper right of
\eqref{eq:unit-square} in degree $d$ lifts by \eqref{eq:unit-syn}.
Consequently
\[
 \ker(\Phi'-p\mid H^d(C_{\mathrm{cris}}))
    \subseteq\operatorname{im}\bigl(H^d(C_{\ge1})\to H^d(C_{\ge0})\bigr).
\]

\emph{From eigenspaces to slopes.}
After extending the residue field, Frobenius is semilinear. Over $\bar k$ the Dieudonn\'e--Manin classification
\cite[Theorem~3.2]{DM} expresses the slope-one part as a sum of
rank-one isocrystals with bases $v_j$ satisfying $\Phi'v_j=pv_j$.
The eigenspace itself need only be a $\mathbb Q_p$-space.
The Hodge subspace on the right is $K'$-linear and therefore
contains the entire $K'$-span of these basis vectors.

For clarity, let $H=H^d_{\mathrm{cris}}(Y/W)[1/p]$ with Frobenius
$\Phi$, and write $\sigma_{W'}$ for Witt Frobenius. Then
\[
 (H^d(C_{\mathrm{cris}}),\Phi')\simeq
       (H\otimes_K K',\Phi\otimes\sigma_{W'}).
\]
Indeed at each finite length apply crystalline base change
\cite[Remark~60.24.9]{Stacks} to $W_b\to W'_b$ with the canonical
divided powers. The base is killed by $p^b$, the structure crystal is
flat, $Y/k$ is smooth proper and the special-fibre square is Tor
independent. The derived base change is compatible with Frobenius by
functoriality. The smooth lift comparison over $W$
\cite[Theorem~3.6 and Corollary~3.8]{BdJ} computes the integral
complex by a bounded complex with finite cohomology over the
discrete valuation ring $W$, hence by a bounded finite free
representative. After tensoring that representative with $W'_b$,
taking the limit amounts to tensoring with $W'$. This gives the
displayed identification. The slope decomposition is compatible
with this extension by the descent following
\cite[Theorem~3.2]{DM}. For the Hodge filtration, flat base change
on the columns of the de Rham complex \cite[Lemma~30.5.2]{Stacks}
and formal functions give the base change isomorphism on both
truncated and full complexes. Flatness preserves the image of
the map on cohomology. Hence the map
\[
 H^d_{\mathrm{cris}}(Y/W)[1/p]_{\mathrm{slope}\,1}
   \longrightarrow H^d_{\mathrm{dR}}(\mathfrak X/W)[1/p]/
                   \operatorname{Fil}^1
\]
vanishes after the faithfully flat extension $K'/K$, and therefore
over $K$.

For the volume class $w_{\mathfrak X}$ of the lift,
$w_{\mathfrak X}\in\operatorname{Fil}^d$ since a relative top
form is closed. Multiplicativity gives
\[
 w_{\mathfrak X}\cup v\in
 \operatorname{Fil}^{d+1} H^{2d}_{\mathrm{dR}}(\mathfrak X/W)[1/p]=0 ,
\]
since $\Omega^{\ge d+1}_{\mathfrak X/W}=0$. Taking the trace gives
the desired vanishing. At the marked unit \eqref{eq:period-zero}
holds by definition and $w_{\mathfrak X}=w_{s_*}$.
\end{proof}

The vanishing holds for every slope-one class on the proper fibre.
It remains to produce a class whose pairing detects the off-diagonal
Cartier coefficient. We begin on the torus, where the two Laurent
classes can be constructed before resolving any singularities.

\section{Two integral classes on the tube of the Laurent hypersurface}
\label{sec:dual}

We construct two linear functionals on pole classes and realize them by
cochains. The first part of the construction takes place on just the
first infinitesimal neighbourhood of the hypersurface. Keeping the
orientation character throughout makes the calculation possible even
when the hypersurface is singular. The use of the square of the ideal
at length two is related to Grabowski's calculation for smooth
projective hypersurfaces \cite[Corollary~1.4 and Proposition~2.3]{Grabowski}.
Here we compute the full pair of functionals on a toric ambient space
and lift their cochains to arbitrary precision. Only the Laurent
assumptions of Section~\ref{sec:setup} enter this construction.

\subsection{The ambient toric scheme}

Fix a lift $s\in W^\times$ on the residue disk, write $f=1-sg$,
and put $n=d+1$, with $d\geq 1$. We use $W=\mathbb Z_p$, $K=\mathbb Q_p$
and $p>2$. Let $M_\Delta$ be the character lattice of the torus in
which the completely symmetric presentation is given. In this lattice
$\Delta$ is reflexive and its only lattice points are the origin and the
vertices. A finite group $\mathcal G$ of lattice automorphisms preserving $g$
acts transitively on the vertices, $p\nmid |\mathcal G|$, and the common vertex
coefficient is a unit. These are the symmetry conditions in
\cite[\S2.2]{Fu} and \cite[\S7]{BV}. We use the two Hasse--Witt
conditions for the specified rank-two quotient. Choose an ordered
basis of $M_\Delta$ with characters $x_1,\ldots,x_n$. We write
$x^m=\prod_i x_i^{m_i}$ for the character of exponent $m$.
For $d\ge2$ put $\mathcal G_P=\mathcal G$.
For $d=1$ let $\mathcal G_P$ be generated by $\mathcal G$ and
the lattice reflections stabilizing each edge setwise
and interchanging its endpoints, one reflection per edge. The proof of
Lemma~\ref{lem:dual-low} below establishes their existence and
$p\nmid|\mathcal G_P|$. The Dwork module always uses the original
$\mathcal G$. For $\tau\in\mathcal G_P$ put
\[
 \chi(\tau)=\det(\tau\mid M_\Delta),\qquad
 \Omega=\bigwedge_{i=1}^n d\log x_i .
\]
Superscript $\chi$ denotes the image of
the idempotent
\[
  \varepsilon_\chi=\frac{1}{|\mathcal G_P|}
       \sum_{\tau\in\mathcal G_P}\chi(\tau)\tau .
\]
The change of characters gives $\tau\Omega=\chi(\tau)\Omega$.
The projector commutes with the differentials below. Projection is
exact even over $W/p^\ell$, since one can apply the projector to
any lift of a projected vector.

We first spell out the choice of compactification, since its
equivariance will be needed in dimensions one and two. Put
$N_\Delta=\operatorname{Hom}(M_\Delta,\mathbb Z)$.
The normal fan consists of cones of covectors attaining their minimum
along a given face of $\Delta$. We use a $\mathcal G_P$-invariant
projective subdivision in which the primitive generators of each
cone are part of a lattice basis. We adapt the multiplicity reduction
in Cox--Little--Schenck \cite[Theorem~11.1.9]{CLS5}, keeping track
of orbits. First subdivide
barycentrically, using the sum of primitive ray generators for the
interior ray of each cone. Successive stellar subdivisions in decreasing
dimension give this fan. Colour its rays by the dimensions of the
original cones. The fan is simplicial, and the rays in each cone have
distinct colours preserved by $\mathcal G_P$. Indeed the simplices
are indexed by strict chains of faces. The multiplicity of a maximal cone is the absolute determinant
of its primitive generators in $N_\Delta$. If the largest
multiplicity exceeds one, take a cone attaining it and choose a nonzero lattice point in the
half-open fundamental parallelepiped. The primitive vector on its ray
has coefficients strictly between zero and one on its minimal face.
The stabilizer of this face fixes its rays individually. Distinct
translates of the face cannot lie in one cone, since their colour sets
coincide. Subdivide along the orbit of the new ray and give the new rays
one fresh colour. These operations commute and preserve the colouring
rule. If the old
primitive generators are $\nu_1,\ldots,\nu_n$ and the new one is
$\nu=\sum_i b_i\nu_i$, the new maximal cones over that cone satisfy
\[
 \big|\det(\nu_1,\ldots,\nu,\ldots,\nu_n)\big|
       =b_i\big|\det(\nu_1,\ldots,\nu_n)\big|,\qquad 0<b_i<1.
\]
Here $\nu$ replaces the $i$th old generator and $i$ runs through
the generators of the minimal face.
Thus every replaced maximal cone gives cones of strictly smaller
multiplicity. The maximum multiplicity
and its frequency decrease lexicographically. Projectivity is preserved
at each step by a small rational truncation of the corresponding face
of a defining polytope \cite[Proposition~11.1.6(c)]{CLS5}.
More precisely the extra inequality for a ray with primitive
generator $\nu$ has lower bound equal to the former minimum in
direction $\nu$ plus a positive rational number smaller than the
gap to every nonminimizing vertex. The surviving vertices retain
their normal cones. At the new vertices on the cut edges the cones
are spanned by $\nu$ and the former edge normals. These are
exactly the cones of the stellar subdivision. One clears
denominators in the final polytope.

Let $\Sigma$ denote this fan. Its toric scheme $P/W$ is obtained
by gluing the affine charts
\[
 U_\upsilon=\operatorname{Spec}R_\upsilon,\qquad
 R_\upsilon=W[\upsilon^\vee\cap M_\Delta],\qquad
 \upsilon^\vee=\{m:\langle m,\nu\rangle\ge0\ \text{for all }\nu\in\upsilon\}.
\]
Here $\langle\, ,\,\rangle$ is evaluation. The intersection of
two charts is $U_{\upsilon\cap\upsilon'}$. For a maximal cone the
coordinates dual to its primitive generators identify the chart
with $\mathbb A_W^n$, and faces give coordinate localizations.
In particular $P$ is smooth. The polytope also gives projectivity
over $W$ directly. At each vertex its primitive edge directions
form a lattice basis, and the first lattice step along each lies
in the polytope. Thus the ratios of lattice monomials to the vertex
monomial generate the corresponding chart ring. The projective
monomial closure is covered by the vertex charts, since a power
of each lattice monomial is a product of vertex monomials of equal
total degree by rational convexity. These charts and their gluings
identify that closure with $P$.

For a
primitive ray generator $\rho\in N_\Delta$ write $D_\rho$ for its divisor,
$a_\rho=-\min_{m\in\Delta}\langle m,\rho\rangle$ and $F_\rho$ for the
minimizing face. Set
\[
 L=\mathcal O_P\Big(\sum_\rho a_\rho D_\rho\Big),\qquad
 Z=(f=0)\subset P,\qquad B_\rho=Z\cap D_\rho .
\]
The polytope defining $L$ here is the original $\Delta$, irrespective
of the truncations just used. For each maximal cone $\upsilon$ of
$\Sigma$, choose the vertex $v$ of $\Delta$ minimizing on $\upsilon$.
The local frame $x^v$ of $L$ gives the equation
\[
 t_\upsilon=x^{-v} f
      =\sum_{m\in\Delta\cap M_\Delta} [x^m]f\,x^{m-v}\in R_\upsilon .
\]
For $\rho$ a ray of $\upsilon$ the order of $x^{m-v}$ on $D_\rho$
is $\langle m,\rho\rangle+a_\rho$. In particular the restriction
to $D_\rho$ retains precisely the terms with exponents on $F_\rho$.
Those terms are distinct monomials there and include a unit vertex
coefficient. Thus the equations on the chart and on each divisor
are nonzero modulo $p$ in polynomial rings, hence nonzerodivisors.
If $p b=t_\upsilon c$, reduction gives $c=p c'$ and then $b=t_\upsilon c'$.
The same calculation on $D_\rho$ and for powers of $t_\upsilon$
proves flatness over $W$ of every thickening of $Z$ and of each
nonempty $B_\rho$. The equations remain regular modulo $p^\ell$
by induction using the filtration by powers of $p$.

In the chart coordinates $y_1,\ldots,y_n$ the logarithmic
volume is $\pm(dy_1\wedge\cdots\wedge dy_n)/\prod_i y_i$.
Consequently $\omega_{P/W}=\mathcal O_P(-\sum_\rho D_\rho)$ in the
rational frame $\Omega$, and $a_\rho\ge1$ makes $\Omega$ a section
of $\omega_{P/W}\otimes L$. Applying
$\mathcal H om_P(-,\omega_{P/W})$ to the locally free resolution
$[L^{-1}\xrightarrow{f}\mathcal O_P]$ of $\mathcal O_Z$ gives
\[
 \omega_{Z/W}
 =\mathcal E xt_P^1(\mathcal O_Z,\omega_{P/W})
 =(\omega_{P/W}\otimes L)|_Z .
\]
We denote the image of the section by $\eta=\operatorname{Res}(\Omega/f)$,
using the adjunction convention dual to the connecting map for that
resolution. This defines the dualizing section without smoothness
of $Z$. It agrees with the ordinary residue on the smooth locus.

\subsection{The two functionals}

Let $\mathcal I_Z$ be the ideal of $Z$ and $jZ$ the closed subscheme
defined by $\mathcal I_Z^j$, $j\ge1$. We regard sheaves on such a
closed subscheme as sheaves on $P$ via pushforward. In degrees zero
and one form the complex of sheaves of $W$-modules on $P$
\[
 \mathcal Q_f=[\,\mathcal O_{2Z}\xrightarrow{d}\Omega^1_{P/W}|_Z\,].
\]
In a local frame with equation $t_\upsilon$, the identity
$d(t_\upsilon^2 b)=2t_\upsilon b\,dt_\upsilon+t_\upsilon^2\,db$ makes the
differential well defined. The terms are quasi-coherent. We compute
their cohomology by alternating \v Cech cochains on the maximal
charts, whose intersections are affine. Taking the associated total
complex computes hypercohomology by the column spectral sequence,
even though the differential is only $W$-linear. The group action
includes the sign of reordering chart indices on alternating cochains.
Projection to form degree zero will give our two functionals. We
must account for classes supported entirely in form degree one. For $d=2$ let
$J_P$ be the image in $\mathbb H^2(P,\mathcal Q_f)$ of the first
Chern classes of torus-invariant divisors, taken with $W$-coefficients.
Specifically, for each ray $\rho$ use a local monomial equation
$g_{\rho,\upsilon}$ of $D_\rho$ on $U_\upsilon$, with value $1$ on a
chart missing $D_\rho$. Up to the common sign convention the
cocycle has entries $d\log(g_{\rho,\upsilon'}/g_{\rho,\upsilon})$ on
overlaps, restricted to $Z$. The ratio is a unit and the cocycle
is closed by the product rule. For $d\ne2$ put $J_P=0$. Define
\[
 B_f=\big(\mathbb H^d(P,\mathcal Q_f)/J_P\big)^\chi.
\]

\begin{lemma}\label{lem:dual-low}
One has $\mathbb H^{d+1}(P,\mathcal Q_f)^\chi=0$. Projection to form
degree zero identifies $B_f$ with $H^d(2Z,\mathcal O_{2Z})^\chi$.
This is a free module whose dual has ordered basis the numerators
$f,sg$ of $e_0=1/f$ and $e_1=sg/f^2$ at denominator $f^2$.
The first functional factors through $H^d(Z,\mathcal O_Z)$ and is
pairing with $\eta$. The assertions hold compatibly over every $W/p^\ell$.
\end{lemma}

In particular the two coordinates are fixed by a trace convention,
including their signs. We calculate the function groups first and
then show why passing to the two-term complex changes only the
ambient Chern contribution.

\begin{proof}
\emph{Line bundles and thickenings.}
Let $\mathcal L_\Pi$ be a globally generated toric line bundle of
polytope $\Pi$ on a complete toric variety $Y$ over a field $E$.
Apply Altmann--Ploog \cite[Theorem~2]{AP} to the pair
$(\{0\},\Pi)$ over an algebraic closure $\bar E$. For every weight
$m$ this gives
\[
 H^i(Y,\mathcal L_\Pi^{-1})_m\otimes_E\bar E
   \simeq\widetilde H^{i-1}(\Pi\setminus\{-m\},\bar E).
\]
The left side is the cohomology of the base change because
extension of the field commutes with the weight decomposition
of the affine toric \v Cech complex and with its cohomology.
This applies to both the residue and the fraction field.
For positive-dimensional $\Pi$, deleting
a relative interior point gives the homotopy type of the sphere of
dimension $\dim \Pi-1$. The other deletions give contractible spaces.
For a point use reduced cohomology of the empty set in degree $-1$.
These computations lift to $W$ with base change to $W/p^\ell$.
Indeed the modules are finite by properness, and the exact sequence
for multiplication by $p$ expresses the special-fibre dimension in
each degree as the generic rank plus the contributions from torsion
in that degree and the next. Equality of the dimensions rules out
both contributions. More explicitly, writing $H^i$ for integral
cohomology of the given bundle and $H^i_k$ for cohomology on the
special fibre, the exact sequence is
\[
 0\longrightarrow H^i/pH^i\longrightarrow H^i_k
  \longrightarrow H^{i+1}[p]\longrightarrow 0 .
\]
Once torsion is excluded, the same sequence for $p^\ell$ identifies
cohomology after reduction with $H^i/p^lH^i$.

Apply this calculation to $\mathcal O_P$ and $L^{-j}$ for $j=1,2$.
The divisor sequence gives
\[
 H^0(\mathcal O_{jZ})=W,\quad
 H^i(\mathcal O_{jZ})=0\quad(0<i<d),\qquad
 H^d(\mathcal O_{jZ})\simeq H^n(P,L^{-j}).
\]
For the duality here, $R\Gamma(P,L^{-j})$ is concentrated in
degree $n$ with free cohomology. Since $P/W$ is smooth proper,
cup product followed by top trace $\operatorname{Tr}_P$ induces
\[
 H^0(P,\omega_{P/W}\otimes L^j)
   \xrightarrow{\ \sim\ }
   \operatorname{Hom}_W(H^n(P,L^{-j}),W).
\]
Indeed the dualizing complex is $\omega_{P/W}[n]$, so there are
no higher extension terms in this degree. This pairing commutes
with reduction \cite[Remarks~48.12.5--48.12.6 and Lemma~48.7.1]{Stacks}.
By the chart description above a monomial $x^m\Omega$ is allowed
precisely when $\langle m,\rho\rangle+j a_\rho\ge1$ for every
ray, in accordance with \cite[Proposition~4.3.3]{CLS5}. This is
equivalent to $m\in(j\Delta)^\circ$. Indeed the facet normals occur
among the rays, and an interior point satisfies the strict
minimum inequality for every nonzero covector. For $j=1$ this gives a
single generator $\Omega$ of character $\chi$. For $j=2$ the allowed
exponents are precisely $\Delta\cap M_\Delta$, since all facet
inequalities have integral height one. Indeed, for each primitive
inward facet normal $\nu$ the condition
$\langle m,\nu\rangle>-2$ on a lattice point is equivalent to
$\langle m,\nu\rangle\ge-1$. Thus the $\chi$-part of the
dual corresponds to invariant numerators. It has the indicated basis
because the invariants are generated by $1$ and the vertex sum, the
vertex coefficient of $sg$ is a unit, and $f+sg=1$.

For clarity, on the affine toric cover lift an $\mathcal O_{2Z}$
cocycle to a cochain $b$ with \v Cech boundary $\delta b=f^2 c$
in the torus trivialization. Its value on $h$ is
$\operatorname{Tr}_P(hc\Omega)$. The corresponding connecting
cochain after restriction to $Z$ is $fc$. In formulas, for the class
$\bar b$ of $b$ on $2Z$,
\[
 \langle f,\bar b\rangle_{2Z}
 =\operatorname{Tr}_P(fc\Omega)
 =\langle\eta,\bar b|_Z\rangle_Z .
\]
For example the two groups of sections here have bases
$(f\Omega,sg\Omega)$ on the $\chi$-part at order two and
$\Omega$ at order one. Multiplication by $f$ on the latter
therefore has column $(1,0)^{\rm t}$. Dually, restriction
$H^d(\mathcal O_{2Z})^\chi\to H^d(\mathcal O_Z)^\chi$ has row
$(1,0)$. This proves the description of the first functional.

\emph{One-forms and the ambient contribution.}
It remains to check the effect of one-forms. The restricted logarithmic
residue sequence is
\begin{equation}\label{eq:dual-res}
 0\longrightarrow\Omega^1_{P/W}|_Z
 \longrightarrow M_\Delta\otimes_{\mathbb Z}\mathcal O_Z
 \longrightarrow\bigoplus_{\rho}\mathcal O_{B_\rho}
 \longrightarrow0 .
\end{equation}
In the coordinates $y_i$ of a maximal chart the unrestricted
sequence is the direct sum, over the rays in that chart, of
\[
 0\to R_\upsilon\,dy_i\xrightarrow{dy_i\mapsto y_i\,d\log y_i}
 R_\upsilon\,d\log y_i\longrightarrow R_\upsilon/(y_i)\to0.
\]
The right arrow takes the coefficient modulo $y_i$. Equivalently,
it takes the residue $\langle m,\rho\rangle$ of $d\log x^m$.
After restriction to $Z$ the only potential obstruction to
left exactness is
$\operatorname{Tor}_1^{R_\upsilon}(R_\upsilon/(y_i),R_\upsilon/(t_\upsilon))$.
This is the kernel of $t_\upsilon$ on $R_\upsilon/(y_i)$, which vanishes
by the chart calculation, also over $W/p^\ell$. The bundle $L|_{D_\rho}$ has
polytope a translate of $F_\rho$, as is seen by dividing the
minimizing monomials by a fixed one. If $F_\rho$ is a point then
$B_\rho$ is empty. Otherwise any relative
interior lattice point of $F_\rho$ would be a nonvertex lattice
point of $\Delta$ different from the origin. There are none, and the negative bundle calculation gives
$H^i(D_\rho,L^{-1}|_{D_\rho})=0$ in \emph{every} degree. Here
relative interior is taken in the affine span of $F_\rho$, even
when $L|_{D_\rho}$ is not big. The exact sequence
\[
 0\longrightarrow L^{-1}|_{D_\rho}
 \xrightarrow{f}\mathcal O_{D_\rho}\longrightarrow\mathcal O_{B_\rho}
 \longrightarrow0
\]
now gives $H^0(\mathcal O_{B_\rho})=W$ and
$H^i(\mathcal O_{B_\rho})=0$ for $i>0$, since $D_\rho$ itself is
complete toric.

The lattice $M_\Delta\otimes W$ has zero invariant part. In fact the
orbit average of any vertex is zero, since averaging a convex
expression for the origin gives the uniform vertex average, and the
vertices span over $\mathbb Q$. Exactness of averaging gives the
same assertion after reduction. For $d\ge2$, \eqref{eq:dual-res}
therefore gives
\[
 H^d(\Omega^1_{P/W}|_Z)^\chi
   =\big(M_\Delta\otimes H^d(\mathcal O_Z)\big)^\chi=0 .
\]
In degree $d-1$ the group vanishes for $d\ge3$. For $d=2$ it is
generated by connecting classes from the constants on $B_\rho$.
Lifting the unit residue by logarithmic differentials of local
equations of $D_\rho$ gives the logarithmic differentials of transition
functions on overlaps. Thus their images in hypercohomology give
precisely $J_P$ before applying the character projector.

For $d=1$, number the $q$ vertices cyclically as $v_i$.
Consecutive vertices are a lattice basis, since an edge is primitive
and has integral height one. We can ensure a reflection stabilizing
each edge. Indeed $\mathcal G$ acts faithfully on the polygon as a transitive
subgroup of the dihedral group. If the rotations are transitive, the
successor rotation $\mathcal R$ satisfies $v_{i+2}=(\operatorname{tr}\mathcal R)v_{i+1}-v_i$.
Interchanging $v_0,v_1$ therefore gives a lattice symmetry sending
$v_i$ to $v_{1-i}$. Adjoin it to $\mathcal G$. If the rotations have two
orbits, the rotations are the even shifts and a reflection interchanging the
orbits has the form $i\mapsto c-i$ for $c$ odd. Composing with even
shifts gives all edge reflections. These exhaust the possibilities
since the rotations have index at most two. The enlarged group still
preserves $f$ and its order divides $2q$, a unit since $q$ divides
the original group order. The invariant numerator space at pole
order two is unchanged.
A generator of the nontrivial rotation subgroup has determinant
one and has finite order. If it had an eigenvalue one over $K$,
both eigenvalues would be one. Since its minimal polynomial divides
a separable polynomial $X^q-1$, it would be the identity. Thus
the subgroup has no fixed vectors over $K$ or $W$, and none after
reduction by exactness of averaging. Since $\chi$ is trivial on
the rotations,
$M_\Delta\otimes W$ also has zero $\chi$-part. The nonempty $B_\rho$
correspond to the edges. Their constants form a permutation module
with zero $\chi$-part, as each edge stabilizer contains a reflection.
In \eqref{eq:dual-res} the degree-zero middle term therefore
has zero $\chi$-part. In degree one it is the tensor product of
$M_\Delta$ with the character line $H^1(\mathcal O_Z)$, and its
$\chi$-part is zero by the vanishing of the invariant part of
$M_\Delta\otimes W$. Exactness gives the desired vanishing in both
degrees, including over every $W/p^\ell$.

\emph{Passage to hypercohomology.}
To assemble the calculations, put
$\mathcal E=\Omega^1_{P/W}|_Z$. The relevant part of the exact
sequence, with the character projector applied to every term, is
\[
 \begin{aligned}
 H^{d-1}(\mathcal O_{2Z})^\chi
 &\longrightarrow H^{d-1}(\mathcal E)^\chi
 \longrightarrow \mathbb H^d(\mathcal Q_f)^\chi
 \longrightarrow H^d(\mathcal O_{2Z})^\chi\\
 &\longrightarrow H^d(\mathcal E)^\chi
 \longrightarrow \mathbb H^{d+1}(\mathcal Q_f)^\chi
 \longrightarrow H^{d+1}(\mathcal O_{2Z})^\chi .
 \end{aligned}
\]
The fourth arrow lands in zero and the last term vanishes by the
divisor sequence. The image of the second arrow is $J_P^\chi$
in every dimension. For $d=2$ the preceding term
$H^1(\mathcal O_{2Z})$ is zero. This proves both claims, also
after reduction.
\end{proof}

\subsection{The first two digits of the matrix}

Let $\varphi$ be the toric map $x\mapsto x^p$ over $W$, and write
$\mathscr C$ for coefficient extraction at multiples of $p$ with
exponents divided by $p$. Denote the matrix of the specialized
Cartier action on the rank-two quotient by $C_s$, in the convention
$\mathscr C e_i=\sum_j(C_s)_{ij}e_j$ in that quotient.

\begin{lemma}\label{lem:dual-mod}
Modulo $p^2$ the map $\varphi$ induces pullback on $\mathcal Q_f$
and on $B_f$. The matrix on the basis of $B_f$ dual to $f,sg$,
with the images written as columns, is $C_s\bmod p^2$.
\end{lemma}

Thus the cohomological matrix and the Laurent matrix have the same
array of entries. The change between column and row conventions
already accounts for duality.
\begin{proof}
Each chart and each intersection is stable under $\varphi$,
which sends each $y_i$ to $y_i^p$. In the monomial frame
the equation $t_\upsilon$ satisfies
$\varphi^*t_\upsilon=t_\upsilon^p+p b_*$ with $b_*$ regular, since the
coefficient reduction lies in $\mathbb F_p$.
The two error terms that have to be controlled are
\[
 \begin{aligned}
 (\varphi^*t_\upsilon)^2
   &=t_\upsilon^{2p}+2pt_\upsilon^p b_*+p^2 b_*^2,\\
 (\varphi^*t_\upsilon)\varphi^*\alpha&=(t_\upsilon^p+pb_*)p\alpha_*,
 \end{aligned}
\]
for any regular one-form $\alpha$, where $\alpha_*=\varphi^*\alpha/p$
is regular because $\varphi^*(dy_i)=py_i^{p-1}dy_i$. The two
expressions belong respectively to $(t_\upsilon^2)$ and
$t_\upsilon\Omega^1_{P/W}$ modulo $p^2$. Thus the pullback descends
to the complex and commutes with its differential. The Chern
cocycles are multiplied by $p$ since their transition characters
are raised to the $p$th power. The toric power map commutes with
$\mathcal G_P$, so it descends further to the indicated quotient
and character summand. In the connecting map
of Lemma~\ref{lem:dual-low}, the cochain $c$ is replaced modulo
$p^2$ by
\[
 D_f\,c(x^p),\qquad D_f=2 f(x^p)f^{p-2}-f^{2p-2}.
\]
Indeed $f(x^p)^2-f^2D_f=(f(x^p)-f^p)^2$. The trace on top
canonical cohomology factors through weight zero by torus
equivariance. In weight zero the \v Cech entries of the canonical
bundle are multiples of $\Omega$ wherever it is regular, with the
same restriction maps. Writing $[x^m]$ for a coefficient, the weight-zero identity on
each intersection is
\[
 [x^0]\big(hD_f\, c(x^p)\big)
 =\sum_m [x^{-pm}](hD_f)\,[x^m]c
 =[x^0]\big(\mathscr C(hD_f)c\big).
\]
This gives identical canonical cochains in weight zero. This
takes the transpose on numerators to
\[
 h\longmapsto \mathscr C(hD_f)
             \equiv f^2\mathscr C(h/f^2)\pmod{p^2}.
\]
The left side has support in $\Delta$, since $hD_f$ has support
in $(2p-1)\Delta$. The congruence follows by expanding at a unit
vertex and using
\[
 \mathscr C(hD_f)\equiv
 \mathscr C\big(f(x^p)^2h/f^2\big)=f^2\mathscr C(h/f^2)
                                     \pmod{p^2}.
\]
Such expansions are integral since the leading monomial has a unit
coefficient.
For $h=f,sg$, use Lemma~\ref{lem:specialized-coordinate} to identify
the two coordinate systems after evaluation. The coefficient congruence
\cite[Proposition~5.11, with $k=2$ and exponent $1$]{BV}
gives the rows of $C_s$ in these numerators. To see the divisibility directly, write
$h_0=f$, $h_1=sg$. By \cite[equation (13) with $k=2$]{BV}
the first Cartier step has remainder in $p^2\mathscr F_2$ of
the target. After specialization the coefficient of the chosen
vertex in $f$ is a unit. Hence in the integral vertex expansion
\[
 \mathscr C(h_i/f^2)
    \equiv\sum_{j=0}^1(C_s)_{ij}h_j/f^2\pmod{p^2}.
\]
Multiplying by $f^2$ recovers the polynomials. For $z_j$ dual to $h_j$ the index convention is therefore
\[
 \langle h_i,\varphi^*z_j\rangle_{2Z}
 =\langle\mathscr C(h_iD_f),z_j\rangle_{2Z}
 \equiv\sum_{\ell=0}^1 (C_s)_{i\ell}\langle h_\ell,z_j\rangle_{2Z}
 =(C_s)_{ij}\pmod{p^2}.
\] In dimension one enlargement of the group was used only
to project ambient cochains. Here both rows are computed in the
original Laurent quotient.
\end{proof}

\subsection{Divided powers and the lifting procedure}

The congruence at the preceding step gives the initial matrix.
We now need a complex in which Frobenius reduces the error by
two powers of $p$ before we divide one column by $p$.

On each affine intersection $U_\upsilon$ choose any one of the
monomial frames above and let $t_\upsilon$ denote its local equation.
Put $t_\upsilon^{[j]}=t_\upsilon^j/j!$ for $j\ge0$ and use the algebras
\[
 \mathscr D_{\rm alg}=R_\upsilon[t_\upsilon^{[j]}\mid j\ge1]
          \subset R_\upsilon[1/p],\qquad
 \mathscr D=\mathscr D_f=\varprojlim_{\ell}
             \mathscr D_{\rm alg}/p^\ell\mathscr D_{\rm alg}.
\]
Let $\mathscr J_{\rm alg}^{[i]}$ be the ideal generated by
$t_\upsilon^{[j]}$ for $j\ge i$, and let $\mathscr J^{[i]}$ be its
closure in $\mathscr D$, with $\mathscr J^{[i]}=\mathscr D$ for $i\le0$.
A change of frame multiplies the $j$th generator by the $j$th
power of a unit, so the definitions agree on overlaps.

The map $W[z]\to R_\upsilon$ given by $z\mapsto t_\upsilon$ is flat.
Indeed $R_\upsilon$ is $W$-flat. Over either field $E=k,K$, the
restriction of $t_\upsilon$ to the torus is nonconstant, because
distinct vertex terms remain nonzero. A rational function in
independent variables over $E$ that is algebraic over $E$ lies in
$E$, as one sees by splitting its polynomial over $\bar E$.
Thus $E[z]$ injects into $R_\upsilon\otimes_W E$. The latter domain
is a torsion-free module over a principal ideal domain and hence flat.
Apply the fibrewise criterion \cite[Lemma~37.16.3, Tag 039D]{Stacks}. Thus base change from the
divided power polynomial algebra in $z$ preserves its embedding
in $K[z]$. To see the quotients explicitly, write $z^{[i]}=z^i/i!$.
In the divided power polynomial algebra
$\bigoplus_{i\ge0}Wz^{[i]}$ the $b$th ideal is the span of the
terms of index at least $b$, since
$z^{[i]}z^{[j]}=\binom{i+j}{i}z^{[i+j]}$. On its successive
quotient $z$ acts as zero. Flat base change gives, before completion,
\[
 \mathscr J_{\rm alg}^{[b]}/\mathscr J_{\rm alg}^{[b+1]}
       \simeq R_\upsilon/(t_\upsilon),\qquad
 \mathscr D_{\rm alg}/\mathscr J_{\rm alg}^{[2]}
       \simeq R_\upsilon/(t_\upsilon^2),
\]
where the subscript denotes the algebra and ideals before completion.
The second identity follows from the basis $1,z$ of the universal
quotient. All the successive quotients are $p$-torsion free. The finite truncations are
therefore $p$-torsion free as well. Their defining sequences stay
exact modulo each $p^\ell$. For example with
$I=\mathscr J_{\rm alg}^{[b]}$ and $D_0=\mathscr D_{\rm alg}$,
torsion freeness of $D_0/I$ gives $I\cap p^\ell D_0=p^\ell I$.
Hence
\[
 0\to I/p^\ell I\to D_0/p^\ell D_0
   \to (D_0/I)/p^\ell(D_0/I)\to0
\]
has surjective transitions on the left. It remains exact in the
inverse limit, identifying the completed ideal with its closure.
These completions are torsion free. Indeed for any $p$-torsion-free
module $N$, an element of $N/p^{\ell+1}N$ killed by $p$ has zero
image in $N/p^\ell N$.

Let $D^\bullet$ be the total complex of alternating \v Cech cochains
of the maximal toric charts with coefficients in
$\mathscr D\otimes\Omega^\bullet_{P/W}$. Use the de Rham
differential $d(t_\upsilon^{[j]})=t_\upsilon^{[j-1]}dt_\upsilon$ for $j\ge1$, and let $\partial$
be the total differential. On a cochain of \v Cech degree $q$ and
form degree $i$ it is $\partial=\delta+(-1)^q d_{\rm dR}$, where
$\delta$ is the alternating restriction map. Thus $\partial^2=0$. In form degree $i$ set
\[
 \operatorname{Fil}^bD:\quad
    \mathscr J^{[b-i]}\otimes\Omega^i_{P/W}.
\]
The displayed derivative lowers the divided power index by at
most one and increases form degree by one, so each filtration step
is a subcomplex. The quotient by $\operatorname{Fil}^1$ is the
completed \v Cech complex of $\mathcal O_Z$. For
$Q^\bullet=D^\bullet/\operatorname{Fil}^2D^\bullet$ the chart
terms in form degrees $0,1$ are respectively the completions of
$R_\upsilon/(t_\upsilon^2)$ and
$\Omega^1_{R_\upsilon/W}/t_\upsilon\Omega^1_{R_\upsilon/W}$, with all
higher terms zero. This is precisely the completed complex for
$\mathcal Q_f$.
Its terms and those of $D^\bullet$ are $p$-torsion free. The
calculations of Lemma~\ref{lem:dual-low} apply to $Q^\bullet$ as
follows. Write $Q_\ell^\bullet=Q^\bullet/p^\ell Q^\bullet$.
Surjectivity on cochains gives the exact sequence of complexes
\[
 0\to Q^\bullet\to\prod_{\ell\ge1}Q_\ell^\bullet
   \xrightarrow{1-\mathrm{shift}}\prod_{\ell\ge1} Q_\ell^\bullet\to0,
 \qquad (\mathrm{shift}\,c)_\ell=c_{\ell+1}\bmod p^\ell .
\]
In cohomology the analogous difference operator on products is
surjective by the Mittag--Leffler criterion
\cite[Lemma~15.88.1, Tag~07KV]{Stacks}. In fact the cohomologies at
each level have finite length by the two coherent columns and
properness, so the descending chain of images stabilizes.
Consequently $H^r(Q^\bullet)=\varprojlim_\ell H^r(Q_\ell^\bullet)$.
This argument applies also to the quotient by
$\operatorname{Fil}^1$. The Chern cocycles lift to the same
closed logarithmic cochains on $P$, hence to $D^\bullet$ in form
degree one. Their spans in the limit are generated by this finite
list over $W$. Indeed, the kernels of the maps from the finite
coefficient modules $(W/p^\ell)^{\#\Sigma(1)}$ to the corresponding
Chern images are again Mittag--Leffler, where $\Sigma(1)$ is the
set of rays. Taking the inverse limit is therefore exact on these
presentations. This gives
\[
 H^{d+1}(Q^\bullet)^\chi=0,\qquad
 H^d(Q^\bullet)^\chi/J_P^\chi=B_f
\]
with $J_P$ understood via the lifted classes.

Pullback $\Phi=\varphi^*$ acts on $D^\bullet$ and satisfies
\begin{equation}\label{eq:dual-div}
 \Phi(\operatorname{Fil}^1D^\bullet)\subset p D^\bullet,\qquad
 \Phi(\operatorname{Fil}^2D^\bullet)\subset p^2 D^\bullet .
\end{equation}
Indeed $\varphi^*t_\upsilon=t_\upsilon^p+pb_*\in p\mathscr D$. Pullback of $t_\upsilon^{[j]}$
is divisible by $p^{j-v_p(j!)}$, whose exponent is at least two
for $j\ge2$ and $p>2$. Pullback in form degree $i$ contributes
a further $p^i$. In detail,
\[
 t_\upsilon^p=p!\,t_\upsilon^{[p]},\quad
 \Phi(t_\upsilon^{[j]}\alpha)\in
 p^{i+j-v_p(j!)}\mathscr D\otimes\Omega^i_{P/W}
                  \quad(\alpha\in\Omega^i_{P/W}).
\]
For $i+j\ge2$ the exponent is at least two. For $j\ge1$, Legendre's formula gives
$j-v_p(j!)\ge j-(j-1)/(p-1)\ge(j+1)/2$. This integer is at
least two for $j\ge2$, also at $p=3$. Substitution on the
algebraic divided powers is thus integral and $W$-linear,
and extends by continuity to the completion.
In general $\Phi$ need not preserve $\operatorname{Fil}^2$.
It induces an endomorphism of the quotient complex modulo $p^2$,
which is exactly the map of Lemma~\ref{lem:dual-mod}.

\begin{theorem}\label{thm:dual}
There is a row $U=(U_0,U_1)$ of integral degree-$d$ cocycles of
$D^\bullet$ projecting in $B_f$ to the basis dual to $f,sg$,
with $U_1\in\operatorname{Fil}^1D^d$. Their coherent projections
pair with $\eta$ to $1,0$, respectively. There exist a row $V$ of two integral degree-$(d-1)$ cochains,
a row $A$ of degree-$d$ cocycles and a $2\times2$ matrix $M$ over
$W$ satisfying
\begin{equation}\label{eq:dual-frob}
 \Phi U=U M+A+\partial V,\qquad
 M\equiv C_s\pmod{p^2},\qquad v_p(\det M)=1 .
\end{equation}
Here $A=0$ for $d\ne2$. For $d=2$ it is a row of integral linear
combinations of ambient toric Chern cocycles. In particular
$M_{00}\equiv h_D\bmod p$ for the first Hasse--Witt scalar $h_D$,
and $M_{01},M_{11}\in pW$.
\end{theorem}

The extra $p$ in the second column is essential. Dividing that
column by $p$ gives an invertible matrix modulo $p$. Meanwhile
the error in filtration two still gains at least one digit under
this divided Frobenius. We make these two estimates simultaneously
at the cochain level.

\begin{proof}
\emph{Initialization.}
Let $\pi_2:D^\bullet\to Q^\bullet$ denote the quotient map.
We work in the image of $\varepsilon_\chi$, which commutes with
$\partial,\Phi$ and $\pi_2$. Thus primitives and lifts of projected
cochains can also be taken in this image. Choose a row
$z=(z_0,z_1)$ of cocycles in $Q^\bullet$ representing the two
dual vectors in $B_f$. Its second entry maps to a boundary in the completed
complex of $\mathcal O_Z$ by Lemma~\ref{lem:dual-low}. If the image of this entry is $\delta b$,
lift $b$ to a cochain $\widetilde b$ of $Q^{d-1}$ and subtract
$\partial\widetilde b$ from the entry. Its projection is now zero
as a cochain. Lift $z$ to $U^{(0)}\in(D^d)^2$ and let
$P_1=\operatorname{diag}(1,p)$. Every lift has its second entry
in $\operatorname{Fil}^1$ because
$D^\bullet\to D^\bullet/\operatorname{Fil}^1$ factors through
$\pi_2$ with the cochain projection just used.

\emph{One lifting step.}
Suppose $U^{(j)}$ projects to $z$ and
$\partial U^{(j)}\in p^j\operatorname{Fil}^2D^{d+1}$ entrywise.
This holds for $j=0$. Put $R_j=\Phi(U^{(j)})P_1^{-1}$.
By \eqref{eq:dual-div}, $R_j$ is integral and
in the two columns we have
\[
 \partial R_j
       =\Phi(\partial U^{(j)})P_1^{-1}
       \in p^{j+2}D^{d+1}\times p^{j+1}D^{d+1}.
\]
Here and below a condition on a product of two modules refers to
the two entries of the row, in order. Torsion freeness gives
$\partial(p^{-j-1}\partial R_j)=0$ since its multiple by $p^{j+1}$
is zero. The projection to $Q^\bullet$ is therefore a cocycle in
degree $d+1$, hence a boundary by Lemma~\ref{lem:dual-low} in the
$\chi$-part.
Choose a lift $Y_j\in(D^d)^2$ of a primitive, so that
\[
 \partial\pi_2Y_j=\pi_2(p^{-j-1}\partial R_j),\qquad
 E_j=p^{j+1}Y_j.
\]
It follows before any reduction that
\[
 S_j=R_j-E_j,\qquad
 \partial S_j\in p^{j+1}\operatorname{Fil}^2D^{d+1}.
\]
Indeed $p^{-j-1}\partial S_j$ projects to zero before multiplying
back by $p^{j+1}$. Consequently $\pi_2 S_j$ is a row of cocycles.
Use the basis $[z]$ to define the unique matrix $H_j$ over $W$
by $[\pi_2S_j]=[z]H_j$ in $B_f$. In the quotient complex,
\[
 \pi_2(S_jP_1)=\pi_2(\Phi U^{(j)})-\pi_2(E_jP_1),
 \qquad E_jP_1\in p^{j+1}D^d\times p^{j+2}D^d.
\]
Reduce column zero modulo $p$ and column one modulo $p^2$.
Although $U^{(j)}$ may fail to be closed in $D^\bullet$, its
projection is exactly $z$. Two lifts of $z$ differ by a cochain
in $\operatorname{Fil}^2$, on which $\Phi$ is zero modulo $p^2$.
Thus the projected first term on the right can be computed from
$z$ alone at both precisions. Lemmas~\ref{lem:dual-low}
and~\ref{lem:dual-mod} imply
\[
 (H_jP_1)_{\bullet,0}\equiv(C_s)_{\bullet,0}\pmod p,\qquad
 (H_jP_1)_{\bullet,1}\equiv(C_s)_{\bullet,1}\pmod {p^2}.
\]
The second column
of $C_s$ is divisible by $p$ by the mod-$p$ Cartier
calculation since $\mathscr C(h/f^2)\equiv
\mathscr C(h f^{p-2})/f$ and $(p-1)\Delta$ contains no nonzero
point of $pM_\Delta$. For $h=f$ this gives $h_D/f$.
The two Hasse--Witt conditions give $v_p(\det C_s)=1$
\cite[Lemma~2.1]{Fu}. Thus $H_j\equiv C_sP_1^{-1}\bmod p$
and
$\det H_j\equiv(\det C_s)/p\not\equiv0\bmod p$. It follows that
$H_j\in\operatorname{GL}_2(W)$.

The class of $\pi_2S_j-zH_j$ belongs to $J_P^\chi$. Choose an
integral row $A_j$ of the corresponding combinations of lifted
Chern cochains, taking zero for $d\ne2$. There exists a row
$V'_j$ in $Q^{d-1}$ with
\[
 \partial V'_j=\pi_2(S_j-A_j)-zH_j .
\]
Lifting $V'_j$ termwise to $V_j$ in $D^{d-1}$ yields the cochain
identity $\pi_2(S_j-A_j-\partial V_j)=zH_j$. Then
\[
 U^{(j+1)}=(S_j-A_j-\partial V_j)H_j^{-1}
\]
has the fixed projection and satisfies
\[
 \partial U^{(j+1)}
 =(\partial S_j)H_j^{-1}
 \in \big(p^{j+1}\operatorname{Fil}^2D^{d+1}\big)^2.
\]
The correction uses only closed $A_j$, boundaries and a matrix
whose inverse is integral.

\emph{Compatible choices.}
We specify the choices for convergence. Initially
$U^{(1)}-U^{(0)}\in\operatorname{Fil}^2$. For $j\ge1$ a difference
$U^{(j)}-U^{(j-1)}\in p^{j-1}\operatorname{Fil}^2$ implies
$S_j-S_{j-1}\in p^jD^d$ by \eqref{eq:dual-div} and the sizes of
the errors. Indeed
\[
 S_j-S_{j-1}
   =\Phi(U^{(j)}-U^{(j-1)})P_1^{-1}-E_j+E_{j-1}
   \in p^j(D^d)^2 .
\]
The divided difference $\Delta_j=(S_j-S_{j-1})/p^j$ still projects to a cocycle,
by torsion freeness of the terms of $Q^\bullet$. Writing $[\pi_2\Delta_j]=[z]K_j$ gives
$H_j-H_{j-1}=p^jK_j$, since $B_f$ is free. Apply the same Chern
and boundary decomposition to $\pi_2\Delta_j-zK_j$ to obtain a
Chern row $\widehat A_j$ and a primitive lift $\widehat V_j$ with
\[
 \pi_2(\Delta_j-\widehat A_j-\partial\widehat V_j)=zK_j .
\]
We may therefore take
\[
 A_j=A_{j-1}+p^j\widehat A_j,\qquad
 V_j=V_{j-1}+p^j\widehat V_j ,
\]
keeping the coefficients of the finite Chern list as part of
the choices. The resulting changes are divisible
by $p^j$, and the inverse matrices satisfy
\[
 H_j^{-1}-H_{j-1}^{-1}
 =H_j^{-1}(H_{j-1}-H_j)H_{j-1}^{-1}
 \in p^j\operatorname{Mat}_2(W).
\]
Substituting into the lifting formula gives
$U^{(j+1)}-U^{(j)}\in p^j(D^d)^2$. This difference also projects
to zero, hence lies in $(p^j\operatorname{Fil}^2D^d)^2$ by torsion
freeness of $Q^d$. This closes the induction. Completeness gives
limits $U,H_\infty,A_*,V_*$ with $\partial U=0$ by the improved estimate
and continuity of $\partial$. The coefficientwise convergence
ensures that $A_*$ itself is a finite Chern combination.
In the limit the errors $E_j$ tend to zero, so
\[
 \Phi(U)P_1^{-1}=UH_\infty+A_*+\partial V_*,
               \qquad H_\infty\in\operatorname{GL}_2(W).
\]
Multiplication of the limiting identity by $P_1$ yields
\eqref{eq:dual-frob} with $M=H_\infty P_1$, $A=A_*P_1$, $V=V_*P_1$.
Reduction of this undivided identity modulo $p^2$ and
Lemma~\ref{lem:dual-mod} give the congruence for both columns,
since $A$ dies in the Chern quotient. Finally
$\det M=p\det H_\infty$ has valuation one.
\end{proof}

\subsection{Extension to the whole tube}
The integral cochains converge on a small neighbourhood of the
characteristic-zero cut. To use their Frobenius relation under
proper comparison, we need classes on the full tube of the
special fibre. Frobenius maps successively larger neighbourhoods
into smaller ones, and the determinant just computed permits
transport in the opposite direction after inverting $p$.

Let $Z_k=Z\times_W k$, $Z_K=Z\times_W K$ and use
$Z_K^{\rm an}$ for its rigid analytification. We denote the
rigid cohomology over $K$ by $H^\bullet_{\rm rig}$ and its
Frobenius action again by $\Phi$. The operator is $K$-linear
because $k=\mathbb F_p$.

\begin{corollary}\label{cor:dual-rigid}
There exist classes $\zeta=(\zeta_0,\zeta_1)$ in
$H^d_{\mathrm{rig}}(Z_k/K)$ with
$\Phi\zeta=\zeta M+[A]$. On a small closed tube they are represented
by $U$. On $Z_K^{\mathrm{an}}$ their images in the complex of
ordinary K\"ahler differentials are obtained from the integral
cochains $U$ by sending positive divided powers to zero and
restricting the forms.
\end{corollary}

We give the gluing argument explicitly. Equality of cohomology
classes on each closed subdomain alone would leave a compatibility
question for the primitives of the Frobenius relation.

\begin{proof}
Use $|\cdot|=p^{-v_p(\cdot)}$. In the generic fibre of the
$p$-adic formal completion of $P$, write $\mathfrak U_\upsilon$
for the affinoid from the completed chart $U_\upsilon$ and put
\[
 \begin{aligned}
 \mathfrak T\cap\mathfrak U_\upsilon&=\{|t_\upsilon|<1\},\\
 \mathfrak T_j\cap\mathfrak U_\upsilon&=
    \{|t_\upsilon|^{p^j}\le |p|\}\qquad (j\ge0).
 \end{aligned}
\]
Transition monomials and their inverses are power bounded, so
the inequalities agree on overlaps. The first condition says
that specialization lands in $Z_k$. The closed subdomains in
the second line give the usual admissible exhaustion of this tube
\cite[\S4.2]{BBE}. Since $P$ is smooth over $W$ and $Z_k$ is proper,
\cite[(4.2)]{BBE} identifies rigid cohomology with the de Rham
hypercohomology of $\mathfrak T$. The toric power map lifts
the absolute Frobenius of the ambient special fibre and restricts
to Frobenius on $Z_k$ after reduction. Thus the induced action is
computed by $\varphi^*$ on the tube.

On $\mathfrak T_0$ we have
$|t_\upsilon^i/i!|\le |p|^{i-v_p(i!)}$. Evaluation of finite
divided power expressions is bounded there and extends to the
completed cochains. It respects the differential by the divided
power derivative formula. On $\mathfrak T_{j+1}$ one has
\[
 |\varphi^*t_\upsilon|\le
 \max\{|t_\upsilon|^p,|p|\}\le|p|^{1/p^j},
 \qquad \varphi(\mathfrak T_{j+1})\subset\mathfrak T_j.
\]

We glue at the level of cochains, retaining a primitive for the
Frobenius relation. Let $\mathcal K_j^\bullet$ denote the total analytic
\v Cech complex on $\mathfrak T_j$ for the toric charts. In every degree
the restrictions $\mathcal K_{j+1}^\bullet\to \mathcal K_j^\bullet$ have dense image
in the Banach topology. Indeed on each intersection the domain is
obtained from the ambient affinoid algebra $A_\upsilon$ as
\[
 A_\upsilon\langle Y\rangle/(pY-t_\upsilon^{p^j}),
\]
where the angle brackets denote restricted series.
Polynomials in $Y$ with ambient coefficients are dense. Each such
polynomial extends to the larger domain by substituting
$t_\upsilon^{p^j}/p$ for $Y$. The substitution need not be bounded
by one on that domain, which is why we use polynomials here.
Local frames of ambient differential forms give the same density
in each form degree. The cover is finite, so density passes to the
finite products in the total complex. This is the quasi-Stein
exhaustion in \cite[Definition~2.3 and Satz~2.4]{Kiehl5}, used
chartwise in \cite[\S4.2]{BBE}. We keep the primitives explicitly
to prove the Frobenius identity on the union.

For $d=2$ take $\mathbf c$ to be the finite row of ambient
Chern cocycles and write $A=\mathbf c J$ with $J$ the matrix of
coefficients in \eqref{eq:dual-frob}. For $d\ne2$ take the row
empty and omit its blocks. Set $v_0=(U,\mathbf c)$ and
$b=(V,0)$ on $\mathfrak T_0$. Then
\[
 \varphi^*v_0=v_0B_{\rm ext}+\partial b
 \quad\text{on }\mathfrak T_0,
\]
where
\[
 B_{\rm ext}=\begin{pmatrix}M&0\\J&pI\end{pmatrix}.
\]
Indeed $\varphi^*\mathbf c=p\mathbf c$ on the chosen logarithmic
cocycles because the transition characters are raised to the $p$th
power. Thus $B_{\rm ext}$ is invertible over $K$. On $\mathfrak T_j$ put
\[
 v_j=(\varphi^j)^*v_0 B_{\rm ext}^{-j},\qquad
 b_j=(\varphi^j)^*b B_{\rm ext}^{-j-1}.
\]
Applying $(\varphi^j)^*$ to the initial relation and multiplying
on the right by $B_{\rm ext}^{-j-1}$ gives
\[
 v_{j+1}|_{\mathfrak T_j}-v_j=\partial b_j,\qquad
 \varphi^*b_j=b_{j+1}B_{\rm ext},\qquad \varphi^*v_j=v_{j+1}B_{\rm ext} ,
\]
where the last two identities hold on $\mathfrak T_{j+1}$.

We require degree-$(d-1)$ rows $a_j$ satisfying
$a_{j+1}|_{\mathfrak T_j}-a_j=b_j$. Start with $a_0^{(0)}=0$.
Given a solution $a_i^{(j)}$ on levels $0\le i\le j$ to all
equations between these levels, use density to choose a provisional
$a_{j+1}^{(j+1)}$ so that the error
\[
 \epsilon_j=a_{j+1}^{(j+1)}|_{\mathfrak T_j}-a_j^{(j)}-b_j
\]
satisfies $\|\epsilon_j|_{\mathfrak T_i}\|_i\le |p|^j$ for
all $i\le j$. This is a finite list of constraints given by
continuous restriction maps and Banach norms on the respective
cochain spaces. Put
$a_i^{(j+1)}=a_i^{(j)}+\epsilon_j|_{\mathfrak T_i}$ for $i\le j$.
Earlier differences are unchanged, and the new difference equals
$b_j$. For fixed $i$ the corrections tend to zero, so completeness
in the nonarchimedean norm gives $a_i=\lim_{j\to\infty}a_i^{(j)}$.
Continuity preserves all the equations. Since $B_{\rm ext}^{-1}$ is block
lower triangular and $b=(V,0)$, the appended coordinates of
$b_j$ are zero and those of the $a_j$ can also be kept zero.

Now the rows $\widetilde v_j=v_j-\partial a_j$ glue to a cocycle on $\mathfrak T$. On $\mathfrak T_{j+1}$
one has
\[
 \varphi^*\widetilde v_j-\widetilde v_{j+1}B_{\rm ext}
       =\partial(a_{j+1}B_{\rm ext}-\varphi^*a_j).
\]
Write $\ell_{j+1}=a_{j+1}B_{\rm ext}-\varphi^*a_j$. These primitives agree
on overlaps since
\[
 \ell_{j+2}|_{\mathfrak T_{j+1}}-\ell_{j+1}
     =b_{j+1}B_{\rm ext}-\varphi^* b_j=0.
\]
Thus the global cocycle has the required relation. Indeed the
toric chart intersections on the tube are quasi-Stein as above,
so Kiehl's vanishing for the coherent sheaves of forms identifies
the cohomology of this total complex with hypercohomology. Its appended
entries are the global Chern classes. Restricting to $\mathfrak T_0$ gives the
original classes there. Finally $Z_K^{\mathrm{an}}$ lies in $\mathfrak T_0$.
Pullback to it annihilates each positive divided power and sends
ambient forms to K\"ahler forms on the cut. The integral cochain map
to the completed K\"ahler complex has exactly this description,
since both $t_\upsilon$ and $dt_\upsilon$ map to zero. In
particular the divided power derivative at index one also maps
to zero. This proves the assertion.
\end{proof}

The two restrictions have different uses. The classes on the whole
tube carry the Frobenius action, while their integral representatives
near the cut retain the normalization by $\eta$. To compare this
action with the Laurent calculation we must still replace the
congruence $M\equiv C_s\bmod p^2$ by an equality.

\section{Cartier adjunction at all pole orders}\label{sec:cartier}

Fix a parameter $s\in W^\times$ in the marked disk and put $f=f_s=1-sg$.
We treat two aspects of the Cartier operator. The geometric comparison
requires a trace description of its matrix. The isometry and
linearization use only the intrinsic projection of
Lemma~\ref{lem:specialized-coordinate} and the transport proved in
Lemma~\ref{lem:cartiertransport}. In particular their proofs can be
read from the latter lemma onwards after Section~\ref{sec:setup}.

The two classes of Theorem~\ref{thm:dual} were normalized on the first
infinitesimal neighbourhood of the divisor $Z=(f=0)$. To recover the
full Cartier matrix we will test them on every thickening of $Z$.
The factorial in the definition of the Dwork module is essential to
the uniform bound in this test.

\subsection{Truncation and duality}
Write $A_m$ for the $W$-module of Laurent polynomials supported in
$(m\Delta)^\circ$, so that $h\in A_m$ means
$h\Omega\in H^0(P,\omega_{P/W}\otimes L^m)$. Let $\mathcal M_f$ be
the $p$-adic completion of the $W$-span of the rational functions
\[
                 (m-1)!\,h/f^m,\qquad h\in A_m,\quad m\geq 1.
\]
We allow all interior numerators here. The evaluations of the
invariant admissible generators of \cite[Section~2.2]{Fu} belong to this
module. Use $\mathscr D_f$ for the completed divided power algebra
of $Z$ and write $mZ$ for the closed subscheme cut out by $f^m$.
The hat on a sheaf denotes $p$-adic completion. On the affine
intersections of the toric cover there are compatible maps
\begin{equation}\label{eq:cartiertrunc}
 \tau_m^f:\mathscr D_f\longrightarrow
       \widehat{\mathcal O}_{mZ}[1/p],\qquad
 (m-1)!\,\tau_m^f(\mathscr D_f)\subset\widehat{\mathcal O}_{mZ}.
\end{equation}
Indeed, for a local equation $z$, the map on finite expressions
is reduction modulo $z^m$ after rationalization. Only the divided
powers $z^i/i!$ with $i<m$ survive. Their denominators divide
$(m-1)!$, which proves continuity and independence of the expression
and of the frame. In a finite sum these claims amount to the formula
\[
 (m-1)!\,\tau_m^f\left(\sum_i b_i\frac{z^i}{i!}\right)
       =\sum_{0\le i<m}\frac{(m-1)!}{i!}\,b_i z^i
          \pmod {z^m}.
\]
The quotient by $z^m$ is $W$-flat since $z$ is a
non-zero-divisor modulo $p$.

Let $u$ be a degree-$d$ \v Cech cocycle of $\mathscr D_f$.
The form-degree-zero component of any degree-$d$ cocycle of
$D^\bullet$ is such a cocycle. Let $\delta_m^f$ be the connecting
homomorphism in degree $d$ of the completed sequence
\[
 0\longrightarrow L^{-m}\xrightarrow{\,f^m\,}
 \mathcal O_P\longrightarrow\mathcal O_{mZ}\longrightarrow 0.
\]
We use coherent top trace $\operatorname{Tr}_P$ in degree $d+1$.
All connecting maps and traces used below can equally be computed
at finite precision, since these sequences remain exact modulo
$p^l$ and the toric top trace commutes with reduction. Put
\begin{equation}\label{eq:cartierpair}
 \left[(m-1)!\,\frac{h}{f^m},u\right]_f
 =\operatorname{Tr}_P\left(
       h\Omega\cdot\delta_m^f\big((m-1)!\,\tau_m^f u\big)\right).
\end{equation}

\begin{lemma}\label{lem:cartierbound}
The pairing is well defined on $\mathcal M_f$, takes values in $W$
and kills \v Cech coboundaries in the second argument. It carries
$p^l\mathcal M_f$ into $p^lW$ for every $l\geq 0$.
\end{lemma}
\begin{proof}
The trace is integral on each generator by \eqref{eq:cartiertrunc}.
For $r\geq m$ naturality under restriction from $rZ$ to $mZ$ gives
\[
 \delta_m^f(\tau_m^f u)=f^{r-m}\delta_r^f(\tau_r^f u)
 \quad\text{after inverting }p.
\]
Thus in a finite relation every summand can be paired against the
same boundary by clearing the denominators to a common order $r$
and keeping its own factorial. Explicitly, the value on
$\sum_{m=1}^r(m-1)!\,h_m/f^m$ is
\[
 \operatorname{Tr}_P\left(
  \left(\sum_{m=1}^r (m-1)!\,h_m f^{r-m}\right)
                    \Omega\cdot\delta_r^f(\tau_r^f u)\right).
\]
The numerator in parentheses vanishes whenever the original
rational function is zero. This calculation is legitimate in $K$
and proves equality in $W$ by the individual integral bounds. The connecting map depends only on the cohomology class. More explicitly,
if $u=\delta v$, the integral lift in $\mathcal O_{mZ}$ of the
truncated cochain is the boundary of $(m-1)!\,\tau_m^f v$. Lifting
this latter cochain to $\mathcal O_P$ on each affine intersection and
applying the boundary twice gives zero.
Linearity gives the asserted bound on the span and hence a unique
continuous extension to the completion.
\end{proof}

The uniformity in the pole order is what permits infinite expansions
after a change of denominator. We next perform this change at a
specified integral precision, tracking the factorial on both sides.

\subsection{Changing the defining equation under Frobenius}
Denote coefficient extraction on Laurent polynomials by
$\mathscr C(\sum a_u x^u)=\sum a_{pu}x^u$, and the diagonal Cartier
operator on $\mathcal M_f$ by $\mathscr C$. Put
\[
        f_{\varphi}=f(x^p)=f^p+p\mathcal E_f,\qquad
        \mathcal E_f\in H^0(P,L^p),\qquad Z_{f_{\varphi}}=(f_{\varphi}=0).
\]
Here $f_{\varphi}$ is the monomial pullback by $\varphi$ over $W$. Its
reduction is $f^p$ modulo $p$, so the truncation and pairing above
apply to $f_{\varphi}$ with $L^p,p\Delta$ in place of $L,\Delta$. On each
chart its equation is a nonconstant Laurent polynomial on both
fibres, as for $f$. Thus the same local description of the divided
power envelope applies, even though the special fibre of $Z_{f_{\varphi}}$ is
nonreduced.

\begin{lemma}\label{lem:cartieradjunction}
For every $\alpha\in\mathcal M_f$ and every degree-$d$ \v Cech
cocycle $u$ of $\mathscr D_f$ one has
\[
                [\alpha,\Phi u]_f=[\mathscr C\alpha,u]_f.
\]
\end{lemma}

The two sides live on the same cut, although the geometric pullback
initially lives on a different divisor. We separate the adjunction
for monomials from the comparison of denominators.

\begin{proof}
\emph{Monomial pullback.}
Pull back the coefficients of $u$ to obtain a cocycle $v$ of
$\mathscr D_{f_{\varphi}}$. The coefficient map sends a local divided power
$t^i/i!$ to $(\varphi^*t)^i/i!$. The subsequent substitution
$\rho:\mathscr D_{f_{\varphi}}\to\mathscr D_f$ is induced by the identity on
ambient functions. It is continuous since the local
equation of $f_{\varphi}$ belongs to $p\mathscr D_f$ and its $i$th divided
power belongs to $p^{i-v_p(i!)}\mathscr D_f$. Then $\rho v=\Phi u$.
For an integer $r\ge1$ and a Laurent polynomial $H$ supported in $(pr\Delta)^\circ$,
\begin{equation}\label{eq:cartierextract}
 \left[(r-1)!\frac{H}{f_{\varphi}^r},v\right]_{f_{\varphi}}
   =\left[(r-1)!\frac{\mathscr C H}{f^r},u\right]_f .
\end{equation}
Indeed, the connecting cocycle on the left is obtained from that on
the right, before inserting either numerator, by replacing each
character $x^b$ by $x^{pb}$ in the torus frame. If $c$
represents $\delta_r^f((r-1)!\,\tau_r^f u)$ and the lift used
to compute it has boundary $f^r c$, pulling this lift back gives
boundary $f_{\varphi}^r c(x^p)$. Only weight zero
contributes to top trace. In each intersection the required identity is
\[
 [x^0]\big(H\,c(x^p)\big)
 =\sum_{m\in M_\Delta}[x^{-pm}]H\,[x^m]c
 =[x^0]\big((\mathscr C H)c\big).
\]
The form $\Omega$ is inserted \emph{after} pullback of the functions,
so there is no factor from the pullback of a differential form.
Reduction modulo each $p^l$ gives the same computation for completed
cochains.

\emph{Comparison at finite precision.}
We next compare the connecting maps for the two different divisors.
For $\alpha=(m-1)!\,h/f^m$ put $\ell=\lceil m/p\rceil$.
We claim that
\begin{equation}\label{eq:cartierden}
 [\alpha,\rho v]_f=
 \sum_{j\geq 0}
 \frac{p^j(m-1)!}{j!\,(\ell-1)!}
 \left[(\ell+j-1)!\frac{h f^{p\ell-m}\mathcal E_f^j}{f_{\varphi}^{\ell+j}},v\right]_{f_{\varphi}} .
\end{equation}
The support of the numerator in the bracket is contained in
\[
 (m\Delta)^\circ+(p\ell-m)\Delta+pj\Delta
              \ \subset\ (p(\ell+j)\Delta)^\circ .
\]
The sum converges by Lemma~\ref{lem:cartierbound}
since $j-v_p(j!)$ tends to infinity for $p>2$.

Fix a desired precision $p^{h_0}$ with $h_0\ge1$. For $N\geq m$ set
$q_N=(N-1)!$ and $b=h_0+v_p(q_N)$. Choose $N$ so large that
\[
 N-\ell+1\geq b,\qquad
 i-\ell+1-v_p(i!)\geq h_0\quad(i\geq N).
\]
For instance $N=\max\{m,2(h_0+\ell)\}$ works. Indeed
$v_p((N-1)!)\le (N-2)/(p-1)\le(N-2)/2$ and
$i-v_p(i!)\ge(i+1)/2$ for $i\ge1$. The section
\[
 S_N=f^{p\ell-m}\sum_{j=0}^{N-\ell}
             \binom{\ell+j-1}{j}(p\mathcal E_f)^j f_{\varphi}^{N-\ell-j}
         \in H^0(P,L^{pN-m})
\]
satisfies $f_{\varphi}^N\equiv f^m S_N\bmod p^b$. Indeed, multiply the
degree-$(N-\ell)$ truncation of $(1-X)^{-\ell}$ by $(1-X)^\ell$
and homogenize with $X=p\mathcal E_f/f_{\varphi}$. The error is divisible by
$p^{N-\ell+1}$. Consequently, over $W/p^b$ there is a morphism
from the defining exact sequence of $NZ_{f_{\varphi}}$ to that of $mZ$.
With $\pi$ denoting the induced restriction, the diagram is
\[
\begin{array}{ccccccccc}
 0&\longrightarrow&L^{-pN}&\xrightarrow{f_{\varphi}^N}&\mathcal O_P&
 \longrightarrow&\mathcal O_{NZ_{f_{\varphi}}}&\longrightarrow&0\\
 &&\big\downarrow{\scriptstyle S_N}&&\big\Vert&&
 \big\downarrow{\scriptstyle\pi}&&\\
 0&\longrightarrow&L^{-m}&\xrightarrow{f^m}&\mathcal O_P&
 \longrightarrow&\mathcal O_{mZ}&\longrightarrow&0 .
\end{array}
\]
The rows remain exact over $W/p^b$ because the quotient sheaves
before reduction are $W$-flat.

At this precision one has the equality of integral cochains
\begin{equation}\label{eq:cartiercomm}
             \pi(q_N\tau_N^{f_{\varphi}} v)=q_N\tau_m^f(\rho v).
\end{equation}
To see it, work first with a finite expression in local divided
powers of $f_{\varphi}$. The terms of index $i<N$ agree by substitution.
In $f_{\varphi}^i/i!=(f^p+p\mathcal E_f)^i/i!$ with $i\geq N$, only powers
$(f^p)^r$ with $r<\ell$ survive modulo $f^m$. Concretely in
the rationalized local quotient, after choosing a common monomial
frame for $L$ and its powers,
\[
 \frac{f_{\varphi}^i}{i!}\equiv
 \sum_{r=0}^{\ell-1}
   \frac{\binom ir}{i!}\,f^{pr} p^{i-r}\mathcal E_f^{i-r}\pmod{f^m}.
\]
Every summand has valuation at least $i-\ell+1-v_p(i!)$, hence at least $h_0$.
Multiplication by $q_N$ gives the required $b$ digits. Both maps
in \eqref{eq:cartiercomm} are continuous on the completed algebra.

\emph{Taking traces before cancelling the factorial.}
Apply the connecting maps to \eqref{eq:cartiercomm}, multiply
by $(m-1)!\,h\Omega$ and take trace. Naturality gives
\[
 q_N[\alpha,\rho v]_f\equiv
 (m-1)!\operatorname{Tr}_P\!
     \left(h\Omega S_N\,\delta_N^{f_{\varphi}}(q_N\tau_N^{f_{\varphi}} v)\right)
                    \pmod {p^b}.
\]
For $r=\ell+j\leq N$, multiplication of the boundary on the right
by $f_{\varphi}^{N-r}$ gives $\delta_r^{f_{\varphi}}(q_N\tau_r^{f_{\varphi}} v)$ by restriction.
Substitution of $S_N$ thus makes the right side exactly $q_N$
times the partial sum in \eqref{eq:cartierden} through $N-\ell$.
In fact
$\binom{\ell+j-1}{j}/(\ell+j-1)!=1/(j!(\ell-1)!)$.
The cancellation takes place in $W$, after lifting the congruence.
If $\Sigma_N$ denotes this partial sum, then
\[
 q_N\big([\alpha,\rho v]_f-\Sigma_N\big)
 \in p^{h_0+v_p(q_N)}W
 \quad\Longrightarrow\quad [\alpha,\rho v]_f-\Sigma_N\in p^{h_0}W .
\]
Thus no division by a nonunit in the truncated ring has been used. We may take $N$ arbitrarily
large at that precision, since $N-v_p((N-1)!)\to+\infty$.
The partial sums converge in $W$, so their limit is congruent to
the left side modulo every $p^{h_0}$. This proves
\eqref{eq:cartierden}.

Finally \eqref{eq:cartierextract} replaces the numerator inside
each bracket by $\mathscr C(h f^{p\ell-m}\mathcal E_f^j)$ and the denominator by
$f^{\ell+j}$. The resulting sum of rational generators is exactly
the Cartier expansion of \cite[equation (3) and Proposition~2.7]{BV}.
Explicitly the expansion is
\[
 \mathscr C\alpha=
 \sum_{j\ge0}\frac{p^j(m-1)!}{j!(\ell-1)!}
       \frac{(\ell+j-1)!\,\mathscr C(hf^{p\ell-m}\mathcal E_f^j)}{f^{\ell+j}}.
\]
Its coefficients tend to zero $p$-adically and the indicated
numerators have interior support after extraction. Continuity
proves the lemma for the entire completion.
\end{proof}

\subsection{Reading the two coordinates}
We can now recover the matrix over $W$ from the pairing with
all rational generators. The only divisibility needed for the
inverse matrix comes from its determinant.
Let $u_i$ denote the form-degree-zero component of $U_i$ in
Theorem~\ref{thm:dual}, and define the row
\[
                B_s(\alpha)=([\alpha,u_0]_f,[\alpha,u_1]_f).
\]
\begin{theorem}\label{thm:cartier}
The matrix $M$ of Theorem~\ref{thm:dual} equals the matrix of
$\mathscr C_{s,s}$ on the level-two Dwork quotient, in the
convention $\mathscr C_{s,s}e_i=\sum_j M_{ij}e_j$. In particular,
\begin{equation}\label{eq:nativecoefficient}
                  M_{01}=\lambda_1(s,s)\qquad\text{in }W .
\end{equation}
\end{theorem}

In particular the entry measured by the coherent trace is the
specific coefficient in Fu's basis, with no change by a unit.
The proof uses the two iterated divisibility estimates in opposite
directions.

\begin{proof}
On pole orders one and two, \eqref{eq:cartierpair} gives the duality
on $2Z$ used to normalize $U$. The numerators for
$e_0=1/f$ and $e_1=sg/f^2$ at order two are $f$ and $sg$.
Thus $B_s(e_0)=(1,0)$ and $B_s(e_1)=(0,1)$. Project the cochain
identity \eqref{eq:dual-frob} to form degree zero. The ambient
Chern representatives have positive form degree, and the total
boundary projects to a \v Cech boundary. Lemma~\ref{lem:cartieradjunction}
therefore gives
\begin{equation}\label{eq:cartierrow}
                  B_s(\mathscr C\alpha)=B_s(\alpha)M .
\end{equation}
If $\mathscr C^j\alpha\in p^{2j}\mathcal M_f$ for all positive $j$,
then $B_s(\alpha)M^j\in p^{2j}W^2$. As $v_p(\det M)=1$,
the adjugate formula gives
$M^{-1}\in p^{-1}\operatorname{Mat}_2(W)$. Therefore
\[
 B_s(\alpha)=B_s(\mathscr C^j\alpha) M^{-j}
           \in p^{2j}p^{-j}W^2=p^jW^2 .
\]
Taking the intersection over all $j$ proves
\begin{equation}\label{eq:cartierkernel}
 \left(\ \forall j\ge1,\quad
       \mathscr C^j\alpha\in p^{2j}\mathcal M_f\ \right)
                \ \Longrightarrow\ B_s(\alpha)=0.
\end{equation}

Apply this to the image of the second filtration step of the
Calabi--Yau crystal. One may use the auxiliary lift
$T\mapsto s^{1-p}T^p$ in \cite[Section~2.2]{Fu}. Evaluation at $s$
then gives the same target $s$ at every iterate. Evaluation of
each twisted crystal maps its integral generators into $\mathcal M_f$,
and commutes with Cartier by the convergent expansion above.
The required divisibilities hold before evaluation by
\cite[Definition~3.1]{BV}, and persist under completion. The
decomposition of \cite[Corollary~5.9 and equation (20)]{BV} thus
identifies the two entries of $B_s$ with the coordinates of the
specialized quotient in the basis $e_0,e_1$. For each $i=0,1$ we obtain
\[
 M_{i,\bullet}=B_s(e_i)M=B_s(\mathscr C e_i)
             =\sum_{j=0}^1(C_s)_{ij}B_s(e_j)=(C_s)_{i,\bullet}.
\]
The first row now gives \eqref{eq:nativecoefficient} by
\cite[equation (5)]{Fu}. Moreover, for $z\in\mathcal I_s$,
$z-\sum_i\pi_s(z)_i e_i(s)\in\mathscr F_{2,s}$. Its inclusion
in $\mathcal M_f$ satisfies \eqref{eq:cartierkernel}, so
$B_s|_{\mathcal I_s}=\pi_s$ by the two normalizations.
\end{proof}

\subsection{Transport and the distance to the excellent target}
We give the valuation refinement of \cite[Lemma~3.1]{Fu} needed
for passage to a limit. The transport operates on the full interior
module and preserves the invariant submodule. We will compute
coordinates there with $\pi_s$, so this part uses no proper model or
geometric realization of the functional.

\begin{lemma}\label{lem:cartiertransport}
For two parameters $v,s\in D_a(W)$, reexpansion
of denominators defines an integral isomorphism
$T_{v,s}:\mathcal M_{f_v}\to\mathcal M_{f_s}$.
For another parameter $v'\in D_a(W)$ one has
\[
       \mathscr C_{s,s}T_{v,s}=T_{v',s}\mathscr C_{v,v'}
       \quad\text{on }\mathcal M_{f_v}.
\]
Here $\mathscr C_{v,v'}$ denotes the coefficient Cartier map with
source $v$ and target $v'$ on the full interior modules.
The isomorphism $T_{v,s}$ takes $\mathcal I_v$ onto $\mathcal I_s$
and $\mathscr F_{2,v}$ onto $\mathscr F_{2,s}$. For every $v,v'$
the matrix of $\mathscr C_{v,v'}$ on these quotients is $C_{v,v'}$
for any coefficient lift with the indicated target.
\end{lemma}
\begin{proof}
Choose a common vertex with unit coefficient. We first justify
injectivity of its formal expansion on $\mathcal M_f$. Set $A_0=0$
and choose a direct complement $E_m$ to $f A_{m-1}$ in $A_m$
over $W$. This is possible since multiplication by $f$ is injective
modulo $p$, and the modules are finite free. Iterating the splitting
at a common pole order gives
\[
 A_m=\bigoplus_{i=1}^m f^{m-i}E_i,\qquad
 A_m/p A_m=\bigoplus_{i=1}^m\bar f^{m-i}(E_i/pE_i).
\]
The rational-function span
defining $\mathcal M_f$ is therefore the direct sum of the modules
$(i-1)!\,E_i/f^i$, since $(i-1)!$ divides $(m-1)!$ for $i\leq m$.
In the completion an element has a unique expression
$\sum_{i\geq1}(i-1)!\,h_i/f^i$ with $h_i\in E_i$ tending to zero
$p$-adically. For a nonzero element take the least coefficient
valuation among all $(i-1)!\,h_i$. After dividing its expansion
by that power of $p$ and reducing, only finitely many terms remain.
Their sum is nonzero by the same direct-sum decomposition modulo
$p$ and clearing to the largest surviving pole order. Expansion
of this rational function at the vertex is injective, since one
can multiply by the common denominator. More explicitly, factoring
off the vertex monomial leaves a unit times $1+q$ with exponents of
$q$ in a pointed cone and of strictly positive weight for an integral
linear form exposing the vertex. Hence each coefficient in
$\sum_{r\ge0}(-q)^r$ is a finite sum, also after reduction. This proves the assertion.

On generators the map is
\[
 T_{v,s}\left((m-1)!\frac{h}{f_v^m}\right)
   =\sum_{j\geq 0}\frac{(v-s)^j}{j!}
                 (m+j-1)!\frac{h g^j}{f_s^{m+j}} .
\]
The support stays interior since
$(m\Delta)^\circ+j\Delta\subset((m+j)\Delta)^\circ$. The coefficient
in front of the integral generator has valuation at least
$j-v_p(j!)\to\infty$. The sign follows from
$f_v=f_s-(v-s)g$.
To see the identity in a common ring of series, take the pointed
cone of $\Delta-\nu$ at the chosen vertex $\nu$. Expansions of
$h/f_v^m$ and $g/f_s$ are supported there. Products are defined by
finite sums at each exponent since bounded slices for an exposing
functional contain finitely many lattice points. Modulo $p^b$ the
element $(v-s)g/f_s$ in this ring is nilpotent of exponent at
most $b$. The ordinary binomial identity for its negative powers
is therefore a polynomial computation at each length. Its coefficient
at index $j$ becomes $(m+j-1)!/j!$ after multiplication by
$(m-1)!$, as in the formula above. Thus the proposed map preserves
all vertex coefficients. Injectivity makes it well defined on the
span, and $W$-linearity extends it continuously. Composing two
such maps preserves the same expansion. This proves
$T_{s,v}T_{v,s}=1$ and also $T_{s,w}T_{v,s}=T_{v,w}$ for
$w\in D_a(W)$.

For extraction from $v$ to $v'$ put
$p\mathcal E_{v,v'}=f_{v'}(x^p)-f_v^p$. It is divisible by $p$
because $v^p\equiv v'\bmod p$. Take $\ell=\lceil m/p\rceil$.
In the cone series ring expand
\[
 \frac{h}{f_v^m}=
 \frac{h f_v^{p\ell-m}}{f_{v'}(x^p)^\ell}
 \left(1-\frac{p\mathcal E_{v,v'}}{f_{v'}(x^p)}\right)^{-\ell}.
\]
As above this identity is a finite binomial computation at each
length. For each polynomial $A$ with the required support,
$\mathscr C(A/f_{v'}(x^p)^r)=\mathscr C(A)/f_{v'}^r$.
Indeed, multiplication by $f_{v'}(x^p)^r$ before extraction
amounts to multiplication by $f_{v'}(x)^r$ afterwards. Multiplying by
$(m-1)!$ and extracting gives, with all factorials displayed,
\[
 \mathscr C_{v,v'}\left((m-1)!\frac{h}{f_v^m}\right)
  =\sum_{j\ge0}\frac{p^j(m-1)!}{j!(\ell-1)!}
   \frac{(\ell+j-1)!\,\mathscr C(h f_v^{p\ell-m}\mathcal E_{v,v'}^j)}
            {f_{v'}^{\ell+j}}.
\]
The numerator before extraction is supported in
$(p(\ell+j)\Delta)^\circ$. On dividing the exponents by $p$ we
obtain interior support at level $\ell+j$. Thus the sum converges
in the intrinsic completion by the same factorial bound, and is
the specialization of \cite[(3)]{BV}. Both sides of the asserted
intertwining now select the same coefficients at the vertex and
take values in the same target. Injectivity proves equality.

Multiplication by $g$ preserves invariance and support in $\Gamma_g$.
The error polynomial $\mathcal E_{v,v'}$ has the same properties,
and extraction preserves them by the index condition. Thus both
displayed series preserve the indicated restricted modules.
Taking $v'=v$ in the intertwining identity and iterating shows
$T_{v,s}\mathscr F_{2,v}=\mathscr F_{2,s}$, using also $T_{s,v}$.
For general $v'$ the intertwining shows that $\mathscr C_{v,v'}$
takes $\mathscr F_{2,v}$ into $\mathscr F_{2,v'}$.

Finally let $\sigma$ be any coefficient Frobenius with
$\sigma(T)|_{T=v}=v'$. Put $v_0=v$, $v_i=\sigma^i(T)|_{T=v}$.
All lie in $D_a(W)$. Evaluating the universal quotient relation
\cite[(13)]{BV} gives
\[
 R_i=\mathscr C_{v,v'}e_i(v)
       -\sum_{k=0}^1(C_{v,v'})_{ik}e_k(v') \in\mathcal I_{v'}
            \qquad(i=0,1).
\]
Since $R_i$ is the evaluation of a term in the second filtration
step of the first twist, for every $j\ge1$ we have
\[
 \mathscr C_{v_j,v_{j+1}}\cdots\mathscr C_{v_1,v_2}R_i
                  \in p^{2j}\mathcal I_{v_{j+1}} .
\]
Indeed evaluation of the twist of index $k$ replaces its equation
by $f_{v_k}$. Its Cartier expansion specializes term by term by
the preceding bound. Applying $T_{v_{j+1},v'}$ gives
$\mathscr C_{v',v'}^j R_i\in p^{2j}\mathcal I_{v'}$, by repeated
intertwining. Consequently $\pi_{v'}(R_i)=0$. This identifies
the quotient rows with $C_{v,v'}$ and proves independence of the
coefficient lift at fixed source and target.
\end{proof}

This transport permits us to compare the diagonal Cartier
coefficient with the coefficient at the excellent target, where
the second component vanishes by construction.

\begin{corollary}\label{cor:distance}
For each $s$ in the marked disk,
\[
       v_p\big(\lambda_1(s,s)\big)=v_p\big(\sigma_{\rm exc}(s)-s\big),
       \qquad v_p(0)=+\infty .
\]
\end{corollary}
\begin{proof}
Set $v=\sigma_{\rm exc}(s)$. By
\cite[Lemma~7.13 and Theorem~7.3]{BV}, the first row of $C_{s,v}$
is $(\lambda_0(s,v),0)$. Apply $T_{v,s}$ to the first Cartier image,
and project by $\pi_s$. Lemma~\ref{lem:cartiertransport} gives
\[
 \big((C_s)_{00},(C_s)_{01}\big)
     =\lambda_0(s,v)\,\pi_s(T_{v,s}e_0(v)).
\]
If $v=s$ the assertion follows at once. Otherwise put
$q=v_p(v-s)\geq1$. The terms of index $j\geq2$ in the transport of
$e_0(v)$ belong to $p^{q+1}\mathcal I_s$, since
\[
 jq-v_p(j!)-q\ge(j-1)\left(q-\frac1{p-1}\right)>0
                                          \qquad(j\ge2).
\]
The linear term is
$(v-s)e_1(s)/s$. Consequently
\[
   \pi_s(T_{v,s}e_0(v))\equiv (1,(v-s)/s)\pmod{p^{q+1}} .
\]
The first coordinate shows that $\lambda_0(s,v)$ is a unit since
$(C_s)_{00}$ is a unit. The second coordinate and
$(C_s)_{01}=\lambda_1(s,s)$ give the equality of valuations.
\end{proof}

\subsection{An analytic coordinate on the entire residue disk}
The valuation in Corollary~\ref{cor:distance} compares every point
with a single centre. To compare \emph{two arbitrary points}, we
transport both rows of the Cartier matrix. This will give a coordinate
without using the proper family, its period map or \eqref{eq:G}.

Let $\xi$ be the point of Lemma~\ref{lem:contraction}. Write
$W\langle X\rangle$ for the ring of series $\sum_{i\ge0}b_iX^i$
with $b_i\in W$ and $b_i\to0$ $p$-adically. This is the $p$-adic
completion of $W[X]$. Substitution of any integral restricted series
in another such series converges in this topology.

\begin{theorem}[The diagonal Cartier coordinate]\label{thm:analytic-coordinate}
There are units $\mathcal U,\mathcal V\in W\langle X\rangle$ with
$\mathcal U\equiv\mathcal V\equiv h_D/a\pmod p$ such that, for
$s=\xi+px$, $x\in W$,
\begin{equation}\label{eq:unitcoordinate}
 \lambda_1(s,s)=(\xi-s)\mathcal U(x)
              =(\sigma_{\rm exc}(s)-s)\mathcal V(x).
\end{equation}
The series $-X\mathcal U(X)$ has a compositional inverse in
$W\langle X\rangle$. In particular $s\mapsto\lambda_1(s,s)$ maps
$\xi+pW$ bijectively onto $pW$. For distinct $s,t$ in the disk,
\begin{equation}\label{eq:paircoordinate}
 \frac{\lambda_1(s,s)-\lambda_1(t,t)}{s-t}
                \ \in W^\times,\qquad
 \frac{\lambda_1(s,s)-\lambda_1(t,t)}{s-t}
                \equiv-\frac{h_D}{a}\pmod p .
\end{equation}
This isometry induces a bijection $\xi+pW_h\to pW_h$ at every
finite length $h$.
\end{theorem}
The sign in \eqref{eq:paircoordinate} depends on the ordered
generators. Here $e_1(T)=T\,d e_0(T)/dT$ and the coefficients
of the Cartier image of $e_0$ occupy the first row.

\begin{proof}
\emph{Transport to the fixed fibre.}
For $s=\xi+px$ define a matrix $A(x)$ by taking its $i$th row
to be $\pi_\xi(T_{s,\xi}e_i(s))$. By
Lemma~\ref{lem:cartiertransport} this is the matrix of the induced
isomorphism of quotients. For $u=\xi+py$ apply $\pi_\xi$ to the
intertwining identity on $e_i(s)$. Lemma~\ref{lem:specialized-coordinate}
gives
\[
 \begin{aligned}
 A_{i,\bullet}(x) C_\xi
 &=\pi_\xi(\mathscr C_{\xi,\xi}T_{s,\xi}e_i(s))\\
 &=\pi_\xi(T_{u,\xi}\mathscr C_{s,u}e_i(s))
   =\sum_{k=0}^1(C_{s,u})_{ik}A_{k,\bullet}(y).
 \end{aligned}
\]
In particular we have both identities
\begin{equation}\label{eq:changingframe}
        A(x) C_\xi=C_{s,u} A(y),\qquad A(x) C_\xi=C_s A(x).
\end{equation}
Only the projection on the fixed fibre enters the definition of
$A(x)$. Its variation will come from the explicit reexpansion of
the two source fractions.

\emph{Integral dependence on the rescaled variable.}
For $j\ge0$ let
\[
 d_j=\pi_\xi\left(j!\,\frac{g^j}{f_\xi^{j+1}}\right)\in W^2.
\]
This polynomial numerator has support in $j\Delta\subset
((j+1)\Delta)^\circ$. The two initial values are
$d_0=(1,0)$ and $d_1=(0,\xi^{-1})$. The series for transport
gives the two rows of a single matrix $A(X)$ by
\begin{equation}\label{eq:Aseries}
 \begin{aligned}
 A_{0,\bullet}(X)&=\sum_{j\ge0}\frac{p^jX^j}{j!}\,d_j,\\
 A_{1,\bullet}(X)&=(\xi+pX)\sum_{j\ge0}\frac{p^jX^j}{j!}\,d_{j+1}.
 \end{aligned}
\end{equation}
Indeed the second row uses pole order two and numerator $sg$,
so the factorial in its $j$th term is $(j+1)!$.
For $j\ge1$ Legendre's formula gives
\[
 j-v_p(j!)\ge j-\frac{j-1}{p-1}\ge\frac{j+1}{2}.
\]
Thus both rows converge in $W\langle X\rangle^2$, $A(0)=I_2$
and $A(X)\equiv I_2\pmod p$. In particular $\det A$ has an
inverse in $W\langle X\rangle$ by the geometric series.
The same bound for $j\ge2$, now using integrality of the valuation,
gives
\[
          A_{01}(X)=pX\,b(X),\qquad
          b(X)\equiv\xi^{-1}\pmod p .
\]

\emph{The upper right entry.}
Put $c_{ij}=(C_\xi)_{ij}$. Corollary~\ref{cor:distance}
gives $c_{01}=0$. The second column of $\operatorname{adj}(A)$
is $(-A_{01},A_{00})^{\rm t}$. Hence \eqref{eq:changingframe}
gives, with all series on the right evaluated at $x$,
\[
 \begin{aligned}
 \lambda_1(s,s)
 &=\frac{-(A_{00}c_{00}+A_{01}c_{10})A_{01}
                    +A_{01}c_{11} A_{00}}{\det A}\\
 &=-px\,\mathcal U(x),\qquad
 \mathcal U=\frac{b\big(A_{00}(c_{00}-c_{11})+
                                A_{01}c_{10}\big)}{\det A}.
 \end{aligned}
\]
Since $c_{00}\equiv h_D$, $c_{11}\equiv0$ and $\xi\equiv a$
modulo $p$, this proves the asserted reduction of $\mathcal U$.

To factor out the excellent displacement, write
$\sigma_{\rm exc}(T)=T^p+pH_{\rm exc}(T)$ as in Lemma~\ref{lem:contraction}.
Substitution $T=\xi+pX$ takes the completed coefficient ring to
$W\langle X\rangle$. Each inverted polynomial has unit constant
term and nonconstant coefficients in $pW$. Its inverse is again
constant modulo $p$, and this property passes to the $p$-adic
completion. Thus $H_{\rm exc}(\xi+pX)-H_{\rm exc}(\xi)\in pXW\langle X\rangle$.
The binomial theorem gives $(\xi+pX)^p-\xi^p\in p^2XW\langle X\rangle$.
Since $\sigma_{\rm exc}(\xi)=\xi$,
\[
 D_{\rm exc}(X)=1-
 \frac{\sigma_{\rm exc}(\xi+pX)-\xi}{pX}\in1+pW\langle X\rangle .
\]
Then $\sigma_{\rm exc}(s)-s=-pxD_{\rm exc}(x)$, and
$\mathcal V=\mathcal U/D_{\rm exc}$ proves \eqref{eq:unitcoordinate}.

\emph{Inverse and distances.}
Choose $u\in W^\times$ lifting $h_D/a$ and write
$-X\mathcal U(X)=-uX+pQ(X)$ with $Q\in W\langle X\rangle$.
For any two elements $z,z'$ of $W$ or $W\langle Y\rangle$ one has
\[
 Q(z)-Q(z')=(z-z')\sum_{i\ge1}q_i
       \sum_{j=0}^{i-1}z^j(z')^{i-1-j},\qquad
 Q(X)=\sum_{i\ge0}q_iX^i .
\]
The sum converges because $q_i\to0$ and the inner sums are integral.
For $z=(s-\xi)/p$ and $z'=(t-\xi)/p$ this proves
\eqref{eq:paircoordinate}. To solve $-uZ+pQ(Z)=Y$, iterate
\[
 Y^*_0=0,\qquad Y^*_{i+1}=u^{-1}(pQ(Y^*_i)-Y)
                         \quad\text{in }W\langle Y\rangle .
\]
The displayed difference formula gives $Y^*_{i+1}-Y^*_i\in
p^iW\langle Y\rangle$ by induction. In detail, $Y^*_1$ is integral
and subtraction of two consecutive equations gives
\[
 Y^*_{i+1}-Y^*_i\in p(Y^*_i-Y^*_{i-1})W\langle Y\rangle \quad(i\ge1).
\]
The resulting limit satisfies the equation by the difference
formula, which also implies continuity of $Q$. Two solutions
have difference in $p^jW\langle Y\rangle$ for every $j$, hence
are identical. Substituting
$Y=-X\mathcal U(X)$, both the resulting series and $X$ solve
the same equation in $W\langle X\rangle$. This proves the second
inverse identity. Evaluation and rescaling now give bijectivity on
the disk. Two parameters agree modulo $p^h$ exactly when their
images do, by \eqref{eq:paircoordinate}, which proves the finite
length statement.
\end{proof}

\subsection{Two varying parameters and the iterates of excellent Frobenius}
The first identity of \eqref{eq:changingframe} carries more information
than its diagonal restriction. Its first row determines the action
of excellent Frobenius on the projective line of row vectors. This gives
a linearizing coordinate around the fixed point on the unit disk.
The coordinate of Beukers and Vlasenko \cite[Corollary~7.11,
Remark~7.12, Lemma~7.13 and Definition~7.14]{BV} is defined at
$T=0$ and satisfies $q(\sigma_{\rm exc}(T))=c_g^{p-1}q(T)^p$ as a
formal power series. Our argument on $D_a(W)$ does not evaluate that
series at a unit.

Use $c_{ij}=(C_\xi)_{ij}$ as above. Put
$\mu_{\rm exc}=c_{11}/c_{00}$. We have $v_p(\mu_{\rm exc})=1$ because $c_{01}=0$,
$c_{00}$ is a unit and $v_p(\det C_\xi)=1$. Write $W\langle X,Y\rangle$
for the $p$-adic completion of $W[X,Y]$, or equivalently the series
whose coefficients tend to zero with total degree.

\begin{theorem}[Linearization and the two-parameter entry]\label{thm:linearization}
There is an isometric bijection $\tau_{\rm lin}:D_a(W)\to pW$ satisfying
\begin{equation}\label{eq:linearization}
 \tau_{\rm lin}(\xi)=0,\qquad \tau_{\rm lin}'(\xi)=1,\qquad
 \tau_{\rm lin}(\sigma_{\rm exc}(s))=\mu_{\rm exc}\tau_{\rm lin}(s).
\end{equation}
The series $\tau_{\rm lin}(\xi+pX)/p$ and its compositional inverse belong
to $W\langle X\rangle$. In particular $\sigma'_{\rm exc}(\xi)=\mu_{\rm exc}$,
and for all $s,t\in D_a(W)$ and $j\ge0$,
\begin{equation}\label{eq:exact-iterate}
 v_p\big(\sigma_{\rm exc}^j(s)-\sigma_{\rm exc}^j(t)\big)
                           = j+v_p(s-t).
\end{equation}
For $s=\xi+px$ and $u=\xi+py$ the coefficient at the varying target satisfies
\begin{equation}\label{eq:bivariate}
 \lambda_1(s,u)=(\sigma_{\rm exc}(s)-u)\,\mathcal W(x,y),
 \qquad \mathcal W\in W\langle X,Y\rangle^\times,\qquad
 \mathcal W\equiv h_D/a\bmod p .
\end{equation}
In particular, for each fixed source $s$, $u\mapsto\lambda_1(s,u)$
is an analytic isometric bijection onto $pW$.
\end{theorem}

The multiplier in \eqref{eq:linearization} is the ratio of the two
Cartier eigenvalues at $\xi$, with the slope-one eigenvalue in the
numerator. In particular each iteration improves agreement of distinct
parameters by exactly one digit.

\begin{proof}
Use the matrix $A(X)$ of \eqref{eq:Aseries}. Since $A_{00}\equiv1\bmod p$,
put
\[
       D(X)=\frac{A_{01}(X)}{p A_{00}(X)},\qquad
       z(s)=pD(x)\quad (s=\xi+px).
\]
We have $D(0)=0$, $D'(0)=1/\xi$ and $D(X)\equiv X/\xi\bmod p$
by the first row of \eqref{eq:Aseries}. Define
\[
 P_0(X)=A_{00}(X)c_{00}+A_{01}(X)c_{10},
 \qquad R_0(Z)=\frac{c_{11}Z}{c_{00}+c_{10}Z}.
\]
The first expression is a unit of $W\langle X\rangle$ and the
denominator of the second is a unit on $pW$. Taking the first row
of $A(x) C_\xi$ and the second column of $A(y)^{-1}$ gives
\[
 \begin{aligned}
 \lambda_1(s,u)
  &=\frac{-P_0(x)A_{01}(y)+c_{11}A_{01}(x)A_{00}(y)}{\det A(y)}\\
  &=\frac{P_0(x)A_{00}(y)}{\det A(y)}
                  \big(R_0(z(s))-z(u)\big).
 \end{aligned}
\]
Set $u=\sigma_{\rm exc}(s)$. The left side vanishes by excellence,
so $z(\sigma_{\rm exc}(s))=R_0(z(s))$. Since $c_{00}-c_{11}$ is
invertible, put
\[
 \ell_0=\frac{c_{10}}{c_{00}-c_{11}},\qquad
 \tau_{\rm lin}(s)=\frac{\xi z(s)}{1+\ell_0 z(s)} .
\]
The identity $c_{10}+\ell_0c_{11}=\ell_0c_{00}$ gives
\[
 \frac{R_0(Z)}{1+\ell_0R_0(Z)}
  =\frac{c_{11}Z}{c_{00}+(c_{10}+\ell_0c_{11})Z}
  =\mu_{\rm exc}\,\frac{Z}{1+\ell_0Z}.
\]
This proves the conjugacy. The rescaled series
\[
 \frac{\tau_{\rm lin}(\xi+pX)}p=\frac{\xi D(X)}{1+p\ell_0 D(X)}
            \equiv X\bmod p
\]
vanishes at zero and has derivative one there. Its denominator is
in $1+pW\langle X\rangle$. The difference and inverse argument in
Theorem~\ref{thm:analytic-coordinate}, with linear coefficient $1$,
proves all the asserted metric and inverse properties of $\tau_{\rm lin}$.
Differentiating at $\xi$ gives $\sigma'_{\rm exc}(\xi)=\mu_{\rm exc}$.
Taking the valuation of
\[
 \tau_{\rm lin}(\sigma_{\rm exc}^j(s))-\tau_{\rm lin}(\sigma_{\rm exc}^j(t))
                     =\mu_{\rm exc}^j(\tau_{\rm lin}(s)-\tau_{\rm lin}(t))
\]
proves \eqref{eq:exact-iterate}. In fact
$\sigma_{\rm exc}^j(D_a(W))=\xi+p^{j+1}W$ by bijectivity of $\tau_{\rm lin}$.

For the two-variable assertion write $D(X)=\sum_{n\ge1}d'_nX^n$ and
define its divided difference by
\[
 D^{[1]}(X,Y)=\sum_{n\ge1}d'_n\sum_{i=0}^{n-1}X^iY^{n-1-i}.
\]
This is in $W\langle X,Y\rangle$ because $d'_n\to0$. Its reduction
is $1/a$, and multiplying by $X-Y$ gives $D(X)-D(Y)$. By the
substitution calculation in Theorem~\ref{thm:analytic-coordinate},
$S(X)=(\sigma_{\rm exc}(\xi+pX)-\xi)/p$ belongs to $pXW\langle X\rangle$.
Consequently
\[
 \begin{aligned}
 z(\sigma_{\rm exc}(s))-z(u)
   &=p\big(D(S(x))-D(y)\big)\\
   &=(\sigma_{\rm exc}(s)-u)\,D^{[1]}(S(x),y).
 \end{aligned}
\]
The desired unit is therefore
\[
       \mathcal W(X,Y)=
       \frac{P_0(X)A_{00}(Y)}{\det A(Y)}\,D^{[1]}(S(X),Y).
\]
The substitution converges since $S$ is integral, and the reduction
is $h_D/a$. This proves \eqref{eq:bivariate} even on the graph of
excellent Frobenius, without dividing a pointwise identity by zero.
For fixed $x$ the rescaled function of $Y$ is
$(S(x)-Y)\mathcal W(x,Y)\equiv-(h_D/a)Y\bmod p$.
The same difference and inverse argument applies once again.
\end{proof}

The Laurent calculation now has a distinguished origin, a linear
description of the dynamics and an integral coordinate detecting
the graph. To identify the origin with a point of the proper
deformation space, we will transport the geometric classes realizing
$C_s$ and control their pairing with the proper volume form.

\section{Integral transport along a correspondence}\label{sec:trace}

The Cartier calculation gives classes on the Laurent cut. The period
calculation takes place on the marked smooth fibre. We now construct
a map between the two cohomology groups at one arithmetic parameter.
Its integrality controls the precision of a pairing, and its compatibility
with a power of Frobenius controls the slope of the class being paired.

Fix $s\in D_a(W)$ in the marked disk. Here $\mathcal X=\mathscr X_s$
is the smooth proper lift of $X_0$, and
$\mathcal Z\subset P$ denotes the divisor $Z$ of Section~\ref{sec:dual}
in the smooth proper toric ambient scheme. It is flat over $W$ and
we write $Z_0=\mathcal Z_k$. We assume the generic
cut is geometrically integral. We allow singularities on both fibres
of $\mathcal Z$. Set
\[
 H_X=H^d_{\rm rig}(X_0/K),\qquad H_Z=H^d_{\rm rig}(Z_0/K),\qquad
 \Lambda_X=H^d_{\rm dR}(\mathcal X/W)/{\rm tors}.
\]
The tube of $X_0$ in the completion of its smooth proper lift is all
of $\mathcal X_K^{\rm an}$. The tube description
\cite[\S4, (4.2)]{BBE} and proper rigid GAGA
\cite[Appendix~A, (A.1.1)]{ConradGAGA} identify $H_X$ with
$H^d_{\rm dR}(\mathcal X_K/K)$. Under smooth crystalline comparison
\cite[Corollary~3.8]{BdJ}, $\Lambda_X$ is the free quotient of
middle crystalline cohomology. Denote the $p$-power Frobenius maps
by $\Phi_X,\Phi_Z$. These operators are $K$-linear since $k=\mathbb F_p$.
We use Berthelot's rigid--crystalline comparison
\cite[Proposition~1.9 and (1.9.2)]{Ber97} on $X_0$. The map is functorial
for Frobenius and respects products by the construction on de Rham
complexes. For the embedding into the smooth lift itself the comparison
is the identity on the completed de Rham complex after inverting $p$.
The rigid cohomology of $Z_0$ will be used via its ambient tube, with
no smooth comparison on $Z_0$.

We use the pairing
\[
 \langle x,x'\rangle=\operatorname{Tr}_{\mathcal X_K}(x\cup x')
\]
with top de Rham trace normalized by coherent trace on top forms.
In detail, for a smooth proper $d$-fold $Y$ over a field $E$ of
characteristic zero we define the trace by the composite
\[
 H^{2d}_{\rm dR}(Y/E)
 \xleftarrow{\ \sim\ } H^d(Y,\Omega^d_{Y/E})
 \xrightarrow{\operatorname{Tr}^{\rm coh}_{Y/E}} E ,
\]
using the inverse of the first arrow. Indeed, in the column spectral
sequence the only possible source of a differential into $(d,d)$ is
$(d-1,d)$ on the first page, since $H^{>d}(Y,\mathcal F)=0$
for coherent $\mathcal F$. Its differential vanishes by
\cite[Lemma~50.24.4]{Stacks}. The coherent trace is the counit
of proper duality with the Verdier identification of the smooth
dualizing complex. In this section $Y$ will denote a resolution
over a field of characteristic zero.

In a form-first totalization, with differential
$d_{\rm dR}+(-1)^i\delta$ in form degree $i$ and \v Cech
differential $\delta$, the product of bidegrees $(i,j),(i',j')$
has sign $(-1)^{ji'}$. Thus a global volume form on the left pairs
with a coherent cocycle with the usual Serre sign. From the totalization
of Section~\ref{sec:dual} the multiplicative change of convention is
multiplication by $(-1)^{ij}$ in bidegree $(i,j)$. It fixes global forms
and form-degree-zero cocycles and transports the top trace. For example,
the sign on the $\delta$-term becomes $(-1)^{i(j+1)-ij}=(-1)^i$
and that on the de Rham term becomes $(-1)^{(i+1)j+j-ij}=1$.

\subsection{Top trace on a possibly singular closure}

Let $L/K$ be a finite extension, with valuation ring $O$, residue
field $\kappa$ and uniformizer $\pi$. In this section $L$ always
denotes a coefficient field. We write subscripts $O,L$ for the
corresponding base changes and $(-)^{\rm an}$ for rigid
analytification. For mixed-characteristic schemes we always use
relative differentials over the indicated valuation ring.
Even the closure of a graph
can have a reducible, nonreduced special fibre. We will obtain
the requisite integral bound directly on the closure, resolving
only its generic fibre.

\begin{lemma}\label{lem:top-trace}
Let $\mathcal C$ be an integral scheme, proper and flat over $O$ via
$q:\mathcal C\to\operatorname{Spec}O$, of generic fibre dimension $d$. For a proper resolution
$\rho:Y\to \mathcal C_L$ in characteristic zero and every class
$z\in\mathbb H^{2d}(\mathcal C,\Omega^\bullet_{\mathcal C/O})$ one has
\[
                     \operatorname{Tr}_Y(\rho^*z_L)\in O .
\]
The complex here uses ordinary exterior powers of K\"ahler
differentials.
\end{lemma}

\begin{proof}
\emph{Construction of an integral functional.}
Let $x$ be the generic point of a component of the special fibre.
Since $\pi$ is a nonzerodivisor, the principal ideal theorem gives
$\dim\mathcal O_{\mathcal C,x}=1$. The dimension formula over the
complete discrete valuation ring $O$, which is universally catenary,
gives \cite[Tag~02JU]{Stacks}
\[
 1=\dim O+\operatorname{trdeg}_L L(\mathcal C_L)
       -\operatorname{trdeg}_\kappa\kappa(x)
   =1+d-\operatorname{trdeg}_\kappa\kappa(x).
\]
Thus the special fibre has pure dimension $d$ and $q$ is flat and
equidimensional of relative dimension $d$. For a proper map we
write $q^!$ for the right adjoint of $Rq_*$ on quasi-coherent
derived categories and $\operatorname{Tr}_q$ for its counit.
Lipman and Neeman construct the integral fundamental class
\[
 c_q:\Omega^d_{\mathcal C/O}[d]\longrightarrow q^!O
 \qquad\text{\cite[(4.4.1) and Theorem~4.5]{LN}}.
\]
More precisely, with $\delta_q$ the diagonal of $q$, their
Definition~4.2 gives a morphism from
$\mathbf L\delta_q^*\delta_{q*}\mathcal O_{\mathcal C}$ to $q^!O$.
In degree $-d$ the exterior product of degree $-1$ classes gives
\[
 \Omega^d_{\mathcal C/O}
 \longrightarrow
 \mathcal H^{-d}(\mathbf L\delta_q^*\delta_{q*}\mathcal O_{\mathcal C})
 \longrightarrow
 \omega_{\mathcal C/O}:=\mathcal H^{-d}(q^!O).
\]
The first map uses the conormal identification
$\mathcal H^{-1}(\mathbf L\delta_q^*\delta_{q*}\mathcal O_{\mathcal C})
\simeq\mathcal I_{\delta_q}/\mathcal I_{\delta_q}^2
\simeq\Omega^1_{\mathcal C/O}$, where $\mathcal I_{\delta_q}$
is the ideal of the diagonal.
No inverse to this map on the singular locus is required. The
vanishing $\mathcal H^{<-d}(q^!O)=0$ of \cite[\S4.4]{LN} supplies
the truncation arrow $\omega_{\mathcal C/O}[d]\to q^!O$.
On the smooth open $c_q$ is the inverse of Verdier's isomorphism
by \cite[Theorem~4.5]{LN}. In particular there is
an $O$-linear functional
\[
 \tau_q:H^d(\mathcal C,\Omega^d_{\mathcal C/O})\longrightarrow H^0(Rq_*q^!O)
       \xrightarrow{\operatorname{Tr}_q} O.
\]
\emph{Identification on the generic fibre.}
We check its value after inverting $\pi$. Write $q_L$ for the
generic structure map. Pullback of differentials to $Y$, followed
by the duality trace of $\rho$, also gives a morphism
\[
 \Omega^d_{\mathcal C_L/L}[d]\longrightarrow
 R\rho_*\Omega^d_{Y/L}[d]\simeq
 R\rho_*\rho^!q_L^!L\xrightarrow{\operatorname{Tr}_\rho}q_L^!L.
\]
To compare this composite with $c_{q_L}$ let
$D_{\rm high}= \tau_{\ge -d+1}q_L^!L$ be the indicated canonical truncation.
Both $\operatorname{Hom}(\Omega^d[d],D_{\rm high})$ and
$\operatorname{Hom}(\Omega^d[d],D_{\rm high}[-1])$ vanish by the cohomological
degree bounds, where $\Omega^d=\Omega^d_{\mathcal C_L/L}$.
The truncation triangle therefore gives
\[
 \operatorname{Hom}_{D(\mathcal C_L)}(\Omega^d[d],q_L^!L)
     \simeq \operatorname{Hom}_{\mathcal O_{\mathcal C_L}}
                       (\Omega^d,\omega_{\mathcal C_L/L}).
\]
The target sheaf is torsion free. Indeed the $S_2$ property of the
dualizing module \cite[Lemma~48.22.3]{Stacks} excludes associated
points of positive codimension on the integral generic fibre. The two maps
agree where $\rho$ is an isomorphism and $\mathcal C_L$ is smooth, hence
everywhere. The generic open immersion is flat, so the trace restricts
by \cite[Lemma~48.7.1]{Stacks}, and the remarks after
\cite[Definition~4.2]{LN} give the corresponding locality of the
fundamental class. The counit for the composite $q_L\rho$ is the
counit for $q_L$ after $Rq_{L*}\operatorname{Tr}_\rho$. We obtain
\begin{equation}\label{eq:closure-functional}
 \tau_q(a)\otimes 1=\operatorname{Tr}_Y(\rho^*a_L)
 \qquad\bigl(a\in H^d(\mathcal C,\Omega^d_{\mathcal C/O})\bigr).
\end{equation}

\emph{Passage from top forms to the ordinary de Rham complex.}
Higher exterior powers on $\mathcal C$ can survive above degree $d$.
Project the complex to the quotient in form degrees $\le d$.
Pullback to $Y$ factors through this quotient. For a coherent
sheaf $\mathcal F$ on $\mathcal C$ and $i>d$, formal functions
and dimension vanishing \cite[Theorem~30.20.5, Proposition~20.20.7]{Stacks}
give
\[
 H^i(\mathcal C,\mathcal F)
 =H^i(\mathcal C,\mathcal F)^\wedge
 =\varprojlim_j H^i(\mathcal C_{O/\pi^j},\mathcal F/\pi^j\mathcal F)
 =0 .
\]
The first equality uses proper finiteness and completeness of $O$.
On every thickening the underlying space has dimension $d$.
In the quotient with form degrees at most $d-1$, every term of total
degree $2d$ on the first page of the column spectral sequence therefore
vanishes. The exact sequence with left term
$\Omega^d_{\mathcal C/O}[-d]$ gives
\[
 H^d(\mathcal C,\Omega^d_{\mathcal C/O})\twoheadrightarrow
 \mathbb H^{2d}(\mathcal C,\Omega^{\le d}_{\mathcal C/O})
 \longrightarrow
 \mathbb H^{2d}(\mathcal C,\Omega^{\le d-1}_{\mathcal C/O})=0 .
\]
Here $\Omega^{\le r}$ is the quotient complex obtained by deleting all
terms of form degree $>r$. In particular no closedness condition
has been imposed on its last term. Lift the projection of $z$ to
$a$ under the surjection. Its pullback
represents $\rho^*z_L$ in top de Rham degree. Our normalization
and \eqref{eq:closure-functional} identify the required trace with
$\tau_q(a)$, which belongs to $O$. Two choices of $a$ have the same
trace over $L$, so give the same scalar in $O$ by injectivity of $O\to L$.
\end{proof}

The functional uses the whole flat closure. In particular, none of
the multiplicities of its special fibre has been divided out. This
will allow the auxiliary field to vary with the arithmetic parameter.

\subsection{Restriction of the integral representatives}

We require integrality on the cut only after restricting from
the tube. Let $\mathfrak T$ denote the tube of $Z_0$ in the
completion of $P$. Pullback by the natural map
$j_{\mathcal Z}:\mathcal Z_K^{\rm an}\to\mathfrak T$ gives
\[
 H_Z=\mathbb H^d(\mathfrak T,\Omega^\bullet_{\mathfrak T/K})
 \xrightarrow{j_{\mathcal Z}^*}
 \mathbb H^d(\mathcal Z_K^{\rm an},\Omega^\bullet_{\mathcal Z_K^{\rm an}/K}),
 \qquad v\mapsto v_{\rm an}.
\]
The target uses the ordinary analytic K\"ahler complex on a
possibly singular space. We need no assertion that this complex
computes rigid cohomology. Say that $v$ has an \emph{integral
restriction} if $v_{\rm an}$ is the analytification of the
generic value of a class
\begin{equation}\label{eq:trace-restriction}
 \widetilde v\in\mathbb H^d(\mathcal Z,\Omega^\bullet_{\mathcal Z/W}).
\end{equation}
Denote the projection of the chosen $\widetilde v$ to
$H^d(\mathcal Z,\mathcal O_{\mathcal Z})$ by $v^0$. Its generic
value is independent of the lift by coherent analytic comparison in
degree $d$ applied to $\mathcal O_{\mathcal Z_K}$.

Consider the cocycles of Theorem~\ref{thm:dual} that give the
classes of Corollary~\ref{cor:dual-rigid}. If $t$ is a local
equation of the cut in a frame over an affine toric chart, put
$t^{[j]}=t^j/j!$. The degree-zero quotient of the divided power
ring by $\mathscr J^{[1]}$ is the completed ring of the cut as in
Section~\ref{sec:dual}. For forms one must also impose $dt=0$.
On finite sums the restriction to the ordinary complex and the
ambient differential are
\[
 \begin{aligned}
 \sum_{j\ge0} t^{[j]}\alpha_j&\longmapsto\alpha_0\bmod(t,dt),\\
 d(t^{[j]}\alpha_j)&=t^{[j-1]}dt\wedge\alpha_j+t^{[j]}d\alpha_j
 \qquad (j\ge1).
 \end{aligned}
\]
The quotient by $(t,dt)$ is precisely the presentation of ordinary
differentials on a hypersurface, including at a singular point.
The formula commutes with the differential even at $j=1$, and
replacing $t$ by $u t$ for a unit $u$ preserves it since
$(ut)^{[j]}=u^jt^{[j]}$ and $d(ut)=u\,dt+t\,du$.
The maps extend continuously to the $p$-adic completions.
For $|t|\le p^{-a'}$ with $a'>1/(p-1)$,
\[
 \left|t^j/j!\right|\le p^{-ja'+v_p(j!)}
 \le p^{-j(a'-1/(p-1))}.
\]
Thus analytic evaluation on a small tube followed by pullback to
the cut gives exactly the same formula.

To algebraize the resulting class write $\mathcal F_i=\Omega^i_{\mathcal Z/W}$
and let $\widehat{\mathcal Z}$ be the formal completion along $p$.
The ordinary sheaves are coherent and vanish for $i>d+1$ since the
ambient relative differentials have rank $d+1$. For each $i,j$ the
comparison maps are
\[
 \begin{aligned}
 H^j(\mathcal Z,\mathcal F_i)
   &\xrightarrow{\sim} \varprojlim_h
     H^j(\mathcal Z_{W_h},\mathcal F_i/p^h\mathcal F_i)
    \xleftarrow{\sim}H^j(\widehat{\mathcal Z},\widehat{\mathcal F}_i),\\
 H^j(\mathcal Z,\mathcal F_i)\otimes_W K
   &\xrightarrow{\sim} H^j(\mathcal Z_K,\Omega^i_{\mathcal Z_K/K})
    \xrightarrow{\sim}
      H^j(\mathcal Z_K^{\rm an},\Omega^i_{\mathcal Z_K^{\rm an}/K}).
 \end{aligned}
\]
The first line uses formal functions \cite[Theorem~30.20.5]{Stacks}
and the affine \v Cech cover. Its transition maps are surjective on
cochains and the cohomology groups at each level have finite length,
so the first derived inverse limits vanish. The second uses flat
localization and proper rigid GAGA \cite[(A.1.1)]{ConradGAGA}.
The analytic differentials have the analytified presentation by
$(t,dt)$. Each comparison is induced by restriction on functions
and forms, hence commutes with exterior differentiation, which is
only linear over the base. Comparing the column spectral sequences
with their finite filtrations now gives the same isomorphisms on
total cohomology. Restriction on the generic fibre of the formal
charts agrees with analytification of algebraic sections, so these
two identifications give the same class on $\mathcal Z_K^{\rm an}$.
This proves \eqref{eq:trace-restriction}
for $\zeta_0,\zeta_1$ and their $W$-linear combinations.
The projection $v^0$ comes from the form-degree-zero component
modulo $t$. Ambient Chern cocycles have positive form degree and
hence zero coherent projection.

\subsection{The adjoint attached to a component}

We can start with any geometrically integral $d$-dimensional
closed subscheme $\mathcal C_L\subset\mathcal X_L\times_L\mathcal Z_L$.
Only the support and the integer multiplicity will be used.
Its scheme-theoretic closure $\mathcal C$ in
$(\mathcal X\times_W P)_O$ is proper, integral and flat over $O$.
Indeed, on an affine chart with ring $R_{\rm aff}$ and generic ideal $I_L$,
the closure has ring
\[
 R_{\rm aff}/\ker(R_{\rm aff}\longrightarrow R_{\rm aff}[1/\pi]/I_L)
 \ \lhook\joinrel\longrightarrow\ R_{\rm aff}[1/\pi]/I_L .
\]
This ring has no $\pi$-torsion, and the equation of the cut belongs
to the kernel. Denote the projections by
$a_X:\mathcal C\to\mathcal X_O$ and $a_Z:\mathcal C\to\mathcal Z_O$.
Resolve $\mathcal C_L$ by $\rho:Y\to\mathcal C_L$ in characteristic
zero \cite{Hir} and put $u_X=a_{X,L}\rho$, $u_Z=a_{Z,L}\rho$.
The maps $u_X,u_Z$ and their analytifications have the same notation.
Define the $K$-bilinear form
\[
 B_{\mathcal C}(x,v)=
 \operatorname{Tr}_Y(u_X^*x\cup u_Z^*v_{\rm an})\in L
 \qquad(x\in H_X,\ v\in H_Z),
\]
where scalar extension to $L$ is understood. The trace is taken
after proper analytic comparison on $Y$. This definition makes
sense even for $v$ without an integral restriction. Two resolutions admit
a common smooth proper refinement by resolving the closure of the
graph of the birational map. For a proper birational morphism
between smooth $d$-folds, trace after pullback on top forms is the
identity on a dense open and hence everywhere. More explicitly, for
such a morphism $\mu:Y'\to Y$ the composite
\[
 \Omega^d_{Y/L}\longrightarrow R\mu_*\Omega^d_{Y'/L}
    \xrightarrow{\operatorname{Tr}_\mu}\Omega^d_{Y/L}
\]
is a morphism of sheaves in degree zero. It equals the identity
where $\mu$ is an isomorphism, and $\Omega^d_{Y/L}$ is torsion
free. Taking $H^d$ and using transitivity of the counits gives
$\operatorname{Tr}_{Y'}\mu^*=\operatorname{Tr}_Y$ in top de Rham
degree. Functoriality of cup product on the common refinement
proves independence of the resolution.

\begin{proposition}\label{prop:transport}
There is a unique $K$-linear map $J_{\mathcal C}:H_Z\to H_X\otimes_K L$
such that $\langle x,J_{\mathcal C}v\rangle=B_{\mathcal C}(x,v)$ for the middle cup
pairing on $\mathcal X_K$. It has the following properties.
\begin{enumerate}
\item If $v$ has an integral restriction then
      $J_{\mathcal C}v\in \Lambda_X\otimes_W O$.
\item For every sufficiently divisible positive integer $b$,
\[
                  (\Phi_X^b\otimes 1)J_{\mathcal C}=J_{\mathcal C}\Phi_Z^b .
\]
\item Suppose $w$ is a relative volume generator, here also denoting
its class on $\mathcal X_K$, and the action
of the component by duality trace on the generic top form is $u_{Z*}u_X^*w=r\eta$,
where $\eta$ is the Laurent residue, viewed in the dualizing
sheaf of the cut. If $v$ satisfies \eqref{eq:trace-restriction}
and $v^0$ denotes the coherent projection of $\widetilde v$, then
\begin{equation}\label{eq:trace-volume}
             \langle w,J_{\mathcal C}v\rangle =
             r\operatorname{Tr}_{\mathcal Z_L}(\eta\cup v_L^0).
\end{equation}
\end{enumerate}
These statements extend additively to integral combinations of
components, with a common iterate for each finite sum.
\end{proposition}

The three assertions require different information about the
correspondence. We use the integral trace on the closure for the
first, the reduced special fibre for the second and the generic
trace of a top form for the third. This separation avoids any
smoothness condition on the closure.

\begin{proof}
\emph{The pairing and its lattice.}
Put $D_X=R\Gamma(\mathcal X,\Omega^\bullet_{\mathcal X/W})$.
Relative de Rham duality \cite[Proposition~50.24.5]{Stacks}
applies to the smooth proper map of pure relative dimension $d$
over $\operatorname{Spec}W$. It gives a perfect pairing of perfect
complexes by cup product and a top trace. We verify the integral
normalization. The global functions on $\mathcal X$ are $W$ by
properness, integral closedness of $W$ in $K$ and geometric
connectedness of the smooth generic fibre. Indeed flatness embeds
$H^0(\mathcal X,\mathcal O_{\mathcal X})$ into the generic global
functions $K$ and this subalgebra is finite over $W$. The exact sequence
\[
 0\longrightarrow W/pW\longrightarrow H^0(X_0,\mathcal O_{X_0})
 \longrightarrow H^1(\mathcal X,\mathcal O_{\mathcal X})[p]
 \longrightarrow 0
\]
has first arrow an isomorphism. Therefore
the finite module $H^1(\mathcal X,\mathcal O_{\mathcal X})$ is
torsion free and thus free over $W$. Applied to coherent duality,
the universal coefficient sequence is
\[
 \begin{aligned}
 0\longrightarrow
 \operatorname{Ext}^1_W(H^1(\mathcal X,\mathcal O_{\mathcal X}),W)
 &\longrightarrow H^d(\mathcal X,\Omega^d_{\mathcal X/W})\\
 &\longrightarrow
 \operatorname{Hom}_W(H^0(\mathcal X,\mathcal O_{\mathcal X}),W)
 \longrightarrow0 .
 \end{aligned}
\]
The left module vanishes. Evaluating on $1$ identifies the middle
module by coherent trace with $W$.
It surjects onto $H^{2d}(D_X)$ by the same column argument as
above. The latter has rank one by de Rham duality over $K$, so
the surjection is an isomorphism. A perfect top trace must be a
unit multiple of coherent trace. In fact in degree $2d$, the
universal coefficient sequence of the perfect duality identifies
the quotient of $H^{2d}(D_X)$ by the torsion term
$\operatorname{Ext}^1_W(H^1(D_X),W)$ with
$\operatorname{Hom}_W(H^0(D_X),W)$. The source is already free
and $H^0(D_X)=W\cdot 1$, so evaluation on $1$ is an isomorphism.
Thus our chosen normalization also induces
a quasi-isomorphism
\[
 D_X\xrightarrow{\ \sim\ }
 R\operatorname{Hom}_W(D_X,W)[-2d]
\]
using the second input for the adjoint. In degree $d$ the universal
coefficient sequence over the discrete valuation ring is
\[
 0\to\operatorname{Ext}^1_W(H^{d+1}(D_X),W)
 \to H^d(D_X)\to \operatorname{Hom}_W(H^d(D_X),W)\to0 .
\]
Its left term is torsion and the right term is free. Hence
$\Lambda_X$ is self-dual and the rational adjoint exists uniquely.
The chosen trace specializes to our characteristic-zero trace
by flat localization in coherent duality.

For $x\in\Lambda_X$ choose an integral lift $\widetilde x\in H^d(D_X)$.
The class
\[
 z=a_X^*\widetilde x_O\cup a_Z^*\widetilde v_O
 \in\mathbb H^{2d}(\mathcal C,\Omega^\bullet_{\mathcal C/O})
\]
satisfies $\operatorname{Tr}_Y(\rho^*z_L)=B_{\mathcal C}(x,v)$
by the restriction just proved. Lemma~\ref{lem:top-trace} makes
this scalar integral. Choose a $W$-basis $(\ell_i)$ of $\Lambda_X$
with right dual basis $(\ell_i^\vee)$, namely
$\langle\ell_i,\ell_j^\vee\rangle=\delta_{ij}$. The identity
\[
 \left\langle x,\sum_i B_{\mathcal C}(\ell_i,v)\ell_i^\vee\right\rangle
   =\sum_i x_i B_{\mathcal C}(\ell_i,v)=B_{\mathcal C}(x,v)
   \quad\left(x=\sum_i x_i\ell_i\right)
\]
gives
\[
 J_{\mathcal C}v=\sum_i B_{\mathcal C}(\ell_i,v)\ell_i^\vee
 \in\Lambda_X\otimes_W O .
\]
This proves the first assertion with no loss depending on the
valuation of the different of $L/K$.

\emph{Top Frobenius on the reduced special fibre.}
The finitely many geometric irreducible components of the reduced
special fibre are each defined over a finite extension of $\kappa$,
since finitely many generators of their ideals suffice on a finite
affine cover. Realize a common extension by an unramified enlargement
of $L$. All the objects just defined are compatible with this
enlargement. Indeed the closure still has torsion-free coordinate
rings over the larger valuation ring by flatness, and its generic
fibre remains integral. Pullback, cup product and the coherent top
trace extend by flat base change. In particular $B_{\mathcal C}$
and its adjoint extend by scalars. We use the enlarged notation
temporarily and put $\mathcal C_0=(\mathcal C_\kappa)_{\rm red}$.

Write $K_\kappa=W(\kappa)[1/p]\subset L$ for the maximal unramified
subfield. For any variety $D$ over $\kappa$ write $\Phi_D$ for
$p$-power Frobenius on rigid cohomology over $K_\kappa$. If
$\sigma_\kappa$ denotes Witt Frobenius, then
$\Phi_D(cu)=\sigma_\kappa(c)\Phi_D(u)$. Put $b_0=[\kappa:k]$.
For every positive multiple $b$ of $b_0$ the iterate $\Phi_D^b$
is $K_\kappa$-linear. We claim that
\begin{equation}\label{eq:top-iterate}
 \Phi_{\mathcal C_0}^b=p^{bd}\operatorname{id}
 \quad\text{on }H^{2d}_{\rm rig}(\mathcal C_0/K_\kappa).
\end{equation}
Delete the pairwise intersections and nonsmooth loci of the
components, retaining disjoint smooth geometrically integral opens
$U_i$. We can further shrink each $U_i$ so that it admits a finite
\'etale map $\nu_i:U_i\to\mathbb A^d_\kappa$
\cite[Proposition~9.1.2]{KedFin}. The complement has dimension
at most $d-1$. Write $U=\coprod_i U_i$ and
$D_{\rm bad}=\mathcal C_0\setminus U$ with its reduced structure.
Temporarily abbreviate compactly supported rigid cohomology over
$K_\kappa$ by $H_c^j$. Excision and dimension vanishing
\cite[(4.4.1.1), Lemma~9.3.1]{KedFin} give the Frobenius-equivariant
exact sequence
\[
 \underbrace{H_c^{2d-1}(D_{\rm bad})}_{0}
 \longrightarrow H_c^{2d}(U)
 \longrightarrow H_c^{2d}(\mathcal C_0)
 \longrightarrow\underbrace{H_c^{2d}(D_{\rm bad})}_{0},
\]
as both outside degrees exceed $2(d-1)$. Compact supports may
be dropped on $\mathcal C_0$ by properness
\cite[Remark~4.3.5]{KedFin}, giving an isomorphism
\[
 \bigoplus_i H^{2d}_{c,{\rm rig}}(U_i/K_\kappa)
 \xrightarrow{\ \sim\ }H^{2d}_{\rm rig}(\mathcal C_0/K_\kappa).
\]
Each summand has dimension one by \cite[Lemma~9.3.2]{KedFin}.

To fix the scalar, let $\mathbf 1$ denote the constant overconvergent
$F$-isocrystal and $m_i$ the degree of $\nu_i$. For the adjunction
and trace maps of Tsuzuki as recalled by Kedlaya
\cite[Definition~2.6.8, first trace composite]{KedSemi}, use the
normalization of $\mathbb P^d_\kappa$ in $\kappa(U_i)$ as the
finite compactification. It restricts to $U_i$ over affine space
because $\nu_i$ is finite and $U_i$ is normal. The maps
\[
 \mathbf 1\longrightarrow \nu_{i*}\mathbf 1
 \xrightarrow{m_i^{-1}\operatorname{Tr}_{\nu_i}}\mathbf 1
\]
compose to the identity and commute with Frobenius. In a split
\'etale frame the composite is
\[
 c\longmapsto(c,\ldots,c)\longmapsto
       m_i^{-1}\textstyle\sum_{j=1}^{m_i}c=c .
\]
The two matrices are invariant under permutations of the sheets
and their entries lie in $\mathbb Q_p$, on which Witt Frobenius
acts trivially. By finite \'etale pushforward
\cite[Proposition~4.4.2]{KedFin} this gives a split injection on
compactly supported top cohomology from affine space into the
$i$th summand. Excision of the hyperplane at infinity identifies
the source with $H^{2d}_{\rm rig}(\mathbb P^d_\kappa/K_\kappa)$.
On the projective lift this is the line generated by
$c_1(\mathcal O(1))^d$ by \cite[Lemma~50.11.4]{Stacks}.
The semilinear lift applying Witt Frobenius to coefficients and
raising homogeneous coordinates to $p$th powers pulls $\mathcal O(1)$
back to $\mathcal O(p)$. Explicitly, for
$\gamma=c_1(\mathcal O(1))$, pullback sends its logarithmic
transition cocycle $d\log(x_j/x_i)$ to $p\,d\log(x_j/x_i)$
in homogeneous coordinates $x_i$. It follows that
$\Phi_{\mathbb P^d}^b(\gamma^d)=p^{bd}\gamma^d$.
The injection between lines is an isomorphism, proving
\eqref{eq:top-iterate}. The division by $\deg\nu_i$ was internal
to this rational computation. It does not enter the lattice bound.

\emph{Comparison with the generic trace.}
Let $\mathfrak P$ be the formal completion of
$(\mathcal X\times_W P)_{W(\kappa)}$, and write $\mathcal T$
for the tube of $\mathcal C_0$ in $\mathfrak P$. The smoothness
of $\mathfrak P$ and properness of $\mathcal C_0$ identify its
rigid cohomology with de Rham cohomology of $\mathcal T$
\cite[\S4, (4.2)]{BBE}. The morphism from $Y^{\rm an}$ to the
analytic ambient product over $L$ factors through $\mathcal T_L$.
Indeed, on any formal chart a function $a$ vanishing on
$\mathcal C_0$ satisfies
\[
 a^m\in I_{\mathcal C}+(\pi)\quad\text{after extension to }O
 \quad\Longrightarrow\quad |a|^m\le|\pi|<1
\]
along the inverse image of the chart in $Y^{\rm an}$, for some
$m\ge1$. Here $I_{\mathcal C}$ is the ideal of the closure.
Denote this factorization by $\jmath_Y:Y^{\rm an}\to\mathcal T_L$.
Write $\epsilon_L$ for the natural map from the de Rham
cohomology of the tube to that of its extension to $L$.
Only pullback along the scalar extension is needed. Define
\[
 \ell_{\mathcal C}:H^{2d}_{\rm rig}(\mathcal C_0/K_\kappa)\longrightarrow L,
 \qquad z\longmapsto
     \operatorname{Tr}_Y(\jmath_Y^*\epsilon_L z).
\]
For $x\in H_X$ and $v\in H_Z$ let $x_\kappa,v_\kappa$ be the
pullbacks to the corresponding tubes over $K_\kappa$. They are
compatible with Frobenius, since the reductions of the scalar
extension maps commute with absolute Frobenius. Write
$a_{X,0},a_{Z,0}$ for the two projections from $\mathcal C_0$
to $X_{0,\kappa}$ and $Z_{0,\kappa}$. By functoriality for the
ambient projections the two composites are
\[
 \jmath_Y^*\epsilon_L a_{X,0}^* x_\kappa=u_X^*x,\qquad
 \jmath_Y^*\epsilon_L a_{Z,0}^* v_\kappa=u_Z^*v_{\rm an}.
\]
Indeed, on the $Z$ side the ambient projection of $\jmath_Y$
factors through $j_{\mathcal Z}$ via $u_Z^{\rm an}$. On the $X$
side its target is already the whole analytic generic fibre.
Taking cup product and trace gives
\[
 B_{\mathcal C}(x,v)
  =\ell_{\mathcal C}\bigl(a_{X,0}^*x_\kappa\cup a_{Z,0}^*v_\kappa\bigr).
\]
This identity needs no Frobenius lift on $Y$. The functional
$\ell_{\mathcal C}$ sees only top cohomology, where
\eqref{eq:top-iterate} holds on the entire space. Pullback and cup
product commute with Frobenius on the special fibres. Hence
\[
 \begin{aligned}
 B_{\mathcal C}(\Phi_X^b x,\Phi_Z^b v)
 &=\ell_{\mathcal C}\bigl(\Phi_{\mathcal C_0}^b
      (a_{X,0}^*x_\kappa\cup a_{Z,0}^*v_\kappa)\bigr)\\
 &=p^{bd}B_{\mathcal C}(x,v).
 \end{aligned}
\]
The same argument as for \eqref{eq:top-iterate} on $X_0$
over $k$ needs no extension, since $X_0$ is geometrically integral.
In particular for $b=1$ on $X_0$ we get
$\langle\Phi_X x,\Phi_X x'\rangle=p^d\langle x,x'\rangle$.
Iteration gives $\langle\Phi_X^b x,\Phi_X^b x'\rangle
=p^{bd}\langle x,x'\rangle$ for every $b\ge1$.
In particular $\Phi_X^b$ is invertible by nondegeneracy. Subtraction
gives
\[
 \big\langle\Phi_X^b x,\,
 J_{\mathcal C}\Phi_Z^b v-(\Phi_X^b\otimes 1)J_{\mathcal C}v
 \big\rangle=0
 \qquad(x\in H_X).
\]
The second entry is therefore zero. The equality descends to the
original field by faithful scalar extension. Only the
$K_\kappa$-linear iterate $\Phi_{\mathcal C_0}^b$ was extended by the identity on
$L$ in this argument. Neither ramification of $L/K$ nor divisibility
of $b$ by $p$ affects the conclusion.

\emph{The volume pairing.}
On $Y$, wedging $u_X^*w$ with every form of positive degree gives
zero. At the level of total complexes left multiplication by the
global closed form $u_X^*w$ therefore factors through
\[
 \Omega^\bullet_{Y/L}\longrightarrow\mathcal O_Y
   \xrightarrow{\,u_X^*w\,}\Omega^d_{Y/L}
   \longrightarrow\Omega^\bullet_{Y/L}[d].
\]
The form-first convention fixes the indicated sign. Thus only
$u_Z^*v_L^0$ contributes. The cut is
a Cartier divisor in a smooth scheme, hence Gorenstein with
invertible dualizing sheaf $\omega_{\mathcal Z_L/L}$. With the coherent trace convention of
\cite[Lemmas~48.27.4 and~48.27.5]{Stacks}, proper duality
for $u_Z$ supplies
$Ru_{Z*}\Omega^d_{Y/L}[d]\to\omega_{\mathcal Z_L/L}[d]$.
Its map on sections is the indicated $u_{Z*}$. To see the projection
formula in this degree, a section $\omega$ of $\Omega^d_{Y/L}$
defines $\mathcal O_{\mathcal Z_L}\to Ru_{Z*}\Omega^d_{Y/L}$ by
the unit followed by multiplication by $\omega$. Applied to
$v_L^0\in H^d(\mathcal Z_L,\mathcal O_{\mathcal Z_L})$, this map
gives $\omega\cup u_Z^*v_L^0$. Its composite with the unshifted
trace to $\omega_{\mathcal Z_L/L}$ is multiplication by
$u_{Z*}\omega$. Applying the structure trace and using transitivity gives
\[
 \begin{aligned}
 \langle w,J_{\mathcal C}v\rangle
 &=\operatorname{Tr}_Y(u_X^*w\cup u_Z^*v_L^0)\\
 &=\operatorname{Tr}_{\mathcal Z_L}
        \bigl((u_{Z*}u_X^*w)\cup v_L^0\bigr)\\
 &=r\operatorname{Tr}_{\mathcal Z_L}(\eta\cup v_L^0).
 \end{aligned}
\]
Since the target sheaf is torsion free on an integral scheme,
the asserted equality of sections can be checked by field trace
on a dense finite \'etale open in the dominant case. Indeed, properness
and generic finiteness give a finite map on a dense open. Shrink to
make that open smooth and the map \'etale by separability. With
$D=L(\mathcal Z_L)$, $D'=L(Y)$ and
$u_X^*w=h\,u_Z^*\eta$ in the function field, the normalization
of Nayak and Sastry \cite[Theorem~9.2.14(i)]{NSVerd} gives
\[
              u_{Z*}u_X^*w=\operatorname{Tr}_{D'/D}(h)\,\eta .
\]
Here both schemes are smooth over $L$ on the chosen open of the
target and its inverse image. One can read the scalar after an
\'etale base change splitting the sheets, where the duality counit
sums the entries. This shows that no factor of the generic degree
or its inverse is inserted by convention. In the
nondominant case the pushforward vanishes on a dense open and
therefore everywhere. For a cycle $\sum_i n_i[\mathcal C_{i,L}]$
use $\sum_i n_i J_{\mathcal C_i}$ over a common field and take a
common multiple of the individual iterates. Integers $n_i$ preserve
the lattice bound, including when they have different signs.
\end{proof}

\begin{remark}\label{rem:iterate-slopes}
The iterate in Proposition~\ref{prop:transport} preserves the
slope information needed below. Work over an algebraic closure of
$K$ and suppose $(\Phi_Z-\lambda)^m v=0$ with $\lambda\ne0$.
Factoring $t^b-\lambda^b$ by $t-\lambda$ gives
\[
 (\Phi_X^b-\lambda^b)^m J_{\mathcal C}v
 =J_{\mathcal C}(\Phi_Z^b-\lambda^b)^m v=0 .
\]
Every eigenvalue $\mu$ contributing to $J_{\mathcal C}v$ therefore
satisfies $\mu^b=\lambda^b$, so $v_p(\mu)=v_p(\lambda)$. By
linearity, an entire generalized slope-one subspace maps into the
slope-one subspace, possibly to zero. No uniform choice of $b$ or
$L$ over the parameter disk is needed.
\end{remark}

We next use the volume formula to detect a nonzero transported
class. The integral bound then compares its pairing at a nearby
parameter with its pairing at the canonical point.

\section{The volume and the nearby pairing}\label{sec:near}

The transport of Section~\ref{sec:trace} is defined fibre by fibre. We now determine its two volume pairings and show how their valuations detect the canonical point. The first step is to control the residue even where a chosen resolution does not extend smoothly.

\subsection{The residue on the geometric generic fibre}
We record the characteristic-zero extension argument including the parameter differential. All resolutions in this section and the next are in characteristic zero \cite{Hir}.

\begin{lemma}\label{lem:residue}
The geometric generic torus cut is smooth and integral. On a smooth projective resolution of its closure the form
$\eta=\operatorname{Res}(\Omega/(1-Tg))$ is regular and spans the top forms. On a smooth proper model of the graph of $T=1/g$ over the nonzero parameter line, the rational total form $\eta\wedge dT/T$ is regular, including above the exceptional parameters.
\end{lemma}
\begin{proof}
\emph{The generic cut.}
Let $D$ be an algebraically closed constant field of characteristic zero. The polynomial $g$ is nonconstant. The generic fibre of $g$ on the torus is regular since its coordinate ring is a localization of the Laurent ring. It is smooth over the perfect field $D(g)$. Write $L_0=D(x_1,\ldots,x_{d+1})$ and let $E$ be the relative algebraic closure of $D(g)$ in $L_0$. Choose a separating transcendence basis $\mathbf t$ of $L_0/D(g)$. Pure transcendence gives
\[
 [E:D(g)]=[E(\mathbf t):D(g)(\mathbf t)]
       \le [L_0:D(g)(\mathbf t)]<\infty .
\]
Let $C$ be the smooth projective curve of $E$. The inclusion $E\subset L_0$ gives a dominant rational map from affine space to $C$. Restrict to a line through two points of its domain with distinct images. The rational map on the line extends to a nonconstant morphism $\mathbb P^1\to C$ of some degree $l$. By the curve correspondence and Riemann--Hurwitz \cite[\S\S53.2, 53.12]{Stacks} its ramification divisor $R_l$ satisfies
\[
                  -2=l(2g(C)-2)+\deg R_l,\qquad \deg R_l\ge0 .
\]
Thus $C$ has genus zero, and over $D$ it is a projective line. Write $E=D(z)$ and $g=H(z)$ with $H$ rational of degree $q=[E:D(g)]$.

Move a pole of $H$ to infinity. If $z$ has a pole at a prime divisor of the torus and $H$ has pole order $b$ at infinity, then $\operatorname{ord}(g)=b\operatorname{ord}(z)<0$, impossible. Normality therefore makes $z$ Laurent. If $H$ has a second pole, move it to zero while retaining the first. The same reasoning applied to $z^{-1}$ makes $z$ a unit. It is then a scalar monomial, and $g$ is a Laurent polynomial in this monomial. Its support would lie on a line, contrary to $\dim\Delta\ge2$.

Otherwise $H$ is a polynomial. For any nonzero integral linear functional $v$ on the lattice, write $\nu_v$ for the minimum weight of the terms of a Laurent polynomial. This is a valuation because the product of initial forms is nonzero. Zero is interior, so
\[
 0>\nu_v(g)=\nu_v(H(z)),\qquad
 \nu_v(z)<0,\qquad \nu_v(g)=q\nu_v(z).
\]
The leading power is the unique term of smallest weight in $H(z)$. Taking $v$ to be an inward primitive facet normal gives $\nu_v(g)=-1$, hence $q=1$. A separably generated field extension with relatively algebraically closed base is regular. Here one can also see linear disjointness by intersecting $L_0$ with every finite Galois extension of $D(g)$ inside an algebraic closure of $L_0$. Thus geometric base change preserves integrality. Replacing $g$ by $T^{-1}$ yields the desired generic cut. Its toric hypersurface has no boundary component since each face polynomial is nonzero, and has no embedded components since it is Cartier in the smooth toric ambient space of Section~\ref{sec:dual}.

\emph{The total volume.}
Resolve the graph of $T=1/g$ keeping the smooth graph on the torus unchanged. For the relative residue, $d_x f_T=-T\,dg$ and on the graph
\[
           dT/T=-dg/g=-T\,dg .
\]
The identity $\Omega=d_x f_T\wedge\eta$ along the cut, in the determinant of the conormal sequence, gives $\eta\wedge dT/T=\pm\Omega$ in the total function field.

At a prime divisor over the nonzero line let $z_0$ be a uniformizer and $\nu$ its valuation. Then $\nu(g)=0$. If all coordinates have valuation zero their logarithmic differentials are regular. Otherwise the Euclidean algorithm gives a unimodular monomial change taking the vector of valuations to $(b,0,\ldots,0)$ with $b>0$. This changes $\Omega$ only by sign. In the new coordinates write $x_1=z_0^b u_1$, $x_i=u_i$ for $i>1$, with $u_i$ units. The only possible pole is simple and
\[
 \operatorname{Res}_{z_0=0}\Omega
        =\pm b\, d\log\bar u_2\wedge\cdots\wedge d\log\bar u_{d+1}.
\]
For the wedge to be nonzero the $d$ residues must be algebraically independent over $D$. Indeed in characteristic zero the dimension of the space of differentials of the field they generate is its transcendence degree. Write
\[
                 g=\sum_{i\ge m}x_1^i g_i(x_2,\ldots,x_{d+1}),
                     \qquad g_m\ne0 .
\]
Interiority gives $m<0$. Algebraic independence gives $g_m(\bar u_2,\ldots,\bar u_{d+1})\ne0$ and hence $\nu(g)=bm<0$. This contradiction eliminates the pole. Regularity at every divisor suffices for a rational section of a line bundle on a smooth space.

\emph{The dimension of the volume line.}
On the smooth generic fibre the determinant sequence for the smooth morphism permits division by the pullback of the generator $dT/T$. Denote the toric ambient variety by $P$ and its hypersurface by $Z$. For a resolution $\pi$ the trace on top forms injects $H^0(\omega_{\widetilde Z})$ into $H^0(\omega_Z)$, since it is the identity on a dense isomorphism locus. By adjunction,
\[
 0\to\omega_P\to\omega_P(Z)\to\omega_Z\to0,\quad
 H^0(\omega_P)=H^1(\omega_P)=0,\quad
 h^0(\omega_P(Z))=\#(\Delta^\circ\cap M_\Delta)=1 .
\]
The vanishings follow by Serre duality from the higher cohomology of $\mathcal O_P$ since $\dim P\ge2$. The last count is the toric section calculation in Lemma~\ref{lem:dual-low}. The residue on the smooth torus cut is nonzero. Pullback and trace through a resolution of the graph of any birational identification carry the same rational form to each smooth projective model.
\end{proof}

Call a characteristic-zero value \emph{good} if the torus cut is smooth and geometrically integral and the residue generates the top forms on a smooth projective resolution. These conditions hold on a nonempty open by the lemma, spreading out the resolution and using generic smoothness, geometric integrality and cohomology and base change. Additional finite exclusions to spread out a correspondence will always be stated or understood on that open.

\subsection{Two slopes before the canonical point is known}
At a good $s$ let an integral cycle over a finite extension $L/K$ with valuation ring $O$ have multiplier $r_s\ne0$ on volumes. Here integral refers to the coefficients, which may have either sign. Resolve its components. Those not dominant over either factor may be discarded when computing both actions on volumes. The pullback along a nondominant map is zero in top degree, and a pushforward supported on a proper subset of a smooth integral target is zero on top forms. Each remaining component maps birationally to its image in the product with the cut over a dense open of the cut. Pass to a finite splitting field and take the indicated integral sum $J$ of Proposition~\ref{prop:transport}. By the coherent normalizations in Theorem~\ref{thm:dual} and \eqref{eq:trace-volume},
\begin{equation}\label{eq:twopairs}
       \langle w_s,J\zeta_0\rangle=r_s,\qquad
       \langle w_s,J\zeta_1\rangle=0 .
\end{equation}
Use the convention on the order of factors in the trace throughout, fixing the residue by duality.

\begin{lemma}\label{lem:slopes}
For such an $s$ the middle cohomology of $X_0$ has slope zero. If $s\ne\xi$, it also has slope one. These assertions require no hypothesis on the period or deformation group of $X_0$.
\end{lemma}
\begin{proof}
By Theorems~\ref{thm:dual} and~\ref{thm:cartier} the characteristic polynomial of $M$ reduces to $X(X-h_D)$. Its roots $\alpha,\beta$ belong to $W$ by Hensel's lemma, with valuations $0,1$ respectively. Put
\[
 c_s=\frac{M_{01}}{M_{00}-\beta},\qquad
 v=\zeta_1-c_s\zeta_0,\qquad
 u=\zeta_0+\frac{M_{10}}{\alpha-M_{11}}\zeta_1 .
\]
Both denominators are units. For clarity set $A=M_{00}$, $B=M_{01}$, $D=M_{10}$ and $E=M_{11}$. Then
\[
 (A-\beta)c_s=B,\qquad (E-\beta)-Dc_s
   =\frac{\det(M-\beta I_2)}{A-\beta}=0 .
\]
For $q=D/(\alpha-E)$ we likewise have $D+Eq=\alpha q$ and
$A+Bq-\alpha=-\det(M-\alpha I_2)/(\alpha-E)=0$. The corresponding columns are right eigenvectors of $M$ with eigenvalues $\beta,\alpha$. In rigid cohomology, $(\Phi_Z-\beta)v$ and $(\Phi_Z-\alpha)u$ are ambient Chern combinations by Corollary~\ref{cor:dual-rigid}. These vanish unless $d=2$, and Frobenius acts by $p$ on them. Hence
\[
 (\Phi_Z-p)(\Phi_Z-\beta)v=0,\qquad
 u_0=u-\frac{(\Phi_Z-\alpha)u}{p-\alpha},\qquad
 (\Phi_Z-\alpha)u_0=0 .
\]
This permits a generalized eigenspace when $\beta=p$. The correction in $u_0$ has zero coherent projection because Chern cocycles have positive form degree. It follows from \eqref{eq:twopairs} and \eqref{eq:trace-volume} that
\[
          \langle w_s,Ju_0\rangle=r_s,\qquad
          \langle w_s,Jv\rangle=-c_s r_s .
\]
Intertwining for the common iterate preserves slopes, so the first pairing proves the slope-zero assertion. By Corollary~\ref{cor:distance} and Lemma~\ref{lem:contraction}, $c_s$ is nonzero for $s\ne\xi$, proving the second. Scalar extension does not change the set of slopes.
\end{proof}

\subsection{A criterion using only nearby values}
Use the fixed lattice
\[
 \Lambda_X=H^d_{\rm cris}(X_0/W)/{\rm tors}
       \ \subset\ H^d_{\rm cris}(X_0/W)[1/p]=H_X .
\]
Under crystalline to de Rham comparison it identifies with the free quotient for each lift. We use the entire slope-one subspace, without choosing a complement.

\begin{theorem}\label{thm:near}
Let $s_*$ be a point in the disk whose first Hodge step contains the slope-one subspace of $H_X$. Let $s$ be good, congruent to $s_*$ modulo $p^N$, and admit an integral cycle as in Lemma~\ref{lem:slopes}. Then
\begin{equation}\label{eq:loss}
              v_p(\lambda_1(s,s))\ge N-v_p(r_s).
\end{equation}
If there are such values $s_N$ for unbounded $N$ with $N-v_p(r_{s_N})\to+\infty$, then $s_*=\xi$. This includes a single good comparison at $s_*$ with nonzero multiplier. When $s_*$ represents the marked unit and the classifying map identifies the disk with its image, all conclusions of Theorem~\ref{thm:main} follow.
\end{theorem}
\begin{proof}
Use $v$ from Lemma~\ref{lem:slopes}. Its coefficients are integral. Corollary~\ref{cor:dual-rigid} and the restriction in Section~\ref{sec:trace} give the integral class on the cut. Thus $Jv\in\Lambda_X\otimes_W O$ by Proposition~\ref{prop:transport}. It has slope one or is zero. By the Hodge assumption
$\langle w_{s_*},Jv\rangle=0$ since $\operatorname{Fil}^{d+1}=0$ in degree $2d$.

The comparison of crystalline and de Rham complexes respects cup products. Hence this vanishing takes place in the common rational top cohomology and survives application of the trace for the lift at $s$.

For precision, represent both sections by their classes in the common crystalline lattice. The difference $w_s-w_{s_*}$ lies in $p^N\Lambda_X$. Indeed the two sections of $S$ agree modulo $p^N$ by formal \'etaleness. The same relative form specializes on these identical thickenings. Functorial crystalline comparison on smooth lifts agrees with reduction of the integral complex \cite[Theorem 3.6 and Corollary 3.8]{BdJ}, \cite[Remark 60.24.9]{Stacks}. For the crystalline complex $C$, the coefficient triangle gives an injection $H^d(C)/p^N\hookrightarrow H^d(C\otimes^{\mathbf L}_W W_N)$. Apply this before passing to the torsion-free quotient. In detail, if $\widetilde w_s,\widetilde w_{s_*}$ denote the integral classes, exactness of
\[
 H^d(C)\xrightarrow{p^N}H^d(C)\longrightarrow H^d(C\otimes_W^{\mathbf L}W_N)
\]
puts their difference in $p^NH^d(C)$ before projection to $\Lambda_X$. The congruence follows even in the presence of torsion. Consequently
\[
       -c_s r_s=\langle w_s-w_{s_*},Jv\rangle\in p^N O.
\]
With $v_p(p)=1$ on $L$, $v_p(c_s)=v_p(M_{01})=v_p(\lambda_1(s,s))$, giving \eqref{eq:loss}.

Corollary~\ref{cor:distance} and Lemma~\ref{lem:contraction} identify the left side with $v_p(s-\xi)$. Thus $s_N$ converges to both $s_*$ and $\xi$. In the single-point case take the constant sequence. For finite $h$ lift any coordinate in $W_h$ to $W$. The lift of Frobenius respects congruences and its difference from the identity has valuation exactly $v_p(s-s_*)$. Hence its fixed locus at length $h$ consists precisely of the reduction of $s_*$. The marked unit has the same inverse image because $\iota$ identifies the disk with its image on these rings. The infinite-length assertion follows either directly or by taking all reductions.
\end{proof}

\subsection{A rational alternative on the canonical fibre}
The preceding estimate is useful when one has integral geometric data away from the unit. There is also a test when a comparison with the Laurent quotient is available directly at the unit. This formulation uses the inverse Frobenius convention of \cite[Theorem~1.1]{Fu}.

\begin{proposition}\label{prop:quotient}
Keep the hypotheses of Theorem~\ref{thm:main} except for \eqref{eq:G}. Put $\Psi=p^d\Phi_X^{-1}$ on $H_X$. Suppose that for some $b\ge1$ a $\Psi^b$-stable subspace $V\subset H_X$ contains $w_{s_*}$ and there is a linear map
\[
 q:V\to Q^{(2)}_{s_*}[1/p],\qquad q\Psi^b=\mathscr C_{s_*,s_*}^b q,
 \qquad q(w_{s_*})\in K^\times e_0(s_*).
\]
Then Theorem~\ref{thm:main} holds. The same test works after finite extension of scalars.
\end{proposition}
\begin{proof}
Cup product satisfies $\langle\Phi_X x,\Phi_X y\rangle=p^d\langle x,y\rangle$. Thus $\Psi$ is adjoint to $\Phi_X$. In the generalized eigenspace decompositions over a splitting field, distinct eigenvalues on the two sides pair to zero. Indeed $(\Psi-\lambda)^j$ killing the first vector is adjoint to $(\Phi_X-\lambda)^j$, invertible on the other eigenspace. Perfectness now identifies the slope-one summand for $\Psi$ with the dual of the slope-one summand for $\Phi_X$. Lemma~\ref{lem:unit-hodge} therefore gives
\[
                 \operatorname{pr}_{\Psi,1}(w_{s_*})=0 .
\]
Passing to the $b$th power multiplies every slope by $b$. The projector onto slope $b$ for that power is a polynomial in the power by the coprime factorization of its minimal polynomial, so restriction to $V$ preserves the assertion. Intertwining sends each generalized eigenspace to the matching one or to zero. The two Cartier eigenvalues $\alpha,\beta$ have valuations zero and one as in Lemma~\ref{lem:slopes}. Consequently $e_0$ lies in the $\alpha^b$-line for the iterate. Explicitly,
\[
 0=(C_{s_*}^b)_{01}
   =\frac{\alpha^b-\beta^b}{\alpha-\beta}(C_{s_*})_{01}.
\]
The equality follows by interpolation of $X^b$ at $\alpha,\beta$. The fraction is a unit. Theorem~\ref{thm:isometry} gives $s_*=\xi$ and the last paragraph of Theorem~\ref{thm:near} gives the marked assertion.
\end{proof}

The preceding map starts on the proper side. The bounded comparison of \cite[Theorem~4.1]{Fu} goes in the other direction. Only its component at a single slope matters here.

\begin{proposition}[A bounded comparison into proper cohomology]\label{prop:bounded}
Keep the assumptions of Proposition~\ref{prop:quotient} on the family, without assuming its map $q$. Write $s=s_*$ and let $P_1$ be the projector onto the slope-one part of $\Psi=p^d\Phi_X^{-1}$. Take $L_s=\mathcal I_s$ or $L_s=CY(g)\widehat\otimes_{R,s} W$, with fixed-target Cartier operator $C$. Suppose there are $b\ge1$ and a linear map $\rho:L_s[1/p]\to H_X$ such that
\[
 \rho(L_s)\subset p^{-c}\Lambda_X\quad(c\ge0),\qquad
 \rho C^b=\Psi^b\rho,\qquad
 \rho(e_0)\in K w_s,\qquad P_1\rho\ne0.
\]
Then the conclusions of Theorem~\ref{thm:main} hold.
\end{proposition}
\begin{proof}
Let $L_s^+$ be the last summand in the splitting into $W e_0$, $W e_1$ and the level-two kernel. For actual fractions use Lemma~\ref{lem:specialized-coordinate}. For the completed specialization use the universal direct sum of Section~\ref{sec:setup}, specialized with the coefficient lift fixing $s$. At each finite length tensoring preserves the split sum. The inverse limit preserves a finite direct sum. On the last summand
\[
                  C^{bj}L_s^+\subset p^{2bj}L_s
\]
by the defining divisibilities, first on the image before completion, then by continuity (equivalently by reducing at length $2bj$).

On $P_1H_X$ put $U=p^{-1}\Psi$. Its characteristic polynomial has integral coefficients and unit constant term since all roots are units. Given a lattice $D$ in this space containing $P_1\Lambda_X$, set $D'=\sum_{i=0}^{r-1}U^iD$ where $r=\dim P_1H_X>0$. The characteristic polynomial expresses both $U^r$ and $U^{-1}$ as integral combinations of the indicated powers on $D$. Thus $UD'=D'$. For $z\in L_s^+$ we obtain
\[
 P_1\rho(z)=p^{-bj}U^{-bj}P_1\rho(C^{bj}z)
                      \in p^{bj-c}D'\qquad(j\ge1).
\]
Separatedness makes this vector zero. By the adjoint calculation of Proposition~\ref{prop:quotient}, $P_1\rho(e_0)=0$. Nonvanishing now forces $P_1\rho(e_1)\ne0$. Applying the intertwining identity to $e_0$ and projecting gives
\[
 0=\Psi^b P_1\rho(e_0)
     =(C_s^b)_{01}P_1\rho(e_1).
\]
The interpolation identity in Proposition~\ref{prop:quotient} gives $(C_s)_{01}=0$, which suffices by Theorem~\ref{thm:isometry} and the marked embedding.
\end{proof}

In particular a bounded surjection to a Frobenius summand of $H_X$ suffices if the holomorphic class has the stated image and the summand has crystalline slope $d-1$. The change of slope is $v_p(p^d/\lambda)=d-v_p(\lambda)$. The argument isolates the boundedness step of \cite[Theorem~1.1 and \S3]{Fu} and does not require a splitting of all the slopes in the source.

It is important to check the target of any proposed use of \cite[Theorem~4.1]{Fu}. Its hypotheses (i)--(iv) supply an equivariant smooth projective compactification with relative simple normal crossings boundary, a monomial action of order prime to $p$ preserving the equation and logarithmic volume, a weakly admissible direct summand of invariant proper cohomology restricting isomorphically onto the indicated invariant weight-$d$ part, and a basis represented by residues of logarithmic derivatives. The resulting bounded map can be used here once the target is realized in $H_X$ with the required volume and slope. These hypotheses are stated separately from the comparison of two residual lines in \cite[\S2.4]{Fu}. The next section gives a geometric procedure even when we have no such map on the canonical fibre.

\section{Specialization of a generic correspondence}\label{sec:horizontal}

The generic hypothesis involves both a field of definition and a nonvanishing condition. We give criteria for the former and bound the order of the multiplier in the latter. These two steps explain why one can work away from the canonical fibre.

\subsection{Which fibrewise comparisons give a generic cycle?}
We first settle the quantifier in \eqref{eq:G}. Shrink the characteristic-zero base to a nonempty open $U$ on which the resolution, the two smooth proper families and their volume generators are defined. A point of $D_a(W)$ lying over $U$ will be called comparable if the two fibres admit a cycle as in \eqref{eq:G} over an algebraic closure of $K$. Fix a finitely generated subfield $K_0\subset K$ over which these data, including $T$, descend. Write $U_0$ for the descended integral curve. We can take it geometrically integral since the original smooth connected component has a $K$-point. Enlarge $K_0$ by finitely many elements if necessary.

\begin{theorem}[Tests for the same parameter]\label{thm:models}
The following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Condition \eqref{eq:G} holds.
\item All but finitely many parameters of $D_a(W)$ are comparable.
\item Uncountably many parameters of $D_a(W)$ are comparable.
\item There is a comparable $s$ transcendental over $K_0$.
\item The comparison exists over some extension field of $F$, using the same inclusion of $F$ on both sides.
\end{enumerate}
In (iii) the cycles, coefficients and degrees may all vary.
\end{theorem}

\begin{proof}
Here is the descent step used twice below. Let $E$ be a characteristic-zero field, $X,Z$ smooth proper geometrically integral $d$-folds over $E$ with volume generators, and suppose a comparison exists over an extension $D/E$. A nonzero sum on volumes has a nonzero summand. Resolve that component and denote the two maps by $u:Y\to X_D$, $v:Y\to Z_D$. Both are dominant since a top differential pulls back to zero along a nondominant map and a trace supported on a proper closed set vanishes. After passing to a geometric component if needed, the equality is
\[
 \operatorname{Tr}_{D(Y)/D(Z)}(u^*w/v^*\eta)=r\ne0 .
\]
We may enlarge $D$ here. For the trace formula, on the finite \'etale locus the top form $u^*w$ is $g_Y v^*\eta$ with $g_Y$ regular after shrinking the target. The trace there is the ordinary algebra trace of $g_Y$ times $\eta$, by \cite[Theorem~9.2.14(i)]{NSVerd}. Equality on this dense open determines the resulting section of the dualizing line. The varieties, maps and equations descend to a finitely generated $E$-subalgebra $A\subset D$ by finite presentation \cite[Lemma~32.10.1 and \S32.8]{Stacks}. Localizing $A$ makes the source smooth proper with geometrically integral fibres. On an affine open of $Z_A$ meeting the generic fibre, $v$ is finite free and \'etale after shrinking that open. Its image in $\operatorname{Spec} A$ contains an open neighbourhood of the generic point by smoothness. In a free basis $(b_i)$ write $g_Y b_i=\sum_j m_{ji} b_j$. The identity to be spread is the single equation $\sum_i m_{ii}=r$. After adjoining $r$ to the finite list of generators it holds over the localization at the generic point, hence over some localization of $A$ by clearing denominators. Finite freeness ensures the same multiplication matrix after base change. Invert the finitely many denominators and $r$ in $A$. The trace identity then specializes to the same nonzero identity at a closed point of the base in that neighbourhood. Its residue field is finite over $E$ by Zariski's lemma. Pushing the fundamental cycle along $(u,v)$ gives the required correspondence, with the degree onto its image included. This proves (v) implies (i), and the reverse implication is immediate.

For (i) spread the same data on the normalization of $U$ in the finite extension. The complement of the resulting open in this curve is finite. The finite surjective map to $U$ loses at most the images of these points, and any remaining fibre has a geometric point. The trace identity there proves (ii). The disk is uncountable, whereas the elements algebraic over the countable field $K_0$ form a countable set. This gives (ii) through (iv).

Finally the point in (iv) maps to the generic point of $U_0$. Indeed the value of $T$ at any closed point would be algebraic over $K_0$. Hence evaluation induces an embedding $E=K_0(U_0)\hookrightarrow K$ taking $T$ to $s$. Apply the descent step with this $E$ and $D=\bar K$ to the descended generic fibres. If $E'/E$ is the resulting finite extension, take any field factor of $E'\otimes_E F$ for the original inclusion $E\hookrightarrow F$. The nonzero scalar stays nonzero. Both factors now have the original generic parameter $T$, proving (i).
\end{proof}

For example a correspondence over the fraction field of a completed local ring of the smooth base at a closed characteristic-zero point suffices. The discrete valuation ring injects into its completion, so its fraction field embeds as required in (v). The same test works with the mixed-characteristic completion $\widehat{\mathcal O}_{S,\bar t}\simeq W[[T-\widetilde a]]$ for a lift $\widetilde a$ of $a$. Indeed the local ring of the integral component injects into its completion by the Krull intersection theorem, and inverting nonzero elements embeds $F$ in the fraction field. What is needed over this field is a cycle on the base-changed algebraic varieties. No algebraization of an arbitrary analytic map of opens is implicit. A cycle over just the residue field of the completed ring has no such implication by this argument. The following two criteria explain how much uniformity in an explicit presentation suffices.

\begin{corollary}[Common covers and families of maps]\label{cor:presentations}
Each of the following implies \eqref{eq:G}.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Over an extension of $F$ the two varieties receive dominant generically finite rational maps from a common smooth proper geometrically integral $d$-fold with a one-dimensional space of top forms.
\item There is a finite type scheme $B$ over $U$ parametrizing maps in one direction between the two families. More precisely, a morphism on an open of the source after base change to $B$ is given over $B$. Call a point of $B$ effective if on its geometric fibre the differential has rank $d$ somewhere on that open. Assume either that the effective points lie over infinitely many points of $U$, or that the following holds at a single geometric closed point $u_0$ after extension of constants. For arbitrarily large $h$ there are jets into $B$ from $\operatorname{Spec} D[t]/(t^h)$ over a field $D$ extending the constants, with effective closed point above $u_0$, taking a fixed base uniformizer to $t$.
\end{enumerate}
The jets need not be compatible.
\end{corollary}
\begin{proof}
For (a) write $u,v$ for the maps to the proper family and the resolution, respectively. A rational map from a smooth variety to a proper target is defined at every point of codimension one by the valuative criterion, so the pulled back forms are regular there and hence everywhere. Generic separability makes both forms nonzero. Thus $u^*w=c\,v^*\eta$ for a nonzero constant over the field in question. On a resolution of the maps the equality persists. Taking trace shows
\[
                         v_*u^*w=c\,\deg(v)\eta\ne0 .
\]
Push forward the fundamental cycle and use Theorem~\ref{thm:models}(v).

For (b) the nonvanishing of the relative top exterior differential defines an open set in the domain. Its image $B^\circ$ is open in $B$ since the domain is smooth over $B$. In characteristic zero, full rank at a point of a smooth fibre of dimension $d$ implies dominance on that fibre, by the \'etale criterion applied there. Equal dimensions imply generic finiteness. If $B^\circ$ does not dominate $U$, its image has closure a finite set of points. This excludes the first alternative. In the second alternative work over algebraically closed constants and remove the other points. On an affine neighbourhood where the uniformizer $t_0$ is defined, its pullback vanishes at every point of $B^\circ$. On each member of a finite affine cover this puts it in the nilradical. For a single $M$ we therefore have $t_0^M=0$ on this inverse image. A jet with effective closed point factors through this open since the test scheme has one point. Pullback gives $t^M=0$ modulo $t^h$, impossible for $h>M$. Here if the fields of the jets vary, the same $M$ works after any further scalar extension.

Thus the generic fibre of $B^\circ$ is nonempty. A closed point of that fibre has finite residue extension over the base function field. Use its graph or transpose. Pullback and trace compose to multiplication by the nonzero degree and both volume spaces have dimension one by Lemma~\ref{lem:residue}. Extension of constants is harmless by Theorem~\ref{thm:models}(v).
\end{proof}

These arguments involve jets in a scheme of maps over a characteristic-zero curve. Agreement modulo $p^h$ between two families for one chosen $h$ is different, as Corollary~\ref{cor:finitejets} will illustrate.

\begin{remark}[Why a common cover needs a trace test]
For a source with several top forms the ratio $u^*w/v^*\eta$ may have trace zero. Take two nonisogenous elliptic curves over an algebraically closed field of characteristic zero, for instance the generic curves constructed independently in Proposition~\ref{prop:translate}. Each has a degree-two map to a line by quotienting by inversion. Translate one branch set by a projective linear transformation to make the branch sets disjoint. Their fibre product is smooth since at least one factor is \'etale at every point. It is connected since the two quadratic extensions are distinct by their branch loci and hence linearly disjoint. The projection to the second curve has deck involution acting by inversion on the first. Consequently
\[
 v^*v_*u^*w=u^*w+(-u)^*w=0.
\]
No other cycle acts nontrivially on these differentials either, by the trace and group law argument in Proposition~\ref{prop:translate}. Thus the common source can be smooth and connected and still fail to supply \eqref{eq:G}.
\end{remark}

\subsection{The transpose and the order on the base curve}

Work on the characteristic-zero curve and clear the finitely many rational denominators in \eqref{eq:G} once. This changes the multiplier by a fixed factor. Let $B$ be the normalization in a field of definition, allowing a further extension of constants to work on a geometrically connected component. Resolve the cycle components dominating both factors and spread them, their projections, the resolution of the cut, and the smooth proper family over a common nonempty open of $B$. This is possible by finite presentation and characteristic-zero generic smoothness, after removing finitely many points. We may require the fibres of each resolved component to be geometrically integral by first splitting the geometric generic components. The action on top forms commutes with specialization on this open by trace and base change. Write
\[
                     \Gamma_*w=r\eta,\qquad
                (\Gamma^{\rm t})_*\eta=bw.
\]

\begin{lemma}\label{lem:constant}
The product $rb=C$ is a nonzero constant on the geometric component.
\end{lemma}
\begin{proof}
Descend the curves, smooth proper families, volume sections and maps on the open to a finitely generated field over $\mathbb Q$ and embed it in $\mathbb C$. The maps on Betti cohomology are rational and horizontal. Indeed the pullbacks are morphisms of local systems, integration on the oriented smooth proper fibres identifies the top cohomology with a constant line, and traces are adjoints for the resulting perfect cup pairings. These operations agree with the algebraic operations under algebraic de Rham comparison \cite[Theorem~1, applied on an affine cover]{Groth}. To see local constancy directly, choose a horizontal distribution for each smooth proper submersion by taking the orthogonal complement of its vertical tangent bundle. Lift the radial paths of a small base ball. Properness ensures existence along each compact path and reversing the path gives an inverse. In these differentiable trivializations the fibre maps vary by homotopy. Thus in flat frames their pullback matrices are constant, and taking adjoints with the constant cup matrices preserves this property. For the action on top forms one can check the adjoint identity directly. Away from the branch and exceptional sets of $v$, cover the target by balls with inverse sheets $v_j^{-1}$. The analytic trace of $u^*w$ is $\sum_j(v_j^{-1})^*u^*w$, the finite \'etale trace calculated above. Changing variables and using that complex subvarieties of positive codimension have measure zero gives
\[
 \int_{\widetilde Z}v_*u^*w\wedge\bar\eta
      =\int_Yu^*w\wedge v^*\bar\eta
      =\int_{\mathscr X}w\wedge \overline{u_*v^*\eta}.
\]
All forms integrated on the compact varieties are smooth. The same change of variables against a closed test form gives the cohomological pushforward by Poincar\'e duality. Summing with the rational multiplicities gives
\[
       r\int_{\widetilde Z}\eta\wedge\bar\eta
           =\bar b\int_{\mathscr X} w\wedge\bar w .
\]
For a nonzero local volume $h\,dz_1\wedge\cdots\wedge dz_d$, multiplication of its product with the conjugate by $\mathrm i^{d^2}$ gives $2^d|h|^2$ times the oriented real coordinate volume. Both integrals are therefore nonzero. In particular
\[
 rb=|b|^2\,\frac{\int_{\mathscr X}\mathrm i^{d^2}w\wedge\bar w}
                      {\int_{\widetilde Z}\mathrm i^{d^2}\eta\wedge\bar\eta}>0
\]
at each point where $r\ne0$. Thus $b$ is generically nonzero. The composite endomorphism on the proper family has constant characteristic polynomial by horizontality. If $A_\Gamma$ and $A_{\Gamma^{\rm t}}$ denote the two maps, then
\[
 (A_{\Gamma^{\rm t}} A_\Gamma) w=rb\,w,\qquad
 \det(rb I-A_{\Gamma^{\rm t}} A_\Gamma)=0 .
\]
The value $rb$ is an eigenvalue on the volume line, hence takes values in a finite set and is constant by connectedness. The algebraic identity descends, equivalently by vanishing of its differential in the geometric function field. Rational coefficients are used in the adjoint identity with complex conjugation.
\end{proof}

\begin{proposition}\label{prop:order}
Let $y$ be a geometric point of the normalized curve over $s_*$, including a point excluded from the spread. Put $e_y=\operatorname{ord}_y(T-s_*)$. Then
\[
             \operatorname{ord}_y b\ge1-e_y,\qquad
             \operatorname{ord}_y r\le e_y-1 .
\]
\end{proposition}
\begin{proof}
Take the smooth total model of the pencil in Lemma~\ref{lem:residue}. The proper family pulled back to a neighbourhood of $y$ is smooth over the smooth curve $B$. For each generic component take its closure in the product over $B$ of the pulled back total pencil and the proper family. The product is proper over $B$, and each closure is proper over the family by projection. Resolve the closures by \cite{Hir}. These resolutions have the same generic function fields as the components used for trace. If a parametrizing source maps to its image with degree greater than one, include that factor in the cycle multiplicity. This gives smooth sources of dimension $d+1$ proper over the proper-family factor. The projection to the original total pencil is available even if its base change to $B$ is singular. Pull back its regular total form and take the indicated sum of traces to the smooth total space of the proper family. Proper duality sends regular top forms to regular top forms. On the common smooth open the resulting form is $b w\wedge dT/T$ by the projection formula. It therefore extends regularly over $y$.

In a local coordinate $z$ write $T-s_*=z^{e_y}u(z)$ with $u(0)\ne0$. As $T$ is a unit and the curve has characteristic zero, $dT/T$ has order exactly $e_y-1$, even for $p\mid e_y$. The form $w$ is a relative generator. More explicitly,
\[
 \frac{dT}{T}=\frac{z^{e_y-1}(e_yu(z)+zu'(z))}{s_*+z^{e_y}u(z)}\,dz,\qquad
 0\le\operatorname{ord}_y(b)+e_y-1 .
\]
The numerator in parentheses has nonzero constant term over the coefficient field. Regularity gives the first inequality, and Lemma~\ref{lem:constant} gives the second.
\end{proof}

The estimate allows $r$ to vanish on the branch. The key is that the permitted order is strictly smaller than the order of the parameter difference. We translate this strict inequality to a gain of digits.

\subsection{Approaching the unit on a branch}
The approach takes place in a finite extension of $K$ although the parameter values themselves all belong to $W$.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By Lemma~\ref{lem:unit-hodge} the point $s_*$ has the required Hodge property. Fix a branch $y$ and work over a finite extension of $K$ containing its residue field. With $e'=e_y$, on a sufficiently small analytic disk the function
\[
               z'=z\big(u(z)/u(0)\big)^{1/e'}
\]
is defined by the binomial series about $1$. Indeed the denominator losses in its $j$th coefficient are at most $jv_p(e')+v_p(j!)$, so a smaller disk suffices. The derivative at zero is one. After shrinking, write $z'=z+\sum_{j\ge2}a_jz^j$ on a ball of radius $\rho$ with $\sup_{j\ge2}|a_j|_p\rho^{j-1}<1$. Subtracting the nonlinear terms from a prescribed target is a strict contraction of that ball. Its fixed point gives the inverse, and the linear term preserves valuation. Hence for all sufficiently large integers $N$ we may take
\[
       s_N=s_*+p^N,\qquad z'=(p^N/u(0))^{1/e'},\qquad
                       v_p(z)=N/e'+O(1).
\]
One fixed extension adjoining roots of $p$ and $u(0)$ of order $e'$ suffices here. The image on $S$ is the prescribed section by the local inverse to the \'etale parameter. These distinct values avoid all excluded points for large $N$. Evaluation of a local unit tends to its nonzero value at zero. Consequently
\begin{equation}\label{eq:horizprecision}
 v_p(r_{s_N})=\frac{\operatorname{ord}_y(r)}{e'}N+O(1),\qquad
 N-v_p(r_{s_N})\ge\frac{N}{e'}-O(1)\longrightarrow+\infty .
\end{equation}
Here $e'$ is a ramification index on a curve in characteristic zero. For a coefficient field with uniformizer $\pi_L$ and absolute index $E_L$, we set $v_p(\pi_L)=1/E_L$. An inclusion in $p^N O_L$ still gives valuation at least $N$.

Push the specialized components to the product with the cut. Their actions on the volume line are unchanged since the resolution is birational. A further splitting field and a common Frobenius iterate may be chosen separately at every $N$. Apply Theorem~\ref{thm:near} to the sum with its fixed integer coefficients. This proves all assertions, including when no specialized correspondence at $s_*$ is given.
\end{proof}

\begin{proof}[Geometric assertion of Corollary~\ref{cor:maps}]
A graph and its transpose act by pullback and trace in the two orders. Pullback of a nonzero volume is nonzero by generic separability. Trace after pullback is multiplication by $m$ on a one-dimensional space, as can be checked on a finite \'etale open. Thus both actions are nonzero. A rational map over the geometric generic field uses finitely many coefficients and descends to a finite extension. This proves \eqref{eq:G}. For a map $u$ of degree $m$ and a target volume $\gamma$ the identity is
\[
                 u_*u^*\gamma=\operatorname{Tr}_{K({\rm source})/K({\rm target})}(1)\gamma=m\gamma,
\]
where the function fields are taken over the chosen common field of definition. The numerical estimate follows in Section~\ref{sec:vertical}.
\end{proof}

The only use of the deformation theorem in this limit argument was to furnish a point with a vanishing period. This gives a uniqueness statement for a larger class of lifts.

\begin{corollary}\label{cor:weakperiod}
Keep the Laurent hypotheses, the smooth proper family with a volume generator, and \eqref{eq:G}. Suppose $X_0$ is Bloch--Kato $1$-ordinary. If a parameter $s_0\in D_a(W)$ has projected periods satisfying \eqref{eq:period-bound}, then $s_0=\xi$. There is at most one such parameter.
\end{corollary}
\begin{proof}
Lemma~\ref{lem:unit-hodge} puts the slope-one space in the first Hodge step for $s_0$. Choose a branch above $s_0$ and apply Proposition~\ref{prop:order} there. The proof uses only smoothness of the proper family and the volume generator at the chosen parameter. The construction giving \eqref{eq:horizprecision} supplies good $s_N\to s_0$ with $N-v_p(r_{s_N})\to\infty$. Theorem~\ref{thm:near} gives $s_0=\xi$. Neither existence of such a lift nor a converse at finite length follows from this argument alone.
\end{proof}

The branch estimate suffices for the limit. A sharper question concerns the precise finite loss for a fixed cycle. We now treat it separately so that the dependence on mixed-characteristic singularities is explicit.

\section{A uniform bound for the loss of precision}\label{sec:vertical}

The estimate \eqref{eq:horizprecision} already gives convergence.
We now bound the loss in \eqref{eq:loss} independently of the
distance to the canonical point. The key is to control \emph{both}
multipliers of a correspondence. For a graph their product is the
degree. If each multiplier is integral, the valuation of either one is
bounded by that of the degree. The main difficulty lies on the Laurent
side, where the proper resolution in characteristic zero need have no
smooth integral model. We shall work with valuations of its function
field and the residue form. At the end we apply the bound to a
sequence of comparison maps whose degrees and fields of definition
may both vary.

\subsection{Relative orders of top forms}

Two normalizations intervene. Write $O$ for the ring of integers in
a finite extension $L/K$, with uniformizer $\pi$ and residue field
$\kappa$. Write $e_L=\operatorname{ord}_{\pi}(p)$ for the absolute ramification
index of $L$. On scalars we always use $v_p(p)=1$. In particular
$v_p(c)=\operatorname{ord}_{\pi}(c)/e_L$ for $c\in L^\times$.
For a finitely generated field $D/L$ of transcendence degree $n_D$,
a vertical divisorial valuation is the valuation of a codimension-one
point over the closed point of $\operatorname{Spec}O$ on a normal
integral finite type $O$-model of $D$. Denote its ring, maximal ideal
and residue field by $A_v,\mathfrak m_v,\kappa(v)$. Normalize
$v$ to have value group $\mathbb Z$. A unit of $O$ has value zero,
so the two normalizations satisfy
\[
 v(c)=v(\pi)\operatorname{ord}_{\pi}(c)=v(p)v_p(c)
                   \qquad(c\in L^\times).
\]
In particular $v(\pi)$ is a multiplicity of the vertical divisor
and need not be $e_L$. A valuation has centre $z$ on a model if
its ring dominates the local ring at $z$.

Equivalently, a discrete valuation of rank one extending a positive
multiple of the valuation of $O$ is vertical divisorial precisely when
$\operatorname{trdeg}_\kappa\kappa(v)=n_D$. Indeed at a vertical
codimension-one point the dimension formula
\cite[Lemma~29.53.1]{Stacks} reads
\[
 1=\dim A_v=\dim O+n_D-\operatorname{trdeg}_\kappa\kappa(v).
\]
Here $O$ is universally catenary since it is a complete Noetherian
local ring \cite[Proposition~15.53.3]{Stacks}. For the converse
lift a residue transcendence basis to units $a_1,\ldots,a_{n_D}$ of $A_v$.
For a nonzero polynomial over $L$, divide by $\pi$ to the minimum
order of its nonzero coefficients. The resulting polynomial has nonzero
reduction at the residues of the $a_i$. Its value is a unit of $A_v$.
This proves independence over $L$ and also shows that denominators
outside $(\pi)$ in $O[a_1,\ldots,a_{n_D}]$ are units of $A_v$. Thus $D/L(a_1,\ldots,a_{n_D})$ is finite and
\[
           O[a_1,\ldots,a_{n_D}]_{(\pi)}\ \subseteq\ A_v .
\]
Normalize the polynomial ring in $D$ and localize over $(\pi)$.
Finiteness follows from excellence and the Nagata property
\cite[Lemmas~15.53.2 and~15.53.5]{Stacks}. Every integral element
belongs to $A_v$ by normality of a valuation ring. Further localization
at the centre gives a one-dimensional normal Noetherian local ring,
hence a discrete valuation ring dominated by $A_v$. The two rings have the same fraction field,
so they agree. Indeed an element of negative order in the smaller ring
has inverse in its maximal ideal. Clearing the localization realizes
this ring on a finite type model.

The relative dualizing line $\omega_{A_v/O}$ is a lattice in the
one-dimensional $D$-space $\Omega^{n_D}_{D/L}$. If $\epsilon_v$ generates
this lattice, set
\[
  \operatorname{ord}_{v/O}(a\,\epsilon_v)=v(a),\qquad
  \operatorname{ord}_{v/O}(0)=+\infty .
\]
Here and below canonical modules at such points are obtained by
localizing on a model. To see the lattice explicitly, present $A_v$
locally as a quotient of a localization $P$ of a polynomial algebra
over $O$ by an ideal $I=(F_1,\ldots,F_c)$. Since both local rings are
regular, the kernel is generated by part of a regular system of
parameters \cite[Lemmas~10.106.3--10.106.4]{Stacks}. We take the
$F_i$ to be this regular sequence. With $P$ of relative dimension $n_D+c$,
adjunction gives
\begin{equation}\label{vert:adjunction}
 \omega_{A_v/O}=
 \big(\det(I/I^2)\big)^\vee\otimes_{A_v}
             \big(\Omega^{n_D+c}_{P/O}\otimes_P A_v\big).
\end{equation}
In fact the Koszul resolution computes the factor
$\operatorname{Ext}^c_P(A_v,P)=\big(\det(I/I^2)\big)^\vee$.
The classes $\bar F_i$ denote the conormal generators modulo $I^2$.
For a wedge $\beta$ of $n_D$ regular differentials, choose a lift
$\widetilde\beta$ to $P$. Its image in \eqref{vert:adjunction} is
\[
 (\bar F_1\wedge\cdots\wedge\bar F_c)^\vee\otimes
       (dF_1\wedge\cdots\wedge dF_c\wedge\widetilde\beta)|_{A_v}.
\]
Changing the lift adds terms in $I$ or terms containing a repeated
$dF_i$. A change of generators contributes inverse determinants in the
two factors. Generically this is the determinant of the conormal
sequence. The intrinsic identification follows from local duality
and the complete intersection construction in
\cite[Lemmas~48.29.1--48.29.2]{Stacks}, using an immersion into
projective space on an affine neighbourhood. In particular regular
wedges have nonnegative order even at points where the morphism to
$\operatorname{Spec}O$ fails to be smooth. In the basis of
coordinate differentials the coefficient for a wedge of exact
forms is the Jacobian determinant of its lifted factors together with
the defining equations. This determinant belongs to $A_v$, even
if it vanishes modulo $\mathfrak m_v$.

\begin{lemma}\label{vert:rules}
Let $D'/D$ be finite and let $v'$ extend $v$, with
$v'|_D=\rho v$. Write $\delta_{v'/v}$ for the different exponent.
If $D'$ contains a finite extension $L'/L$, write $O'$ for its ring
of integers, $\pi'$ for a uniformizer and $\delta_{O'/O}$ for the
coefficient different exponent. On pulling back a rational top form
$\alpha$ one has
\begin{align}
 \operatorname{ord}_{v'/O}\alpha
   &=\rho\,\operatorname{ord}_{v/O}\alpha+\delta_{v'/v},
                      \label{vert:pull}\\
 \operatorname{ord}_{v'/O'}\alpha
   &=\operatorname{ord}_{v'/O}\alpha-\delta_{O'/O}\,v'(\pi').
                      \label{vert:base}
\end{align}
If $\beta\in\Omega^{n_D}_{D'/L}$ has nonnegative order over $O$ at
\emph{every} $v'$ above $v$, its trace to $D$ has nonnegative order
at $v$.
\end{lemma}

\begin{proof}
Let $A=A_v$ and let $B$ be its integral closure in $D'$. This is a
finite torsion-free semilocal $A$-algebra, with localizations at its
maximal ideals equal to the rings $A_{v'}$. Indeed $A$ is excellent
as above. Each localization is a discrete valuation ring, and any
extension of $v$ dominates one of these rings and so equals it.
Each extension is vertical divisorial because the residue field
extension is finite \cite[Lemma~15.113.2]{Stacks}. Separability gives
$\Omega^{n_D}_{D'/L}=D'\otimes_D\Omega^{n_D}_{D/L}$, and the trace of a form
takes the field trace of its coefficient. Use finite duality \cite[Lemma~48.11.4]{Stacks} on a model and
localize. The $A$-module $B$ is free, so there are no higher
$\operatorname{Ext}$ terms. By the trace description of the
complementary module \cite[Lemmas~49.8.2--49.8.3]{Stacks} we get
\[
 \begin{aligned}
 \omega_{B/O}&=\operatorname{Hom}_A(B,A\epsilon_v)=B^\vee\epsilon_v,\\
 B^\vee&=\{x\in D'\mid \operatorname{Tr}_{D'/D}(xB)\subset A\},\\
 (B^\vee)_{\mathfrak m_{v'}\cap B}
     &=\mathfrak m_{v'}^{-\delta_{v'/v}} .
 \end{aligned}
\]
The embedding of the first line into rational top differentials
uses $x\mapsto(z\mapsto\operatorname{Tr}_{D'/D}(xz))$.
To check it generically, extend scalars to split the finite separable
algebra. Its dual is then a product of the duals of the summands.
The counit evaluates the functional at $(1,\ldots,1)$, giving the
sum of the coefficients, exactly the field trace after descent.
This also verifies compatibility with pullback of differentials.
The last equality defines the exponent. It is nonnegative since
$B\subseteq B^\vee$ by integrality of trace. Writing
$\alpha=a\epsilon_v$ gives order $v'(a)+\delta_{v'/v}$, proving
\eqref{vert:pull}. For $\beta=x\epsilon_v$ the hypotheses put $x$ in
every indicated localization of $B^\vee$, hence in $B^\vee$ itself.
Indeed $\{z\in B:zx\in B^\vee\}$ then lies in no maximal ideal of $B$.
Evaluation at $1\in B$ gives $\operatorname{Tr}_{D'/D}(x)\in A$.
This last step explains the quantifier over the extensions of $v$.

For \eqref{vert:base} the coefficient lattice is computed by the
same argument,
\[
 \omega_{O'/O}=\operatorname{Hom}_O(O',O)
   =\{x\in L':\operatorname{Tr}_{L'/L}(xO')\subset O\}
   =(\pi')^{-\delta_{O'/O}} O'.
\]
The valuation ring $A_{v'}$ contains $O'$ by integrality. Use
transitivity of duality \cite[Lemma~48.16.3]{Stacks} on finite type
models and the fact that $\omega_{O'/O}$ is invertible. In the common
generic space of differentials over $L$ and over $L'$ this gives
\[
 \omega_{A_{v'}/O}
  =\omega_{A_{v'}/O'}\otimes_{O'}\omega_{O'/O}
  =(\pi')^{-\delta_{O'/O}}\omega_{A_{v'}/O'} .
\]
A generator over $O'$ therefore has order $\delta_{O'/O}v'(\pi')$
over $O$. Subtracting this order gives the second formula.
\end{proof}

The different in \eqref{vert:pull} preserves nonnegativity of orders
under pullback. The opposite sign in \eqref{vert:base} will let us
strengthen a discrepancy estimate by changing the coefficient ring.

\subsection{From Frobenius splitting to an order bound}

Let $\mathcal B$ be a flat hypersurface in a smooth $O$-scheme of
finite type with geometrically integral, geometrically normal generic
fibre. Write $D$ for its function field. Assume that the special
fibre is locally Frobenius split. Thus
on its local rings $A$ the map $A\to F_*A$, $a\mapsto a^p$, has an
$A$-linear retraction, where $F$ is absolute Frobenius and scalars on
$F_*A$ act by $p$th powers. Let $\alpha$ generate the relative
dualizing sheaf on an open of $\mathcal B$.

\begin{proposition}\label{vert:lc}
For each vertical divisorial valuation $v$ of the function field of
$\mathcal B$ centred in this open one has
\[
                   \operatorname{ord}_{v/O}\alpha\ge v(\pi)-1.
\]
\end{proposition}

\begin{proof}
\emph{The local singularities.}
Flatness gives an injection into the generic fibre on affine rings.
Every nonempty affine open meets the generic fibre by this
injection. Since that fibre is integral, the total space is integral,
and it is Cohen--Macaulay as a hypersurface in a regular scheme. The special fibre is
reduced, since its Frobenius is injective. At a generic point of a
special component the quotient by $\pi$ is thus a field, so the
one-dimensional local ring there has maximal ideal generated by $\pi$.
Normality on the generic fibre supplies the remaining codimension-one
points. We have thus verified regularity in codimension one and the depth
condition $(S_2)$. Serre's criterion \cite[Lemma~10.157.4]{Stacks}
gives normality of $\mathcal B$. This
argument works over any finite totally ramified extension of $O$,
since reduction modulo its own uniformizer gives the same special
fibre and the generic hypotheses persist.

Let $(R,\mathfrak m)$ be a local ring at a point of this special
fibre and put $A=R/\pi R$, $\mathfrak n=\mathfrak m A$. To check the
mixed-characteristic input, take the perfection
$A^{\rm perf}=\varinjlim_j F^j_*A$, where the transition maps
send $a$ to $a^p$. This perfect ring of characteristic $p$ is
perfectoid \cite[Remark~4.3]{PerfectoidPure}. For a splitting
$\sigma:F_*A\to A$, the composite
\[
 F^j_*A \xrightarrow{F^{j-1}_*\sigma} F^{j-1}_* A
       \longrightarrow\cdots\longrightarrow F_*A
       \xrightarrow{\sigma}A
\]
retracts $a\mapsto a^{p^j}$. Each map on local cohomology induced
by $A\to F^j_* A$ is therefore split injective. A \v Cech complex
on generators of $\mathfrak n$ commutes with filtered colimits
because localization does, and filtered colimits of modules are
exact. A class sent to zero in the colimit would die at a finite
stage. Thus for every $i$ we have an injection
\[
 H^i_{\mathfrak n}(A)\ \lhook\joinrel\longrightarrow\
 \varinjlim_j H^i_{\mathfrak n}(F^j_*A)
       =H^i_{\mathfrak n}(A^{\rm perf}).
\]
This proves perfectoid injectivity in the sense of Bhatt, Ma,
Patakfalvi, Schwede, Tucker, Waldron and Witaszek
\cite[Definition~4.1(c)]{PerfectoidPure}. The ring $R$ is a
Noetherian local complete intersection of residue characteristic $p$,
and $\pi\in\mathfrak m$ is a nonzerodivisor by flatness. Thus
\cite[Theorem~6.6]{PerfectoidPure} gives perfectoid injectivity of
$R$. Importantly the nonzerodivisor used in this step is the
uniformizer, even when $p$ is a unit times a higher power of $\pi$.
The localizations of $R$ are complete intersections and $p$ lies
in the Jacobson radical of $R$. By
\cite[Definition~4.1(a) and Corollary~4.26]{PerfectoidPure}, $R$ is
perfectoid pure, meaning that it admits a map $R\to B$ to a
perfectoid algebra for which $M\to M\otimes_R B$ is injective for
every $R$-module $M$. The normal hypersurface ring is Gorenstein,
so its canonical divisor is Cartier and its index is one, prime to
$p$. It follows from \cite[Corollary~5.11]{PerfectoidPure} that
$R$ is log canonical. We spell out the discrepancy consequence
that is needed.

\emph{The initial discrepancy bound.}
On a normal proper birational model $\mu:Y\to\mathcal B$ carrying
a divisor $E$ for $v$, the order of the chosen generator is
\[
 \operatorname{ord}_{v/O}\alpha
    =\operatorname{coeff}_E(K_{Y/O}-\mu^*K_{\mathcal B/O})\ge-1.
\]
Indeed we use $\alpha$ to define both canonical divisors near the
centre. It trivializes the lower line there, and the canonical line
of the regular base is trivial, so relative and absolute discrepancies
agree. A divisor already on $\mathcal B$ has coefficient zero.
The inequality may be checked on $\operatorname{Spec}R$, where
$R$ is taken at the centre of $v$, since localization retains the
generic point of $E$ and its relative dualizing lattice.
To see that such models suffice, take a normal affine model realizing $v$
and embed it in a projective closure over $O$. Normalize the closure
of the generic graph in the product of that closure with $\mathcal B$.
The map to $\mathcal B$ is proper and birational. The map from the
affine model to $\mathcal B$ is defined near the divisorial point
because it is defined on its local ring. In fact we can work in an
affine neighbourhood of the centre, express finitely many generators
in that valuation ring, and clear the denominators away from the
divisor. On the resulting normal open the graph projection is an
isomorphism and normalization leaves it unchanged. This realizes
$v$ on the asserted proper birational model.

\emph{Improvement by a tame extension.}
Put $h=v(\pi)$ and choose a prime $q>h$ distinct from $p$. Adjoin
$\tau$ with $\tau^q=\pi$ and set $O'=O[\tau]$. If $\varrho$ generates
$\mathfrak m_v$, take integers $a_0,b_0$ with $a_0h+b_0q=1$. Then
\[
 \varpi=\tau^{a_0}\varrho^{b_0},\qquad
 \varpi^q=\pi^{a_0}\varrho^{qb_0},\qquad
 v(\varpi^q)=1 .
\]
Thus $X^q-\pi^{a_0}\varrho^{qb_0}$ is Eisenstein over $A_v$, even
when a displayed exponent is negative. It gives the whole degree-$q$
extension since $\varpi$ lies in $D(\tau)$ and $[D(\tau):D]\le q$.
In $A_v[\varpi]$ the ideal $(\varpi^q)$ equals $(\varrho)$, and
reduction modulo $\varpi$ gives $\kappa(v)$. The ring is integral
over $A_v$, so all maximal ideals contract to $(\varrho)$ and
contain $\varpi$. This one-dimensional Noetherian local domain
with principal maximal ideal is a discrete valuation ring, hence the
whole integral closure of $A_v$ in $D(\tau)$. Its valuation $v'$
satisfies
$v'|_D=qv$ and $v'(\tau)=h$. The monogenic different formula
\cite[Example~49.12.5]{Stacks} gives
\[
  \delta_{v'/v}=v'(q\varpi^{q-1})=q-1,\qquad
  \delta_{O'/O}=\operatorname{ord}_\tau(q\tau^{q-1})=q-1 .
\]
Here $q$ is invertible in both local rings. The same calculation
would fail to give these exponents for an arbitrary wild extension.
The centre lifts to $\mathcal B_{O'}$ by the maps from $O'$ and the
original local ring to $A_{v'}$. Hypersurface adjunction commutes
with flat base change, so $\alpha$ remains a relative generator.
Apply the initial discrepancy bound over $O'$ and then
\eqref{vert:pull}--\eqref{vert:base} to obtain
\[
 -1\ \le\ \operatorname{ord}_{v'/O'}\alpha
       =q\operatorname{ord}_{v/O}\alpha+(q-1)-(q-1)h .
\]
Consequently $q\operatorname{ord}_{v/O}\alpha\ge (q-1)h-q$ or,
equivalently, $\operatorname{ord}_{v/O}\alpha\ge h-1-h/q$.
Since $0<h/q<1$ and the order is integral, this gives $h-1$.
\end{proof}

The choice of the tame degree is local to a single valuation. The
bound itself contains no auxiliary degree. We next construct
hypersurfaces to which this bound applies even for valuations escaping
the original torus.

\subsection{Divisors centred over toric boundary strata}

Take a Laurent polynomial $f=\sum_m a_m x^m$ over $O$ with Newton
polytope $\Delta$ as in Section~\ref{sec:setup}. We use reflexivity,
the condition that the only lattice points are the vertices and zero,
and the following requirements on coefficients and on the cut.
All vertex coefficients are units, the generic torus cut is
geometrically integral and geometrically normal, and
\[
                         H_f=\operatorname{CT}(\bar f^{p-1})\ne0
                            \quad\text{in }\kappa .
\]
Here a bar means reduction modulo $\pi$ and $\operatorname{CT}$
extracts the constant Laurent coefficient. For $f=1-sg$ the coefficient
conditions follow from the vertex and first Dwork hypotheses. Put
$D=\operatorname{Frac}(L[M_\Delta]/(f))$ and write
$\Omega_x=\bigwedge_{j=1}^{d+1}d\log x_j$ in the ordered lattice
basis, with $d\log x_j=dx_j/x_j$. The form of interest is
$\eta=\operatorname{Res}_{f=0}(\Omega_x/f)$.

Use the normal fan of $\Delta$ with the minimum convention. Fix a cone
whose primitive rays are $r_1,\ldots,r_\nu\in
\operatorname{Hom}(M_\Delta,\mathbb Z)$. Reflexivity gives
$\langle m,r_i\rangle\ge-1$ on $\Delta$, with simultaneous equality
on the nonempty dual face. Introduce a copy $u$ of the full torus and
$\nu$ independent affine coordinates $y_i$. On the open where all
$y_i$ are invertible put $x^m=u^m\prod_i y_i^{\langle m,r_i\rangle}$.
The equation
\begin{equation}\label{vert:chartpoly}
 \mathcal P=(y_1\cdots y_\nu)f(x)
       =\sum_m a_m u^m\prod_{i=1}^{\nu}y_i^{1+\langle m,r_i\rangle}
\end{equation}
is regular on the entire product. The zero cone gives $\nu=0$ and
$\mathcal P=f$. Keeping the full torus avoids any need to choose
coordinates from a possibly singular cone.

\begin{lemma}\label{vert:chart}
The hypersurface $\mathcal P=0$ satisfies the hypotheses of
Proposition~\ref{vert:lc}. Its adjunction generator restricts on
the torus, up to sign, to
\[
                \eta_{\mathcal P}
                  =\eta\wedge\bigwedge_{i=1}^{\nu}d\log y_i .
\]
\end{lemma}
\begin{proof}
\emph{Flatness and the generic fibre.}
The equation is nonzero modulo $\pi$. If $\pi h=\mathcal P h'$
in the ambient ring, reduction forces $\bar h'=0$, and cancellation
then gives $h\in(\mathcal P)$. This proves flatness. On inverting the
$y_i$, the inverse substitution $u^m=x^m\prod_i y_i^{-\langle m,r_i\rangle}$
identifies the cut with the product of the original torus cut and
a torus. Each $y_i$ is relatively prime to $\mathcal P$ because a
vertex of the minimizing face survives. Over an algebraic closure
$\bar L$ of $L$, the ambient Laurent-polynomial ring is factorial.
Consequently $\mathcal P\mid (y_1\cdots y_\nu)^j h$ implies
$\mathcal P\mid h$. The quotient injects into the localization just
described and is integral.

For a subset $I\subseteq\{1,\ldots,\nu\}$, setting $y_i=0$ for
$i\in I$ retains all the terms indexed by the common minimizing face.
Their distinct $u$-exponents prevent cancellation. The ambient stratum in which precisely the coordinates indexed
by $I$ vanish has dimension $d+1+\nu-|I|$. The restriction of
$\mathcal P$ is nonzero there. If it is a nonunit it defines a
hypersurface of pure dimension $d+\nu-|I|$. Thus the intersection
with this stratum is empty or has codimension $|I|$ in the cut.
It therefore suffices for regularity in codimension one to check
a single vanishing $y_i=0$ with all other $y_j$ invertible. After the
substitution $u^m\mapsto u^m\prod_{j\ne i}y_j^{\langle m,r_j\rangle}$,
the boundary equation is the face polynomial, up to a unit. In
particular the substitution is an automorphism on this stratum,
with inverse obtained by negating the exponents of the $y_j$.

That polynomial is square-free over $\bar L$. Indeed if a nonunit
factor occurred twice, the face would be $2P_1+P_2$ for lattice
polytopes $P_1,P_2$, $\dim P_1>0$. This uses additivity of Newton
polytopes under multiplication, obtained by multiplying nonzero
initial forms for each weight. Fix an edge $J$ of $P_1$ and choose a
general weight in the relative interior of its normal cone. The weights
exposing a face of $P_2$ of dimension at least two lie in a finite
union of cones of codimension at least two. The same choice avoids
the normal cones of nonparallel edges of $P_2$, since their spanning
hyperplanes differ from the hyperplane perpendicular to $J$.
The resulting edge of $2P_1+P_2$ has lattice length at least two.
It is an edge of $\Delta$ and would contain a nonvertex boundary
lattice point, a contradiction. At a generic point of this reduced
boundary the quotient by $y_i$ is a field, so $y_i$ generates the
maximal ideal. This proves regularity in codimension one, and the
hypersurface is Cohen--Macaulay. Serre's criterion gives geometric
normality.

\emph{The special fibre.}
In the special ambient ring
$A=\kappa[M_\Delta][y_1,\ldots,y_\nu]$, let $\mathbf 1$ be the vector
of $\nu$ ones. For $m\in M_\Delta$, $a\in\mathbb Z_{\ge0}^{\nu}$ and
$c\in\kappa$ define the additive extraction $E:F_*A\to A$ by
\[
 E(cu^m y^a)=
 \begin{cases}
 c^{1/p}u^{m/p}y^{(a-(p-1)\mathbf 1)/p},
     &m\in pM_\Delta,\quad a\equiv-\mathbf 1\pmod p,\\
 0,&\text{otherwise}.
 \end{cases}
\]
The retained affine exponents are nonnegative. Perfectness of
$\kappa$ makes the coefficient rule unambiguous, and the formula
gives $E(h^p h')=h E(h')$. In the expansion
\[
 \bar{\mathcal P}^{\,p-1}
  =\sum_{m\in (p-1)\Delta\cap M_\Delta}
    [x^m]\bar f^{p-1}\,u^m
            \prod_i y_i^{p-1+\langle m,r_i\rangle}
\]
the only possible retained weight is zero. Indeed if $m=pm_0$
then $m_0\in(1-1/p)\Delta\subset\Delta^\circ$, forcing $m_0=0$.
The affine exponents at zero are all $p-1$. Hence the map
\[
        \operatorname{spl}(h)=H_f^{-1/p}E(\bar{\mathcal P}^{\,p-1}h)
\]
satisfies $\operatorname{spl}(1)=1$, $\operatorname{spl}(h^p)=h$ and
$\operatorname{spl}(\bar{\mathcal P}h)=H_f^{-1/p}\bar{\mathcal P} E(h)$.
The last identity makes the map well defined on the quotient.
It is linear for the Frobenius-twisted scalar action and retracts
the $p$th power map there. Localization preserves the retraction.
For an element $a$ to be inverted this uses the identification
$(F_*A)_a\simeq F_*(A_a)$ sending $(F_*h)/a^j$ to
$F_*(h/a^{pj})$.

\emph{Normalization of the form.}
Let $\Omega_u$ be the ordered logarithmic volume in the $u$ variables.
The generator from hypersurface adjunction is the residue of
\[
 \frac{\Omega_u\wedge dy_1\wedge\cdots\wedge dy_\nu}{\mathcal P}
  =\frac{\Omega_x}{f}\wedge\bigwedge_i d\log y_i .
\]
Indeed $d\log x^m-d\log u^m=\sum_i\langle m,r_i\rangle d\log y_i$,
and every added term vanishes in the wedge. Taking residues gives
the stated normalization.
\end{proof}

A vertical valuation of $D$ need not have its centre on the affine
torus cut. We now extend it to a valuation on one of these larger
hypersurfaces. The correction to the order of the form will be
computed exactly.

\begin{theorem}\label{vert:order}
For every vertical divisorial valuation $v$ of $D$ one has
\begin{equation}\label{vert:val}
                 \operatorname{ord}_{v/O}\eta\ge v(\pi)-1 .
\end{equation}
In particular the residue has no vertical pole, even when the special
torus cut is singular.
\end{theorem}

\begin{proof}
The assignment $\lambda(m)=v(x^m)$ is an integral cocharacter.
If $\lambda=0$, all $x^m$ are units, so the zero cone in
Lemma~\ref{vert:chart} and Proposition~\ref{vert:lc} suffice. Otherwise
choose a cone containing $\lambda$, possible since $\Delta$ is a
full-dimensional polytope. Clearing denominators in a nonnegative
rational expression in its rays and removing a common factor gives
\[
  \ell\lambda=\sum_{i=1}^{\nu} b_i r_i,\qquad
  \ell>0,\quad b_i\ge0,\quad\gcd(\ell,b_1,\ldots,b_\nu)=1 .
\]
For example, to obtain a rational expression first take a minimal
set of rays expressing $\lambda$ with positive real coefficients.
A linear dependence would allow one to move along the relation
until one coefficient vanished. The rays of the minimal set are
therefore independent and the coefficients solve an integral linear
system of full column rank, so are rational. We set the unused
coefficients to zero. By integral row reduction the primitive
column extends to a matrix
\[
 U=\begin{pmatrix}
      \ell& c_0\\ b_1&c_1\\ \vdots&\vdots\\ b_\nu&c_\nu
    \end{pmatrix}\in\operatorname{GL}_{\nu+1}(\mathbb Z),
             \qquad c_i\in\mathbb Z^\nu .
\]
Take a uniformizer $\varrho$ of $A_v$, Laurent variables
$z=(z_1,\ldots,z_\nu)$ and one affine variable $z_0$. Put
\[
   Q=z_0^\ell z^{c_0}-\varrho,\qquad
   A'=\big(A_v[z_1^{\pm1},\ldots,z_\nu^{\pm1},z_0]/(Q)\big)_{(z_0)},
              \qquad y_i=z_0^{b_i}z^{c_i}.
\]
Over the localization of $A_v[z_1^{\pm1},\ldots,z_\nu^{\pm1}]$ at
$(\varrho)$, $z^{-c_0}Q$ is Eisenstein. More explicitly the monic
relation gives a free module on $1,z_0,\ldots,z_0^{\ell-1}$ over that
localized ring, and irreducibility over its fraction field gives a
domain. Modulo $\varrho$ the relation becomes $z_0^\ell=0$.
The unique maximal ideal is $(z_0)$ since $\varrho=z_0^\ell z^{c_0}$.
Thus $A'$ is a discrete valuation ring with uniformizer $z_0$ and
residue field
$\kappa(v)(z_1,\ldots,z_\nu)$. The inverse integral matrix $U^{-1}$
expresses $z_0,z_j$ as Laurent monomials in $\varrho,y_1,\ldots,y_\nu$.
The fraction field is therefore $D(y_1,\ldots,y_\nu)$, with the $y_i$
algebraically independent by transcendence degree. This is the generic
function field of \eqref{vert:chartpoly}. The residue field criterion
shows that the valuation $v'$ of $A'$ is divisorial. It satisfies
\[
 \begin{aligned}
 v'|_D&=\ell v,\qquad v'(y_i)=b_i,\\
 v'(u^m)&=\ell\lambda(m)-\sum_i b_i\langle m,r_i\rangle=0 .
 \end{aligned}
\]
Thus the chart coordinates lie in $A'$ and the torus characters are
units. This exhibits the required centre.

It remains to compare relative canonical generators. Over $A_v$
let $\epsilon$ be the adjunction generator associated with $Q$ and
$dz_0\wedge\bigwedge_j d\log z_j$. Write $c_i\cdot d\log z$ for
$\sum_j(c_i)_j d\log z_j$. Computing in the ambient differential
module over $A_v$ after inverting $z_0$, then restricting the
coefficients modulo $Q$, gives
\[
 \begin{aligned}
 dQ\wedge\bigwedge_i d\log y_i
  &=\varrho(\ell\,d\log z_0+c_0\cdot d\log z)
       \wedge\bigwedge_i(b_i\,d\log z_0+c_i\cdot d\log z)\\
  &=\det(U)\frac{\varrho}{z_0}\,dz_0\wedge\bigwedge_j d\log z_j .
 \end{aligned}
\]
By \eqref{vert:adjunction} the coefficient of $\bigwedge_i d\log y_i$
relative to $\epsilon$ has order $v'(\varrho/z_0)=\ell-1$.
This is a computation with rational forms. In particular it does
not assert that the individual $d\log y_i$ are regular at $z_0=0$.
The determinant is a unit even for $p\mid\ell$. To combine the
lattices, present $A_v$ as in \eqref{vert:adjunction} and lift
$\varrho$ to the ambient local ring. Adjoin the variables $z_j,z_0$
and append the lifted equation $Q$ to the original regular sequence.
Its image is a nonzerodivisor modulo the earlier equations, so
the sequence remains regular. Taking the two determinants in
\eqref{vert:adjunction} first for the old sequence and then for
$Q$ identifies a generator over $O$ with $\epsilon_v\otimes\epsilon$
up to a unit. On the generic fibre the determinant isomorphism is
wedge product, as terms with a factor in $\Omega^1_{D/L}$ disappear
after wedging with $\epsilon_v$. Thus Lemma~\ref{vert:chart} and
Proposition~\ref{vert:lc} give
\[
 \ell\operatorname{ord}_{v/O}\eta+\ell-1
   =\operatorname{ord}_{v'/O}\eta_{\mathcal P}
   \ge v'(\pi)-1=\ell v(\pi)-1 .
\]
Subtract $\ell-1$ and divide by $\ell$ to obtain \eqref{vert:val}.
\end{proof}

The extra variables have contributed exactly the order needed to
cancel the factor introduced by clearing the ray denominators. We can
therefore apply the estimate to the function field without choosing a
regular toric compactification over $O$.

\subsection{The two multipliers}

We return to the marked disk and the pairing estimate. Fix a lift
$s$ for which the characteristic-zero torus cut of $f=1-sg$ is smooth
and geometrically integral and $\eta$ spans the space of regular top
forms on a smooth proper resolution $\widetilde Z_s$. Retain the
polytope, vertex unit and constant term hypotheses above.
Write $\mathcal X=\mathscr X_s$ for the smooth proper lift over $W$
and $w$ for its relative volume generator. Its generic top forms
constitute the line spanned by $w$.

\begin{corollary}\label{cor:degree}
Over any finite extension $L/K$ let $\Gamma$ be a dimension-$d$
cycle with integer coefficients on
$\mathcal X_L\times_L\widetilde Z_{s,L}$. Write
\[
           \Gamma_*w=r\eta,\qquad (\Gamma^{\rm t})_*\eta=bw .
\]
Then $r,b\in O$. If $rb=C\ne0$ one has
\[
               0\le v_p(r),\,v_p(b)\le v_p(C).
\]
For the graph in either orientation of a dominant generically finite
rational map of degree $m$, $C=m$.
\end{corollary}

\begin{proof}
We may enlarge $L$ to split the finitely many geometric components.
The hypotheses on the Laurent cut persist, and integrality descends
because the enlarged ring of integers intersects $L$ in $O$.
By Theorem~\ref{vert:order} the form $\eta$ has nonnegative order at
every vertical divisorial valuation. For $w$ properness gives a centre
on $\mathcal X_O$ for each such valuation of its field. Smoothness
expresses $w$ locally as a regular top differential. Its pullback to
the valuation ring has nonnegative order by \eqref{vert:adjunction}.

Resolve a component of the cycle in characteristic zero
\cite{Hir}, writing its two projections as
$P_1:Y\to\mathcal X_L$ and $P_2:Y\to\widetilde Z_{s,L}$.
If a projection fails to dominate, pullback of top differentials
along it vanishes by rank. Pushforward along that projection also
vanishes, since it is zero at the generic point and the target
canonical sheaf is torsion-free. Otherwise let $D_1,D_2$ be the
two target fields and $D_Y=L(Y)$. Both extensions are finite separable.
On a dense open where each respective trace is finite \'etale the
actions are
\[
 w\longmapsto\operatorname{Tr}_{D_Y/D_2}(P_1^*w),\qquad
 \eta\longmapsto\operatorname{Tr}_{D_Y/D_1}(P_2^*\eta).
\]
For a vertical divisor of $D_2$, each prolongation to $D_Y$ is
divisorial and restricts, after normalization, to a vertical divisor
of $D_1$. For clarity, let $v_Y$ be one such prolongation. The subgroup
$v_Y(D_1^\times)$ contains the positive integer $v_Y(\pi)$, so is
$\rho_1\mathbb Z$ with $\rho_1>0$. Set
$v_{D_1}=\rho_1^{-1}v_Y|_{D_1}$. By
\cite[Lemma~15.113.2]{Stacks} both residue extensions into
$\kappa(v_Y)$ are finite. The residue transcendence degree for
$v_{D_1}$ is thus $d$, which proves divisoriality by the criterion
at the beginning of this section. By \eqref{vert:pull} the order of
$P_1^*w$ at every such prolongation is nonnegative. The trace
assertion of Lemma~\ref{vert:rules} applies. Exchanging the two fields
proves the same assertion for the other action. Integral linear
combinations preserve these lower bounds.

To detect the scalar $b$ take a generic point of the special fibre
of $\mathcal X_O$. Its valuation $v_1$ satisfies $v_1(\pi)=1$ and
$\operatorname{ord}_{v_1/O}w=0$. For $r$ take a generic point of a
component of the special torus cut. This cut is nonempty since the
surviving distinct vertex monomials preclude a Laurent unit. It is
reduced by the splitting for the zero cone in Lemma~\ref{vert:chart}.
Its generic points are smooth over the perfect field $\kappa$ and
flatness gives relative smoothness there
\cite[Lemmas~33.25.8 and~29.35.14]{Stacks}. Its valuation $v_2$ satisfies $v_2(\pi)=1$ and
$\operatorname{ord}_{v_2/O}\eta=0$ by adjunction. We have proved
\[
 0\le\operatorname{ord}_{v_1/O}(bw)=\operatorname{ord}_\pi b,\qquad
 0\le\operatorname{ord}_{v_2/O}(r\eta)=\operatorname{ord}_\pi r .
\]
This gives integrality. For a graph of degree $m$ the operations are
pullback and trace. Their trace-after-pullback composite on the
volume line sends $\alpha$ to
$\operatorname{Tr}(1)\alpha=m\alpha$, so $rb=m$ in either orientation.
Finally $v_p(r)+v_p(b)=v_p(C)$ for a nonzero product.
\end{proof}

The last identity bounds the loss even when the degree vanishes in
the residue field. In particular no division by the degree inside an
integral cohomology lattice is required.

\begin{proof}[Precision assertion of Corollary~\ref{cor:maps}]
Use the graph with coefficient one on every good nearby fibre where
the degree is $m$. For $s\equiv s_*\bmod p^N$, \eqref{eq:loss} and
Corollary~\ref{cor:degree} give
\[
 v_p(\lambda_1(s,s))\ge N-v_p(r_s)\ge N-v_p(m).
\]
Writing $m=p^j m_0$ with $p\nmid m_0$, the lower bound is $N-j$,
positive for $N>j$ and tending to infinity with $N$.
\end{proof}

The same control holds for a fixed correspondence even if the
specialization at the canonical parameter is unavailable.

\begin{corollary}\label{vert:branch}
For a cycle as in \eqref{eq:G}, clear its denominators once and take
$C=rb$ for the resulting cycle on a geometric component as in
Lemma~\ref{lem:constant}. On every good specialization on this
component in the marked disk one has
\[
      0\le v_p(r_s),\,v_p(b_s)\le v_p(C),\qquad
      v_p(\lambda_1(s,s))\ge N-v_p(C)
\]
when $s\equiv s_*\bmod p^N$ and $s_*$ satisfies the Hodge condition
of Theorem~\ref{thm:near}. At a branch $y$ above $s_*$ both
multipliers are units of the local ring of the normalized
characteristic-zero curve.
\end{corollary}

\begin{proof}
Corollary~\ref{cor:degree} applies to each specialized cycle.
The product $C$ is constant, so \eqref{eq:loss} gives the second bound.
For the points $s_N$ of \eqref{eq:horizprecision} we now have
\[
  0\le v_p(r_{s_N})
      =\frac{\operatorname{ord}_y(r)}{e_y}N+O(1)\le v_p(C).
\]
Dividing by $N$ and passing to the limit gives
$\operatorname{ord}_y(r)=0$. Since $\operatorname{ord}_y(C)=0$,
also $\operatorname{ord}_y(b)=0$.
\end{proof}

Being a unit on the characteristic-zero curve permits a nonzero
$p$-adic valuation. Nor does extension of the two scalars supply an
extension of the original cycle. The fixed point comparison used
only the weaker order bound of Proposition~\ref{prop:order}.
The uniform estimate describes the additional precision available
when the geometry is given by a fixed cycle.

\subsection{A degree obstruction for a sequence of independent comparisons}

We may now let the comparison vary with the parameter. This addresses
a different quantifier from Theorem~\ref{thm:models}. A countable set
of fibres might miss every point transcendental over a given field
of definition. The following test uses proximity to the marked unit
and a bound on degrees in place of genericity.

\begin{corollary}\label{vert:varying}
Keep the Laurent hypotheses and let $s_*$ satisfy the Hodge condition
of Theorem~\ref{thm:near}. Suppose that for a positive integer $N$ a
good parameter $s_N\in D_a(W)$ satisfies $s_N\equiv s_*\bmod p^N$.
On this fibre let an integral cycle as in Corollary~\ref{cor:degree}
have multipliers $r_N,b_N$ with $r_N\ne0$. Put $C_N=r_Nb_N$. Then
$C_N\ne0$ and
\[
 v_p(s_*-\xi)\ge N-v_p(r_N)\ge N-v_p(C_N).
\]
In particular a dominant generically finite map of degree $m_N$
in either direction gives $v_p(s_*-\xi)\ge N-v_p(m_N)$.
Thus $s_*=\xi$ if the numbers $N-v_p(C_N)$ are unbounded above
along a sequence of such comparisons. For graphs it suffices that
$m_N=o(p^N)$ as $N$ tends to infinity along the sequence.

Conversely, if $\ell_*=v_p(s_*-\xi)<\infty$, every such graph
at precision $N>\ell_*$ satisfies
\[
                         p^{N-\ell_*}\mid m_N .
\]
The fields, maps and cycles may be chosen separately at each $N$.
\end{corollary}

\begin{proof}
Apply the single-fibre adjunction calculation in the proof of
Lemma~\ref{lem:constant}. Indeed the two varieties, forms, resolved
components and projections descend simultaneously to a finitely
generated field of characteristic zero. After embedding that field
in $\mathbb C$, the complex conjugate of $b_N$ is $r_N$ times
a ratio of nonzero volume integrals. Thus $b_N\ne0$. This uses no
variation of the cycle in a family.

By Corollary~\ref{cor:degree}, $0\le v_p(r_N)\le v_p(C_N)$.
Theorems~\ref{thm:isometry} and~\ref{thm:near} give
\[
 \begin{aligned}
 v_p(s_N-\xi)
 &=v_p(L_D(s_N)-L_D(\xi))
   =v_p(\lambda_1(s_N,s_N))\ge N-v_p(r_N),\\
 v_p(s_*-\xi)
 &\ge\min\{v_p(s_*-s_N),v_p(s_N-\xi)\}
    \ge N-v_p(r_N).
 \end{aligned}
\]
For a graph $C_N=m_N$, and $p^{v_p(m_N)}\le m_N$ shows that
$N-v_p(m_N)\ge\log_p(p^N/m_N)$. This tends to infinity under
the displayed growth condition. If $\ell_*$ is finite instead, the
same valuation inequality gives $v_p(m_N)\ge N-\ell_*$, proving
divisibility.
\end{proof}

When $s_*$ represents the marked unit, equality with $\xi$ gives
the full conclusion at every Witt length by Theorem~\ref{thm:near}.
For the threefold in the next section a single geometric construction
provides the comparison throughout an open set. The elliptic example
in Section~\ref{sec:simplex-elliptic} illustrates why the control of
degrees matters when no such construction is supplied.

\section{The Hulek--Verrill quotient on the smooth locus}\label{sec:hv}

We prove Corollary~\ref{cor:hvintro} uniformly in the residue class.
There are two independent geometric issues. The action on the volume
determines the correspondence in \eqref{eq:G}. The action on the
deformation space determines whether a prescribed marked lift comes
from the pencil. We compute both actions before using the two Dwork
tests. The calculation at the rational attractor will then require only
one further input, namely the identification of a particular fixed
point.

\subsection{The parameter and the compactification}
In the five-parameter family of Hulek and Verrill
\cite[\S3.2, (10)]{HVorig}, the torus equation on the diagonal is
$(\sum_i y_i)(\sum_i y_i^{-1})=t_{\rm HV}$. Thus Fu's coordinate
is $T=1/t_{\rm HV}$. This conversion applies to both factors of the
comparison.
The order-ten quotient and the elimination of an auxiliary variable
appear in \cite[\S2, (2.1)--(2.2)]{CdOES}. For the toric presentation
we follow \cite[\S\S2.3--2.4]{CdOKM} and
\cite[\S6.1 and Appendix A]{Fu}. Fix $p>5$. Throughout this section
the base $S$ is the open subscheme of the affine $W$-line defined by
\[
             T(1-T)(1-9T)(1-25T)\in\mathcal O^\times .
\]
We keep this coordinate on the cover, on the quotient and in the
Laurent polynomial.

For the rest of this section $\operatorname{CT}$ extracts the
coefficient of the trivial character. We write $M_{\Delta,\mathbb R}$
for the real scalar extension of the character lattice $M_\Delta$.
Take $y_1,\ldots,y_5$ for coordinates up to simultaneous scaling,
$\epsilon_i$ for the standard vectors of $\mathbb Z^5$ and
$M_\Delta=\{u\in\mathbb Z^5:\sum_i u_i=0\}$ for the character lattice.
The Laurent polynomial and its Newton polytope are
\[
 g=\Big(\sum_{i=1}^5y_i\Big)\Big(\sum_{i=1}^5y_i^{-1}\Big)
     =5+\sum_{i\ne j}y_i/y_j,\qquad
 \Delta=\Big\{u\in M_{\Delta,\mathbb R}:\sum_i\max(u_i,0)\le1\Big\}.
\]
Indeed the sum of the standard simplex and its negative
consists of differences of probability vectors. For the reverse
inclusion write $u=u^+-u^-$ with disjoint nonnegative parts of equal
mass $b\le1$ and add $(1-b)\epsilon_1$ to both parts. The inequalities
$\sum_{i\in J}u_i\le1$ for nonempty proper $J$ describe the same
polytope, so its polar is integral and $0$ is interior. Every nonzero
lattice point is a root $\epsilon_i-\epsilon_j$. It is exposed by a
linear functional with unique maximum at $i$ and unique minimum at $j$
on the simplex. The roots generate $M_\Delta$, have coefficient one
and form one orbit under $\mathcal G=S_5$. Thus the lattice index is
one and $p\nmid|\mathcal G|=120$. The group used for descent below has
a different role.

Let $\mathcal I=\{0,\ldots,5\}$ and let $V$ be the permutohedral
variety with cocharacter lattice $\mathbb Z^{\mathcal I}/\mathbb Z\mathbf1$.
A ray is the class of the indicator of $\varnothing\ne J\subsetneq
\mathcal I$, with corresponding divisor $E_J$. Cones are chains of
such subsets. The fan is projective as the normal fan of the
permutohedron, and each maximal chain gives a lattice basis by taking
successive differences. The maps to $\mathbb P^5$ given by homogeneous
torus coordinates $U_i$ and their inverses extend over $V$ since this
fan refines both projective-space fans. Denote the respective
pullbacks of the hyperplane class by $A,B$, in additive notation.
Define $Y$ by the sections with torus equations
\begin{equation}\label{eq:hv}
        P=\sum_{i=0}^5 U_i=0,\qquad
        Q=U_0^{-1}+T\sum_{i=1}^5 U_i^{-1}=0 .
\end{equation}
More precisely, the torus functions in the two frames are $P/U_5$
and $U_5Q$. At the ray $J$ the minima of the corresponding character
pairings are $-\mathbf1_{5\in J}$ and $\mathbf1_{5\in J}-1$.
Consequently $A+B=\sum_J E_J=-K_V$ in these frames. On the first
equation $U_0=-\sum_{i=1}^5 U_i$, and $U_0Q=1-Tg$ with $y_i=U_i$.
Conversely $1-Tg=0$ forces $\sum_{i=1}^5 U_i\ne0$. This identifies the
two open hypersurface presentations over the base.

\begin{lemma}\label{lem:hv-cover}
The intersection $Y$ is smooth and projective of relative dimension
three with geometrically integral fibres. The five-cycle $c$ of the
last five indices and the involution
\[
     \tau[U_0:\cdots:U_5]=[1/U_0:T/U_1:\cdots:T/U_5]
\]
generate a freely acting group $H\simeq C_{10}$. For the quotient
$q:Y\to X=Y/H$ there is a relative volume generator $w$ with
$q^*w=\eta$ on the Laurent open. In particular the multiplier in
\eqref{eq:G} can be taken to be one.
\end{lemma}

\begin{proof}
On a proper orbit, let $J_-$ and $J_+$ be the first and last blocks
of the ordered partition, in increasing order of the weights of $U_i$.
Write $b_0=1$, $b_i=T$ for $i>0$. The two initial forms, after
division by monomials indexed by $i_-\in J_-$ and $i_+\in J_+$, are
\[
  \sum_{i\in J_-} U_i/U_{i_-},\qquad
  \sum_{i\in J_+} b_i U_{i_+}/U_i .
\]
A singleton extreme block gives a unit. Otherwise the differentials
are independent since the ratios other than $1$ form disjoint parts
of a coordinate system on the orbit. Thus any intersection there
has codimension two in that orbit. On the dense torus the two
logarithmic gradients lift to $(U_i)_i$ and $(-b_i/U_i)_i$ on the
scaling torsor. Both annihilate the scaling direction on $Y$.
Dependence would imply $U_i^2=T U_0^2$ for $i>0$. Over an algebraic
closure this gives
\[
  U_i/U_0=\delta_i\sqrt T,\qquad
  1+\sqrt T\sum_{i=1}^5\delta_i=0,\qquad \delta_i\in\{1,-1\}.
\]
The sum is one of $\pm1,\pm3,\pm5$, all excluded by the base.
This proves relative smoothness by the Jacobian criterion. No
component can be contained in the boundary, by the orbit dimensions.

For any geometric fibre over a field $\kappa$ the Koszul resolution is
\[
 0\to\mathcal O_V(K_V)\to\mathcal O_V(-A)\oplus\mathcal O_V(-B)
       \xrightarrow{(P,Q)}\mathcal O_V\to\mathcal O_Y\to0 .
\]
The negative simplex bundles are acyclic and $\mathcal O_V$ has
only the constants in degree zero
\cite[Appendix A, (44)]{Fu}. Serre duality and the two connecting
maps give
\begin{equation}\label{eq:hv-structure}
  H^0(Y,\mathcal O_Y)=\kappa,\quad H^1(Y,\mathcal O_Y)=H^2(Y,\mathcal O_Y)=0,
  \quad H^3(Y,\mathcal O_Y)\simeq H^5(V,K_V)=\kappa .
\end{equation}
This also proves nonemptiness and connectedness. Smooth connected
geometric fibres are integral.

The fan is preserved by permutations and by negation. Translation
by $(b_i)_i$ after inversion therefore extends to $V$ and interchanges
the equations. More explicitly, for the weights $b_i$ above,
\[
 P\big((b_i/U_i)_i\big)=Q(U),\qquad
 Q\big((b_i/U_i)_i\big)=P(U).
\]
The two transformations commute and have orders five
and two. Any nontrivial stabilizer contains $c$ or $\tau$. Negation
cannot fix a nonzero strongly convex cone. In a $c$-stable chain
each subset is fixed by its size, so the only possible rays are
$\{0\}$ and its complement. Both miss $Y$ by the singleton test.
On the torus a fixed point of $c$ has $U_1=\cdots=U_5$ since $U_0$
fixes the projective scale. Substitution gives $25T=1$. Fixedness
under $\tau$ gives the excluded squares above. Thus the action is
free. By \cite[Tag 07S7]{Stacks} the quotient is a scheme and $q$ is
a torsor, hence finite \'etale of degree ten. Smoothness descends
\'etale locally. Properness follows by finite surjective descent,
and the naturally linearized tensor product of all translates of
a relatively ample bundle descends to a relatively ample bundle.

In the chart $U_5=1$ set $\Omega=\bigwedge_{i=1}^4d\log U_i$,
using relative differentials. The form
$(d\log U_0\wedge\Omega)/(PQ)$ has just the two indicated poles
by the calculation of $A+B$. Adjunction gives a generator of
$\omega_Y$ by successive residues. The first is
\[
  \operatorname{Res}_{P=0}\frac{d\log U_0\wedge\Omega}{PQ}
     =\left.\frac{\Omega}{U_0 Q}\right|_{P=0}
     =\frac{\Omega}{1-Tg}.
\]
The second is precisely $\eta$ in this orientation. On the
four-dimensional torus $c$ has determinant $+1$ and $\tau$ acts on
characters by $-1$, also of determinant $+1$. Both preserve $g$.
The volume is therefore invariant and descends to $w$. The generic
Laurent resolution is birational to $Y$ by elimination. On a common
smooth resolution the pulled-back forms agree on a dense open, hence
everywhere. The transpose graph of the induced map to $X$ acts
on $w$ by pullback to $\eta$, while the forward graph sends
$\eta$ to $10w$ by trace.
\end{proof}

In particular the graph is defined over the original function field.
The degree costs $v_p(10)=0$ digits in Corollary~\ref{cor:degree}.
Also \eqref{eq:hv-structure} holds for $X$ with $H^3(X,\mathcal O_X)$
one-dimensional by the descended volume and duality. Write $\pi:X\to S$ for the quotient
family and $X_0$ for its special fibre at the specified
$a\in S(k)$. Over any point of $S$ we use $X,Y,V$ also for
the fibres when the base field has been fixed.
For every vector
bundle $\mathcal E$ on $X$ we will use
\[
 H^j(X,\mathcal E)\xrightarrow[\ \sim\ ]{q^*}
 H^j(Y,q^*\mathcal E)^H,\qquad
 \text{projector onto invariants }=\frac1{10}\sum_{h\in H}h^*.
\]
This follows from finiteness, the projection formula and exactness of
the projector.

\subsection{The tangent line and the five divisor classes}
We work on fibres over $\kappa$, either in characteristic zero or in
characteristic $p$. Write $h^{i,j}=\dim_\kappa H^j(\Omega^i)$, and
$\mathcal T$ for the tangent sheaf. The normal sequence computes
the middle Hodge groups, while the boundary determines degree two.
The latter calculation will allow a Newton polygon comparison in
every degree.

\begin{lemma}\label{lem:hv-hodge}
For every fibre $X$ one has $H^0(X,\mathcal T_X)=0$, and the
Kodaira--Spencer map sends $\theta=T\,d/dT$ to a basis of
$H^1(X,\mathcal T_X)$. The only nonzero Hodge numbers are
\[
 h^{0,0}=h^{3,3}=h^{3,0}=h^{2,1}=h^{1,2}=h^{0,3}=1,\qquad
 h^{1,1}=h^{2,2}=5 .
\]
Five divisors defined over the base give a basis of $H^1(X,\Omega^1_X)$
by their first Chern classes.
\end{lemma}

\begin{proof}
We detail the deformation computation of \cite[Proposition 6.1]{Fu}
to identify its generator. The six coefficients of each equation
are nonzero, the action is free by Lemma~\ref{lem:hv-cover}, and
$10\in\kappa^\times$. Twisting the Koszul resolution by $A$ gives
the terms preceding $\mathcal O_Y(A)$ as
\[
 \mathcal O_V(-B)\longrightarrow\mathcal O_V\oplus
 \mathcal O_V(A-B)\longrightarrow\mathcal O_V(A).
\]
Here $A-B=K_V+2A$ is acyclic by duality since $-2A$ has the
cohomology of $\mathcal O_{\mathbb P^5}(-2)$ by the projection
formula \cite[Appendix A, Proposition A.1]{Fu}. The same argument
with $A,B$ interchanged proves for each $L=A,B$ that
\begin{equation}\label{eq:hv-positive}
 H^0(Y,\mathcal O_Y(L))=\kappa^6/\langle\text{defining section}\rangle,
 \qquad H^{j}(Y,\mathcal O_Y(L))=0\quad(j>0).
\end{equation}
For the $62=2^6-2$ rays the restricted Euler sequence is
\[
 0\to\mathcal O_Y^{57}\to\bigoplus_J\mathcal O_Y(E_J)
       \to\mathcal T_V|_Y\to0 .
\]
Here $57=62-5$ since the divisor classes are the quotient of
the free ray group by the rank-five character lattice, with no
torsion as the rays of a maximal cone form a lattice basis.
For clarity the cohomology calculation underlying \cite[(15)]{Fu}
uses, for $E=E_J$, the complex
\[
 \mathcal O_V(E+K_V)\ \longrightarrow\
 \mathcal O_V(E-A)\oplus\mathcal O_V(E-B)\ \longrightarrow\
 \mathcal O_V(E)
\]
in degrees $-2,-1,0$. By \cite[Proposition~A.1]{Fu} the middle
term has zero cohomology in degrees $0$ through $3$ and the
last has only a copy of $\kappa$ in degree zero. The first
term is acyclic by duality. Indeed the map from the cohomology
of $\mathcal O_V$ to that of $\mathcal O_E$ is an isomorphism
on constants and both sides vanish in positive degrees since
$V,E$ are smooth projective toric varieties. The divisor
sequence then gives $H^*(\mathcal O_V(-E))=0$.
The hypercohomology in degrees zero and one is consequently
$\kappa$ and zero, respectively. With \eqref{eq:hv-structure}
this gives $h^0(\mathcal T_V|_Y)=5$ and $h^1(\mathcal T_V|_Y)=0$.
The five torus vector fields are independent on the dense torus
and therefore account for all sections.

Normalize the zeroth coefficient of each equation to one. Express
a variation of each of the remaining coefficients as a fraction of
that coefficient. The vector field $U_i\partial_{U_i}$ for $i>0$
then contributes $+1$ to the $i$th coordinate of the first equation
and $-1$ to the $i$th coordinate of the second. Thus the normal
sequence reads on cohomology
\[
 0\to H^0(\mathcal T_Y)\to\kappa^5
 \xrightarrow{\,z\mapsto(z,-z)\,}\kappa^5\oplus\kappa^5
 \longrightarrow H^1(\mathcal T_Y)\to0 .
\]
Addition identifies the cokernel with $\kappa^5$. In these coordinates
$c$ permutes the entries and $\tau$ interchanges the two original
summands, inducing the identity on the cokernel
\cite[(16) and its proof]{Fu}. The invariant subspace is
$\kappa\mathbf1$. Under the connecting homomorphism the variation
$T\mapsto T(1+\varepsilon)$, $\varepsilon^2=0$, contributes
$(0,\mathbf1)$, giving the claimed basis on the quotient.
Contraction with $w$ identifies $\mathcal T_X$ with $\Omega_X^2$.
This proves the middle Hodge numbers using Serre duality.

To determine the remaining groups let $D_J=Y\cap E_J$ and let $V_J$
denote the permutohedral variety on $J$. The star of the ray gives
$E_J=V_J\times V_{J^c}$. On this product the two equations restrict to
simplex sections on separate factors \cite[Appendix A, (45)--(46)]{Fu}.
If either factor is a point the corresponding section is a unit.
Otherwise on each factor the divisor sequence of a simplex section
has acyclic negative term by the same projection formula as above.
K\"unneth therefore gives
\[
 H^0(D_J,\mathcal O_{D_J})=\kappa,\qquad
 H^{>0}(D_J,\mathcal O_{D_J})=0\quad(2\le |J|\le4).
\]
The other intersections are empty. Put
$M_V=\{m\in\mathbb Z^{\mathcal I}:\sum m_i=0\}$.
The logarithmic residue sequence for the toric boundary stays exact
on restriction to $Y$ because each boundary equation acts injectively
on $\mathcal O_Y$. Taking cohomology and using
\eqref{eq:hv-structure} gives
\[
 0\to H^0(\Omega_V^1|_Y)\to M_V\otimes\kappa
 \xrightarrow{\rho}\bigoplus_{2\le |J|\le4}\kappa
 \to H^1(\Omega_V^1|_Y)\to0,\qquad
 \rho(m)_J=\sum_{j\in J}m_j .
\]
The pair sums determine $m$ since
$2m_i=(m_i+m_j)+(m_i+m_l)-(m_j+m_l)$ for distinct $i,j,l$.
The conormal sequence has left term
$\mathcal O_Y(-A)\oplus\mathcal O_Y(-B)$, whose groups in degrees
zero through two vanish by \eqref{eq:hv-positive}, adjunction and
duality. Hence the kernel and cokernel displayed above also compute
$H^0(\Omega^1_Y)$ and $H^1(\Omega^1_Y)$.

There are $\binom62+\binom63+\binom64=50$ summands. No indexing
subset is fixed by $c$ or by complementation, the action of $\tau$.
Any nontrivial stabilizer in $H$ would contain the order-two
or the order-five subgroup, and this excludes both. The summands
form five free orbits, while
$(M_V\otimes\kappa)^H=0$ since $\tau$ acts by $-1$. Exact invariants
therefore give $h^{1,0}(X)=0$ and $h^{1,1}(X)=5$. To identify the
classes, lift the residue $1$ at $D_J$ locally by $d\log u_\alpha$
for local equations $u_\alpha$. Their differences are
$d\log(u_\alpha/u_\beta)$, the Chern cocycle up to the common sign
convention. Each orbit sum $\sum_{J\in\mathcal O}D_J$ is an invariant
Cartier divisor and descends along $q$. The orbit sums give the five
basis vectors over the base field. Duality now fills the remaining
Hodge groups.
\end{proof}

The same tangent calculation identifies the two residual generators
of \cite[\S2.4]{Fu}. We give the identification below after checking
integrality of the Hodge filtration, so reduction of the connection
can be taken on the proper family.

\subsection{From the two Dwork tests to ordinary reduction}
Fix $a$ in the indicated open over $k$. The first test can be read
directly on the quotient. We spell out the calculation of
\cite[\S7.2, proof of Theorem 1.3]{Fu} because it applies without
specializing to the attractor.

Under \eqref{eq:hv-structure}, Frobenius on $H^3(\mathcal O_Y)$ is
the composite of pullback into $H^5(V,pK_V)$ and multiplication by
$(PQ)^{p-1}$ into $H^5(V,K_V)$, with $T=a$. Indeed the comparison
from the Koszul complex on $P^p,Q^p$ to that on $P,Q$ is the identity
in degree zero, $\operatorname{diag}(P^{p-1},Q^{p-1})$ in degree
$-1$, and multiplication by $(PQ)^{p-1}$ in degree $-2$.
In the toric \v Cech complex the generator of top canonical
cohomology has weight zero. Pullback multiplies exponents by $p$
and keeps this weight, and only weight zero of the product survives
the trace. The factor of weight zero acts on the weight-zero
cochains by its scalar coefficient. Taking the constant term first
in $U_0$ gives
\begin{align*}
 \operatorname{CT}((PQ)^{p-1})
   &=\sum_{j=0}^{p-1}\binom{p-1}{j}^{\!2}a^j
                    \operatorname{CT}(g^j)\\
   &=\operatorname{CT}((1-ag)^{p-1})=h_D\qquad\text{in }k .
\end{align*}
The second equality uses $\binom{p-1}j=(-1)^j$ in $k$.
Pullback from $X$ identifies its top coherent group with this whole
line. Thus the scalar is the same on the quotient.

\begin{proposition}\label{prop:hv-ordinary}
Assume both Dwork tests are units at $a$. The Hodge cohomology and
de Rham cohomology of any lift in the disk over $W$ are free and
commute with reduction to all $W_h$. The Hodge spectral sequence
degenerates at $E_1$ over all these rings. The special fibre $X_0$
satisfies the hypotheses of \cite[Theorem 8.28]{BT}.
\end{proposition}

\begin{proof}
Fix a lift $s\in W$. For $L^j_i=H^j(X_s,\Omega^i_{X_s/W})$
the coefficient sequence reads
\[
 0\to L^j_i/pL^j_i\to H^j(X_0,\Omega^i_{X_0/k})
         \to L^{j+1}_i[p]\to0 .
\]
The middle dimension equals $\operatorname{rank}_W L^j_i$ by
Lemma~\ref{lem:hv-hodge} and flat base change to $K$. The left
dimension is at least this rank, with equality precisely for
torsion-free $L^j_i$. Replacing $p$ by $p^h$ proves base change.
In characteristic zero the Hodge spectral sequence degenerates by
classical Hodge theory, applied after descending to a finitely
generated field and embedding it in $\mathbb C$. Over $W$ each
$d_1$ vanishes after inverting $p$ and has free target, hence is
zero. Inductively the same holds for each $d_r$. The abutment is an
iterated extension of finite free modules and is free. Its coefficient
sequence gives base change on the abutment. Reduction on the first page
is surjective and commutes with $d_1$, and induction gives degeneration
on every reduction.

By crystalline--de Rham comparison for the smooth lift, the ranks
in degrees $0$ through $6$ are $(1,0,5,4,5,0,1)$. In degree two
the only Hodge piece is $H^1(\Omega^1)$, where the reductions of the
five crystalline divisor classes are the Chern cocycles of
Lemma~\ref{lem:hv-hodge}. They form a basis by Nakayama's lemma.
Write $\Phi$ for crystalline Frobenius on the cohomology of
$X_0$ in the degree under discussion. On each of these classes
$\Phi$ acts by $p$ since absolute Frobenius
pulls a line bundle back to its $p$th power. Duality gives slope two
in degree four.

Choose now a lift $s'\equiv a\bmod p$ distinct from $\xi$, which is
possible by Lemma~\ref{lem:contraction}. The Laurent cut is good by
Lemma~\ref{lem:hv-cover}. Its graph has multiplier one. Consequently
Lemma~\ref{lem:slopes} gives slopes zero and one on the common special
fibre in degree three. In the relation
\[
        \langle\Phi x,\Phi y\rangle=p^3\langle x,y\rangle
\]
the coefficient Frobenius is trivial over $W=\mathbb Z_p$, so each
slope $\nu$ has the same multiplicity as $3-\nu$. Rank four forces
the following complete table, with multiplicities in parentheses.
\[
\begin{array}{c|ccccc}
  \text{degree}&0&2&3&4&6\\ \hline
  \text{slopes}&0&1\ (5)&0,1,2,3&2\ (5)&3
\end{array}
\]
The omitted groups vanish. By Lemma~\ref{lem:hv-hodge} these are the
Hodge slopes in every degree. Proposition~8.9 of \cite{BT} gives
Bloch--Kato $2$-ordinarity, and Remark~8.29 there gives torsion-freeness
of $H^3_{\rm\acute et}(X_{0,\bar k},\mathbb Z_p)$ since
$H^2(X_0,\mathcal O_{X_0})=0$. Explicitly, after extending scalars
to $\bar k$, the Artin--Schreier sequence gives
\[
 H^1(\mathcal O_{X_{0,\bar k}})\longrightarrow
 H^2_{\rm\acute et}(X_{0,\bar k},\mathbb F_p)
 \longrightarrow H^2(\mathcal O_{X_{0,\bar k}}).
\]
Both outer terms vanish. Multiplication by $p$ on integral
\'etale cohomology in degree three thus has zero kernel. Together with smoothness, properness
and the volume this verifies the asserted hypotheses.
\end{proof}

The choice of $s'$ separates the Newton polygon argument from the
period argument. Only the excellent coordinate is needed to make
that choice. We can now invoke the canonical deformation group and
ask where its unit lies.

\subsection{The marked deformation functor and the residue lines}
It remains to prove membership, since an isomorphism of tangent
spaces alone would leave open the question of higher lifts.
Here the smooth source disk and the absence of infinitesimal
automorphisms give an induction at every length.

\begin{proof}[Proof of Corollary~\ref{cor:hvintro}]
Let $R'\twoheadrightarrow R$ be a small extension of local Artin
$W$-algebras with residue field $k$, with kernel $J$ annihilated by
the maximal ideal. Fix a parameter over $R$. Its lifts form a torsor
under $J$, by $s'\mapsto s'(1+u)$ for $u\in J$. On the geometric
side fix the identification of a lift over $R'$ with the given
fibre after reduction. The set of lifts with this identification
is nonempty by the parameter construction. It is a torsor under
$H^1(X_0,\mathcal T_{X_0})\otimes_k J$.

Indeed, two lifts are locally isomorphic on affine opens by formal
smoothness. To see the isomorphism assertion, choose local maps
in both directions lifting the given identifications. Each composite
on rings has the form $1+D$ with $D$ valued in the square-zero
ideal and vanishing on that ideal by linearity over $R'$. It has
inverse $1-D$. Flatness identifies the ideal with
$\mathcal O_{X_0}\otimes_k J$. On overlaps their chosen identifications differ by
$1+D_{\alpha\beta}$, where $D_{\alpha\beta}$ is a derivation with
values in $\mathcal O_{X_0}\otimes_k J$. As $J^2=0$,
\[
 D_{\alpha\beta}+D_{\beta\gamma}=D_{\alpha\gamma},\qquad
 D'_{\alpha\beta}-D_{\alpha\beta}=D_\beta-D_\alpha
\]
for a change of identifications. Conversely such a cocycle changes
the gluing maps to give a lift, and a coboundary gives a compatible
isomorphism. Automorphisms over the identity form
$H^0(X_0,\mathcal T_{X_0})\otimes_k J=0$. By induction a marked
automorphism is therefore trivial at all lengths, so the reduction
identification creates no additional ambiguity. The difference map
between the two torsors is
\[
     J\longrightarrow H^1(X_0,\mathcal T_{X_0})\otimes_k J,
       \qquad u\longmapsto\operatorname{KS}(\theta)\otimes u .
\]
This is the definition of Kodaira--Spencer applied to the
multiplicative change of parameter, and it is bijective by
Lemma~\ref{lem:hv-hodge}. Factoring an Artin quotient into small
extensions proves that the entire marked functor is the disk. For polarized pairs the assertion below is on isomorphism classes, allowing scalar automorphisms of the line bundle.

For a polarization, the kernel of reduction on units is
$1+\mathcal O_{X_0}\otimes_k J\simeq\mathcal O_{X_0}\otimes_k J$.
Thus the obstruction and ambiguity for lifting its line bundle
are in $H^2(\mathcal O_{X_0})\otimes J$ and
$H^1(\mathcal O_{X_0})\otimes J$, both zero. Ampleness is preserved
under nilpotent thickening \cite[Lemmas~37.4.1 and 37.3.2]{Stacks}.
Thus forgetting a polarization induces a bijection on the marked
isomorphism classes in question at each induction step. In particular the marked
Achinger--Zdanowicz lift occurs in the disk, and every marked
length-two lift extends to $W$ by lifting its parameter. The same
argument at each $W_h$ realizes the Brantner--Taelman unit of
Proposition~\ref{prop:hv-ordinary} by a compatible system of
parameters, hence by $s_*\in W$.

For completeness, the residual comparison of \cite[\S2.4]{Fu} uses
the following integral representatives in the family. The first is
$w$ by Lemma~\ref{lem:hv-cover}, with the normalization of
\cite[(17)]{Fu}. For the second, at fixed torus coordinates,
\[
     \theta\!\left(\frac{\Omega}{1-Tg}\right)
         =\frac{Tg\,\Omega}{(1-Tg)^2}.
\]
The compact representative is obtained by applying the
Gauss--Manin connection to the first residue. To see the compatibility,
locally lift $\theta$ to vector fields tangent to the moving smooth
hypersurface. Differentiation in a local defining coordinate commutes
with taking its logarithmic residue for these lifts. Relative to fixed
coordinates the change is a vertical Lie derivative
$\mathcal L_D(\Omega/f_T)=d(\iota_D(\Omega/f_T))$, since the form has
top relative degree. On the compact family the differences of local
lifts $\theta_\alpha$ of $\theta$ represent the Kodaira--Spencer
class. The boundary in the sequence of absolute forms modulo two
base differentials gives, with matching \v Cech conventions,
\[
 [\nabla_\theta w]\bmod\operatorname{Fil}^3
    =[(\theta_\beta-\theta_\alpha)\mathbin{\lrcorner}w]
    =\operatorname{KS}(\theta)\mathbin{\lrcorner}w
          \quad\text{in }H^1(X,\Omega_X^2).
\]
Indeed lifting the relative volume to kill each $\theta_\alpha$
gives these contractions as the coefficients of the base differential
on overlaps, up to the common choice of connecting sign.
The connection and pullback by $q$ are compatible by functoriality of
that sequence.

Here the same base change assertion holds for infinitesimal variations
of the parameter. Indeed the relative Hodge complexes
$R\pi_*\Omega^i_{X/S}$, with $\pi$ as above,
are perfect with derived base change by
\cite[Tag 0FM0, proof]{Stacks}. In a local finite free representative
$P^\bullet$, the ranks $r_j$ of the differentials on fibres satisfy
$r_{j-1}+r_j=\operatorname{rank}P^j-h^{i,j}$. They are therefore
constant by induction and Lemma~\ref{lem:hv-hodge}. The larger minors
vanish because $S$ is reduced, and a unit minor locally splits each
image. The Hodge groups are locally free with arbitrary base change.
As in Proposition~\ref{prop:hv-ordinary}, degeneration on the generic
fibre now implies degeneration over $S$ and after base change.
The filtration has locally free successive quotients. Thus the two
residual generators $\bar e_0,\bar e_1\bmod\bar L$ map to the volume
and its Kodaira--Spencer contraction. Both are bases by
Lemma~\ref{lem:hv-hodge}. The polarization identifies the dual of the
latter line with all of $\operatorname{gr}^1$ by perfect cup product.

The Laurent hypotheses, the graph, ordinarity and membership have
now all been verified. Theorem~\ref{thm:main} gives the assertions.
\end{proof}

This proof determines the canonical coordinate through the fixed point
condition on every eligible disk. Determining whether it equals a
specified rational number requires a further argument.

\subsection{The attractor and the first two digits}
Take $p=13$. Then $-1/7\equiv11\bmod13$, and the three excluded
factors at $-1/7$ are $8/7,16/7,32/7$. To check the tests before
assuming ordinarity, let $R_s$ denote the two-row extraction in
Lemma~\ref{lem:dual-mod} on the numerators $f_s,sg$ modulo $p^2$.
Changing from $1,sg$ to $f_s,sg$ has determinant one, and the
normalized determinant is independent modulo $p$ of the coefficient
lift by \cite[Definition 5.1 and Lemma 7.2]{BV}. The integer
coefficient calculation of Section~\ref{sec:code} gives
\[
 R_{11}\equiv\begin{pmatrix}135&52\\109&0\end{pmatrix},\qquad
 R_{24}\equiv\begin{pmatrix}18&0\\83&117\end{pmatrix}\pmod{169}.
\]
Indeed the first test is $135\equiv5$ and the second is
$-52\cdot109/13\equiv6\bmod13$. Hence $R_s=C_s\bmod169$ on
this disk. Each entry is a Laurent polynomial modulo $169$ in the
unit $s$ by the extraction formula. Its restriction to $11+13j$
is affine in $j$ since $(13j)^2=0\bmod169$. The two displayed
values therefore give
\[
       \lambda_1(11+13j,11+13j)\equiv52(1-j)\pmod{169}.
\]
Consequently $s_*\equiv24\equiv-1/7\bmod169$. This calculation
alone provides two digits.

\begin{corollary}[The rational parameter]\label{cor:attractor}
For $p>5$, $p\ne7$, suppose that both Dwork tests pass at $-1/7$.
Then $s_*=\xi=-1/7$ in $\mathbb Z_p$, and the marked fibre at this
parameter is canonical at every Witt length. In particular this
holds at $p=13$.
\end{corollary}

\begin{proof}
The modular prediction is Dummigan's
\cite[Conjecture~1.1]{DumHV}. We use the splitting of Xiao and Wu
\cite[Theorem 2.1.1, (2.1) and Appendix D]{XW}.
Let $X^{\rm smres}$ denote their small-resolution quotient at
$\varphi=-1/7$, and let $f_4,f_2$ be the level-fourteen newforms
of weights four and two in their theorem. For every prime $\ell$,
writing $\rho_{f_i,\ell}$ for the corresponding Galois representation,
they prove
\[
 H^3_{\rm\acute et}(X^{\rm smres}_{\overline{\mathbb Q}},\mathbb Q_\ell)
       \simeq \rho_{f_4,\ell}\oplus\rho_{f_2,\ell}(-1).
\]
The model comparison in their Appendix D identifies the torus
parameters $\varphi=T$ and the order-ten actions over $\mathbb Q$.
In their auxiliary coordinate $s_{\rm XW}$ one has
$T=\varphi=-1/s_{\rm XW}$, so $s_{\rm XW}=7$ here. Eliminating
$U_0$ in \eqref{eq:hv} gives the same equation
$(\sum y_i)(\sum y_i^{-1})=\varphi^{-1}$. On the five projective
coordinates the common factor $T$ in $\tau$ drops out. Thus both
the cyclic permutation and inversion agree on the common open.
Passing to invariant function fields gives the birational
identification of the quotients. By
\cite[Proposition 6.2]{Fu} their rational degree-three Galois
representations agree after semisimplification. Proposition~6.3 of
\cite{Fu} upgrades the splitting by polarization. This supplies the
modularity input to \cite[Theorem 1.2]{Fu}. Its prime restrictions
and both unit tests are exactly those imposed here, so that
$\sigma_{\rm exc}(-1/7)=-1/7$ in $\mathbb Z_p$. The excluded factors
listed above are units for every such $p$.
Corollary~\ref{cor:hvintro} now gives the assertion.
\end{proof}

The modular input identifies one rational fixed point. The comparison
on the smooth locus uses the graph of the cover and does not require
an identification of integral lattices between the two compact models.

\section{The mirror quartic and its marked disk}\label{sec:quartic}

We now verify both the parameter convention and membership for Fu's second geometry. We work with the resolution of the mirror quotient. Its cover, the original Fermat--Dwork quartic, has a different marked deformation problem.

\subsection{The quotient and the resolution}
Take
\[
 g=x_1+x_2+x_3+(x_1x_2x_3)^{-1},\qquad
 d=2,\quad p>3,\quad a\in k^\times,\quad (4a)^4\ne1
\]
and invert $T(1-(4T)^4)$ on the base. The four vertices sum to zero and any three form a lattice basis. The cones from zero over the facets decompose the tetrahedron into four unimodular simplices. The facets have distance one and the five points of the decomposition are the only lattice points. The support generates the full lattice and the vertex permutation group has order $24$.

Put $S_z=\sum_{i=1}^4z_i$, $P_z=\prod_{i=1}^4 z_i$. The model for \cite[\S8.1]{Fu} in projective three-space is
\begin{equation}\label{eq:quartic}
 Q_T:\quad F_T=P_z-T^4 S_z^4=0 .
\end{equation}
On $S_z\ne0$ set $x_i=z_i/(T S_z)$ for $1\le i\le4$. Then $\prod_i x_i=1$ and $\sum_i x_i=1/T$. Conversely the four $x_i$ give $[x_1:x_2:x_3:x_4]$. This open is exactly the Laurent cut, even though $T^4$ occurs in the projective equation. For the covering presentation write
\[
 \sum_i X_i^4=T^{-1}\prod_i X_i,\qquad z_i=X_i^4,\qquad
 x_i=X_i^4/\prod_j X_j .
\]
Over a geometric torus point set $z_4=X_4=1$. There are $4^3$ choices of the remaining fourth roots before imposing $\prod_i X_i=T S_z$. This product condition selects one of four equally large sets. Thus the map has degree $16$, with group the diagonal fourth roots of product one modulo simultaneous scaling. Both the birational and the covering presentations give \eqref{eq:G}.

For the complex quotient and resolution see Hartmann \cite[Propositions~4.1, 4.2 and 4.4]{Hartmann}. We include integral charts to keep track of the special fibre and its divisor classes.

\begin{lemma}\label{lem:kres}
There is a simultaneous projective resolution $\pi_T:Y_T\to Q_T$ with smooth K3 fibres. Over each of six disjoint sections the exceptional curves form a split chain of three smooth rational curves of self-intersection $-2$.
\end{lemma}
\begin{proof}
On the torus logarithmic differentiation at a singular point gives $x_i=x_4$ for $i\le3$, forcing $(4T)^4=1$. On $S_z=0$ the partial derivatives are the four triple products. The singular points are therefore the six permutations of $[0:0:1:-1]$ up to scaling. Every geometric fibre is integral since a repeated factor or two distinct components would give a singular locus of dimension at least one. The hypersurface is normal by the complete intersection property and regularity in codimension one.

At the displayed point take $z_3=1$, $u=z_1$, $v=z_2z_4$, $z=T S_z$. The Jacobian determinant in $(z_1,z_2,z_4)$ is $-T$ there. In these \'etale coordinates the equation is $uv=z^4$. Blow up the origin section. In the $u$-chart the strict transform has $v/u=u^2(z/u)^4$, and the $v$-chart is symmetric. In the $z$-chart it has $(u/z)(v/z)=z^2$. The exceptional locus consists of two lines meeting at the remaining singular point. Blow up that point section. For $U=u/z$, $V=v/z$ the $U$-chart has $V/U=(z/U)^2$, the $V$-chart is symmetric, and the $z$-chart has $(U/z)(V/z)=1$. The middle curve is the smooth split conic $UV=z^2$ in the projective tangent plane. The two strict transforms meet it transversely at different coordinate points. These equations, obtained by cancelling the common exceptional square, work over the entire base. All six configurations are disjoint.

Adjunction gives trivial relative dualizing bundle on the quartic. In each ambient blowup the centre has codimension three and the hypersurface multiplicity two. The ambient canonical divisor acquires twice the exceptional divisor and the strict transform subtracts twice that divisor. Thus adjunction preserves the canonical generator. On the smooth surface adjunction to the rational curves now gives self-intersection $-2$.

On a geometric fibre let $E$ be a reduced exceptional chain. For a line bundle of nonnegative degree on each component, the node differences on sections map onto the two residue fields by choosing sections along the chain from one end. The normalization sequence then gives vanishing of $H^1$. The degrees of $\mathcal O_E(-E)$ are $(1,0,1)$. Applying this vanishing in
\[
 0\to\mathcal O_E(-jE)\to\mathcal O_{(j+1)E}\to\mathcal O_{jE}\to0
                  \qquad(j\ge1)
\]
gives $H^1(\mathcal O_{jE})=0$ inductively. The ideals of the reduced chain and the scheme-theoretic fibre have cofinal powers because they have the same radical on a Noetherian neighbourhood. Formal functions \cite[Theorem~30.20.5]{Stacks} and faithfulness of completion on finite modules now give $R^i\pi_{T,*}\mathcal O_{Y_T}=0$ for $i>0$ on each fibre. Normality gives $\pi_{T,*}\mathcal O_{Y_T}=\mathcal O_{Q_T}$. The sequence
\[
 0\to\mathcal O_{\mathbb P^3}(-4)\xrightarrow{F_T}
 \mathcal O_{\mathbb P^3}\to\mathcal O_{Q_T}\to0
\]
gives $H^1(Q_T,\mathcal O)=0$, hence $H^1(Y_T,\mathcal O)=0$ by Leray.
\end{proof}

The pullback of the hyperplane bundle will recover the equation from the resolution. It contracts the exceptional chains and need not be ample on the resolution.

\subsection{Ordinarity and the deformation direction}
Let $Y=Y_a$, $Q=Q_a$, and let $\mathcal H$ denote the pullback of $\mathcal O(1)$. Write $E_{ij}$ for the exceptional curves, with $1\le i\le6$ indexing the chains and $1\le j\le3$ in chain order. All nineteen line bundles $\mathcal H,\mathcal O(E_{ij})$ exist relatively.

\begin{lemma}\label{lem:kordinary}
If $h_D\ne0$ then $Y$ satisfies the hypotheses of the Brantner--Taelman deformation theorem. The underlying marked canonical lift carries lifts of all nineteen line bundles.
\end{lemma}
\begin{proof}
The hypersurface sequence identifies $H^2(Q,\mathcal O_Q)$ with the line $H^3(\mathbb P^3,\mathcal O(-4))$ generated by $1/P_z$. In the connecting cocycle Frobenius raises the generator to the $p$th power and multiplies by $F_a^{p-1}$ since $F_a^p=F_a F_a^{p-1}$. Only the term with all exponents $p-1$ survives. The same scalar acts on $Y$ by the functorial Leray identification. Explicitly it is
\[
 [P_z^{p-1}]F_a^{p-1}
  =\sum_{j=0}^{p-1}\binom{p-1}j(-a^4)^j\frac{(4j)!}{j!^4}
  \equiv\sum_{4j<p}\frac{(4j)!}{j!^4}a^{4j}=h_D\pmod p .
\]
Indeed the constant terms of $g^\ell$ require equal multiplicities of all four vertices. The terms with $4j\ge p$ vanish since $j<p$. Thus Frobenius is bijective on the coherent cohomology of the structure sheaf, which is concentrated in degrees zero and two. The exact sequence for $B^1$ in Section~\ref{sec:unit-hodge} gives $1$-ordinarity.

Write $F_{Y/k}$ for relative Frobenius. The pairing of $F_{Y/k,*}\mathcal O_Y$ with $F_{Y/k,*}\omega_Y$ is multiplication followed by Cartier on top forms. In two \'etale coordinates the monomials of exponents $0\le i,j<p$ pair with those of exponents $p-1-i,p-1-j$ times the coordinate volume. Indeed the only surviving residue in each exponent is $p-1$. A top monomial with another residue in one exponent is exact by integrating in that variable. Thus the pairing into $\omega_{Y^{(p)}}$ is perfect and the annihilator of $\mathcal O_{Y^{(p)}}$ consists of the exact top forms. It follows that
\[
                 B^2\simeq (B^1)^\vee\otimes\omega_{Y^{(p)}}.
\]
Serre duality gives the required vanishing for $B^2$. Since $H^1(Y,\mathcal O_Y)=0$, the torsion condition follows also from \cite[Remark~8.29]{BT}.

For any one of the line bundles take its class in $H^1(Y,\mathbb G_m)$, equivalently the map $\mathbb Z[-1]\to\mathbb G_m$ of \cite[Theorem~8.28]{BT}. Forgetting the class carries the unit for the pair to the underlying unit by \cite[Definition~8.27 and proof of Corollary~8.32]{BT}. This lifts the line bundle at each length to the canonical deformation. Uniqueness of the isomorphism class at each small step follows from $H^1(Y,\mathcal O_Y)=0$ by the sequence of units. All nineteen classes therefore lift on the same marked object.
\end{proof}

We still need to check that the direction left by these classes is exactly that of $T$. A dimension count alone would allow an inseparable parametrization.

\begin{lemma}\label{lem:kmarked}
The formal disk of the resolution identifies, on marked isomorphism classes, with the subfunctor of deformations of $Y$ on which the nineteen classes lift.
\end{lemma}
\begin{proof}
The Hodge diamond of a K3 surface gives $h^1(\Omega_Y^1)=20$ and $H^0(Y,\mathcal T_Y)=0$ by \cite[Propositions~2.4--2.5]{Liedtke} and the vanishing theorem of Rudakov and Shafarevich \cite{RS}. A volume trivialization identifies $\mathcal T_Y$ with $\Omega_Y^1$. The nineteen first Chern classes in $H^1(Y,\Omega_Y^1)$ are linearly independent over $k$. Restrict a relation to the exceptional curves and use $d\log$ of the transition functions \cite[\S50.9]{Stacks}. On $\mathbb P^1$ the degree-$m$ class is represented by $m\,dz/z$, so restriction reads off degree modulo $p$. On each chain the coefficient matrix is
\[
              \begin{pmatrix}-2&1&0\\1&-2&1\\0&1&-2\end{pmatrix},
              \qquad\det=-4 .
\]
The other chains are disjoint and $\mathcal H$ has degree zero there. Thus all exceptional coefficients vanish. The strict transform of the line $z_1=S_z=0$ has normalization $\mathbb P^1$, with $\mathcal H$ of degree one on it, proving the last independence assertion.

Consider a small extension of local Artin $W$-algebras with residue field $k$ and kernel $J$ annihilated by the maximal ideal. Two lifts of the same marked surface differ by $v\in H^1(Y,\mathcal T_Y)\otimes J$ \cite[Lemma~91.8.1]{Stacks}. The difference of the obstructions to lifting a line bundle $L$ is, up to a common sign,
\[
              v\mathbin{\lrcorner} c_1(L)\in H^2(Y,\mathcal O_Y)\otimes J.
\]
Indeed on a trivializing affine cover the gluings differ by $1+v_{\alpha\beta}$ for derivations with values in $J$. Applied to a lifted transition function $g_{\beta\gamma}$, the extra factor in the triple product is $1+v_{\alpha\beta}(g_{\beta\gamma})/g_{\beta\gamma}$. This gives the stated cup cocycle. The pairing is perfect by Serre duality and triviality of $\omega_Y$. The common kernel for the nineteen conditions therefore has dimension one before tensoring with $J$.

Suppose the lift at $a+\epsilon$ over $k[\epsilon]/(\epsilon^2)$ were marked trivial. Its line bundle $\mathcal H$ would also be trivial as a deformation, by $H^1(Y,\mathcal O_Y)=0$. The four coordinate sections form a basis on the special fibre by the projection formula for $\pi_a$ and the quartic sequence. Under the assumed trivialization the four lifted sections are still a basis by reduction. They induce a projective linear change reducing to the identity. In degree four the only relation on the special fibre is $F_a$, again by $\pi_{a,*}\mathcal O_Y=\mathcal O_Q$. Under trivialization the kernel of the multiplication map on sections is its scalar extension by flatness over $k$. Consequently the derivative of $F_T$ is an infinitesimal projective change of $F_a$ up to a scalar multiple. Absorb the scalar using Euler's identity since $4$ is invertible. There must be linear forms $L_i$ such that
\[
 -4a^3 S_z^4=\sum_i L_i\,\partial_{z_i}F_a,\qquad
 \sum_i L_i\prod_{j\ne i}z_j=S_z^3\left(4a^4\sum_i L_i-4a^3 S_z\right).
\]
Setting any two coordinates equal to zero forces the linear form in parentheses to vanish on every remaining coordinate plane, hence identically. Now set just $z_i=0$. The left side gives $z_i\mid L_i$. Writing $L_i=c_i z_i$ gives $\sum_i c_i=0$, whereas the vanishing linear form gives $c_i=a^{-1}$ for every $i$. This contradicts $4/a\ne0$.

The tangent map of the disk is therefore an isomorphism onto the common kernel. Given a lift over the small extension with all classes lifted, use induction to identify its reduction with a parameter and lift that parameter arbitrarily. The resulting family already lifts all nineteen classes. Their isomorphism classes on the reduction are unique. The difference of the surface lifts belongs to the common kernel, so exactly one change of parameter by an element of $J$ cancels it. There are no infinitesimal automorphisms since $H^0(\mathcal T_Y)=0$. Induction gives both existence and uniqueness of the parameter. The disk is a formal subscheme of the marked deformation space of \cite[Theorem~2.7]{Liedtke}. Indeed the map from the universal ring to $W[[T-\widetilde a]]$, for a lift $\widetilde a$ of $a$, is surjective since the relative cotangent map is surjective. The image contains $p$ and a parameter modulo the square of the maximal ideal, so one lifts homogeneous terms successively and uses completeness.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:k3intro}]
Choose a relatively ample bundle $\mathcal A$ on the resolution. For the polarization take $\mathcal A\otimes\mathcal H^j$ for some $j\ge0$, where $\mathcal H$ is pulled back from the hyperplane class. It is relatively ample since $\mathcal H$ is generated by sections over the base. Its self-intersection is a quadratic polynomial in $j$ with leading coefficient $4$, so one can choose $j$ making the degree prime to $p$. Its marked lift, when it exists, is unique up to isomorphism by the same sequence of units. Lemmas~\ref{lem:kordinary} and~\ref{lem:kmarked} put the canonical unit on this disk. The birational presentation in \eqref{eq:quartic} supplies \eqref{eq:G}, so Theorem~\ref{thm:main} applies.
\end{proof}

For the residue normalization, put $S_z=1$, $y_i=z_i$ for $i\le3$ and $z_4=1-\sum_{i\le3}y_i$. At fixed $T$ one has
\[
       f_T(y/T)=z_4-T^4/(y_1y_2y_3),\qquad
       \Omega/f_T=dy_1\wedge dy_2\wedge dy_3/F_T .
\]
Thus the residue extends by adjunction to a volume generator. The first graded image of its logarithmic derivative is contraction with Kodaira--Spencer by the overlap computation in Section~\ref{sec:hv}. It is nonzero by Lemma~\ref{lem:kmarked}. This identifies the residual lines without using them to reconstruct the family.

For completeness take any smooth marked lift $Y_2/W_2$ of $Y=Y_a$ and write $\mathcal E_i=\Omega^i_{Y_2/W_2}$. Flatness gives
\[
 0\longrightarrow\Omega^i_{Y/k}\xrightarrow{\ p\ }\mathcal E_i
 \longrightarrow\Omega^i_{Y/k}\longrightarrow0
\]
where the first arrow multiplies any lift by $p$. By \cite[Proposition~2.4]{Liedtke}, odd total degrees vanish on the special fibre. The long exact sequence gives the same vanishing over $W_2$. In even total degree the sequence stays short exact on $H^j$ since both adjacent groups vanish. Lift a basis of the reduction. Its multiples by $p$ form a basis of the kernel, so the lifts form a free basis over $W_2$. All Hodge differentials raise total degree by one, hence vanish. The resulting filtration has free graded pieces and splits as a filtration of modules. This checks freeness and degeneration for the length-two comparison in \cite[\S2.4]{Fu}. Serre duality and $\bigwedge^2\Omega^1=\omega_Y$ make the pairing on $H^1(\Omega^1)$ perfect, so a line dual to the Kodaira--Spencer image exists.

\begin{corollary}\label{cor:k37}
The root $t_{37}$ of $12288 T^4+1=0$ in $15+37\mathbb Z_{37}$ is the canonical parameter of the marked mirror resolution at every Witt length.
\end{corollary}
\begin{proof}
The residue $15$ is a simple root and $1-(4t_{37})^4=49/48$ is a unit. The two tests are $4,4$ by \cite[\S8.2]{Fu}, also checked in Section~\ref{sec:code}. Fu's Theorem~1.5 gives excellent fixedness at this root. Apply Corollary~\ref{cor:k3intro}.
\end{proof}

The identification of this individual parameter uses Fu's arithmetic theorem. The marked comparison on the entire open of Corollary~\ref{cor:k3intro} uses only the geometry and the two tests. The elliptic example below explains what can fail if the parameter is changed on only one side.

\section{The simplicial elliptic pencil and the model hypothesis}
\label{sec:simplex-elliptic}

The two-variable simplicial pencil of \cite[\S7]{BV} permits a direct
calculation of the marked deformation space. This will let us vary
the identification of parameters while keeping the two residual
lines fixed. We first establish the comparison in the geometric
coordinate. Put
\[
 \begin{gathered}
 g=x+y+(xy)^{-1},\qquad f_T=1-Tg,\qquad D(T)=1-27T^3,\\
 c_m=\frac{(3m)!}{(m!)^3},\qquad H_p(T)=\sum_{0\le 3m<p}c_mT^{3m}.
 \end{gathered}
\]
Over $W[T,1/(TD(T))]$ let $E_T$ be the cubic
\[
 X^2Y+XY^2+Z^3=T^{-1}XYZ,\qquad O=[1:0:0],
\]
with the degree-one line bundle $\mathcal O_{E_T}(O)$. On the disk
at $a$ the marking is the given identification with $E_a$ on the
special fibre.

\begin{theorem}\label{thm:elliptic}
For every prime $p>3$ and every $a\in\mathbb F_p^\times$ satisfying
$D(a)H_p(a)\ne0$, the disk $T\equiv a\bmod p$ parametrizes all
marked polarized deformations of $E_a$ up to isomorphism. Its
canonical parameter $s_*$ is the excellent fixed point. The
equivalence at every Witt length and the valuation identity of
Theorem~\ref{thm:main} hold. For $p=5$ and $a=1$ one has
$s_*\equiv11\bmod 25$.
\end{theorem}

The single open condition on $a$ accounts for three different tests.
Smoothness implies the second Dwork condition in this example, and
the first Dwork scalar is the coherent Frobenius scalar of the curve.
Membership in the disk will follow separately from a marked normal
form, including at points with extra automorphisms.

\begin{proof}
\emph{The two Hasse--Witt tests.}
In $M_\Delta=\mathbb Z^2$ the vertices $(1,0),(0,1),(-1,-1)$
generate the lattice. The inequalities for $(i,j)\in\Delta$ are
\[
 i+j\le1,\qquad i-2j\le1,\qquad j-2i\le1.
\]
They give primitive facets at distance one. The area is $3/2$ and
each edge is primitive, so Pick's formula gives one interior lattice
point, the origin. The three monomials of $g$ are permuted by
$\mathcal G=S_3$ since any two exponents form a basis and their sum
is the negative of the third. The coefficient and lattice index
are one, and $p\nmid 6$. Replacing the three bounds by strict bounds
of two leaves the same lattice points. Thus the admissible invariant
numerators at level two have basis $1,Tg$ and the extended fractions
are $e_0=1/f_T$, $e_1=Tg/f_T^2$.

A constant monomial in $g^j$ requires the same number of factors of
each type. Hence
\[
 \operatorname{CT}(f_T^{p-1})
 =\sum_{0\le3m<p}(-1)^{3m}\binom{p-1}{3m}c_mT^{3m}
 \equiv H_p(T)\pmod p,
\]
where $\binom{p-1}{j}\equiv(-1)^j$. The normalized second
determinant satisfies
\begin{equation}\label{eq:ell-hw}
 \mathrm{hw}^{(2)}(T)\equiv D(T)^{p-1}\pmod p.
\end{equation}
For this calculation alone work at the formal origin. The two
determinants there are units by \cite[Lemma~7.2 and the computation
preceding it]{BV}. Put $h_j=\sum_{i=1}^j1/i$ with $h_0=0$, and
$d_m=h_{3m}-h_m$. For the single primitive relation $(1,1,1)$
among the vertices, the pair in \cite[Propositions~7.6 and~9.1,
and the simplicial example following Proposition~7.6]{BV} is
\[
 Y_0=\sum_{m\ge0}c_mT^{3m},\qquad
 Y_1=Y_0\log T+\sum_{m\ge1}c_md_mT^{3m}.
\]
Here $\theta=T\,d/dT$ acts by $\theta\log T=1$. To compute their
Wronskian, set $\mathscr L=\theta^2-27T^3(\theta+1)(\theta+2)$.
For $m\ge1$ and $j=3m$ we have
\[
 j^2c_m=27(j-2)(j-1)c_{m-1},\qquad
 d_m-d_{m-1}=\frac1{j-2}+\frac1{j-1}-\frac2j.
\]
The first identity gives $\mathscr LY_0=0$. For $Y_1$ the
coefficient of $T^j$ after cancellation of logarithms is
\[
 \begin{aligned}
 [T^j]\mathscr LY_1
 &=j^2c_m(d_m-d_{m-1})+2jc_m-27(2j-3)c_{m-1}\\
 &=27\big((j-1)+(j-2)-(2j-3)\big)c_{m-1}=0.
 \end{aligned}
\]
The constant term vanishes as well. Consequently
$\mathcal W=Y_0\theta Y_1-Y_1\theta Y_0$ satisfies
\[
 \theta\mathcal W=Y_0\theta^2Y_1-Y_1\theta^2Y_0
  =\frac{81T^3}{D(T)}\mathcal W,\qquad
 \theta(D\mathcal W)=0,\qquad \mathcal W(0)=1 .
\]
Thus $\mathcal W=D^{-1}$. By \cite[Proposition~7.9]{BV} the
normalized determinant reduces to $\mathcal W^{1-p}$. Both sides
of \eqref{eq:ell-hw} are polynomials modulo $p$, so injectivity of
$k[T]\to k[[T]]$ gives the identity at every $a$ without evaluating
a formal solution there. The two units give the desired quotient
and excellent lift by \cite[Corollary~5.9 and Theorem~7.3]{BV}.

\emph{The proper family and its volume.}
With $u=T^{-1}$ the projective change
$[X:Y:Z]\mapsto[-Z:X:Y]$ gives affine coordinates $U=-Z/Y$,
$V=X/Y$. In these coordinates the equation and invariants are
\begin{equation}\label{eq:ell-tate}
 V^2+uUV+V=U^3,\qquad \Delta_E=u^3-27=T^{-3}D(T),
 \qquad c_4=u^4-24u .
\end{equation}
Indeed the Weierstrass quantities $(b_2,b_4,b_6,b_8)$ are
$(u^2,u,1,0)$, giving
$\Delta_E=-8u^3-27+9u^3$ and $c_4=b_2^2-24b_4$.
The fibres are smooth geometrically integral cubics. The complement
of the torus cut consists of $O,[0:1:0],[1:-1:0]$, as follows by
setting each homogeneous coordinate to zero. In particular the
smooth projective model of the generic cut is $E_T$ itself.

Write $L_T=XYZ-T(X^2Y+XY^2+Z^3)$. On $Z=1$ take
$x=X/Z$, $y=Y/Z$. Since $(x,y)=(-V/U,-1/U)$, we find
\[
 \begin{aligned}
 L_T(x,y,1)&=\frac{T}{U^3}(V^2+uUV+V-U^3),\\
 \frac{d\log x\wedge d\log y}{f_T}
   &=\frac{dx\wedge dy}{L_T(x,y,1)}
   =\frac{dU\wedge dV}{T(V^2+uUV+V-U^3)}.
 \end{aligned}
\]
The residue $\eta$ is therefore $T^{-1}dU/(2V+uU+1)$ up to the
sign convention for residues. This is a unit times the invariant
differential, a global generator by adjunction. Taking $w=\eta$,
the diagonal gives \eqref{eq:G} with multiplier one. The transpose
of the graph of multiplication by $p$ gives another comparison.
Its degree is $p^2$ by \cite[Lemma~39.9.8]{Stacks}, and
$[p]^*\eta=p\eta$ since the tangent map at the origin is
multiplication by $p$. This realizes a degree divisible by $p$
in exactly the same parameter.

\emph{Ordinarity of the marked fibre.}
Put $L=L_a$. In the exact sequence
\[
 0\longrightarrow\mathcal O_{\mathbb P^2}(-3)
 \xrightarrow{\ \cdot L\ }\mathcal O_{\mathbb P^2}
 \longrightarrow \mathcal O_{E_a}\longrightarrow0
\]
the connecting map identifies $H^1(\mathcal O_{E_a})$ with
$H^2(\mathcal O_{\mathbb P^2}(-3))$. Frobenius lifts to the
middle term by $z\mapsto z^p$ and to the left one by
$z\mapsto L^{p-1}z^p$, since $L(L^{p-1}z^p)=(Lz)^p$.
For the standard affine cover the resulting \v Cech class is
\[
 \frac{1}{XYZ}\ \longmapsto\
 \frac{L^{p-1}}{(XYZ)^p}\
 \equiv \frac{[(XYZ)^{p-1}]L^{p-1}}{XYZ}
 =\frac{\operatorname{CT}(f_a^{p-1})}{XYZ}.
\]
Indeed a nonnegative exponent gives a coboundary, and the only
remaining triple of exponents of total degree $-3$ is
$(-1,-1,-1)$. The scalar is $H_p(a)\ne0$. Frobenius on $H^0$
is bijective as well. Thus the sequence
$0\to\mathcal O_{E_a^{(p)}}\to (F_a)_*\mathcal O_{E_a}\to B^1\to0$
for relative Frobenius $F_a$ gives $H^i(B^1)=0$ for every $i$, and
$B^2=0$ by dimension. Finally the map on geometric constants
$H^0_{\mathrm{\acute et}}(E_{a,\bar k},\mathbb Z_p)\to
H^0_{\mathrm{\acute et}}(E_{a,\bar k},\mathbb F_p)$ is onto.
The long exact sequence for multiplication by $p$ gives
$H^1_{\mathrm{\acute et}}(E_{a,\bar k},\mathbb Z_p)[p]=0$.
These are the conditions of \cite[Theorem~8.28]{BT}.

\emph{The marked disk.}
We adapt the normal form with a point of order three in
\cite[Propositions~3.1--3.2]{MR3}. Let $A$ be a local Artin
$W$-algebra with residue field $k$ and maximal ideal $\mathfrak m_A$.
On a marked lift of $E_a$ a lifted line bundle of degree one has
$H^1=0$ and its space of sections is free of rank one by
Riemann--Roch and base change. A generator cuts out a relative
divisor of degree one, hence a section lifting $O$. Conversely a
section lifting $O$ exists by smoothness, and the corresponding
line bundle lifts $\mathcal O_{E_a}(O)$. Two such choices differ
by a translation reducing to the identity. Thus forgetting the line
bundle induces a bijection on marked isomorphism classes.

Use this section as origin. The residual point $P=(0,0)$ has
order three, since the line $V=0$ cuts out $3P$ and the line at
infinity cuts out $3O$. It has a unique lift killed by three.
Indeed $[3]$ is proper with finite fibres and its differential is
invertible everywhere by translation, so its kernel is finite
\'etale. Choose coordinates lifting the residual Weierstrass
coordinates. To see that this is possible, choose lifts of $U,V$
as sections with poles bounded by $2O,3O$. For $j>0$ the module
of sections with poles bounded by $jO$ is free of rank $j$ and
commutes with reduction. At $j=6$ the list
\[
 1,\ U,\ V,\ U^2,\ UV,\ U^3
\]
is a basis by its distinct residual pole orders. Express $V^2$
in it. The coefficient of $U^3$ is a unit congruent to one, so a
rescaling congruent to the identity makes it one. These coordinates
give the cubic embedding by $|3O|$, since the reduction is the
given embedding.

Translate to put the lifted $P$ at $(0,0)$, and shear $V$ by a
multiple of $U$ to make the tangent horizontal. This is possible
because the linear coefficient of $V$ is a unit. The remaining
equation is
\[
 V^2+a_1UV+a_3V=U^3+a_2U^2.
\]
The divisor on $V=0$ is $2P+Q$ with $Q=(-a_2,0)$, by the
factorization $U^2(U+a_2)$. It is linearly equivalent to $3O$,
hence $Q=-2P=P$ in the elliptic group over $A$. Thus $a_2=0$
even in the presence of nilpotents. By the pole bases any other
choice has coordinates
$U'=b_2'U+r$, $V'=b_3'V+sU+t$. Preserving $P$ and its tangent
forces $r=t=s=0$. The leading coefficient gives
$(b_3')^2=(b_2')^3$, so $b_2'=b^2$, $b_3'=b^3$ with
$b=b_3'/b_2'$. The change sends
\[
 (a_1,a_3)\longmapsto (ba_1,b^3a_3).
\]
The equation $b^3a_3=1$ has exactly one solution in
$1+\mathfrak m_A$ by Hensel's lemma. The normalized first coefficient
is a unique lift of $a^{-1}$, and its inverse gives the parameter
$T$. The restriction $b\equiv1$ comes from the marking, so no
further quotient by special-fibre automorphisms occurs.

This construction is natural in $A$ by uniqueness. It realizes the
entire marked deformation space on isomorphism classes and hence
contains both the length-two point of \cite[Corollary~4.1.3]{AZ}
and the compatible Brantner--Taelman unit. All four Hodge groups
are free of rank one by the invariant differential and relative
duality. For a length-two point, lift $T$ to $W$. The differentials
on Hodge cohomology vanish over $K$ by characteristic-zero
degeneration, hence over $W$ by freeness of the targets and over
$W_2$ by base change. In dimension one there are no further
differentials. This verifies the hypotheses concerning the lifts
in \cite[\S\S1.1--1.2]{Grabowski}.

\emph{The two residual identifications.}
The residue calculation identifies the first line with
$H^0(E_a,\Omega^1_{E_a/k})$. To check the second line, write
$\Omega=d\log x\wedge d\log y$ and differentiate in the fixed
ambient coordinates. In characteristic zero,
\[
 \theta(\Omega/f_T)=Tg\Omega/f_T^2,\qquad
 \operatorname{Res}[Tg\Omega/f_T^2]=\nabla_\theta[\eta].
\]
Here the second residue is the cohomological residue. For the
second equality one can choose local lifts $\theta_i$ of $\theta$
tangent to the smooth divisor. In a local defining coordinate $z$
one has $\theta_i z\in(z)$, so the Lie derivative of $dz/z$
is regular and residue commutes with this differentiation. The
change from the ambient lift is a vertical vector field $v$ and
acts on a closed relative form by $d\iota_v$ by Cartan's formula.
The contractions give the corresponding homotopy on overlaps.
This computes the Gauss--Manin derivative, whose integral lift
is defined by the connection on proper relative de Rham cohomology.

More explicitly, modulo the holomorphic line the class reduces to
the cocycle
\[
 \big[(\theta_j-\theta_i)\mathbin{\lrcorner}\eta\big]_{ij}
   =\mathrm{KS}(\theta)\mathbin{\lrcorner}\eta
   \ \in H^1(E_a,\mathcal O_{E_a}),
\]
with the same order of differences in the Kodaira--Spencer map
$\mathrm{KS}$. The marked normal form makes $\mathrm{KS}$ an
isomorphism on tangent spaces and $\theta|_a=a\partial_T$ is
nonzero. Contraction by the nowhere vanishing $\eta$ identifies
the tangent sheaf with the structure sheaf. Thus the image
generates $I_{\bar t}=H^1(E_a,\mathcal O_{E_a})$, whose dual line
under cup product is $K_{\bar t}=H^0(E_a,\Omega^1_{E_a/k})$.
This verifies the residual identifications of \cite[\S2.4]{Fu}.
Theorem~\ref{thm:main} now gives the comparison.

\emph{The first nontrivial digit.}
For $p=5$, $a=1$ the tests use $D(1)=-26$ and $H_5(1)=7$.
For $t\equiv1\bmod5$ use the coefficient Frobenius fixing $t$.
With $f=1-tg$ put
\[
 \mathcal U_t=2f^3 f(x^5,y^5)-f^8,\qquad
 R_t(A)=\big([x^0y^0]A,\ t^{-1}[x^5y^0]A\big).
\]
By \cite[Definition~5.1, Lemma~7.2 and (11)]{BV} the matrix
with rows $R_t(\mathcal U_t)$ and $R_t(tg\mathcal U_t)$ computes
Cartier modulo $25$ in the basis $1/f^2,tg/f^2$. Denote this
matrix by $J_t$. Since $1/f=(1-tg)/f^2$, the matrix in the
extended basis is $B J_t B^{-1}$ modulo $25$, where
$B=\left(\begin{smallmatrix}1&-1\\0&1\end{smallmatrix}\right)$.
In particular
\[
 J_1=\begin{pmatrix}-2195&10\\3228&342\end{pmatrix},
 \qquad \det J_1=-782970,\qquad
 \lambda_1(t,t)\equiv(1,-1)J_t\binom11\pmod{25}.
\]
For an explicit expansion use
\[
 [x^iy^j]f^\ell=
 \sum_{\substack{k\ge0,\ i+k,j+k\ge0\\i+j+3k\le\ell}}
 \frac{\ell!\,(-t)^{i+j+3k}}
 {(i+k)!(j+k)!k!(\ell-i-j-3k)!}.
\]
The sum counts $i+k,j+k,k$ choices of the three vertex monomials.
Substituting in $R_t(f\mathcal U_t)$ and adding its entries gives
\[
\begin{array}{c|rrrrr}
 t\bmod 25&1&6&11&16&21\\ \hline
 \lambda_1(t,t)\bmod 25&20&10&0&15&5 .
\end{array}
\]
By the valuation identity, the sole zero in this row occurs at
the reduction of $s_*$.
\end{proof}

\subsection{What can be recovered from a finite comparison?}

The marked normal form separates the point of the deformation
space from its coordinate. We now keep the Laurent coordinate
fixed and change only the map from the parameter curve to the
proper family. This tests exactly how much information one loses
by specifying that map to finite precision.

\begin{proposition}\label{prop:translate}
Let $p,a,s_*$ be as in Theorem~\ref{thm:elliptic}. Fix $h\ge2$
and retain the Dwork polynomial $f_T$. For every $b\in s_*+p^hW$
there is an affine automorphism $\psi_b$ of the parameter line over
$W$ with the following properties on the common smooth open.
\begin{enumerate}
\item The polarized family $E'_T=E_{\psi_b(T)}$ agrees with $E_T$
over $W_h$, with its marking and both residual identifications.
\item Its canonical parameter is $b$. At length $n$ its canonical
parameter equals the excellent fixed parameter of $f_T$ if and only
if $n\le v_p(b-s_*)$, allowing $n=\infty$.
\item Over $\overline{K(T)}$ the two elliptic curves are not
isogenous. In particular \eqref{eq:G} fails for $E'_T$ and $f_T$.
\end{enumerate}
\end{proposition}

This includes a translation producing a discrepancy at the very
next digit. It also includes a change of coordinate fixing the
canonical point exactly. The assertion about isogenies holds in
both cases.

\begin{proof}
Define
\[
 \rho_b=\begin{cases}1& b\ne s_*,\\1+p^h& b=s_*,\end{cases}
 \qquad
 \psi_b(T)=s_*+\rho_b(T-b).
\]
Then $\rho_b$ is a unit and
$\psi_b(T)-T=(s_*-b)+(\rho_b-1)(T-b)\in p^hW[T]$.
Thus the families and their degree-one line bundles coincide after
reduction modulo $p^h$. On the marked disk the new classifying map
is $\iota\circ\psi_b$, and $d\psi_b=\rho_b\,dT\equiv dT\bmod p^h$.
In particular the volume and Kodaira--Spencer comparisons just
computed agree after reduction. The canonical equation
$\psi_b(T)=s_*$ has the unique solution $T=b$ over $W$ and the
corresponding solution over every $W_n$. The excellent lift of
$f_T$ still fixes precisely $s_*$ at each length. This proves the
first two assertions. Taking $b=s_*-p^h$ gives $\psi_b(T)=T+p^h$.

For the geometric assertion write $E,E'$ for the generic curves.
Consider the discrete valuation of $K(T)$ defined by $T-1/3$.
It has residue field $K$ of characteristic zero. Formula
\eqref{eq:ell-tate} gives
\[
 D(1/3)=0,\quad D'(1/3)=-9,\quad
 c_4|_{T=1/3}=9,\quad
 \operatorname{ord}_{T=1/3}j(E)=-1 .
\]
On the other hand $\psi_b(1/3)$ is a $p$-adic unit congruent to
$1/3$ modulo $p$. It differs from $1/3$ by $s_*-b$ if $b\ne s_*$
and by $p^h(1/3-s_*)$ otherwise. The latter is nonzero since
$D(a)\ne0$. The root $1/3$ of $D$ is simple modulo $p$, so it is
the unique root in that residue disk by Hensel's lemma. Therefore
$D(\psi_b(1/3))\ne0$ in $K$ and \eqref{eq:ell-tate} gives a smooth
proper model of $E'$ over $K[[T-1/3]]$. This uses the $p$-adic
valuation only to distinguish the roots. Good reduction here is
for the valuation of the parameter.

An isogeny would give one from $E'$ to $E$. Indeed an isogeny in
the other direction of degree $m$ has kernel killed by $m$ in
characteristic zero, so multiplication by $m$ descends through it.
Descend the resulting isogeny to a finite extension of $K(T)$,
complete at a place above $T=1/3$, and split its kernel by a further
finite extension. Let $R$ be the final valuation ring and $q$ the
degree of the isogeny from $E'$. On the good model of $E'$ over
$R$, multiplication by $q$ is proper with finite fibres and
invertible differential since $q$ is a unit in $R$. Thus its
kernel is finite \'etale. The kernel of the isogeny extends to a
finite \'etale subgroup, since its points extend by properness and
distinct sections of a finite \'etale scheme over $R$ stay disjoint.
Translation acts freely on the projective model. The quotient is
a scheme and the quotient map a finite \'etale torsor by
\cite[Tag~07S7]{Stacks}. It is smooth and proper by descent, with
the image of the origin as section. The geometric fibres are
connected of genus one by the \'etale genus formula. This gives a
good model of $E$, forcing $j(E)\in R$. Its pole instead has order
equal to the positive ramification index over $T=1/3$. This
contradiction proves non-isogeny.

Finally suppose a cycle on $E'\times E$ acts nontrivially on
differentials. Clear denominators, normalize the components
dominating both factors, and denote their multiplicities by $n_i$
and their projections by
$\alpha_i:C_i\to E'$, $\beta_i:C_i\to E$. Components constant
over either factor act by zero. On the common \'etale open of the
$\beta_i$ the map
\[
 A(Q)=\sum_i n_i\sum_{z\in\beta_i^{-1}(Q)}\alpha_i(z)
\]
is algebraic by descent from a cover splitting the sheets. It
extends to $E$ by properness of $E'$ and regularity of $E$.
For an invariant differential $\omega'$ on $E'$, additivity under
the group law gives
\[
 A^*\omega'=\sum_i n_i\operatorname{Tr}_{\beta_i}
                (\alpha_i^*\omega')\ne0
\]
for a generator $\omega'$. Set $A_0=A-A(O)$. The map
$(Q_1,Q_2)\mapsto A_0(Q_1+Q_2)-A_0(Q_1)-A_0(Q_2)$ pulls back
$\omega'$ to zero because $A_0^*\omega'$ is invariant on $E$.
A nonconstant map to a smooth curve in characteristic zero is
generically separable and cannot do this. The map is therefore
constant, with value zero at $(O,O)$. Thus $A_0$ is a nonconstant
homomorphism of elliptic curves, the excluded isogeny.
\end{proof}

For $b=s_*$ the equality of the two points at every length therefore
does not characterize \eqref{eq:G} in this enlarged class of pairs.
For $b\ne s_*$ the finite comparison leaves every later digit of
the canonical parameter free. Neither case is a counterexample
for a geometric Laurent presentation. The actual torus equation
of $E'_T$ is $f_{\psi_b(T)}=0$. Transporting the original excellent
map through this same coordinate change gives
$\psi_b^{-1}\circ\sigma_{\rm exc}\circ\psi_b$ on the disk, whose
fixed parameter is precisely $b$. This distinction also explains
why the coefficient checks below use the specified parameter on
both sides.

\subsection{Agreement on finitely many jets}
The example admits a refinement that distinguishes two meanings of
a finite test. One may prescribe several exact characteristic-zero
comparisons and all their derivatives up to any fixed orders, as well
as the reduction of the entire family to a fixed Witt length.

\begin{corollary}\label{cor:finitejets}
Fix $p,a,s_*$ as in Theorem~\ref{thm:elliptic}, an integer $h\ge2$,
distinct $t_1,\ldots,t_l\in D_a(W)\setminus\{s_*\}$ and integers
$m_i\ge1$. There is a reparametrized proper family agreeing with
$E_T$ over $W_h$ and over each
$W[T]/((T-t_i)^{m_i})$, with its polarization. For the unchanged
Laurent polynomial $f_T$, both \eqref{eq:G} and the fixed point
comparison fail for this pair.
\end{corollary}
\begin{proof}
Take $P_0(T)=\prod_{i=1}^l(T-t_i)^{m_i}$ and
$\psi(T)=T+p^hP_0(T)$. Over the common smooth open we use
$E'_T=E_{\psi(T)}$. The denominators $T,D(T),\psi(T),D(\psi(T))$
are units on each of the indicated jets since their values at
$t_i$ are units. The identifications over the jets and over $W_h$
are literal equalities of equations. The marking at $a$ is unchanged.
On $D_a(W)$ the equation $\psi(T)=v$ is equivalent to the contraction
$T=v-p^hP_0(T)$ for any $v$ in the disk. The inverse exists at each
finite length as well. Thus the new canonical parameter is the unique
$b$ with $\psi(b)=s_*$, and $\psi(s_*)\ne s_*$ by choice of the $t_i$.
Indeed
\[
 v_p(b-s_*)=v_p(\psi(b)-\psi(s_*))
        =h+\sum_i m_i v_p(t_i-s_*),
\]
because the difference quotient of $\psi$ is a unit.
Since $D(a)\ne0$, none of the $t_i$ equals $1/3$. Hence
$\psi(1/3)\ne1/3$ but $\psi(1/3)\equiv1/3\bmod p$. The argument of
Proposition~\ref{prop:translate} gives good reduction of $E'$ and
a pole of $j(E)$ at this place. It excludes a nonzero comparison
even after finite extension of the function field.
\end{proof}

The exclusion of $s_*$ from this finite list matters. An exact
identification there, with the prescribed marking, would already
identify the canonical parameter. The next example allows infinitely
many comparison points approaching the new canonical parameter, at
the cost of increasing the degrees.

\subsection{Countably many isogenies and sharp loss of precision}
We test the distinction between an uncountable set in
Theorem~\ref{thm:models} and a countable set of points in a single
disk. We continue to hold the Laurent equation fixed. Thus the
objects being tested are pairs of families with the prescribed
residual data. The following statement does not presume a geometric
Laurent model for the reparametrized family.

\begin{theorem}\label{thm:countable}
In Proposition~\ref{prop:translate}, take $b\ne s_*$ and set
$\ell=v_p(b-s_*)$. For every $n\ge1$ there are a parameter
$s_n\in D_a(W)$ and a degree-$p^n$ isogeny over $W$
\[
           u_n:E_{s_n}\longrightarrow E'_{s_n}.
\]
With $\eta_s$ the volume at $s$ and $w'_s=\eta_{\psi_b(s)}$ on
$E'_s$, write $u_n^*w'_{s_n}=r_n\eta_{s_n}$. Then
\begin{equation}\label{eq:sharpcountable}
 v_p(s_n-b)=\ell+n,\qquad
 v_p(r_n)=n,\qquad
 v_p(L_D(s_n))=\ell .
\end{equation}
Consequently these distinct points converge to the marked canonical
parameter $b$ of the proper family, although \eqref{eq:G} fails and
$b$ is not the excellent fixed point of $f_T$.
\end{theorem}

In particular the bound $v_p(m)$ in Corollary~\ref{cor:maps} is
attained on individual graphs. The data on the approaching fibres
alone do not replace the growth condition of Theorem~\ref{thm:near}.

\begin{proof}
\emph{The quotient map on the marked disk.}
We use the ordinary case of Lubin's canonical subgroup theorem
as given by Katz \cite[Theorem~3.1 and \S3.4]{Katz73}. We recall
the construction to specify the markings and the congruence of
the resulting parameter map. Let $A$ be a local Artin $W$-algebra
with residue field $k$, or $W$ itself. For $t$ lifting $a$ in $A$
the smooth curve $E_t$ has ordinary reduction by the calculation
of $H_p(a)$ above. There is a finite locally free subgroup
$C_t\subset E_t[p]$ of rank $p$ lifting the kernel of relative
Frobenius on the special fibre.

Indeed $E_t[p]$ is finite locally free of rank $p^2$
\cite[Theorem~2.3.1]{KM85}. On $E_a$, write $F_a$ for relative
Frobenius and $V_a$ for its dual, so that $V_aF_a=[p]$
\cite[Theorem~2.6.1]{KM85}. The tangent map of $V_a$ is pullback
by $F_a$ on $H^1(\mathcal O)$, by the description of the dual map
as pullback of line bundles. In fact a first-order line bundle
with transition functions $1+\varepsilon f_{ij}$ pulls back to
$1+\varepsilon F_a^* f_{ij}$. Since $H_p(a)\ne0$, $V_a$ is
\'etale. Thus $\ker F_a$ is the open and closed piece above zero
in $E_a[p]\to\ker V_a$. Its idempotent lifts uniquely to the
finite algebra of $E_t[p]$ by Hensel's lemma. This gives $C_t$,
which is locally free of the stated rank since the special piece
has length $p$. It is a subgroup because the inverse images of
the complementary piece under inversion on $C_t$ and addition
on $C_t\times_A C_t$ are finite over $A$ with empty closed fibre.
The construction commutes with changes of these local bases.
Over an Artin $k$-algebra it gives the actual Frobenius kernel.
Indeed relative Frobenius has rank $p$ on a smooth curve, as
seen in an \'etale coordinate. Its kernel is killed by $p$
and factors through $C_t$ by reduction. A closed immersion
between finite free schemes of equal rank is an isomorphism.

The canonical quotient $E_t/C_t$ is an elliptic curve
\cite[\S3.4]{Katz73}, marked by the induced identification
$E_a/\ker F_a=E_a^{(p)}=E_a$ over $\mathbb F_p$. In particular
the quotient map on reduction is $F_a$ with this marking.
Let $\varphi(t)$ be the unique parameter of the quotient in
the marked normal form of Theorem~\ref{thm:elliptic}.
Over $W$ the same normal form applies directly. The pole spaces
of positive order are free and commute with reduction by
cohomology and base change, and the two Hensel steps work over
$W$. The pointed isomorphisms are group isomorphisms by
\cite[Theorem~2.5.1]{KM85}. Hence the parameter and the
degree-$p$ quotient map exist over $W$, compatibly with every
finite reduction.

\emph{Contraction.}
Choose $\widehat a\in W$ lifting $a$. Apply the quotient to
$t=\widehat a+X$ over $W[[X]]/(p,X)^j$ for every $j\ge1$.
Compatibility produces a series $B(X)\in W[[X]]$ with
$B(x)=\varphi(\widehat a+x)$ for $x\in pW$. On reducing
the construction over $k[X]/(X^j)$, the quotient is the
Frobenius twist. Its marked equation has parameter
$(a+X)^p$, so
\[
 B(X)=(\widehat a+X)^p+pB_1(X),\qquad B_1\in W[[X]].
\]
For $x,y\in pW$, the difference $B_1(x)-B_1(y)$ belongs to
$(x-y)W$ by termwise subtraction and completeness. The
difference quotient of the $p$th powers is divisible by $p$
since the two arguments agree modulo $p$. Thus
\[
 v_p(\varphi(s)-\varphi(t))\ge1+v_p(s-t)
          \qquad (s,t\in D_a(W)).
\]
We use $\varphi$ only for this geometric quotient operation.
No identification with $\sigma_{\rm exc}$ as a function is needed.

\emph{Its fixed parameter.}
Let $z$ be the unique fixed point of the contraction $\varphi$.
The marked quotient gives an endomorphism of $E_z/W$ lifting
$F_a$. By functoriality of crystalline--de Rham comparison
\cite[Corollary~3.8]{BdJ}, its action on $H^1_{\rm dR}(E_z/W)[1/p]$
is crystalline Frobenius. It preserves the line of invariant
differentials and acts there by a scalar divisible by $p$, since
$F_a$ kills differentials. The slopes are zero and one. Indeed
the first follows from Lemma~\ref{lem:slopes} for the diagonal,
and the other follows from the rank-two cup pairing with
Frobenius multiplier $p$. Thus the line of invariant differentials
is the full slope-one space. Apply Theorem~\ref{thm:near} at $z$
with the identity correspondence on $E_z$, for which the
multiplier is one. This gives $z=\xi=s_*$. This argument uses
the Hodge condition at $z$ without assuming any comparison for
the translated family.

\emph{Isogenies over the same specialized parameter.}
Since $\psi_b$ is an isometry of $D_a(W)$, the map
$\psi_b^{-1}\circ\varphi^n$ is a contraction. Write $s_n$ for
its unique fixed point. Composing the $n$ successive quotient maps
and the marked normal-form isomorphisms gives
\[
 E_{s_n}\longrightarrow E_{\varphi(s_n)}\longrightarrow
 \cdots\longrightarrow E_{\varphi^n(s_n)}
      =E_{\psi_b(s_n)}=E'_{s_n}.
\]
This is $u_n$ of degree $p^n$. The equality $s_n=s_*$ would
force $\psi_b(s_*)=s_*$, contrary to $b\ne s_*$. Hence
\[
 v_p(s_n-b)=v_p(\varphi^n(s_n)-s_*)
           \ge n+v_p(s_n-s_*)>v_p(s_n-s_*).
\]
The ultrametric inequality with unequal valuations gives
$v_p(s_n-s_*)=v_p(b-s_*)=\ell$. In particular $s_n$ agrees with
$b$ to at least $\ell+n$ digits.

On the proper side use the family $E'_T$ and its marked unit
at $b$. By Lemma~\ref{lem:unit-hodge} it has the required Hodge
property there. On the Laurent side use the original cut with
smooth resolution $E_{s_n}$. The transpose graph of $u_n$ acts
on volumes by pullback, so it is an integral comparison with
nonzero scalar $r_n$ by separability in characteristic zero.
Corollary~\ref{cor:degree} gives $v_p(r_n)\le n$.
For every integer $N\le v_p(s_n-b)$, $N\ge1$, the estimate of
Theorem~\ref{thm:near} and the Laurent isometry give
\[
           \ell=v_p(L_D(s_n))\ge N-v_p(r_n)\ge N-n .
\]
Taking $N=\ell+n$ forces $v_p(r_n)=n$, and taking $N=\ell+n+1$
would be impossible. This proves \eqref{eq:sharpcountable}.
\end{proof}

The comparison points are Zariski dense on the parameter curve.
The gap $v_p(s_n-b)-v_p(r_n)$ nevertheless stays equal to
$\ell$. Thus Zariski density of specialized graphs permits a
bounded gain, while a fixed generic cycle supplies an unbounded
gain by Corollary~\ref{vert:branch}. This is also the distinction
between the geometric question and the finite calculations below.

\subsection{What is left of the model question?}
The distinction can now be made without appealing to terminology. Fix the family, its marking, the polynomial and the map to the parameter line. In testing a proposed definition of model, one must keep this last map fixed. With the other hypotheses of Theorem~\ref{thm:main} in force the following conclusions hold.

\begin{enumerate}[label=\textup{(\roman*)}]
\item If model means a birational presentation, a generically finite cover in either direction, or a quotient as in Section~\ref{sec:hv}, Corollary~\ref{cor:maps} proves the required implication. Even a construction over an extension field of the generic field works by Theorem~\ref{thm:models}. Thus a choice of compatible algebraic cycles over the entire disk is unnecessary.
\item If only a fibrewise geometric presentation is meant, a nonzero trace at every parameter suffices. In fact it suffices on an uncountable set, or at a single parameter transcendental over the fixed field of definition. For an arbitrary sequence converging to the unit, the estimates in Theorem~\ref{thm:near} and Corollary~\ref{vert:varying} give sufficient quantitative replacements. Theorem~\ref{thm:countable} excludes an argument from infinitude or Zariski density alone.
\item If a model is given cohomologically, one may instead exhibit the map of Proposition~\ref{prop:quotient} or~\ref{prop:bounded}. These are statements about actual Frobenius operators after inverting $p$. Even perfect agreement of the two residual lines together with a prescribed finite set of jets cannot in general force either test. Otherwise Corollary~\ref{cor:finitejets} would imply the fixed point assertion that it disproves for those weakened data.
\end{enumerate}

In particular the last construction is not an example of two different fixed points for an unchanged geometric presentation. The new proper family has the evident Laurent equation $1-\psi_b(T)g$ in the affine example. Its comparison problem with that equation uses $\psi_b(T)$ on both sides. Retaining $1-Tg$ on just the Laurent side was essential to the failure.

The remaining implication for any more inclusive meaning of \emph{Laurent model} in \cite[\S2.4]{Fu} is from the geometric content of that meaning to a sufficient comparison. It cannot be proved from the residual identifications alone. Conversely we do not assert that a nonzero algebraic cycle is necessary for coincidence of the two points. Proposition~\ref{prop:translate} with $b=s_*$ shows why equality of points cannot itself supply a generic cycle.

\section{Code and reproducibility}\label{sec:code}
The reproducibility package for this paper \cite{Code} has DOI \href{https://doi.org/10.5281/zenodo.25222601}{\nolinkurl{10.5281/zenodo.25222601}}. It contains six Python programs with plain text outputs. They use only integer arithmetic and the standard library. No floating point roots, numerical periods or heuristic searches enter the proofs.

\subsection{Finite pole calculations}
The script \texttt{truncation.py} multiplies $(1-X)^\ell$ by the degree $N-\ell$ truncation of its inverse. It checks the vanishing of the low coefficients of the error, the divisibility obtained on substituting $X=pG/F$ after homogenization, and the first eight discarded divided powers in \eqref{eq:cartiercomm}. It tests $p=3,5,7,11$, all $1\le m\le48$ and precisions $1,2,5,10,20$, giving 960 parameter triples. The bound for the infinite tail is proved in Lemma~\ref{lem:cartieradjunction}.

\subsection{Threefold coefficients}
For \texttt{a4.py} set $D_n(q)=[(y_1/y_2)^q] f_s^n$. The integer formula used is
\[
 D_n(q)=\sum_{j=0}^{n}\binom nj(-s)^j
 \sum_{\substack{|u|=|v|=j\\u-v=(q,-q,0,0,0)}}
       \binom{j}{u}\binom{j}{v},
\]
where the indices are nonnegative and the multi-index symbols are multinomials. It follows by expanding the two five-term sums separately. The direct sparse product in the root lattice checks the constant and all twenty shifted root coefficients for powers one through $21$ at $(p,s)=(11,3)$.

For $i=1,2$ the numerator for $1/f_s^i$ modulo $p^2$ at target order two is
$\mathscr C(2f_s(x^p)f_s^{p-i}-f_s^{2p-i})$ by Lemma~\ref{lem:dual-mod}. The coefficient of a root in $\mathscr C(f_s^{p-i})$ vanishes by the support bound. Thus the constant and common root coefficients of the numerator are
\[
 A=2(1-5s)D_{p-i}(0)-D_{2p-i}(0),\qquad
 B=-2sD_{p-i}(0)-D_{2p-i}(p).
\]
Since the target basis of numerators is $f_s,sg$, its coordinates are $(A-5B,A-5B+B/s)$. Keep the first row and subtract it from the second, using $sg=1-f_s$. This yields $C_s$ modulo $p^2$ at ordinary values. Without the unit tests it merely computes the reduced extraction matrix. The two tests use the first entry and the determinant divided by $p$, each reduced modulo $p$.

Write $h_1=h_D$ and $h_2=h_{D,2}$ for the two residues in this table.
\begin{center}
\small
\begin{tabular}{rrrrr@{\qquad}rrrrr}
\toprule
$p$ & $a$ & $h_1$ & $h_2$ & $\xi\bmod p^2$ & $p$ & $a$ & $h_1$ & $h_2$ & $\xi\bmod p^2$\\
\midrule
11&3&5&0&-- &31&22&10&22&549\\
13&11&5&6&24 &37&21&24&11&391\\
17&12&6&2&165 &41&35&39&29&240\\
19&8&4&8&103 &43&6&18&15&264\\
23&13&3&0&-- &47&20&24&41&631\\
29&4&16&20&120 &53&15&0&0&--\\
\bottomrule
\end{tabular}
\end{center}
Here $a=-1/7\bmod p$. The script enumerates every lift modulo $p^2$ when both tests pass and checks uniqueness of the vanishing entry. A dash indicates that the hypotheses fail. The table is a calculation of the fixed digit from Laurent coefficients. Its canonical interpretation uses the geometric proof in Section~\ref{sec:hv}.

\subsection{Elliptic coefficients}
The script \texttt{example.py} recomputes the elliptic extraction by multinomial coefficients and checks all five lifts at $p=5$, $a=1$ by an independent sparse multiplication. For the nine primes from $5$ through $31$ it checks \eqref{eq:ell-hw} on all 146 nonzero residues. It also counts points on \eqref{eq:ell-tate} on the 129 smooth disks and checks that the trace modulo $p$ is the first scalar. Of these disks 112 are ordinary. The computations check the conventions for the matrices and the examples. The limiting argument and the existence of the cycles are independent of the tables.

\subsection{Pairwise distances}
The script \texttt{pairs.py} uses the two coefficient implementations above. In the elliptic basis $(1/f^2,sg/f^2)$ write the raw rows as $(A,B),(C,D)$. Replacing the first basis vector by the difference of the two gives the entry $A+B-C-D$. For each ordinary disk in the two samples, the script checks that the $p$ entries exhaust $pW_2$ and for every $0\le i<j<p$ that
\[
 a\big(L_D(a+pj)-L_D(a+pi)\big)+p h_D(j-i)\equiv0\bmod p^2 .
\]
It tests $4\,726$ pairs on nine threefold disks and $30\,847$ pairs on $112$ elliptic disks. This checks the sign and the basis changes at the first nontrivial length. The passage to all lengths is the restricted-series argument in Theorem~\ref{thm:analytic-coordinate}.

\subsection{The quartic and its lattice}
For \texttt{quartic.py} take $D_n(q)=[x_1^q]f_s^n$ with zero exponents in the remaining variables. The multiplicities of the four vertices must be $(j+q,j,j,j)$, whence
\[
 D_n(q)=\sum_{4j+q\le n,\ j\ge0}
       \binom{n}{4j+q}\frac{(4j+q)!}{(j+q)!\,(j!)^3}(-s)^{4j+q}
                  \qquad(q\ge0).
\]
The row formula is the same as for the threefold with constant term of $g$ changed from $5$ to $0$. We check the determinant $4^7$ of the nineteen divisor classes, and compare the first test with the expansion in the quartic equation. Among $152$ smooth nonzero disks at primes $5$ through $37$, $124$ pass both tests. The $3\,196$ lifts give $44\,136$ unordered pairs. In the disk of Corollary~\ref{cor:k37} the calculation gives
\[
 (h_D,h_{D,2})=(4,4),\qquad \xi\equiv1088\bmod37^2,\qquad
 C_{1088}\equiv
 \begin{pmatrix}1299&0\\437&37\end{pmatrix}\pmod{37^2}.
\]

\subsection{Varying the target independently}
For a fixed vertex $\nu$ put $D_n(q)=[x^{q\nu}]f_s^n$ and write $c=[x^0]g$. All vertex coefficients in the three examples are one. The first numerator at the target $u$ is obtained by extracting
$2f_u(x^p)f_s^{p-1}-f_s^{2p-1}$ modulo $p^2$. The first term contributes only a multiple of $f_u$ since extraction of $f_s^{p-1}$ gives a constant. Write $A=-D_{2p-1}(0)$ and $B=-D_{2p-1}(p)$. The second contributes the invariant numerator $A+B(g-c)$. Solving
\[
        A+B(g-c)=(A-cB)f_u+(A-cB+B/u)ug
\]
gives the independent formula checked by \texttt{targets.py},
\[
 \lambda_1(s,u)\equiv-D_{2p-1}(0)+(c-u^{-1})D_{2p-1}(p)
              \equiv h_D(\xi-u)/a\pmod{p^2}.
\]
The last congruence follows from \eqref{eq:bivariate} and $\sigma_{\rm exc}(s)\equiv\xi\bmod p^2$. Here $\xi\bmod p^2$ is first found from the diagonal matrix alone. At that lift the triangular reduction also gives
$\mu_{\rm exc}/p\equiv h_{D,2}/h_D^2\bmod p$. We check this ratio and all target rows, including their bijectivity, on $245$ disks, $6\,019$ sources and $165\,437$ ordered pairs. The pair counts for the threefold, elliptic and quartic samples are $9\,729$, $64\,240$ and $91\,468$.

Run \texttt{python3 verify.py} from the extracted software directory with Python 3.9 or later and assertions enabled. The verifier checks the manifest and compares the six outputs byte for byte after text newline normalization. The full manuscript bundle also checks the labels, the dependency list and the order of first citation. Its optional \texttt{--compile} switch runs pdf\LaTeX{} three times in a fresh directory. The figures and bibliography are embedded in the source. The finite checks test normalizations, sample sizes and arithmetic identities. The proofs of the comparison, the deformation assertions and the analytic estimates do not depend on the samples.

\end{document}